\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs,longtable,array,enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage{indentfirst}
\hypersetup{pdftitle={Conditional semistable reduction in positive characteristic},pdfsubject={Semistable reduction over higher-dimensional bases},pdfkeywords={semistable reduction, positive characteristic, alterations, logarithmic geometry}}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{remark}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Bl}{Bl}
\DeclareMathOperator{\Frac}{Frac}

\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\rk}{rk}

\newcommand{\PS}{\operatorname{PS}}
\newcommand{\See}{\operatorname{See}}
\newcommand{\Eq}{\operatorname{Eq}}
\newcommand{\GEq}{\operatorname{Eq}^{\circ}}
\newcommand{\OO}{\mathcal O}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}

\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\gp}{\mathrm{gp}}

\newcommand{\red}{\mathrm{red}}

\newcommand{\main}{\mathrm{main}}

\newcommand{\inputcommit}{\texttt{f9d0f3ea45aac15c4ff1b89bf742a005a3d52b92}}
\title{Conditional semistable reduction in positive characteristic}
\date{December 8, 2026}
\begin{document}
\begin{abstract}
Assuming the fixed external resolution, marked local-uniformization,
residue-field refinement and stable-family inputs specified below,
we prove semistable reduction for
dominant morphisms of varieties in positive characteristic over bases of
arbitrary dimension. The base is altered and the reduced dominating
pullback is modified birationally. The resulting source and base are
regular, and the morphism has disjoint monomial blocks with exponent one.
This gives a conditional positive-characteristic form of the semistable
reduction conjecture formulated by Abramovich and Karu in 1997.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}
Semistable reduction seeks a regular model of a family whose singular
fibres are defined by products of distinct local parameters. Over a
higher-dimensional base, several such products occur simultaneously.
The products use disjoint sets of parameters. This condition controls
both the singularities of individual fibres and their variation over
intersections of boundary divisors.

The stable reduction theorem for curves of Deligne and Mumford
\cite{DM1969} and the work of Kempf, Knudsen, Mumford and Saint-Donat
\cite{KKMS1973} established the basic one-parameter models. The latter
work separates a geometric preparation from the subdivision problem
for a toroidal embedding. Mumford's introduction asks for a corresponding
theory over bases of higher dimension. Once the base has dimension at
least two, a normal-crossings divisor is no longer the appropriate
description of an entire fibre: equations such as
\(t_1=x_1x_2\) and \(t_2=x_3x_4\) have to occur together.

De Jong's alteration theorem \cite{deJong1996} provided regular
alterations in arbitrary characteristic and a method of organizing
them through families of curves. His treatment of families of curves
\cite{deJong1997} gives semistable models over much more general bases
after alteration. For a general family, the distinction between an
alteration of the source and a birational modification of its base
change is essential: the latter preserves the generic function field
once the extension on the base has been specified.

Abramovich and Karu formulated the higher-dimensional semistable
reduction conjecture in their 1997 preprint, published in 2000
\cite{AK2000}. For a projective family with geometrically integral
generic fibre, it asks for a projective alteration of the base and a
projective modification of the resulting family that make the morphism
semistable. They proved weak semistable reduction in characteristic
zero: the prepared morphism is toroidal, flat, and has reduced fibres,
and the base is regular. Their remaining combinatorial problem is to
make the source regular while retaining these relative properties.
Karu treated the corresponding subdivision problem in small relative
dimensions \cite{Karu2000}.

Adiprasito, Liu and Temkin solved the general combinatorial problem and
obtained semistable reduction in characteristic zero
\cite{ALT2019}. Their construction of subdivisions and lattice
alterations is a statement about monoids and polyhedra. Its geometric
application begins with a logarithmically smooth morphism. The
positive-characteristic argument below uses this combinatorial
construction after producing that geometric input. The same
separation appears over valuation rings in the work of Adiprasito,
Liu, Pak and Temkin \cite{ALPT2019}, where polystability accommodates
value groups that need not be discrete.

Relative desingularization introduces a second issue: a preparation
must preserve a previously prepared part of the family. Abramovich,
Temkin and W\l odarczyk developed relative principalization and
desingularization in characteristic zero \cite{ATW2020}. Their
relative approach requires modifications of the base to control
coefficient ideals. In positive characteristic, ordinary differential
operators do not distinguish all monomials. We use all coefficients of
the relative Hasse--Schmidt expansions. The resulting coefficient
ideals admit a preparation by modifications of the base, and the
prepared ideals preserve the entire previously logarithmically smooth
open subset.

For positive-characteristic geometry, the external inputs of this
paper are the resolution, marked local-uniformization, residue-field,
and generic stable-family statements in the fixed source identified in
Hypothesis~\ref{hyp:external}. The local-uniformization statement has
arbitrary algebraically closed nontrivially real-valued ground fields
with countable value group. Its output lies in the prescribed function
field and accommodates every finite set of marks. The generic
stable-family statements retain the original algebraic families,
their composition laws, and coefficients in every order. Their exact
declarations, including their hypotheses, specify the conditional
input \cite{LeanInputs,IAS2026}.

\begin{theorem}\label{thm:main}
Assume Hypothesis~\ref{hyp:external}. Let \(k\) be a field of
characteristic \(p>0\), and let \(f:X\to B\) be a dominant separated
morphism of integral separated schemes of finite type over \(k\).
There are a projective alteration \(g:B'\to B\), an integral reduced
dominating component \(X_{B'}^{\main}\) of \(X\times_B B'\), and a
projective birational morphism
\[
 h:X'\longrightarrow X_{B'}^{\main}
\]
such that \(X'\) and \(B'\) are regular and the induced morphism
\(f':X'\to B'\) is semistable in the sense of
Definition~\ref{def:semistable}. In particular, \(f'\) is flat with
geometrically reduced fibres. If \(F=k(X)\), \(K=k(B)\), and
\(L=k(B')\), then
\[
 k(X')=k(X_{B'}^{\main})=FL
\]
for the embedding corresponding to the selected component.
\end{theorem}

The theorem applies to arbitrary dimensions of the source and the
base. All finite extensions in its construction occur on the base.
The source modifications, normalizations, and auxiliary quotients are
taken in the selected compositum \(FL\). Applying the construction
simultaneously to the finitely many generic components gives the same
conclusion for their disjoint union after a common base alteration.

\subsection*{The relative construction}
The proof first fixes a principal vertical boundary. A complete base
state records centres on every finite alteration and modification of
the base, together with a normalized bounded real semivaluation.
Its coefficient ring is a rank-one valuation ring \(V\), with
algebraically closed fraction field \(C\). A state can have nonzero
support. The family over \(C\) is therefore obtained from the actual
base state, with all of its smooth generic components retained.

Over \(V\), a marked stable chart is constructed by embedding \(C\)
in a Hahn field with its actual value group. Finite algebraic carriers
make the ideals generated by all coefficient words finite. A graded
normalization and Veronese construction combine the generic components
into one ordinary blowup centre. This yields a modification of the
whole family over \(V\).

The valuation-ring model is then transported to a finite base model.
Flat closure identifies the entire generic family and both sides of
every carrier. After fixing this model and its lifting conductor,
finite-precision algebraization produces a good open containing the
whole selected closed fibre. An induction over the boundary strata
enlarges this to a genuine neighbourhood in the space of complete base
states. The lower-dimensional applications take place after deeper
strata have been removed; their boundary marks are consequently units
on their entire generic fibres.

Finite cubical gluing combines these neighbourhoods. The induction
first constructs ordinary extensions and then extensions preserving
the old good open. Its wall bound is the transcendence degree of the
fixed frame. The finite family to be glued is selected before the
gluing induction starts. Finally, coherent ideal extension and Cartier
padding assemble a fixed finite cover of the base. The resulting
global saturated logarithmically smooth morphism is converted into a
semistable morphism of regular schemes by the monoidal construction
and a strict finite flat scheme cover.

\subsection*{Conventions}
A variety is an integral separated scheme of finite type over a field.
An alteration is a proper surjective generically finite morphism of
integral schemes. A modification is a proper birational morphism.
Whenever a main pullback is specified, it means the reduced closure of
the chosen generic component; its normalization is taken in that
component's function field. Logarithmic structures on finite-type
field models are fine and saturated. The canonical logarithmic
structure of a nondiscrete valuation ring is allowed to be non-fine;
its finite coefficient charts are always recorded explicitly.
All chart assertions are made in the \(\et\)ale topology.
Ideals are coherent on Noetherian schemes and finitely
generated on valuation models. An ideal is vertical for a boundary
\(D\) if it restricts to the unit ideal away from the inverse image
of \(D\). A vertical ideal is admissible if it contains a positive
power of the boundary ideal locally.
\section{Models, families, and external inputs}\label{sec:inputs}

\subsection{Semistable and logarithmic models}
\begin{definition}\label{def:semistable}
Let \(S\) be a regular scheme. A morphism \(Y\to S\) is
\emph{semistable} if, at every geometric point of \(Y\), it admits
\(\et\)ale neighbourhoods and an \(\et\)ale comparison with
\begin{equation}\label{eq:semistable-chart}
 \Spec\frac{\OO_S[x_1,\ldots,x_n]}
 {\bigl(\prod_{j\in I_1}x_j-t_1,\ldots,
         \prod_{j\in I_r}x_j-t_r\bigr)}.
\end{equation}
Here \(t_1,\ldots,t_r\) are part of a regular system of parameters
at the base point, and \(I_1,\ldots,I_r\) are pairwise disjoint
nonempty subsets of \(\{1,\ldots,n\}\). Parameters outside their
union are free. The case \(r=0\) is allowed.
\end{definition}

The standard chart in \eqref{eq:semistable-chart} is regular: in its
local cotangent space, the equations eliminate the independent base
parameters \(t_i\). It is flat over \(S\). One may verify flatness
by the monomial basis in each disjoint block, or by successive use of
the flat hypersurface \(\OO_S[x_j:j\in I_i]/(\prod x_j-t_i)\).
Over a field, a square-free product generates a radical ideal, and
disjoint blocks preserve geometric reducedness. These properties
persist under \(\et\)ale localization.

We use additive notation for monoids. A fine saturated monoid is a
finitely generated integral monoid \(P\) such that
\(a\in P^{\gp}\) and \(na\in P\), for an integer \(n>0\),
imply \(a\in P\). Its sharp quotient is
\(\overline P=P/P^\times\). A homomorphism \(P\to Q\) is
integral if its pushouts by integral monoids are integral, and it is
saturated if it is integral and its pushouts by fine saturated monoids
are saturated. Logarithmic smoothness is used in its usual chart
sense \cite{Kato1989}: after choosing a chart \(P\to Q\), the
ordinary comparison to the associated monoid-algebra base change is
smooth, and the kernel and torsion part of the cokernel of
\(P^{\gp}\to Q^{\gp}\) have invertible order. Smooth relative
coordinates can be included so that the comparison is \(\et\)ale.

A regular scheme with a simple normal-crossings divisor carries the
divisorial logarithmic structure
\[
 M_S=\OO_S\cap j_*\OO_{S\setminus D}^{\times},
 \qquad j:S\setminus D\hookrightarrow S.
\]
All structures occurring below are vertical: the logarithmic
structure is trivial away from the selected boundary on the base.
A \emph{good model} is a model with actual integral saturated
logarithmically smooth charts over the prepared logarithmic base.
On a valuation ring it is given by a finite coefficient diagram of
such charts; its vertical logarithmic monoids and ordinary rings are
retained as part of the data. A good open is an open subset equipped
with these charts and their actual overlap identifications.

For an integral base \(S\), a chosen finite extension
\(L/k(S)\), and a specified component field \(M\) of the generic
pullback, a \emph{normal main pullback} means the normalization in
\(M\) of the reduced closure of that generic component. If several
component fields are retained, this operation is performed on their
disjoint union. All dominating comparisons are taken in these
specified fields.

\subsection{Algebraic families and their coefficient ideals}
\begin{definition}\label{inp:families}
An algebraic family near the identity on \(X/S\) consists of a
finite collection of affine diagrams with a common identity section,
two projections \(p,q:E\to X\), and a common parameter map
\(U:E\to\mathbb A^e_S\). The maps
\((p,U),(q,U):E\to X\times_S\mathbb A^e_S\) are both
\(\et\)ale near the entire identity section, on which \(U=0\).
In affine coordinates, completion along that section gives an
\(\OO_S\)-linear homomorphism
\[
 \tau:A\longrightarrow A[[U_1,\ldots,U_e]],
 \qquad \tau(a)\bmod(U)=a.
\]
The two projections, section, inverse, and finite composition laws are
maps on the algebraic diagrams. On overlaps, the parameters are
related by invertible formal substitutions with regular coefficients
and zero constant term, induced by these diagrams. The algebraic
diagram is called the \emph{carrier} of the expansion. A finite chain
is a finite ordered list of such families, with the specified
composition and restriction data.
\end{definition}

Writing
\(\tau(a)=\sum_{\alpha\in\NN^e}\tau_\alpha(a)U^\alpha\)
defines its Hasse--Schmidt coefficients. Multiplicativity is the
identity
\begin{equation}\label{eq:hs-leibniz}
 \tau_\alpha(ab)=
 \sum_{\beta+\gamma=\alpha}
 \tau_\beta(a)\tau_\gamma(b).
\end{equation}
For an ideal \(I\), its coefficient hull under a finite chain is
the ideal generated by all values \(D(a)\), where \(a\in I\)
and \(D\) is a finite word in the coefficient operators of the
chain. A strictly stable ideal has equal pullbacks under the two
actual carrier projections on a neighbourhood of the whole identity
section. The finite-carrier lemma below relates this equality to
coefficient stability.

On a good chart the \emph{full relative Hasse--Schmidt operators}
are all coefficients of the relative logarithmic Taylor expansion.
They include multiplicative changes of the relative logarithmic
coordinates and additive changes of the smooth coordinates, in every
order. Full stability means preservation by all of these operators.
For a multi-index \(\alpha\), write
\(|\alpha|=\sum_i\alpha_i\). If \(w\) is a bounded
semivaluation and \(0\le r\le1\), the Taylor norm is
\[
 \|a\|_{w,r}
 =\sup_\alpha |\tau_\alpha(a)|_w r^{|\alpha|}.
\]
For a finite ideal \(I=(a_1,\ldots,a_m)\) its ordinary norm is
\(|I|_w=\max_i|a_i|_w\). Boundedness makes this independent of
the chosen generators. The coefficient-ideal construction gives the
corresponding independence for the Taylor norms used below.

\subsection{The conditional package}
The external source is the original import of the resolution project
\cite{LeanInputs}, at the fixed commit
\[
 \inputcommit.
\]
The mathematical interfaces used from it are specified in the next
hypothesis. Appendix~\ref{app:interfaces} identifies the corresponding
declarations and their source contexts. A declaration with parameters
is used with all those parameters and hypotheses.

\begin{hypothesis}[External input package \(\mathcal E\)]
\label{hyp:external}
The following fixed-source statements hold with their stated
mathematical meanings.
\begin{enumerate}[label=\textup{(E\arabic*)}]
\item\label{hyp:absolute}
The absolute resolution, log-resolution, and principalization
statements for reduced finite-type schemes over perfect fields of
characteristic \(p\) hold. They give projective modifications in
the original function fields, regular outputs, and simple
normal-crossings total boundaries, and preserve their stated regular
or already prepared open sets. The stable refinements of these
statements are used with the finite algebraic families, stable ideals,
and prescribed good-open hypotheses occurring in their original
declarations.
\item\label{hyp:lu}
The marked same-field local-uniformization statement in
Hypothesis~\ref{hyp:marked-lu} holds.
\item\label{hyp:aux}
The generic word-flow, specialization, concrete-system, Hahn
automorphism, Gauss-extension, Hensel, tower, ball, toric-refinement,
coefficient, transport, descent, and corank component declarations
listed in Appendix~\ref{app:interfaces} hold. Their ambient fields,
coefficient-support conditions, finite-family and marking data,
radius bounds, and stability hypotheses are retained. This is the
fixed package of original component statements identified there.
\item\label{hyp:residue}
For every algebraically closed field \(\kappa\) of characteristic \(p\), the
original ordinary-field local-refinement statement
\(\operatorname{FieldExtensionProperty}(\kappa)\) holds:
for every integer \(n\ge0\), every original localized algebraic
frame over \(\kappa\) of effective dimension at most \(n\)
has a stable ideal seeing its prescribed region. The original frame,
region, Taylor comparison, and all quantifiers are those in
\texttt{LocalDominatingModels/LocalDominatingModels.lean}, and the
closed root is \texttt{fieldExtensionPropertyPosChar}. In the
vertical argument it is applied to an ordinary residue-field frame
with \(n\) equal to that frame's effective dimension.
\end{enumerate}
\end{hypothesis}

For clarity, we give the complete mathematical statement of the
local-uniformization input. Multiplicative valuations take values in
\(\RR_{\ge0}\), with \(|0|=0\). Write
\(V_C=\{c\in C:|c|\le1\}\) and
\(\Gamma_C=-\log|C^\times|\). The relative rational rank of
\((L,|\cdot|)/(C,|\cdot|)\) is
\(\dim_\QQ((\Gamma_L/\Gamma_C)\otimes_\ZZ\QQ)\).

\begin{hypothesis}[Marked same-field local uniformization]
\label{hyp:marked-lu}
Let \(C\) be an algebraically closed field of characteristic
\(p>0\), equipped with a nontrivial real valuation whose range is
countable. Let \(L/C\) be a finitely generated field extension
with a real valuation extending that of \(C\). There are
nonnegative integers \(r,s,c\), with \(r\) the relative
rational rank, \(s\) the transcendence degree of the residue-field
extension, and \(r+s+c=\trdeg_C L\), with the following property.

For every finitely generated bounded \(V_C\)-subalgebra
\(A\subset L\) with \(\Frac A=L\), and every finite subset
\(\Psi\subset L^\times\), there exist
\(0\ne\varpi\in V_C\), \(|\varpi|<1\), a local
\(V_C\)-subalgebra \(R\subset L\), and elements
\[
 x_0,\ldots,x_r,\quad y_1,\ldots,y_c,\quad
 W_1,\ldots,W_s\in L
\]
satisfying the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The ring \(R\) is the localization at the valuation centre
of a bounded \(\et\)ale algebra over
\[
 V_C[x_0,\ldots,x_r,y_1,\ldots,y_c,W_1,\ldots,W_s]
 /(x_0\cdots x_r-\varpi),
\]
where the displayed variables map to the named elements of \(L\),
and \(\Frac R=L\).
\item All \(x_i\) and \(y_j\) have norm less than one;
the values of \(x_1,\ldots,x_r\) are independent modulo
\(\Gamma_C\); and the residues of the \(W_l\) are
algebraically independent over the residue field of \(C\).
\item We have \(A\subset R\). Every \(g\in R\) can be
written \(g=a/b\), where \(a,b\in A\), \(b\ne0\), and
\[
 b=\gamma x_1^{e_1}\cdots x_r^{e_r}u,
 \quad \gamma\in C^\times,\quad e_i\in\ZZ,\quad u\in R^\times.
\]
\item Every \(\psi\in\Psi\) has such a monomial-times-unit
expression. If \(|\psi|\le1\), then \(\psi\in R\); if
\(|\psi|<1\), then \(\psi=\epsilon a\) for some
\(\epsilon\in C\) with \(|\epsilon|<1\) and \(a\in R\).
\end{enumerate}
\end{hypothesis}

The quantified ring \(R\), its charts, and the marked elements in
this statement all lie in \(L\). In later applications, a finite
list of prescribed rational functions, carrier coefficients, and
denominators is included in \(\Psi\) before the input is applied.
The order of these quantifiers will be retained throughout.

\subsection{Finite presentation and the scope of the interfaces}
The usual results on coherent ideals, flattening, normalization over
excellent Noetherian rings, and \(\et\)ale approximation are used
in their scheme-theoretic forms; specific statements are cited at
their applications. Over a valuation ring, finite presentation and
normalization require separate arguments, supplied in
Section~\ref{sec:valued}. The finite-carrier construction is made
over a Noetherian coefficient ring before completion or faithful-flat
descent is used.

The two coefficient conditions in the generic Hahn interfaces are
particularly useful. For a coefficient section \(k_0\subset C\)
and a Hahn embedding \(C\hookrightarrow\kappa((\RR))\), they
are
\begin{align}
 &\text{every coefficient of every }c\in C\text{ belongs to }k_0,
 \label{eq:coefficient-condition}\\
 &\operatorname{supp}(c)\subset\Gamma_C\quad(c\in C).
 \label{eq:support-condition}
\end{align}
Section~\ref{sec:valued} constructs an embedding with both properties,
fixing the selected coefficient section. The subsequent relative
construction uses the actual subgroup \(\Gamma_C\subset\RR\)
and finite transcendence degree over \(k_0\).
\section{Geometry of logarithmically smooth families}\label{hs:section}

On schemes of finite type over fields we use fine saturated log
structures. The canonical divisorial log structure of a valuation
ring need not be fine; every use over such a ring retains a finite
coefficient chart as specified in Section~\ref{sec:inputs}.
A monomial ideal is an ideal
locally generated by images of sections of the log structure.  A vertical
log structure on a scheme over an integral base is one whose restriction
to the generic fibre is trivial.  All schemes in this section are
Noetherian and quasi-compact, unless a valuation ring is explicitly
specified. All field bases in this section are perfect of
characteristic $p>0$. The absolute preparation hypothesis of
Section~\ref{sec:inputs} is understood throughout; arbitrary ground
fields are handled by the descent in Section~\ref{sec:main-proof}.

\subsection{Coefficient envelopes and relative logarithmic motions}

Let $A$ be a Noetherian ring.  A formal motion on $A$ is a homomorphism
\[
 \tau:A\longrightarrow A[[U_1,\ldots,U_e]],\qquad
 \tau(a)\bmod(U_1,\ldots,U_e)=a.
\]
Write $D_{\tau,\alpha}(a)$ for its coefficient of $U^\alpha$.
For finitely many such motions and an ideal $J\subset A$, define
$\mathcal H(J)$ to be the ideal generated by all
\[
 D_{\tau_1,\alpha_1}\cdots D_{\tau_l,\alpha_l}(a),
 \qquad a\in J,\quad l\geq 0.
\]
The term $l=0$ includes $J$.  The product formula for coefficients shows
that this is the smallest ideal containing $J$ and preserved by every
coefficient operator.  Noetherianity makes it a finite ideal; its
generators can be selected among the displayed, actual coefficient
values.

\begin{lemma}\label{hs:localization}
Coefficient envelopes commute with localization.  On a finite affine
atlas, motions related on overlaps by invertible formal changes of
parameters with zero constant term define a coherent coefficient
envelope.  Taking this envelope leaves an already stable restriction of
an ideal unchanged.
\end{lemma}

\begin{proof}
For $s\in A$ the unique extension to $A_s$ is
\[
 \tau(a/s^m)=\tau(a)\tau(s)^{-m}.
\]
The constant coefficient of $\tau(s)$ is the unit $s$.  Each coefficient
of its inverse is a polynomial in finitely many coefficients of
$\tau(s)$ and $s^{-1}$.  The coefficient product formula therefore shows
that $\mathcal H(J)A_s$ is stable and contains $JA_s$.  Minimality gives
$\mathcal H(JA_s)\subseteq\mathcal H(J)A_s$.  The reverse inclusion holds
because the original coefficient words remain coefficient words after
localization.

Under a zero-constant formal substitution, a coefficient of any fixed
degree is a finite linear combination of coefficients of bounded degree.
Applying the inverse substitution gives the converse implication for
stability.  Thus the locally defined envelopes agree on overlaps.
Their finite local generators give coherence.  The last assertion is
the same equality applied to the relevant open restriction.
\end{proof}

We will also use the full relative logarithmic coefficient algebra.
Suppose $X\to S$ is integral, saturated and log smooth and, locally, has
an injective chart $P\to Q$ with free quotient
$L=Q^{\mathrm{gp}}/P^{\mathrm{gp}}$.  After an ordinary smooth comparison,
choose relative smooth coordinates $y_1,\ldots,y_s$ and a basis of $L$.
Let $\lambda_i(q)$ be the coordinates of the image of $q$ in that basis.
The logarithmic Taylor homomorphism has the form
\begin{align}
 \Theta(\chi^q)&=\chi^q
       \prod_{i=1}^{r}(1+Z_i)^{\lambda_i(q)},
       &&r=\rk L,\label{hs:taylor}\\
 \Theta(y_j)&=y_j+T_j, &\Theta(a)&=a\quad(a\in\OO_S).
\end{align}
Integer exponents, including negative ones, are interpreted as integral
binomial series.  At order $n$ this is a homomorphism into the quotient
by $(Z,T)^{n+1}$.  The logarithmic chart criterion identifies that
quotient with the principal-parts algebra of the exactified relative
diagonal; an étale comparison lifts its second structure map uniquely.
Consequently the coefficient operators are intrinsic.  We denote by
$\mathcal M_{X/S}(J)$ the smallest ideal containing $J$ and stable under
all these operators, at every order, and call it the full logarithmic
Hasse--Schmidt envelope.

\begin{lemma}\label{hs:base-change}
For an integral saturated log-smooth morphism with the preceding
charts, full logarithmic coefficient envelopes commute with logarithmic
base change, where ideals on the new source are total ideal images.
\end{lemma}

\begin{proof}
An integral saturated chart has integral saturated pushout under fs
base change.  Its underlying scheme product is therefore the ordinary
scheme product.  At the group level, for a new base chart $P'$,
\[
 (Q^{\mathrm{gp}}\oplus_{P^{\mathrm{gp}}}P'^{\mathrm{gp}})
                 /P'^{\mathrm{gp}}=L.
\]
Before removing units, the relative Taylor variables in
\eqref{hs:taylor} are unchanged.  The smooth coordinates and étale
comparison pull back.  The finite-order principal-parts algebras are
locally free with the same monomial bases; thus every new coefficient
operator is obtained from the old operators after scalar extension.
Coefficients of a scalar multiple of an old generator lie in the ideal
generated by its coefficient images, by the product formula.  Conversely
the old coefficients occur among the new ones. This proves equality
of the generated total ideal images.
\end{proof}

The following elementary observation identifies the motions that the
full coefficient algebra must preserve.

\begin{lemma}\label{hs:unit-ratio}
Let $A$ be a normal Noetherian domain and let
$\tau:A\to A[[U]]$ be a formal motion.  Suppose $J\ne0$,
$\tau(J)\subseteq\sqrt J[[U]]$, and
$0\ne m\in A$ satisfies $J\subseteq\sqrt{(m)}$.  Then
\[
                   \tau(m)/m\in A[[U]]^{\times},
                   \qquad (\tau(m)/m)(0)=1.
\]
In particular, the conclusion holds whenever $\tau$ is $R$-linear and
$m$ divides a nonzero element of the base domain $R$.
\end{lemma}

\begin{proof}
First $\sqrt J$ is stable.  Indeed, if $a^n\in J$, reduce $\tau(a)^n$
modulo any prime containing $J$.  The resulting power series lies in
a power-series ring over a domain and is zero, so $\tau(a)$ itself is
zero there.  Intersecting these primes proves the assertion coefficient
by coefficient.

Extend $\tau$ to the discrete valuation ring $A_{\mathfrak p}$ for each
height-one prime $\mathfrak p$.  This extension exists by the inverse
series formula in Lemma~\ref{hs:localization}.  If $m$ is a unit there,
its unit ratio is immediate.  Otherwise $J A_{\mathfrak p}$ is a nonzero
ideal contained in the maximal ideal.  Its radical is that maximal
ideal, which is stable.  For a uniformizer $\rho$ we therefore have
$\tau(\rho)=\rho v$ with $v\in A_{\mathfrak p}[[U]]$ and $v(0)=1$.
Writing $m=\epsilon\rho^a$ proves the required assertion in
$A_{\mathfrak p}[[U]]$.  Normality gives
$A=\bigcap_{\mathrm{ht}(\mathfrak p)=1}A_{\mathfrak p}$ inside its
fraction field.  Applying this equality to every coefficient gives
$\tau(m)/m\in A[[U]]$.  Its constant term is one.  For the last assertion
take $J=(d)$, where $0\ne d\in R$ and $d=ma$ in $A$.
\end{proof}

\begin{corollary}\label{hs:old-motions}
On a normal vertical log-smooth good open, a full logarithmic
Hasse--Schmidt ideal is stable under every relative formal motion
whose controlled boundary ideal is coefficient-stable.  This remains
true after adjoining finitely many nonzero base functions to the
boundary.
\end{corollary}

\begin{proof}
For the controlled boundary, apply Lemma~\ref{hs:unit-ratio} to its
stable ideal.  Every additional vertical chart monomial $m$ is a unit
on the whole generic fibre.  On a finite affine chart, clearing the
base denominators in its inverse gives $ma=d\ne0$ with $d$ on the base.
The last assertion of that lemma therefore applies.  This also covers
new boundary functions, which are fixed by a relative motion.

Each characteristic monomial is consequently mapped to itself times
a regular unit series with constant term one.  Send $Z_i$ in the
exactified diagonal to the corresponding unit ratio minus one, and
$T_j$ to $\tau(y_j)-y_j$.  These are regular, zero-constant series.
The uniqueness in the étale chart criterion identifies the resulting
finite-order map with $\tau$.  Hence each coefficient of $\tau$ is a
finite $\OO_X$-linear combination of full logarithmic coefficients.
Full coefficient stability implies the asserted stability.  Laurent
representatives for a relative character cause no change: the ratio
for a quotient is the quotient of the two regular unit ratios.
\end{proof}

\subsection{Preparation of full coefficient ideals by changing the base}

\begin{theorem}\label{hs:preparation}
Let $S$ be an integral scheme of finite type over a perfect field of
characteristic $p>0$, with a generically trivial fs log structure given
locally by nonzero functions.  Let $X\to S$ be quasi-compact, finitely
presented, integral, saturated and log smooth, with free relative
characteristic group quotients.  Let $J_1,\ldots,J_a$ be coherent ideals
stable under the full relative logarithmic coefficient algebra.
There is a projective birational base modification $S'\to S$ such that
$S'$ is regular with an SNC boundary mapping to the original log
structure, and each total image $J_i\OO_{X'}$ is monomial on
$X'=X\times_S S'$.  The same conclusion holds simultaneously for a
finite diagram of such families.
\end{theorem}

\begin{proof}
We give the proof for one ideal; direct sums perform the finite
simultaneous flattening.  Generic flatness supplies a dense base open
$S^0$ on which $J$ and $\OO_X/J$ are flat.  Apply flattening by a
$S^0$-admissible blowup to their direct sum
\cite[Tag 0815]{Stacks}.  This result applies to a quasi-compact
finitely presented source.  Write $S_1\to S$ for the blowup,
$X_1=X\times_S S_1$, and $E$ for its exceptional Cartier divisor.
Integral log smoothness makes $X_1$ flat over $S_1$.

The kernel of $J\otimes\OO_{S_1}\to\OO_{X_1}$ is supported over $E$;
locally each of its elements is killed by a power of an equation of
$E$.  Conversely all such torsion maps to zero, since that equation is
a nonzerodivisor on the base-flat algebra $\OO_{X_1}$.  The pure
transform of $J$ is therefore its total ideal image $J_1$.  In
particular $J_1$ is base-flat.  If $S_2\to S_1$ is any further dominant
map of integral bases, then $J_1\otimes\OO_{S_2}$ is base-flat and
maps generically injectively to $\OO_{X_2}$.  Its kernel is base
torsion, hence zero.  Thus $J_2$ remains exactly the total image and
remains base-flat.

Let $Q_1$ be the flat pure transform of $\OO_X/J$, and put
\[
 T_1=\ker(\OO_{X_1}\longrightarrow Q_1).
\]
The quotient is base-flat, $J_1\subseteq T_1$, and their generic fibres
are equal.  Moreover $T_1$ is exactly the inverse image of $J_\eta$ in
$\OO_{X_1}\otimes K(S_1)$: a section of the flat module $Q_1$ which
vanishes generically is zero.  This description and
Lemma~\ref{hs:base-change} show that $T_1$ is full-coefficient-stable.
The coherent quotient $T_1/J_1$ vanishes generically.  Its support has
constructible image on $S_1$ and that image misses the generic point.
A dense constructible subset of an irreducible Noetherian space
contains its generic point, so the closure of this image is proper.
If $H$ is a coherent ideal defining that closure, finite generation
gives an integer $b$ for which
\begin{equation}\label{hs:bounding-ideal}
                       H^bT_1\subseteq J_1\subseteq T_1.
\end{equation}
The exact sequence with quotient $Q_1$ remains exact after every base
change.  Under a further dominant integral base change, all the
flatness assertions and inclusions just established therefore persist.

Apply absolute resolution and principalization on the base to $H$
and the finitely many original boundary functions.  The result $S'$
is regular with SNC boundary.  Locally the image of $H^b$ is generated
by a base monomial $h$.  On the ordinary integral saturated log
pullback $X'$, write $J'$ and $T'$ for the preceding total image and
flat-quotient kernel.  We have
\begin{equation}\label{hs:bounding-function}
 hT'\subseteq J'\subseteq T',\qquad
 J'\text{ flat over }S',\qquad
 \OO_{X'}/T'\text{ flat over }S'.
\end{equation}

We prove monomiality at a closed point of each geometric fibre.
Complete the regular local base and extend its coefficient field
faithfully flatly to an algebraic closure.  Denote the resulting
complete regular local ring by $R$.  Its boundary parameters remain
regular parameters.  At the chosen point, use a sharp integral chart
$P\to Q$, with $P=\NN^m$ given by those SNC parameters, and the ordinary smooth coordinates in
\eqref{hs:taylor}.  The completed source is the completed relative
monoid algebra with formal variables $y_1,\ldots,y_s$.

Set $L=Q^{\mathrm{gp}}/P^{\mathrm{gp}}$.  For each occurring weight
$\lambda\in L$ there is a unique minimal representative $q_\lambda$
such that
\begin{equation}\label{hs:weight-module}
 \{q\in Q:q\bmod P^{\mathrm{gp}}=\lambda\}=q_\lambda+P,
 \qquad A_\lambda=R\chi^{q_\lambda}.
\end{equation}
Here the integral refinement criterion gives a common lower
representative for any two elements in the displayed set.  This set
is a finite $P$-set: intersect the rational cone of $Q$ with the
corresponding lattice coset and use a bounded fundamental polytope
for $P$.  Taking common lower representatives of a finite generating
set gives the minimum; sharpness makes it unique.  This is the
integral-monoid criterion recorded in
\cite[Remark 3.2.3]{ATW2020}.

We next extract the individual weights in characteristic $p$.
On a monomial of integer weight $n$ in one direction, the coefficient
operator of order $p^j$ multiplies by $\binom{n}{p^j}$, the $j$th
$p$-adic digit of $n$ in the prime field.  This formula holds for
negative integers as well, by the binomial series.  If $a_{ij}$ are
the digits of a selected weight in a basis of $L$, then
\begin{equation}\label{hs:digit-projector}
 \prod_{i=1}^{r}\prod_{0\leq j<e}
       \left(1-(D_{i,p^j}-a_{ij})^{p-1}\right)
\end{equation}
projects onto its congruence class modulo $p^eL$.  On each quotient
by a power of the maximal ideal only finitely many sharp monomial
weights occur.  Choose $e$ separating them.  The multiplicative
operators preserve this adic filtration.  Increasing the power and
then $e$ gives the projection onto a single weight in the completed
ring.  A coefficient-stable ideal is closed, so it contains each
projected component.

For the ordinary formal variables, additive coefficients satisfy
\begin{equation}\label{hs:additive-extraction}
  \sum_{\alpha\in\NN^s}(-y)^\alpha D^{[\alpha]}(f)=f|_{y=0}.
\end{equation}
The sum converges adically: its terms with $|\alpha|\geq n$ lie in
$(y)^n$.  Applying it to $D^{[\beta]}(f)$ extracts the coefficient of
$y^\beta$.  Thus every full-coefficient-stable completed ideal is
generated by ideals $I_\lambda\subseteq R$ times
$\chi^{q_\lambda}$, independently of $y$.  Weight projection followed
by $y=0$ is an $R$-linear idempotent preserving the ideal.  Its image
on the ideal is $I_\lambda\chi^{q_\lambda}$, an $R$-module direct
summand.

Apply this first to $T'$.  The quotient in
\eqref{hs:bounding-function}, after the indicated completions, is
$R$-flat.  Its weight-zero-coordinate projection has image
$R/I^T_\lambda$.  This is a finite flat quotient of the local ring
$R$, so $I^T_\lambda$ is either $0$ or $R$.  Apply the same projection
to the flat ideal $J'$.  Its image $I^J_\lambda$ is a finite flat ideal
of $R$.  It vanishes if $I^T_\lambda=0$.  Otherwise
\[
                  hR\subseteq I^J_\lambda\subseteq R.
\]
A nonzero finite flat ideal of a local domain is free of rank one;
write it as $(a_\lambda)$.  The inclusion shows $a_\lambda\mid h$.
Since $R$ is a regular local unique factorization domain and $h$ is
a boundary monomial, $a_\lambda$ is a unit times a boundary monomial.

Choose finitely many homogeneous generators of the completed ideal.
Discarding their units, they are products of the actual base boundary
parameters and actual chart sections $\chi^q$.  Let $K$ be the ideal
generated by these products in the algebraic local chart.  Then
$K\widehat A=J'\widehat A$ under the faithfully flat completed
geometric local map, hence $K=J'$.  All completions used here are of
Noetherian rings; flatness of the completed modules follows from
flatness of local completion.  Thus these are algebraic monomial
generators.  Their ideal equalities extend to neighbourhoods.  The
complement of the monomial locus in a geometric fibre is closed;
if nonempty it contains a closed point, already treated above.
Monomiality follows at every point.  Applying the same argument after
the common finite flattening and base principalization proves the
simultaneous assertion.
\end{proof}

The total-image formulation has a useful consequence.  Once an ideal
in Theorem~\ref{hs:preparation} is monomial, its ideal-image equality
and monomiality survive every later log base change.  The family
remains integral, saturated and log smooth.  A later normalized main
pullback is identified with this ordinary pullback whenever the
normality criteria below apply.

\subsection{Normality and finite toroidal preparation}

\begin{lemma}\label{tor:normal-base}
Let $R$ be a normal Noetherian domain containing a field, with generically trivial log
structure and a chart $P=\NN^m\to R$ taking nonzero values.  Let
$P\to Q$ be integral and saturated, with $Q^{\mathrm{gp}}$ torsion-free
and $Q^{\mathrm{gp}}/P^{\mathrm{gp}}$ free.  A log-smooth scheme with
this chart over $\Spec R$ is normal.
\end{lemma}

\begin{proof}
The integral toric map is flat.  Its source semigroup algebra is
Cohen--Macaulay and its base polynomial algebra is regular; hence its
geometric fibres are Cohen--Macaulay.  Saturation makes them
geometrically reduced.  These two fibre properties survive base
change and the smooth comparison in the chart criterion.  The flat
depth formula and $S_2$ for $R$ now give $S_2$ for the source.

At a source point of codimension one, flat going-down bounds the
height of its image by one.  Above the generic point the source is
log regular over a field, hence normal.  Above
a height-one point of $\Spec R$, the base local ring is a DVR.  The
source local ring has dimension one, and its quotient by a base
uniformizer is zero-dimensional and reduced.  This local quotient
is a field, so the maximal ideal of the source local ring is
generated by that uniformizer.  It is a regular local ring.  The
source therefore satisfies $R_1$, and Serre's criterion proves the
claim.
\end{proof}

\begin{lemma}\label{tor:face}
For a chart $P=\NN^m\to Q$ as in Lemma~\ref{tor:normal-base}, let
$F\subseteq Q$ be a face and $E\subseteq P$ its inverse image.
Then $E\to F$ is integral and saturated, and
\[
       F^{\mathrm{gp}}\cap P^{\mathrm{gp}}=E^{\mathrm{gp}}.
\]
In particular $F^{\mathrm{gp}}/E^{\mathrm{gp}}$ is free.  If a reduced
closed base $Z$ kills precisely the complementary base characters,
the ordinary selected face trace is
\[
             \OO_Z\otimes_{\ZZ[E]}\ZZ[F],
\]
with the inherited smooth or étale factors.
\end{lemma}

\begin{proof}
The integral refinement of an equality between elements of $F$
stays in $F$: the face property forces every summand into that face.
The corresponding terms in $P$ lie in $E$, proving integrality.
Write $P=E\oplus\NN^a$.  For a saturated monoid $E'$ under $E$, form
$P'=E'\oplus\NN^a$.  The pushout $Q\oplus_P P'$ is saturated.
A supporting integral linear form for $F$, zero on $E'$ and positive
on the complementary generators, identifies $F\oplus_E E'$ with
its zero face.  A face of a saturated monoid is saturated, proving
the assertion.  If $p_1-p_2\in F^{\mathrm{gp}}$, write
$p_1+f_2=p_2+f_1$ with $f_i\in F$.  Integral refinement and the face
property put the corresponding $P$-summands in $E$, giving
$p_1-p_2\in E^{\mathrm{gp}}$.  The quotient embeds in the original
free relative group and is therefore free.  Killing the monomials
outside the selected faces in the chart presentation gives the
stated algebra.  In particular this operation uses the selected
face, with its actual label, and the normality lemma applies after
the lower base has been prepared.
\end{proof}

\begin{lemma}[The log-smooth entrance for a monomial algebra]
\label{tor:monomial-entrance}
Let $R_B$ be a regular SNC chart over a perfect field $k$, with
boundary coordinates $t_1,\ldots,t_a$, and put $P=\NN^a$.
Suppose $c_i=u_i t^{\beta_i}$ with $u_i\in R_B^\times$ and
$\beta_i\in\ZZ^a$. Let $M_0$ be the actual lattice generated
by finitely many exponents $m_i$, and let
\[
 D_0=R_B[c_i\chi^{m_i}]\subset K_B[M_0],
 \qquad K_B=\Frac R_B.
\]
Its normalization in its existing field is a log-smooth
monomial target with free relative group $M_0$. The source
lattice remains $M_0$; integrality and saturation of the base
morphism are obtained by the subsequent base preparation.
\end{lemma}

\begin{proof}
After shrinking, the SNC chart map to $\Spec k[P]$ is smooth:
the base and all its boundary intersections are smooth over the
perfect field. Remove the unit factors $u_i$ from the algebra
generators. Let $Q\subset P^{\mathrm{gp}}\oplus M_0$ be the
submonoid generated by $P$ and all $(\beta_i,m_i)$. Then
\[
 Q^{\mathrm{gp}}=P^{\mathrm{gp}}\oplus M_0,
 \qquad D_0=R_B\otimes_{k[P]}k[Q].
\]
Indeed $R_B$ is flat over $k[P]$, so tensoring the monoid-algebra
inclusion into $k[P^{\mathrm{gp}}\oplus M_0]$ stays injective;
its image in $K_B[M_0]$ is the displayed actual algebra.

Saturate $Q$ inside this same group. The algebra
\[
 D_1=R_B\otimes_{k[P]}k[Q^{\mathrm{sat}}]
\]
is finite and birational over $D_0$. It is smooth over the
normal semigroup algebra $k[Q^{\mathrm{sat}}]$ and still
injects into $K_B[M_0]$, so it is normal and is the specified
normalization. The map $P\to Q^{\mathrm{sat}}$ has zero
group kernel and free group cokernel $M_0$. Its actual monoid
algebra comparison is the identity, so the log-smooth chart
criterion applies.
\end{proof}

For a finite list of scalar coefficients one first resolves the
coefficient base and principalizes their numerator and denominator
divisors, using E1. The lemma then applies on a finite SNC atlas.
It also gives the entrance for a finite coefficient diagram over
the fixed $V$: descend the coefficients, perform this base
preparation, and lift the prepared base through $\Spec V$.
Any finite coefficient-field extension embeds in the already
algebraically closed $C$. These operations precede the following
preparation of an already log-smooth diagram.

\begin{proposition}\label{tor:finite-preparation}
Consider a finite diagram of already log-smooth models over a
quasi-projective integral base, with finite fs chart and overlap
data, specified main function fields, and geometrically integral
generic fibres.  Assume the models have Zariski log charts and a
finite global fan.  Include any already prescribed coherent source
log blowups in the diagram.  After a projective base alteration, the
normalized main ordinary pullback of every model is integral,
saturated and log smooth, with free relative characteristic group
quotients.  The base can be chosen regular with an SNC boundary.
The operation consists of the base alteration and these
normalized main pullbacks.
Equal old centre rings, together with the same base map and retained
lift, remain equal after this operation.
\end{proposition}

\begin{proof}
First resolve and principalize the finite boundary on the base.
For every cone $\sigma$ of every source fan and every face of
$\sigma$, retain its image under the map $p:N_\sigma\to N_\tau$ to
the base cone.  Make a common rational hyperplane subdivision of
the base so that each of these finitely many images is a union of
cones.  This subdivision is coherent.  Indeed, embed the base
cones using the global SNC divisor labels into coordinate cones
in $\RR^d$, extend the finitely many supporting forms to $\RR^d$,
clear their denominators, and sum their absolute values.  A large
linear boundary function converts the negative of this support
function into a minimum of finitely many nonnegative integral
linear forms.  The corresponding sum of products of boundary
ideals realizes the subdivision by a normalized blowup.  A further
coherent regular subdivision of the base retains the property.

Over a new cone $\tau'$ the induced source cones are exactly
\[
                         \sigma\cap p_{\RR}^{-1}(\tau').
\]
Every face of such a cone is obtained using faces already retained
in the construction.  Each therefore maps onto a base cone.  This
is the cone description of the normalized main ordinary pullback;
cf.\ \cite[Lemma 2.1.1]{Molcho2021}.

For a resulting surjective cone map $\sigma\to\tau$, take a Hilbert
basis $h_1,\ldots,h_s$ of $N_\tau\cap\tau$.  Each $h_i$ has a rational
lift in $\sigma$, so some positive multiple $d_i h_i$ has an integral
lift there.  Choose one integer $m$ divisible by all these $d_i$ for
all cone pairs and all faces.  Replace the base lattice by $mN_\tau$
and the source lattice by $p^{-1}(mN_\tau)$.  Then
\begin{equation}\label{tor:positive-surjection}
 p\bigl(p^{-1}(mN_\tau)\cap\sigma\bigr)=mN_\tau\cap\tau.
\end{equation}
This is a statement about positive monoids.  Since these monoids
span the lattices on their sharp cones, it also makes the dual
relative group quotient free.  The equational criterion for
integrality gives flatness.  Equivalently, equidimensionality of
these toric maps, the Cohen--Macaulay source and the regular base
give the same flatness conclusion. The chart map is log smooth,
since its relative group quotient is free. At a generic point of
a base boundary divisor, each generic fibre component is detected
by a source ray mapping onto that base ray. Equation
\eqref{tor:positive-surjection} for these faces sends the primitive
source generator to the primitive base generator. The associated
DVR ramification index is therefore one, and the fibre is regular
at each of its generic points. The base is log regular, so the
codimension-one criterion of \cite[Theorem II.4.11]{Tsuji2019}
gives saturation. Theorem II.4.2 of the same reference, applied
also after residue-field extension, gives geometrically reduced
fibres.

Realize the dilation simultaneously by taking $m$th roots of the
global base boundary divisors.  The resulting root stack has finite
diagonalizable inertia and quasi-finite separated diagonal.  It has
a finite surjective scheme cover \cite[Theorem B]{Rydh2015}.  Take a
component dominating the original base, a projective Chow
modification, and its absolute resolution with the finite boundary.
The resulting regular SNC scheme $S'$ maps logarithmically to the
root stack: the pulled-back root divisors are Cartier divisors
supported on its boundary.  It is projective and generically finite
over the original base.  Integral saturated log smoothness survives
this log base change, whose underlying product is ordinary.
The source is log regular and hence normal.

Locally, integralization of the original chart product takes the
component containing the selected torus product.  Saturation is
finite over it.  The constructed source is therefore finite and
birational over the reduced main ordinary pullback and is normal.
It is its normalization in the specified composite field.  The same
construction on every object and arrow preserves the whole finite
diagram, including its actual étale comparisons, marked ideals,
units and inverse identities.

Finally suppose two selected centres have the same local subring
$R\subset F$ and the same map from the base local ring $A$.  At a
fixed new base centre $A'$ both ordinary pullbacks are localizations
of $R\otimes_A A'$.  Their selected main quotient and their integral
closure in the prescribed common composite field are identical.
Selecting the corresponding prime therefore gives identical new
local rings.  This proof also retains all finite ideal identities.
Relative Taylor data are preserved by Lemma~\ref{hs:base-change}.
\end{proof}

The required Zariski charts and finite global fan can be obtained
before making centre-ring comparisons.  A coherent log blowup gives
Zariski log structures \cite[Theorem 5.4]{Niziol2006}; a coherent
barycentric subdivision gives a global fan
\cite[\S5.2.9]{ALPT2019}.  On a log-regular scheme these are normalized
ordinary monomial blowups \cite[Proposition 4.3]{Niziol2006}.  After
the initial source preparation, Proposition~\ref{tor:finite-preparation}
restores integrality and saturation for the complete diagram.  A
primitive inclusion $P^{\mathrm{gp}}\subset Q^{\mathrm{gp}}$ also
removes unit discrepancies between actual base and source charts:
extend the unit homomorphism on $P^{\mathrm{gp}}$ along a lattice
splitting and rescale the $Q$-chart by its inverse.  This gives
commuting charts using existing units.

\subsection{Canonical-log valuation bases}

\begin{proposition}\label{tor:valuation}
Let $V$ be a rank-one valuation ring with algebraically closed fraction
field $C$, and give it the canonical log structure $V\setminus\{0\}$.
Suppose a finite diagram of integral saturated log-smooth $V$-models
has finite relative chart, overlap and cofinality data.  Their ordinary
pullbacks from prepared coefficient bases are normal.  For vertical
log structures their log structure is
\[
                \OO_Y\cap\OO_Y[1/\pi]^{\times}
\]
for any fixed nonzero nonunit $\pi\in V$.  A prescribed coherent
monomial log blowup is the finite normalization, in the same field,
of the ordinary blowup of its total monomial ideal.
\end{proposition}

\begin{proof}
Descend the finite rings, relative monoids, overlaps, equations,
marked functions and their inverses to a finitely generated
integral coefficient ring contained in $V$.  Resolve this base and
its finitely many nonzero boundary functions.  Properness lifts
$\Spec V$ to the resulting model.  If a finite field extension is
used in Proposition~\ref{tor:finite-preparation}, choose its embedding
in $C$ and again lift by properness.  Thus the valuation field itself
remains fixed.

Consider all subsequent finite coefficient subalgebras in $V$,
followed by resolution of the base and its finite boundary.  Localize
at the selected centre.  The resulting regular SNC local rings
$R_i\subset V$ form a directed system: a ring containing two finite
sets of coefficients, followed by the common graph closure and
resolution, dominates both chosen models.  Every element of $V$
can be included.  Every nonzero element can also be included in
the boundary.  More explicitly, rank one gives
$\pi^n/a\in V$ for sufficiently large $n$; including
$a(\pi^n/a)=\pi^n$ shows that the divisor of $a$ is supported in
the prepared divisor of $\pi$.  Units are included with their
inverses.  Consequently
\[
                 V=\varinjlim R_i
\]
both for rings and for their specified canonical-log data.

Let $A_i$ be a source algebra over $R_i$ on a retained component.
Its ordinary pullback is log regular and therefore normal.  It is
flat over $R_i$.  These flatness assertions make the transition
maps injective on the retained generic component.  Their union is
the ordinary $V$-algebra $A$.  If a fraction is integral over $A$,
its numerator, denominator, monic equation and the equation's
coefficients occur at one finite stage.  Normality of that stage
places the fraction in $A$.  Thus $A$ is normal, componentwise
when several generic components are retained.

Every vertical log monomial is a unit after inverting $\pi$.
Conversely, a regular function $f$ which is such a unit satisfies
$fg=\pi^n$ on a suitable affine chart.  Include this finite identity
at a regular SNC coefficient stage.  Its log-regular source has the
divisorial log structure of the complement of its boundary, and
$f$ is a section of that structure.  Pulling back gives $f$ in the
original log structure.  This proves the stated identification.

For the final assertion, descend the given log blowup with its ideal
$I$ to a prepared coefficient model.  There it is finite over the
ordinary blowup by \cite[Proposition 4.3]{Niziol2006}.  Prepare the
whole finite diagram by Proposition~\ref{tor:finite-preparation} and
pull it back ordinarily to $V$.  Its source $Z$ is normal by the
preceding argument and finite over the pulled-back old blowup.
The ideal $I\OO_Z$ is an invertible nonzero monomial ideal, so the
blowup universal property factors this map through
$\Bl_{I\OO_Y}Y$.  The latter is a closed subscheme of the old
blowup's pullback, by the degreewise Rees surjection.  The factor
is therefore finite.  It is birational in the specified field, since
the monomial centre is the unit ideal on the generic fibre.  This
identifies $Z$ with the claimed normalization and proves finiteness
of that normalization.  The argument applies successively to a
finite prescribed monomial tower.
\end{proof}
\section{Valued fields and finite algebraic presentations}\label{sec:valued}

Throughout this section, $C$ is an algebraically closed field of
characteristic $p>0$, equipped with a nontrivial real nonarchimedean
absolute value.  Put
\[
 V=\{c\in C:|c|\leq1\},\qquad
 \mathfrak m=\{c\in C:|c|<1\},\qquad k_0=V/\mathfrak m.
\]
We also use $k_0$ for a specified coefficient section in $V$.  We assume
that $\trdeg_{k_0}C$ is finite and that the additive value group
$\Gamma_C=-\log|C^\times|\subset\RR$ is countable.  In the global
application $\Gamma_C$ has finite rational rank.  Fix
$0\ne\pi\in\mathfrak m$.  The rank-one hypothesis implies
$C=V[1/\pi]$.  An ideal on a finite-type $V$-scheme is called
\emph{admissible} if it is finitely generated and contains a power of
$\pi$ locally.  Quasi-compactness makes the power uniform.

\subsection{Finite presentations and their coefficient operators}

We use algebraic presentations in the following concrete sense.  On an
affine chart $\Spec A$, a presentation consists of a finitely presented
algebra $E$, two maps
\[
 s,t:A[U_1,\ldots,U_d]\longrightarrow E
\]
which are \emph{both} \'etale, and a common identity section
$\sigma:E\to A$.  Both maps send $U_i$ to the same parameter, and
$\sigma(U_i)=0$.  Completion along the section identifies $E$ with
$A[[U_1,\ldots,U_d]]$ formally via $s$.  The other map has expansion
\begin{equation}\label{val:expansion}
 \tau(a)=\sum_{\alpha\in\NN^d}D_\alpha(a)U^\alpha,
 \qquad D_0=\id.
\end{equation}
When a carrier is used on a centre local ring, it means the
centre germ of a finite affine carrier diagram, with any indicated
section-unit restrictions. Finite generators and identities are
spread to one affine neighbourhood before taking the centre
localization.
The finite atlas carries the given inverse, group-law, and
reparametrization identities.  A presentation over $V$ fixes $V$.
An ideal $I\subset A$ is \emph{stable} if
$D_\alpha(I)\subset I$ for every $\alpha$ and every presentation in the
specified finite list.  The Leibniz identity is
\begin{equation}\label{val:leibniz}
 D_\alpha(ab)=\sum_{\beta+\gamma=\alpha}
 D_\beta(a)D_\gamma(b).
\end{equation}
All stability statements below concern every coefficient in
\eqref{val:expansion}.

\begin{definition}[Controlled chains and admissible frames]
\label{val:admissible-frame}
A controlled local presentation on a model with function field $F$
is a presentation as above, realized by its identity branch
$E\subset F[[\mathbf U]]$, with a fixed element $T\in A$ and
indicators $\varepsilon_i\in\{0,1\}$. It satisfies
$\tau(T)=T$ and the complete group law
\[
 (U\star W)_i=U_i+W_i+\varepsilon_i T U_iW_i.
\]
It also has the following residue-rationality property. At every
prime $q\subset E$ containing the common image of $T$, both maps
on residue fields
\[
 \kappa(s^{-1}q)\longrightarrow\kappa(q),\qquad
 \kappa(t^{-1}q)\longrightarrow\kappa(q)
\]
are isomorphisms. Explicitly, for every $e\in E$ there are
$n,d\in A[\mathbf U]$ with $s(d)\notin q$ and
$s(d)e-s(n)\in q$, and there are such $n,d$ for $t$ as well.
This condition holds on the entire radius-zero locus.

An admissible valued frame consists of a normal finite-type flat $V$-model,
smooth over the complement of its specified vertical boundary,
a rational split-torus grading of its source field, and a finite
ordered atlas of controlled presentations. The coefficient base
is fixed by every presentation. The
boundary ideals are preserved. Each radius is either zero or
a nonzero vertical monomial. The torus and every earlier family
commute with a later one up to a regular invertible formal
substitution of parameters: in two parameter blocks the second
block is replaced by $g(U,W)$ with
$g(0,W)=W$ and $g(U,0)=0$, while the first block is retained.
The overlap substitutions have invertible linear part.

There is one further condition on the locus where a radius $T$
is a unit. That locus carries actual good relative charts,
retained as part of the frame. On those charts the word consisting
of the torus and that presentation is logarithmically submersive: for relative log
coordinates and ordinary smooth coordinates, some square minor
of its linear coefficient matrix, using normalized expressions
$\tau(x)/x$ in the logarithmic directions, is a unit. Equivalently,
after selecting those parameters, formal inversion expresses the
entire relative Taylor ball as a substitution in that word.
This is a condition on the locus where it is used, and is vacuous
for a zero radius.

An admissible finite-base frame consists of a normal finite-type
model, smooth over $D(\pi)$, with the same grading, base-linear
controlled carriers, boundary and compatibility data. The flatness
needed in transfer is obtained by the flattening step of
Proposition~\ref{tr:exact-reference}. Its actual finite diagram is
retained on passage to a supported coefficient state. The
normalized generic-component closures over $V$ are torsion free
and hence $V$-flat. The degree-zero
field dimension $n$, torus rank $j$, and the defect bound $m$
are the invariants specified in \eqref{cube:defect-invariant}.
The defect bound is imposed only on the region under
consideration. The initial empty-chain frame satisfies all the
chain conditions. New families in the ball construction and
restricted families below are retained with these conditions.
\end{definition}

\begin{lemma}[Finite coefficient modules]\label{val:coefficient-module}
Let $E/A[U]$ be a finitely presented \'etale algebra with a section
$\sigma:E\to A$.  For a finite vector $b\in E^r$, let $N\subset A^r$
be the module generated by the coefficient vectors of its expansion
along the section.  Then $N$ is generated by finitely many actual
coefficient vectors.  There is $h\in E$ with $\sigma(h)=1$ such that
$b\in NE_h$.
\end{lemma}

\begin{proof}
Descend the finite diagram, including $b$ and the section, to
$E_0/A_0[U]$, where $A_0$ is a finitely generated algebra over the prime
ring.  Formal \'etaleness gives the unique expansion of $E_0$ along its
section.  Its coefficients lie in $A_0$, and their images are exactly
the coefficients over $A$.  The corresponding coefficient module
$N_0\subset A_0^r$ is finite because $A_0$ is Noetherian.  Choose its
generators among the coefficient vectors.  Thus $N$ is their image
module.

Write $J_0=\ker(E_0\to A_0)$ and
$E_0'=E_0[(1+J_0)^{-1}]$.  The ideal $J_0E_0'$ lies in the Jacobson
radical.  The section identifies its completion with $A_0[[U]]$.
Expressing every coefficient vector as an $A_0$-linear combination of
the fixed generators, and collecting the coefficients of each
generator, gives
$b\in N_0A_0[[U]]$.  Completion of the Noetherian ring $E_0'$ is
faithfully flat \cite[Tag 00MC]{Stacks}; hence $b\in N_0E_0'$.
Only finitely many denominators occur in this membership statement.
Their product is an element $h_0\in1+J_0$.  Its image $h$ has section
value one and has the required property.
\end{proof}

\begin{lemma}[Stable hull and the identity section]\label{val:stable-hull}
For finitely many algebraic presentations on a common finite atlas,
the smallest stable ideal containing a finite seed is finite.
Formation of this ideal commutes with localization.  If $I$ is a
finite stable ideal, then, after localizing a carrier by an element
with section value one,
\begin{equation}\label{val:two-sided-ideal}
 s(I)E_h=t(I)E_h.
\end{equation}
\end{lemma}

\begin{proof}
Descend the entire finite atlas and the finite seed to a common
Noetherian coefficient diagram.  Take the ideal generated by the
values of all finite words in all the coefficient operators on the
seed.  It is stable by \eqref{val:leibniz}, and it is generated by a
finite subset of those word values.  Base change gives a finite stable
ideal.  Every stable ideal containing the seed contains each word
value, proving its minimality.

For localization at $a$, expand
\[
 \tau(a)^{-1}=a^{-1}
 \left(1+\sum_{|\alpha|>0}a^{-1}D_\alpha(a)U^\alpha\right)^{-1}.
\]
Each coefficient on the right is a finite polynomial in the displayed
coefficients and $a^{-1}$.  Together with the Leibniz identity this
proves localization compatibility.  The stipulated invertible
reparametrizations give the same coefficient-stable subsheaf on
overlaps, so the affine hulls glue.

For \eqref{val:two-sided-ideal}, apply
Lemma~\ref{val:coefficient-module} to the expansions of finite
generators of $t(I)$, using the $s$-structure.  Their coefficients
belong to $I$, so $t(I)\subset s(I)$ on a section neighbourhood.
Apply the same argument to the inverse presentation and intersect
the two neighbourhoods.  Multiplying the two localizing elements
still gives section value one.
\end{proof}

The hypotheses of these lemmas are finite algebraic diagrams.
They will always be applied before restricting the whole diagram to
a supported point.  The group laws need not commute with one
another for the hull argument: the generators are all ordered words.

\begin{lemma}[Bounded algebraic series]\label{val:attained-norm}
Let $L$ be a real valued field and let
$f\in L[[U_1,\ldots,U_d]]$ be nonzero, algebraic over $L(U)$, with
bounded coefficients.  The supremum of its coefficient norms is
attained by a coefficient.
\end{lemma}

\begin{proof}
First let $d=1$.  A polynomial relation for $f$ with nonzero constant
coefficient gives $P_0(U)=f g$, where $0\ne P_0\in L[U]$ and $g$ is
a bounded series.  For $0<r<1$, the terms $|f_i|r^i$ tend to zero.
Let $e_r(f)$ be the largest index attaining their maximum.  The
ultrametric product formula gives
\[
 \|fg\|_r=\|f\|_r\|g\|_r,
 \qquad e_r(fg)=e_r(f)+e_r(g).
\]
Indeed, the coefficient at the sum of the two largest maximizing
indices has a unique summand of maximal norm.  Therefore
$e_r(f)\leq\deg P_0$ for every $r<1$.  Letting $r$ tend to one gives
$\sup_i|f_i|=\max_{i\leq\deg P_0}|f_i|$.

For several variables, adjoin independent Gauss units
$\lambda_1,\ldots,\lambda_d$ and substitute $U_i=\lambda_i T$.
The norm of the coefficient of $T^n$ is exactly
$\max_{|\alpha|=n}|f_\alpha|$.  A nonzero polynomial relation remains
nonzero because the $\lambda_i$ are algebraically independent.  The
one-variable result proves the assertion.
\end{proof}

\subsection{Normalization and saturated modules}

\begin{lemma}[Finite normalization]\label{val:normalization}
Let $A$ be a finite-type flat $V$-domain. Its normalization in $\Frac A$
is finite.  More generally, if $A$ is finite type and flat over $V$
and $A_C$ is normal, its integral closure in $A_C$ is finite.
\end{lemma}

\begin{proof}
In the first case, normalize $A_C$ in $\Frac A$.  This is finite,
since $A_C$ is a finite-type algebra over a field.  If $z$ is one of
its integral generators, choose $r$ so that the monic equation for
$\pi^r z$ has all coefficients in $A$.  Adjoining these finitely
many scaled generators gives a finite extension $A\subset B$ for
which $B_C$ is normal and geometrically reduced.  The height-one
normalization theorem over a separably closed valued field
\cite[\S3.5.5, Step 3]{Temkin2010} says that the integral closure of
$B$ in $B_C$ is finite.  Since $B_C$ is normal, this is the full
normalization in $\Frac A$.  The same theorem applied directly to
$A$ proves the second assertion; it allows a geometrically reduced
generic fibre with finitely many components.
\end{proof}

\begin{lemma}[Rank-one detection with finite strict conditions]
\label{val:rank-one-detection}
Let $A\subset F$ be a normal finite-type flat $V$-domain.
Every local ring $A_{\mathfrak p}$ is the intersection of its
height-one valuation localizations. If a valuation ring $O$ of
$F$ dominates $A_{\mathfrak p}$ and a finite set $T$ belongs
to $\mathfrak m_O$, there is a real rank-one valuation ring of
the same field dominating $A_{\mathfrak p}$ and having every
element of $T$ in its maximal ideal, provided
$A_{\mathfrak p}\ne F$.
\end{lemma}

\begin{proof}
For normal finite-type valuation models, horizontal divisor
local rings are DVRs, vertical generic local rings are real
rank-one valuation rings, and their intersection is the affine
ring \cite[Proposition 2.3]{GublerSoto2015}. To localize this
intersection, write a proposed fraction as $a/b$. Only the
finitely many divisor primes containing $b$ can be poles:
the support of the Cartier divisor $(b)$ is its finite
codimension-one support \cite[Corollary 2.12]{GublerSoto2015}.
For each such pole prime not contained in $\mathfrak p$, choose
an element of that prime outside $\mathfrak p$. A sufficiently
large common power of their product clears all these poles,
by rank one. The global intersection then proves membership
in $A_{\mathfrak p}$.

For the second assertion, normalize $A[T]$ in $F$. This is
finite by Lemma~\ref{val:normalization} and is contained in $O$.
Let $\mathfrak p'$ be its centre. Its spectrum is topologically
Noetherian: it is the union of the Noetherian generic-fibre
open and the Noetherian special-fibre closed subset. Thus
there is a finite nonzero ideal $J$ with
$\sqrt J=\mathfrak p'$. Normalize its blowup. The resulting
proper birational normal model is surjective, and the support
of the invertible ideal $J\OO$ maps onto
$V(\mathfrak p')$. It has finitely many codimension-one
components by the Cartier-support assertion just cited. Their
proper images cover the irreducible set $V(\mathfrak p')$,
so one component dominates that set. Its generic local ring
is the required rank-one valuation ring. Its centre is exactly
$\mathfrak p'$, so every element of $T$ stays in its maximal
ideal and it dominates the original local ring.
\end{proof}

\begin{lemma}[A denominator along the entire identity section]
\label{val:section-denominator}
Let $A$ be a normal finite-type flat $V$-domain, and let $E$
be a domain \'etale over $A[\mathbf U]$, with an injective
$A[\mathbf U]$-map $\alpha:E\to A[[\mathbf U]]$.
Write $\sigma:E\to A$ for its constant-term section. If
$b,c\in E$, $b\ne0$, and $x\in A[[\mathbf U]]$ satisfy
$\alpha(b)x=\alpha(c)$, there is $h\in E$ with
\[
                 \sigma(h)=1,\qquad hx\in E.
\]
The same conclusion holds for a twisted coefficient map
$a\mapsto\tau(a)$ with integral coefficients and identity
constant term, fixing the parameters.
\end{lemma}

\begin{proof}
Identify $x$ with $c/b$ in $\Frac E$ and put
$J=\ker\sigma$. The ring $E$ is normal. Suppose
$x\notin E_P$ for a prime $P\supset J$.
Lemma~\ref{val:rank-one-detection} gives a height-one prime
below $P$ detecting a negative value of $x$. Compose its
valuation with a valuation of its residue field dominating
the image of $E_P$. This produces a valuation ring dominating
$E_P$ in which $x^{-1}$ is strictly positive. Apply the second
part of that lemma to the one-element set $\{x^{-1}\}$.
We obtain a real rank-one absolute value $w$ such that
\[
 |x|_w>1,\qquad |U_i|_w<1,\qquad |a|_w\leq1\quad(a\in A).
\]
In the completed valued field, every series in
$A[[\mathbf U]]$ consequently converges: the tail of total
degree at least $n$ has norm at most
$(\max_i|U_i|_w)^n$. Evaluation defines a map to its valuation
ring $H$.

The inclusion $E\to H$ and the composite of $\alpha$ with
this evaluation are two $A[\mathbf U]$-maps whose residue
maps agree, because $e-\sigma(e)\in J\subset P$.
An unramified morphism has open diagonal
\cite[Tag 00US]{Stacks}. The inverse image of that diagonal
in $\Spec H$ contains its closed point, and hence is all of
$\Spec H$. The two maps are equal. Evaluating the displayed
relation therefore gives $b\operatorname{ev}(x)=c$.
Thus $\operatorname{ev}(x)=x$, contrary to $|x|_w>1$ and
$\operatorname{ev}(x)\in H$. This proves $x\in E_P$ for
every $P\supset J$.

The denominator ideal $D_x=\{h\in E:hx\in E\}$ consequently
satisfies $D_x+J=E$. Choose $h\in D_x$ with $1-h\in J$.
Then $\sigma(h)=1$, as required. With no parameter variables, the assertion
reduces to the same argument with evaluation equal to inclusion.

For the twisted map extend $\tau$ coefficientwise to
$A[[\mathbf U]]$. It is a continuous automorphism: recursion
on total degree constructs its inverse, since its reduction
modulo $(\mathbf U)$ is the identity. Conjugating the carrier
by this automorphism reduces to the untwisted assertion and
then transports the same section denominator back.
\end{proof}

Both lemmas also apply to localizations of finite-type normal
valuation models: all finite carrier data lie in one finite
localization, and the detected centres and section arguments
are unchanged.

We shall also use the following elementary version of Artin--Rees.
Its flatness hypothesis is attached to the quotient.

\begin{lemma}[Saturated Artin--Rees]\label{val:saturated-ar}
Let $A$ be a finite-type $V$-algebra, let $J\subset A$ be finite, and
let $M$ be a finite $A$-module.  Suppose $N\subset M$ and $M/N$ is
$V$-flat.  Then the graded module
\[
 \bigoplus_{q\geq0}(J^qM\cap N)
\]
is finite over the Rees algebra $\bigoplus_{q\geq0}J^q$.
Consequently there is $e$ such that, for $q\geq e$,
\[
 J^qM\cap N
 =\sum_{0\leq i\leq e}J^{q-i}(J^iM\cap N).
\]
\end{lemma}

\begin{proof}
The finite Rees module $\mathcal M=\bigoplus J^qM$ has quotient
\[
 \mathcal Q=\bigoplus J^qM/(J^qM\cap N)
 \subset(M/N)[u].
\]
This quotient is finite over the finite-type Rees algebra and is
$V$-flat, since it is torsion free.  It is therefore finitely
presented \cite[Tag 053E]{Stacks}.  Take a finite free module
surjecting onto $\mathcal M$.  The kernel of its composite
surjection onto $\mathcal Q$ is finite; its image in $\mathcal M$
is precisely the required graded kernel.  Choose homogeneous
generators and take their largest degree.
\end{proof}

\subsection{Hahn fields with the actual value group}

\begin{lemma}[Compatible Hahn embedding]\label{val:hahn}
There is an isometric embedding
\begin{equation}\label{val:hahn-embedding}
 C\longrightarrow k_0((\Gamma_C))
 \longrightarrow\Omega=\kappa((\RR)),
\end{equation}
fixing the chosen coefficient section, where $\kappa/k_0$ is any
algebraically closed extension of infinite transcendence degree.
Every coefficient of an element of $C$ belongs to $k_0$, and every
exponent occurring in its support is the value of an element of
$C^\times$.  The ambient-field conclusions in the generic input
hold for $C\subset\Omega$.
\end{lemma}

\begin{proof}
The group $\Gamma_C$ is divisible and the residue field is
algebraically closed.  Poonen's extension theorem
\cite[Theorem 2]{Poonen1993}, applied with the specified trivially
valued subfield $k_0$, gives the first embedding in
\eqref{val:hahn-embedding}.  The second extends coefficients and
includes the ordered group.  The coefficient assertion follows from
the first factorization.  If an exponent $\gamma$ occurs, then
$\gamma\in\Gamma_C$; by the definition of the actual value group,
there is $d\in C^\times$ with $-\log|d|=\gamma$.

For the ambient assertion, let $C\subset L\subset\Omega$ have
finite transcendence degree over $C$.  Then
\[
 \trdeg_{k_0}L
 =\trdeg_{k_0}C+\trdeg_C L<\infty.
\]
The two generic large-Hahn-field statements in the external input
apply to this finite transcendence degree.  They extend every
isometric $C$-embedding of $L$ into $\Omega$ to an isometric
$k_0$-automorphism of $\Omega$, and produce finite Gauss tuples over
$L$ of any prescribed positive radii.  The extending automorphism
fixes $C$, since its restriction to $L$ is $C$-linear.  Hahn
completeness and algebraic closedness give the remaining ambient
conditions.
\end{proof}

For completeness, the coefficient section needed here exists in the
application.  Lift a transcendence basis of the residue field over
the algebraically closed ground field to $V$.  The resulting
rational function field has trivial valuation.  Its algebraic
closure inside $C$ still has trivial valuation: otherwise a minimal
polynomial of an element of value different from one has a unique
term of largest absolute value.  Reduction maps that algebraic
closure onto the residue field, producing the desired section.

\begin{lemma}[Divisors of chart monomials]\label{val:monomial-divisor}
Let $R$ be the local ring at a valuation centre of a standard
\'etale chart over
\[
 V[x_0,\ldots,x_r,y_1,\ldots,y_s]
 /(x_0\cdots x_r-a),\qquad 0\ne a\in\mathfrak m.
\]
If $f,g\in R$ and $fg$ is a nonzero chart monomial, then $f$ and $g$
are chart monomials.  Here a chart monomial means a ground scalar
times a unit times a Laurent monomial in the $x_i$.
\end{lemma}

\begin{proof}
Choose a finite \'etale neighbourhood carrying $f,g$, the product
identity, and all its units and inverse units.  Descend this finite
diagram to a finitely generated domain $V_0\subset V$.  Apply the
absolute embedded resolution input to $\Spec V_0$ and its finite
boundary.  The resulting proper modification has regular base and
SNC boundary.  Its generic point is unchanged, so $\Spec V$ lifts
by the valuative criterion.

On a base chart $P=\NN^d$, write the divisor of $a$ as
$v=(v_1,\ldots,v_d)$.  The chart monoid after base change is
\[
 Q=P\oplus_{\NN}\NN^{r+1},
 \qquad 1\longmapsto v,\quad 1\longmapsto(1,\ldots,1).
\]
This monoid is saturated.  Indeed, for an integral representative
$(b,c)$ in its group, membership in its rational cone means that
some real $\lambda$ satisfies $b+\lambda v\geq0$ and
$c_j-\lambda\geq0$.  The integer $\lambda'=\min_jc_j$ is also
feasible, since $v_i\geq0$.  The relative group is free.  Hence the
resulting \'etale chart is log regular.  Since $fg$ is invertible
off its boundary, each factor is a section of its divisorial log
structure and is locally a unit times a monomial.

Let $E_0$ be the descended chart and $S'$ the resolved coefficient
base.  Along the chosen lift $\Spec V\to S'$,
\[
 (E_0\times_{\Spec V_0}S')\times_{S'}\Spec V
 =E_0\times_{\Spec V_0}\Spec V.
\]
Thus the unit and the factorization pull back to the original local
ring $R$.  Base parameters become nonzero ground scalars.  Eliminating
$x_0$ by $x_0\cdots x_r=a$ gives the asserted form in $R$.
\end{proof}

\begin{lemma}[The abstract chart entrance]\label{val:abstract-chart}
Let an original \texttt{ValuationChart} over $C$ have local ring
$R\subset K$ and coordinates $x_0,x_1,\ldots,x_r,y_1,\ldots,y_c,
W_1,\ldots,W_s$, with $x_0\prod_i x_i=\varpi\ne0$.
Keep all the original chart axioms: a finite bounded affine model
whose localization is $R$, generation of its maximal ideal by the
ground maximal ideal and $x_0,x_i,y_j$, the residue separability
condition, and $r+c+s=\trdeg_CK$. Then $R$ is the valuation-centre
localization of an \'etale algebra over the standard chart
\[
 B=V[x_0,\ldots,x_r,y_1,\ldots,y_c,W_1,\ldots,W_s]
       /(x_0\cdots x_r-\varpi).
\]
Its indicated coordinates and its element $\varpi$ are unchanged.
Consequently Lemma~\ref{val:monomial-divisor} proves the original
predicate \texttt{DivisorOfMonomialIsMonomial} for every abstract
chart over this ground.
\end{lemma}

\begin{proof}
Initially write $B_0$ for the actual subalgebra of $K$ generated by
the indicated coordinates. Enlarge the finite affine model in the
chart axiom by these finitely many elements, all of which already
belong to its localization. The resulting bounded finite-type
$V$-algebra $A$ still has $R=A_{\mathfrak q}$ at its valuation
centre. Put $\mathfrak p=\mathfrak q\cap B_0$. The original
\texttt{max\_eq} axiom gives
\[
 \mathfrak qR=\mathfrak pR:
 \quad f=\epsilon a_0+a'x_0+\sum_i a_ix_i+\sum_j b_jy_j
       \quad(f\in\mathfrak qR),
\]
where $\epsilon\in\mathfrak m_V$ and all the displayed coefficients
belong to $R$. The reverse inclusion follows from the valuation
centre. The \texttt{res\_sep} axiom supplies, for every residue
class of $R$, a polynomial over $V[W]$ vanishing on that class with
nonzero derivative. Hence $\kappa(\mathfrak q)$ is algebraic
separable over $\kappa(\mathfrak p)$. It is finite since $A$ is of
finite type over $B_0$. By \cite[Tag 02FM]{Stacks}, $B_0\to A$ is
unramified on a neighbourhood of $\mathfrak q$.

Both algebras are subalgebras of $K$, and $A$ is a domain. This
nonempty neighbourhood contains its generic point. Unramifiedness
there gives that $K/\Frac B_0$ is finite separable. Since
$x_0=\varpi/\prod_i x_i$, the field $\Frac B_0$ is generated over
$C$ by the $r+c+s$ elements $x_i,y_j,W_l$. The retained dimension
equality therefore makes these elements algebraically independent.
The evaluation map from the displayed standard ring $B$ to $B_0$
is now injective: after inverting the product of the $x_i$ it is the
injective Laurent-polynomial evaluation, and the standard ring
injects into that localization by its monomial normal form.
Thus $B=B_0$ as actual subrings of $K$.

This standard ring is normal. Indeed its diagonal monoid relation
is integral and saturated, as in the proof of
Lemma~\ref{val:monomial-divisor}, and
Proposition~\ref{tor:valuation} applies to its finite relative
chart. Its local ring $B_{\mathfrak p}$ is consequently a normal,
geometrically unibranch domain. The injective local map
$B_{\mathfrak p}\to R$ is essentially of finite type, has the
maximal-ideal equality just proved, and has separable residue-field
extension. By \cite[Tag 0GS6]{Stacks} it is a localization of an
\'etale ring map. Equivalently, the unramified factorization of
\cite[Tag 0395]{Stacks} gives a surjection from a local \'etale
algebra over this normal domain; its kernel must vanish because it
contracts to zero and the \'etale generic fibre is zero-dimensional.
This proves the asserted local presentation of the original $R$.

An original monomial is a ground scalar times a unit of $R$ times
a Laurent monomial in the $x_i$. If $f,g\in R$ and their product is
such a monomial, Lemma~\ref{val:monomial-divisor} applies to this
same local ring and these same coordinates, proving the required
factor assertion. The argument applies to every original abstract
chart over the fixed $C$, with its original parameter $\varpi$.
\end{proof}

\subsection{Marked Gauss charts}

We recall three terms of the local-chart input.  A nonzero
monomial $f$ is \emph{adapted} if $|f|\leq1$ implies $f\in R$
and $|f|<1$ implies $f\in aR$ for some $a\in\mathfrak m$.
A chart $R$ has \emph{monomial denominators over} $A$ if
$A\subset R$ and every $f\in R$ admits a nonzero chart
monomial $b\in A$ with $bf\in A$.  If a chart has
logarithmic coordinates $x_i$ and ordinary coordinates
$y_j,W_l$, let its logarithmic scale be $x_i$ in the first
directions and one in the others.  For a refinement, its
logarithmic Jacobian is the determinant of the dual
coordinate derivatives divided by the incoming
logarithmic scales.  The chart constant is the infimum
of the absolute values of these Jacobians over all
refinements.  A valuation is \emph{full} if some chart
has positive chart constant.  Its relative corank is
$\trdeg_CK-\operatorname{ratrk}(K/C)
 -\trdeg_{k_0}\widetilde K$, where $\widetilde K$ is the
residue field of the valuation of $K$ and
$\operatorname{ratrk}(K/C)$ is the dimension of its
value group modulo $\Gamma_C$ after tensoring with $\QQ$.

A one-parameter \emph{formal flow} on a finitely generated field
$L/C$ is a map $\tau:L\to L[[U]]$ with constant term the identity
and law
\[
 U\star W=U+W+cUW,\qquad |c|\leq1,\quad \tau(c)=c.
\]
It includes a cap $0<\rho<1$ and a finite local model $S$ at the
given valuation.  Its finite presentation consists of elements
$t_1,\ldots,t_D\in S$, a selected sublist $t_{b_1},\ldots,t_{b_r}$,
and $x_0\in S$ with
\[
 x_0\prod_{i=1}^rt_{b_i}=\varpi\in C^\times,
 \quad |x_0|,|t_{b_i}|,|\varpi|<1.
\]
The field $L$ is separable algebraic over $C(t_1,\ldots,t_D)$;
each $\tau(t_i)$ is polynomial in $U$; and $S$ is the local ring of
a monic standard \'etale extension of $V[t_1,\ldots,t_D,x_0]$.
All coefficients of $\tau(S)$ and of
$\tau(t_{b_i})/t_{b_i}$ lie in $S$.  The finite list $t_i$ is
allowed to be algebraically dependent.

Put $D_e(f)=[U^e]\tau(f)$ and
\[
 r(\tau)=\min\left(\rho,
 \sup\{r\leq1: |D_e(f)|r^e\leq|f|
       \text{ for all }f\in L,\ e\geq0\}\right).
\]
A radius is \emph{tight} if equality holds for some $e>0$ and
$f\ne0$.  A \emph{visible coefficient} on a local chart $R$ means
a positive-order coefficient which is a unit of $R$, either in the
expansion of some $f\in R$ or in the logarithmic expansion of a
boundary monomial.

\begin{proposition}[Marked Gauss extension]\label{val:marked-gauss}
Assume the external input package.  Let $K_0/C$ be finitely generated,
let $T=(T_1,\ldots,T_j)$ be algebraically independent over $K_0$, and
put $K=K_0(T)\subset\Omega$.  Give $K$ a full valuation in the
sense of the local-chart input and a finite compatible list of
parameter families containing every $T_i$-torus, with common
unit-radius Gauss parameter tuple $a=(a_1,\ldots,a_N)$ over $K$
and $N\geq1$. Let
$\tau_1,\ldots,\tau_h$ be formal flows forming a flow configuration
with these families.  This means that each flow evaluated at a
specified $T_i$ and a unit Gauss parameter is its specified family;
that $|T_i|=r(\tau_l)$; that the selected radius variables are fixed
by all flows and semi-invariant under all families; and that every
flow marked tight has a tight witness at this radius.

For every finite affine model $A$ at the valuation, every finite
$\Psi\subset K^\times$, every $g>1$, and every finite-transcendence
degree ambient subfield containing the parameters, there is a
finite Gauss tuple $u=(u_1,\ldots,u_s)$ with $0<|u_i|<1$ and a
valuation chart $R$ in $K(u)$ with the following properties.
\begin{enumerate}
\item $R$ has monomial denominators over $A[V[u]]$ and over
$B[V[u]]$ for every finite affine model $B$ defining one of the
flow rings $S$. Every element of
$\Psi$ and every $u_i$ is an adapted monomial.
\item Every original family extends, fixes $u$, and stabilizes $R$.
Every family representing any new $u_i$-torus stabilizes $R$.
\item For each $l$ one may select $z_l$ among the permitted old
radius variables and the $u_i$, with
\[
 |z_l|\leq\rho_l,\qquad |z_l|<g\,r(\tau_l).
\]
For a marked tight flow the original selected variable is retained.
For every extension of the flow fixing $u$,
\[
 z_l^eD_e(R)\subset R,
 \qquad z_l^eD_e(m)/m\in R
\]
for every boundary coordinate $m$ and every $e\geq0$.
If $|z_l|<\rho_l$, one of these positive-order coefficients is a
unit in $R$.
\end{enumerate}
All field adjunctions in this conclusion are purely transcendental.
\end{proposition}

\begin{proof}
Before making the construction, enlarge $\Psi$ by the nonzero
bounded generators of $A$ and of one finite affine algebra
defining each of the finitely many flow local rings $S_l$.
Adaptedness puts these generators in the output ring. Every
element inverted in passing to a valuation-centre local ring
has norm one and is a unit in the output; hence $A$ and each
$S_l$ are contained in it. Every other affine algebra defining
the same $S_l$ is contained in $S_l$. This proves the inclusion
part of our monomial-denominator convention, in addition to
the denominator-expression assertion of the component input.
Only finitely many marks have been added.

Appendix~\ref{app:e3-instantiation} gives the pointwise construction
of every nested premise and the corank induction. We describe the
construction here to track the fields, marks and radii in the
statement. Throughout it uses the generic forms of the interfaces
at the actual pair $(C,\Omega)$ of Lemma~\ref{val:hahn}.

The Hahn factorization supplies the coefficient-field and
actual-support conditions, while the two generic ambient extension
declarations give isometric automorphism extension and arbitrary
finite Gauss tuples over every subfield of finite transcendence
degree. Lemma~\ref{val:abstract-chart}, followed by
Lemma~\ref{val:monomial-divisor}, gives the monomial-divisor
predicate for every original abstract chart. Standard monogenic
presentations and multivariate Hensel lifting give the near-point
extension predicate for every admissible target valued field.
The five premises of Gauss chart adjunction are constructed in
Appendix~\ref{app:e3-charts}.

At positive corank, shift an ordinary chart coordinate, fixing all
boundary and residue coordinates and the protected variables $T$.
The closed endpoint of the maximal strict-shift disc still acts
trivially on the graded field. It has no uniform relative error
bound less than one: otherwise an improved chart and its finite
standard presentation enlarge that disc. Section~\ref{app:e3-start}
proves both assertions and constructs the starting family after one
Gauss adjunction. Section~\ref{app:e3-gauss-fullness} proves that this
adjunction preserves fullness, as well as the separate corank
calculation. The old families and all required tori extend fixing
the new variable.

The concrete move-system declaration, its five attachment
identities, and the word-specialization callback for every balanced
generic word give the Theta letters and their inverses. Their
finite additive systems and uniform closeness laws are retained.
The first-chart declaration chooses $C_1$ and $\rho_A>1$ before
an arbitrary second finite marking set is supplied. This permits
that set to contain all original marks, every axis denominator,
all nonzero law constants, and finite tightness and radius
witnesses chosen after $\rho_A$.

The pushed embedding $Q:K(u)\to\Omega$ preserves the centre and
strictly lowers corank. Section~\ref{app:e3-push} constructs its
actual compatible families on $Q(K(u))$, including fullness,
group laws and exact torus identities. The map extended by an
ambient isometry is the comparison on the image field.
The logarithmic Jacobian and near-point estimates supply the
uniform ball comparison for all field elements. Every higher-order
premise of later-chart descent is assembled in
Section~\ref{app:e3-tower}, including product charts with the same
$\varpi$.

Apply strong induction to the smaller corank with allowance
$\gamma=\sqrt{\min(g,\rho_A)}>1$. Before that call add a protected
Gauss variable of radius exactly $r_u$; fullness and corank again
persist. This provides the exact radius index required for descent.
The finite marks and all stable family and torus actions are
returned to a chart in the original field with finitely many Gauss
variables. The two successive axis allowances multiply to at most
$\gamma^2\leq g$, while the cap inequalities are retained
separately. Tight axes keep their original marked variables.
The coefficient and unit-witness declarations, followed by a finite
sequence of stable toric refinements, give every coefficient order
and preserve all previously obtained axis conclusions. The
zero-corank construction and the complete successor verification
are in Section~\ref{app:e3-successor}; they constitute an internal
induction using the listed component declarations.

All denominator assertions use $A[V[u]]$ and the individual
$B[V[u]]$ with the same final tuple. For the complementary
coordinate, the relation $x_0\prod x_i=\varpi$ gives
\[
 \frac{\tau(x_0)}{x_0}
 =\prod_i\left(\frac{\tau(x_i)}{x_i}\right)^{-1}.
\]
Each series on the right has constant coefficient one, so its
inverse has integral coefficients. Finally, extensions agreeing on
$K$ and fixing the algebraically independent tuple $u$ agree on
$K(u)$. This proves the stated quantifier over all allowed extended
flows. The final field adjunction is purely transcendental;
the henselizations occur only in its auxiliary constructions.
\end{proof}

\subsection{Relative toric axes as formal flows}

In the geometric applications below, the common tuple $a$ contains
the parameters of every incoming carrier and every relative axis.
If any such direction occurs, its length is positive, as required
in Proposition~\ref{val:marked-gauss}. If the parameter list is
empty, there are no axis conditions. Each zero-parameter carrier
is the identity near its identity section: its first projection
is \'etale and the section identifies an open neighbourhood with
the source, on which the second projection also equals the
identity. In this empty case the marked chart is supplied directly
by E2; stability under the recorded carriers is automatic.

\begin{lemma}[Polynomial presentations of toric axes]\label{val:axis}
Let $L/C$ carry a finite relative toric and smooth chart followed by
a standard \'etale chart.  Each multiplicative coordinate axis and
each additive smooth-coordinate axis, at any valuation centre,
has a formal-flow presentation with the same action and any
prescribed cap.  It uses a finite model in the same field $L$.
\end{lemma}

\begin{proof}
For a multiplicative axis write
$\tau(g_i)=g_i(1+U)^{w_i}$ on the finite nonzero monomial
generators, where $w_i\in\ZZ$.  Choose a weight-one character $x$
and multiply it by a ground scalar until $v(x)>0$, where
$v=-\log|\cdot|$.  Choose $\varpi\in C$ so that
\[
 0<\delta=v(\varpi)-v(x)
 <\min_{w_i<0,\,v(g_i)>0}\frac{v(g_i)}{-w_i}.
\]
If the index set is empty, impose only $\delta>0$.  The divisible
nontrivial ground value group is dense, so this is possible.
Put $x_0=\varpi/x$.  For $w_i=-n_i<0$ and $v(g_i)>0$, replace
$g_i$ by the invariant bounded element
\[
 c_i=g_i(x/\varpi)^{n_i};
 \qquad v(c_i)>0,\quad g_i=c_ix_0^{n_i}.
\]
For a negative-weight generator of value zero use $g_i^{-1}$
instead, and recover $g_i$ by centre-unit localization.  Retain all
nonnegative-weight generators, fixed smooth coordinates, the
$c_i$, these inverses, and $x$.  Their expansions are polynomial.

Let $B$ be the algebra generated by this list and $x_0$.  The old
standard \'etale coefficients belong to $B[1/D]$ for one centre
unit $D$.  If the old monic equation has degree $d$, replacing its
root $\theta$ by $D^N\theta$ changes the equation to
$D^{Nd}G(T/D^N)$.  For large $N$ it is monic over $B$, and its
derivative at the new root is $D^{N(d-1)}G'(\theta)$, a centre
unit.  After centre localization the selected local algebra is
unchanged.  Formal \'etale lifting supplies all coefficient
integrality and the original group law.  Select $x$ as the single
boundary coordinate.  Then $xx_0=\varpi$ and
\[
 \tau(x)/x=1+U,\qquad
 \tau(x_0)/x_0=(1+U)^{-1}.
\]
The polynomial requirement concerns the selected finite list;
the complementary coordinate $x_0$ has the displayed integral series.

For an additive axis take the ordinary and toric generators as the
finite list, take the empty boundary sublist, and set $x_0=\varpi$.
The law coefficient is zero.  In either case the old coordinates
are rational functions of the new list and $x_0$, and the standard
\'etale extension proves the required separability, with the
action and cap preserved.
\end{proof}

The construction is applied separately to finitely many axes.  All
new generators and denominator inverses form one finite marking
model.  Each axis retains its own local presentation.  The marked
theorem makes its output stable under the old family list and
retains monomial denominators over each of these axis models
after adjoining the same Gauss tuple $u$.

\begin{lemma}[Support and a full relative ball]\label{val:full-ball-support}
On a smooth integral generic fibre, a seminorm invariant under a
positive-radius full relative coordinate ball has zero support.
\end{lemma}

\begin{proof}
Reduce the Taylor expansion at the support prime.  A separating
coordinate tuple maps to its residue plus independent formal
variables; an invertible multiplicative coordinate maps to its
residue times $1+U_i$.  This substitution is injective on the
rational coordinate field.  It remains injective on the selected
integral \'etale extension: a nonzero algebraic element has an
equation with nonzero constant coefficient over that field, so it
cannot map to zero.  Positive-radius invariance makes every
coefficient of a supported element have zero norm.  Its reduced
expansion is consequently zero, and injectivity shows that the
element itself is zero.
\end{proof}

The fullness assertion used here has a quantitative verification.
For a full separating ball of radius $r>0$, let $D$ be the
matrix of its coordinate derivations in one valuation chart.
Its determinant is nonzero by separability.  On any refined
chart with logarithmic Jacobian $J$, ball invariance bounds
each entry in the comparison matrix by $1/r$.  Expanding
its determinant therefore gives, for $d=\trdeg_CK$,
\[
 |\det D|\leq d!\,r^{-d}|J|.
\]
Thus every such $J$ has norm at least
$|\det D|r^d/d!>0$, which is a positive chart constant.

\subsection{Full Gauss pushes and original-state return}

\begin{lemma}[A supported maximal Gauss push]
\label{val:supported-maximal-push}
Let $R\subset K$ be a local domain with fraction field $K$.
Let $q_U$ be the full Taylor map for a separating coordinate tuple
over a fixed field $F$.  Its coordinates consist of multiplicative
coordinates $x_i$ and ordinary coordinates $y_j$; thus
\[
 q_U(x_i)=x_i(1+U_i),\qquad q_U(y_j)=y_j+U_j.
\]
The field $K$ is finite separable over $F(x_i,y_j)$, and $q$ fixes
$F$.

Let $w$ be a bounded semivaluation centred on $R$, with support
$\mathfrak p$, regarded as a valuation on $R_{\mathfrak p}$ with
its support retained.  Let $h\in R$ satisfy
\[
 t:=|h|_w>0,\quad t\leq1,\qquad
 h^{|\alpha|}D_\alpha(R)\subset R,
 \quad q_U(f)=\sum_\alpha D_\alpha(f)U^\alpha.
 \tag{MP1}
\]
Assume that $F$ and the separating coordinates belong to $R[1/h]$,
with $F$ embedding in $\kappa(\mathfrak p)$ and each $x_i$ having
nonzero image there.
Fix $0<r<t^2$.  Then
\[
 |f|_{w_r}=\max_\alpha |D_\alpha(f)|_w r^{|\alpha|}
 \quad(f\in R)                                      \tag{MP2}
\]
extends uniquely to a field valuation on $K$.  It has the following
properties.
\begin{enumerate}[label=(\roman*)]
\item It has exactly the same centre on $R$ as $w$ and is invariant
under the full $q$-ball of radius $r$.
\item For every $f\in R\setminus\{0\}$ such that $h/f\in R$, one has
$|f|_{w_r}=|f|_w$. In particular $|h|_{w_r}=t$.
\item If $w$ is not invariant under the $q$-ball of radius $r$, then
$w_r$ is not invariant under that ball at any radius $r'>r$.
\item For this assertion only, assume there is a subring
$A\subset R$ with fraction field $K$, an actual good relative
toric--smooth chart for the displayed Taylor map, which $q$
preserves together with its canonical vertical log structure.
Characters may be fractions of vertical monomials of $A$.
Suppose an old formal family $\tau_S$ preserves $A$ and its
canonical vertical log structure, fixes $F$ pointwise, and
preserves $w$ at unit parameter radius.  Then it also preserves
$w_r$ at unit parameter radius.  The assertion holds simultaneously
for every member of a finite old family list.
\item Every finitely generated ideal $I\subset R$ containing $h$
has the same norm at $w_r$ and $w$.  Thus finitely many prescribed
admissible ideal norms can be retained by choosing $h$ in their
intersection before choosing $r$.
\end{enumerate}
The valuation on the fixed relative base is unchanged, since $q$
fixes that base.  The support of $w_r$ is zero.  Its positive full-ball invariance also
gives the positive Jacobian lower bound in the quantitative fullness
argument following Lemma~\ref{val:full-ball-support}.
\end{lemma}

\begin{proof}
All coefficients $D_\alpha(f)$ for $f\in R$ belong to $R[1/h]$,
which is contained in the domain of $w$.  Condition (MP1) gives
\[
 |D_\alpha(f)|_w r^{|\alpha|}
       \leq (r/t)^{|\alpha|},\qquad r/t<t\leq1.       \tag{MP3}
\]
Consequently the weighted terms tend to zero with total degree.
After reduction to the valued field $\kappa(\mathfrak p)$, the
series belongs to the corresponding restricted power-series ring
at radius $r$.  Its Gauss norm is multiplicative: its nonzero leading
weighted form lies in a polynomial ring over the associated graded
domain of that valued field, and leading forms multiply.  This also
proves the ultrametric triangle inequality.  Every nonzero norm is
attained, since only finitely many terms exceed any positive bound.

We check that the reduced expansion of every nonzero element of
$R$ is nonzero, including elements in the original support.  As
$h\notin\mathfrak p$, the reduced series $q(h)$ has nonzero
constant coefficient.  Hence the reduced Taylor map extends
formally to $R[1/h]$.  On the separating coordinate algebra the
reduced substitution is
\[
 x_i\longmapsto\overline x_i(1+U_i),\qquad
 y_j\longmapsto\overline y_j+U_j.
\]
It is injective because the $U_i$ are independent and
$\overline x_i\ne0$.  If a nonzero element $f\in R$ had zero
reduced expansion, take a polynomial equation for $f$ over the
separating coordinate field with nonzero constant coefficient.
Clear its coordinate denominators; its coefficients now belong
to $F[x_i,y_j]\subset R[1/h]$.  Applying the reduced
expansion would make that nonzero constant coefficient zero, a
contradiction. This argument takes place in the reduced Taylor
series of the selected separable algebraic extension. Thus (MP2) has zero kernel and extends to $K$ by fractions.

The constant coefficient gives $|f|_{w_r}\geq|f|_w$ on $R$.
For $f$ in the maximal ideal of $R$, the constant term has norm
strictly less than one and all nonconstant terms are at most
$r/t<1$.  Hence $|f|_{w_r}<1$.  For a unit of $R$, the constant
term has norm one and all terms have norm at most one, so the new
norm is one.  This proves equality of centres.

If $f,h/f\in R$, then $|f|_w\geq|h|_w=t>0$.
Every nonconstant term in (MP2) is at most $r/t<t$, while the
constant term is $|f|_w$.  This proves (ii).  In particular the
constant term of $q(h)$ strictly dominates its nonconstant terms
at radius $r$.  Its inverse is a convergent restricted series.
It follows that (MP2) holds also for elements of $R[1/h]$, and that
\[
 |c|_{w_r}\geq|c|_w\quad(c\in R[1/h]).               \tag{MP4}
\]
The coordinate group law is $U+V$ in an ordinary direction and
$U+V+UV$ in a multiplicative direction.  Hence every term
contributing to $D_\beta D_\alpha(f)$ is an integral multiple of
some $D_\gamma(f)$ with
$|\gamma|\leq|\alpha|+|\beta|$.  Since $r<1$, (MP2) gives
\[
 |D_\beta D_\alpha(f)|_w r^{|\alpha|+|\beta|}
       \leq |f|_{w_r}.
\]
Taking the maximum over $\beta$ and using (MP2) on $R[1/h]$
proves
$|D_\alpha(f)|_{w_r}r^{|\alpha|}\leq|f|_{w_r}$ for $f\in R$.
This extends to all fractions in $K$: the expansion of a nonzero
denominator has constant coefficient of norm $|b|_{w_r}$ and all
other coefficients bounded by that norm at radius $r$, so formal
inversion gives the reciprocal bound coefficient by coefficient.
Thus $w_r$ is invariant under the full ball.

If $|f|_{w_r}=|f|_w$ for every $f\in R$, the same coefficient
bounds and formal inversion would show that $w$ is invariant on
the localization $R_{\mathfrak p}$ as well.  Therefore failure of
invariance supplies $f\in R$ with $|f|_{w_r}>|f|_w$.  An attained
maximum in (MP2) then has positive degree $|\alpha|>0$ and satisfies
\[
 |D_\alpha(f)|_w r^{|\alpha|}=|f|_{w_r}.
\]
For every $r'>r$, (MP4) gives
\[
 |D_\alpha(f)|_{w_r}(r')^{|\alpha|}
 \geq |D_\alpha(f)|_w(r')^{|\alpha|}>|f|_{w_r}.
\]
This proves (iii) with a witness in the original centre ring.

Finally fix an old family $\tau_S$.  There is an integral formal
substitution $g(S,U)\in(U)A[[S,U]]$ satisfying
\[
 q_U\tau_S(f)=\bigl(\tau_S q_U(f)\bigr)_{U=g(S,U)}.
 \tag{MP5}
\]
On an ordinary coordinate use
$g_j=q_U\tau_S(y_j)-\tau_S(y_j)$; on a multiplicative coordinate
use $g_i=q_U\tau_S(x_i)/\tau_S(x_i)-1$.
The latter is integral even if $x_i$ is a fraction of monomials:
$\tau_S(x_i)=x_i u_i(S)$ with $u_i\in A[[S]]^\times$ and
$q_U(x_i)=x_i(1+U_i)$.  All these $g_i$ vanish at $U=0$.
The identity (MP5) first holds on the separating coordinate field
and then on the selected \'etale extension by uniqueness of its
formal lift.

At the weighted radii $(|S|,|U|)=(1,r)$, each $g_i$ has norm at
most $r$: every monomial has positive $U$-degree and its coefficient
lies in the bounded ring $A$.  For $f\in A$, invariance of $w$
under $\tau$ bounds the double series $\tau_Sq_U(f)$ by
$|f|_{w_r}$.  Bounded formal substitution in (MP5) gives the same
bound for $q_U\tau_S(f)$.  For each $S$-coefficient this says
\[
 |[S^\beta]\tau_S(f)|_{w_r}\leq |f|_{w_r}.
\]
Here $[S^\beta]\tau_S(f)\in A$, so (MP2) applies directly.
Formal inversion extends this inequality from $A$ to $K$.
This proves (iv) in all coefficient orders.

For (v), a finite generating set $f_1,\ldots,f_s$ of $I$ satisfies
$|I|_w=\max_i|f_i|_w\geq t$, since $h\in I$ and $w$ is bounded
on $R$.  By (MP3), every nonconstant term in every $q(f_i)$ has
weighted norm at most $r/t<t$.  Consequently
\[
 \max_i|f_i|_{w_r}=\max_i|f_i|_w.
\]
This proves simultaneous norm retention for every ideal containing
the fixed $h$.
\end{proof}

\paragraph{Obtaining the single scale.}
The next two paragraphs concern the common-good-chart P8 entrance
of part (iv).  For a different entrance, parts (i)--(iii) and (v)
can instead receive (MP1) from its own finite coefficient
preparation; its old-family invariance must then be proved by
that entrance's commutation estimate.

The coefficient integrality (MP1) is a finite-presentation
calculation.  In the geometric entrance used for directions one
has a finite set $T\subset R$, a nonzero $j\in A$, and $N$ such
that $R$ is a centre localization of $A[T]$,
$j^{e_g}g\in A$ for every $g\in T$, and $p^N/j\in R$ for an
adapted boundary element $p\in A$.  Choose $M$ so large that
$h=p^M$ satisfies $h/j\in R$ and $h/j^{e_g}\in R$ for all $g$.
Then $q(hU)(j)/j$ has constant term one and all other coefficients
in $R$, and the same holds for $q(hU)(g)$ after expanding
$g=(j^{e_g}g)/j^{e_g}$.  Formal inversion treats every centre-unit
localization. This proves (MP1) for the entire local ring.  One common $M$ works for finitely
many actual full balls and axes.  Enlarging $M$ also makes $h/x$
regular for every recorded regularized vertical coordinate $x$.
The chosen $p$ has positive norm at the supported state.  These
are the finite denominator data retained by the caller together
with the preserved good chart $A$.

\paragraph{The actual carrier for the return family.}
Retain the common good chart $A$ of part (iv).
Adjoin an independent variable $z$ and put $\phi_U=q_{zU}$, fixing
$z$ and all subsequently adjoined radius variables.  On $A[z]$
this is an actual algebraic two-sided \'etale presentation: base
change the toric--smooth Taylor carrier by the substitution of
$zU$ for its parameters and retain the identity branch.  The
inverse uses $-U_i/(1+zU_i)$ in multiplicative directions and
$-U_j$ in ordinary directions.  Invert the finitely many
$1+zU_i$, all of which have section value one.  The resulting
carrier fixes the base and carries the canonical boundary to
itself.

Here is the additional finite-ring step needed before using a
stable hull on a dominating ring.  Choose the finite centre
algebra and its finite rational generators before localization.
Use the common denominator $j$ from the preceding paragraph and
adjoin $z/h$; retain the finitely many further monomial generators
required by the copied-radius chart.  The formula
$[U^\alpha]\phi(f)=(z/h)^{|\alpha|}
h^{|\alpha|}D_\alpha(f)$ makes the expansion integral on the
un-normalized centre algebra.  The same calculation treats its
monomial fractions, since the recorded boundary monomials have
unit ratios under the scaled Taylor map.  Construct the actual
carrier on this algebra first, as follows; only then pass to its
finite normalization.

To algebraize this calculation, base change the actual carrier on
$A[z]$ to the finite dominating algebra.  On that \'etale carrier,
the formal divisibilities of the finitely many transformed
numerators by $j^e$ become actual divisibilities after inverting
an element of section value one, by
Lemma~\ref{val:coefficient-module} applied to the finite ideals
$(j^e)$.  Likewise $\phi(j)/j$ becomes an actual unit after a
section-unit localization.  Thus the transformed rational
generators define an actual second map $t$ on one finite carrier
$E$, while its first map $s$ remains \'etale.  All defining
relations hold on its identity branch, where the carrier embeds
in $K(z)[[U]]$.

The second map is also \'etale on a section neighbourhood.  Indeed
both maps are finitely presented, they fix the parameter variables,
and $t$ induces the identity modulo $(U)$.  Under the first
completion $E^{\wedge}=R'[[U]]$, the second map is a formal
automorphism: an endomorphism congruent to the identity modulo
$(U)$ has an inverse obtained successively in every total degree.
Descend this finite diagram to a Noetherian coefficient algebra.
At each section point, completing the formal automorphism further
at its maximal ideal gives an isomorphism of completed local rings.
The completed-local-ring criterion for \'etaleness
\cite[Tag 039M]{Stacks} shows that $t$ is \'etale along the section.
Its \'etale locus contains that entire quasi-compact section, so
one more localization with section value one suffices.  Formal
inverse and group identities then hold as identities of the
actual identity-branch carriers.  The finite boundary-unit ratios
are retained on the same neighbourhood.  Hence $\phi$ can be put
in the actual two-sided carrier list before taking the stable
finite seed used in the return argument.

For normalized monomial adjunctions, now pass to normalization:
the stable carrier equality and smooth-base-change normalization
give both projections of the lifted carrier as the corresponding
base changes of the same finite normalization.  Retain the identity
branch. The construction retains the finite rational Taylor diagram
and the displayed section-unit localizations.

\begin{lemma}[All-axis comparison after the supported push]
\label{val:maximal-push-axis}
In the preceding situation, let $q^\gamma$ be finitely many full
relative coordinate balls over the same fixed coefficient field $F$, with individual axes $a^{\gamma,l}$.
Assume their coordinates lie in $R$, their multiplicative
coordinates $x$ satisfy $h/x\in R$, and every rescaled axis
$a^{\gamma,l}(hU)$ preserves $R$ coefficientwise.  If $w$ is not
invariant under any positive $q$-ball and $2r/t^2\leq1$, then for
every $\gamma$ some axis of $q^\gamma$ is not invariant at $w_r$
at radius $2r/t^2$.
\end{lemma}

\begin{proof}
We first record the coordinate comparison in the form actually
needed.  Suppose a field valuation $v$ centred on $R$ is invariant
under a full coordinate ball $B$ of radius $\rho\leq1$.
Let $a'$ be any $F$-linear deformation with $a'(hU)(R)\subset R[[U]]$,
and suppose that $B$'s multiplicative coordinates satisfy $h/x\in R$.
Write $a'$ as a substitution in $B$.  In degree $d\geq1$, the
substitution coefficient for an ordinary coordinate is bounded by
$|h|_v^{-d}$; for a multiplicative coordinate it is bounded by
$|h|_v^{-d-1}$.  Thus at any radius
$\rho'\leq\rho|h|_v^2$ the corresponding weighted term is at most
\[
 \rho^d |h|_v^{d-\epsilon}\leq\rho,
 \qquad \epsilon\in\{0,1\},\quad d\geq1.
\]
The constant term of the substitution is zero.  Bounded substitution
therefore proves that $a'$ is invariant at radius $\rho'$ on the
whole field, in every coefficient order.

If every axis of $q^\gamma$ were invariant at radius $2r/t^2$,
their commuting product would make the full ball $q^\gamma$
invariant at that radius.  Apply the comparison with $v=w_r$,
$B=q^\gamma$, $a'=q$, and $\rho'=2r$; (ii) gives $|h|_{w_r}=t$.
The conclusion would make $q$ invariant at radius $2r$, contrary
to (iii).  Hence some axis fails at the asserted radius.
\end{proof}

\paragraph{Quantitative margins.}
For a prescribed finite comparison constant $D\geq1$, one can take
\[
 c=\min\{t^4/2,\,1/(2D),\,1/2\},\qquad
 r=t^2c/(8D^2).
\]
Then $0<c<t^4$, $Dc\leq1$, $c<1$, $0<r<t^2$,
$2r/t^2\leq1$, and $2D^2(2r/t^2)\leq c$.
These give the strict finite axis margins used in the direction
construction. The return construction below takes an output chart
selected at $w_r$ back to the original supported state $w$, retaining
all required old-family and visible-axis conclusions. Its finite
contraction is chosen after the marked-Gauss output and therefore
includes that output's denominators.

\begin{lemma}[From a controlled carrier to a parameter family]
\label{val:carrier-parameter-family}
Let $w$ be a field valuation centred on a finite normal chart $R$,
and let $\tau$ be an actual controlled algebraic presentation
preserving $w$ at unit parameter radius.  Suppose either its
radius element $T$ has $|T|_w<1$, or it is one of the rational
variable-torus presentations.  Choose independent unit Gauss
parameters $a$ over the field, in the ambient Hahn field of
Lemma~\ref{val:hahn}.  Then the presentation gives an isometric
ambient automorphism fixing $a$ and preserving the actual valued
henselization $K(a)^h$.  Thus it supplies the four fields of
\texttt{ParameterFamily}, including \texttt{hens\_eq}.
Its complete controlled group law gives the required parameter
family group law.  Every independent radius variable fixed by
the original presentation is still fixed; the rational variable
tori have their exact required action on those variables.
\end{lemma}

\begin{proof}
First suppose $|T|<1$.  Put the unit Gauss seminorm on the
identity-branch carrier by taking the coefficient norm of its
formal expansion over $w$.  The series are bounded and algebraic.
Lemma~\ref{val:attained-norm} makes their norms attained, so this
is a multiplicative norm.  Let $q$ be its centre prime on the carrier.  It contains
$T$.  The residue-rationality clause in
Definition~\ref{val:admissible-frame} therefore says that both
carrier projections have identical residue fields at $q$.

After passing to the Gauss valuation ring of $K(a)$, the selected
\'etale point consequently has degree-one residue field.  A finite
standard \'etale presentation has a simple residue root in that
base residue field.  Represent that root by a rational function
of $a$, with unit denominator, and apply the finite Hensel system
for the selected branch.  This puts each transformed generator
in $K(a)^h$.  This reasoning applies to both projections and to
the inverse presentation, using the rational residue-root clause
in each case.

The field map obtained by fixing $a$ is an isometry on all of $K(a)$.
On a polynomial in the parameters, coefficientwise invariance
makes the substitution induced by $\tau$ nonexpanding for the
Gauss norm.  The inverse uses
$-U_i/(1+\varepsilon_iTU_i)$, whose coefficients are bounded
because $|T|\leq1$.  It is likewise nonexpanding.  Their formal
composition is the identity, so both are isometries.  Algebraic
Gauss specialization in the selected simple Hensel branch retains
these identities, and fractions give the assertion on $K(a)$.
Equivalently, the same independent tuple $a$ is Gauss over the
transformed coefficient field.

The map and its inverse now extend uniquely to inverse isometries
of $K(a)^h$.  This field is algebraic over a field of finite
transcendence degree over $C$.  The ambient isometry-extension
component used in Appendix~\ref{app:e3-ground} extends that
automorphism to the common ambient Hahn field.  It fixes the
parameters and sends $K(a)^h$ onto itself, as required.

For a variable torus the transformation is already the rational
map $z\mapsto z(1+a_i)$, fixing all other coordinates.  Its inverse
is $z\mapsto z/(1+a_i)$.  The independent Gauss formula proves
isometry, and both maps preserve $K(a)$ itself.  They therefore
preserve its henselization and extend to the ambient field in the
same manner.  This treats the torus case even though its law
constant is one.

The finite Hensel descriptions commute with isometric embeddings
and with independent Gauss parameter substitutions: the rational
residue root and the unique simple lift are transported together.
Evaluate the two sides of the complete group identity in two
independent parameter blocks.  Uniqueness of their selected
Hensel branches gives the identical field map.  Thus the
\texttt{HasGroupLaw} conclusion holds, with zero error, and in
particular with the strict uniform comparison required there.
The same argument retains every fixed radius variable and every
specified exact torus identity.
\end{proof}

\paragraph{Nonunit radii at the direction-chart entrance.}
The marked-chart construction is used in the non-unit-ball-
invariant branch of the finite-cell argument.  Work at the common
chain-Gauss state, so all old families and the variable tori
preserve the state.  If a non-torus old radius were a unit at its
centre, the unit-radius submersivity condition of the frame would
express the full relative unit ball as an integral substitution
in that old family and the torus word.  The state would then be
full-unit-ball invariant, which is the separate HS-envelope
branch.  Hence all old non-torus radii have norm strictly less
than one in the branch where the marked chart is used.  The
supported maximal push has the same centre, so these inequalities
are retained at the pushed field valuation.  Radius zero is
allowed, because the controlled residue-rationality clause is
then imposed on the entire carrier.

\paragraph{The return family.}
For the pushed valuation $w_r$, adjoin $z$ with $|z|=r$ and put
$\phi_U=q_{zU}$.  The push gives unit-parameter invariance of
$\phi$ on this Gauss extension.  Its actual carrier is the one
constructed after (MP5).  On the original good Taylor chart,
every nonconstant coefficient is divisible by $z$ and has norm
strictly less than one.  The carrier has the identity rational
residue branch and a simple standard \'etale lift.  Thus the
preceding Hensel argument applies directly.  Its group constants
are $z$ in multiplicative directions and zero in ordinary
directions, and it fixes $z$ and every further independent radius
variable.  Use its own parameter block in the common unit Gauss
tuple.

\paragraph{Building an exact flow configuration.}
Let $\alpha_1,\ldots,\alpha_s$ be the finite relative axes to be
used after the push, with finite models supplied by
Lemma~\ref{val:axis}.  At the pushed full valuation their
invariant radii are positive: the comparison proof of
Lemma~\ref{val:maximal-push-axis}, with a sufficiently
small radius, gives this for every one of the finitely many
axes.  Give every axis the common cap $c<1$, and set
\[
 r_l=\min\left(c,\sup\{\rho:\alpha_l
          \text{ preserves the valuation at radius }\rho\}\right).
\]
The preservation conditions are closed coefficient inequalities,
so the axis really preserves the valuation at $r_l$.  All
$r_l$ are positive and less than one.

Before invoking Proposition~\ref{val:marked-gauss}, adjoin
simultaneously independent Gauss variables $T_l$ with
$|T_l|=r_l$.  Extend all flows and old families fixing this tuple,
and append its exact rational variable tori.  The Gauss coefficient
formula shows that extending a flow while fixing independent
Gauss variables does not change its invariant radius: bounds on
the original field extend to polynomials and fractions, and the
converse follows by restriction.  Thus the equality
$|T_l|=r(\alpha_l)$ remains exact after every other variable in
this finite tuple is adjoined.  The underlying field is still
of the required form $K_0(T_{\rm old},z,T_1,\ldots,T_s)$, a
purely transcendental extension of the unchanged coefficient
field.  The fullness calculation in
Section~\ref{app:e3-gauss-fullness} applies to these Gauss
adjunctions.

Evaluate $\alpha_l$ at $T_la_l$ in its own independent unit
parameter coordinate.  The finite flow presentation is polynomial
on its marked generators and standard \'etale on the remaining
finite algebra. Its flow local ring is preserved by every
coefficient operator, so those coefficients are bounded on
the entire ring. Since $|T_l|<1$, every positive-order change
has norm less than one there; the scaled series converges
with this geometric bound.  The simple
residue root is the original one.  Finite Hensel lifting and the
preceding isometry argument therefore give its actual parameter
family.  Its group coefficient is the original flow coefficient
times $T_l$, and has norm at most one.  The protected variable set in the flow configuration is exactly
the newly selected tuple $(T_l)$. The flows fix this tuple and
retain their specified action on the earlier cube variables.
All families fix the selected tuple $(T_l)$ or
act by their specified rational torus characters.  This supplies
the complete flow configuration in the statement of
Proposition~\ref{val:marked-gauss}.

Leave the initial axes unmarked for tightness. To retain a
previously tight selected variable, include its actual finite
positive-order equality witness among the marking data.  Use disjoint parameter blocks for
the finite old list, $\phi$, all the displayed scaled axes and all
variable tori.  A nonempty full ball supplies $N\geq1$.  The case of zero full relative coordinate dimension (including
the torus directions) is already full-unit-ball invariant and is
handled without this call.

\paragraph{Two distinct non-unit-ball-invariant cases.}
At a copied state where the full unit ball is noninvariant, there
are two entrances, according to whether some positive full ball
is invariant.  If the chosen full relative ball has some positive
invariant radius, Lemma~\ref{val:full-ball-support} and the
Jacobian lower bound give an already full field valuation.  Apply
the exact flow-configuration construction directly at that valuation.  For the finite list
of incoming charts which are not unit-ball invariant, let $m<1$
be their common noninvariance witness from the finite-cell
construction, and choose $D>1$ with $mD^3<1$.  Choose
\[
 D^2m<c<1,\qquad 1<g<c/(D^2m).
\]
In each such chart a selected axis has true invariant radius
strictly below $m$.  Its returned scale then satisfies
\[
 D^2|u_l|<D^2g r_l<D^2gm<c.
\]
It is consequently visible and has the finite-cell comparison
margin. This direct branch chooses $c$ independently of $h$.
The old nonunit-carrier and Henselization argument above
is still used to supply its parameter families.

Before this construction, dispatch every state having any
unit-ball-invariant incoming chart, or any unit old non-torus radius, to
Lemma~\ref{val:simultaneous-invariant-radius}. That lemma treats
the whole finite incoming list on one common reference, including
any mixture of invariant and noninvariant incoming charts. Thus
in the present direction construction all incoming charts are
noninvariant, and the displayed $m,D,c,g$ apply to their whole
finite list.

Only in the other case, where the chosen full ball has no positive
invariant radius at the original supported state, apply the
maximal push and its original-state return.  Its smaller cap is
chosen as follows.

\paragraph{The quantitative cap in the push-and-return case.}
Write $t=|h|$ and use the explicit constants
\[
 c=\min\{t^4/2,1/(2D),1/2\},\qquad
 r=t^2c/(8D^2),\qquad s_*=2r/t^2=c/(4D^2).
\]
For each incoming chart some axis fails invariance at $s_*$.
Its true capped radius is therefore $r_l<s_*<c$; closedness of
the coefficient inequalities gives the strict inequality.
Apply the marked-Gauss theorem with allowance $g=2$.  For this
axis its returned scale $u_l$ satisfies
\[
 |u_l|<2r_l<2s_*\leq c/(2D^2)<c<t^4,
 \qquad 2D^2s_*\leq c.
\]
It has a visible coefficient because its scale is strictly below
the cap.  In particular $|u_l/h^4|<1$, exactly as required by the
visibility-descent argument.  If a selected scale is one of the
earlier exact-radius variables $T_l$, the same inequality holds
without the factor two.  Axes whose true capped radius is $c$ are
allowed to have scale $c$; visibility is required only for the
designated axes with scale strictly below the cap.  The finite cell comparisons use the displayed strict
margin to select a minimizing visible axis.

Only these designated scales need the visibility conclusion.
Every scale which is used in that conclusion is marked together
with its ratio to $h^4$ for the subsequent adapted monomial
refinement. The choice $c<t^4$ precedes the marked-chart call and
keeps $h$ and the original supported state fixed through all later
scale refinements.

\paragraph{Visibility under the subsequent toric refinement.}
The finite refinement adapting the newly known monomial ratios
uses monomial centres on the marked good chart.  Every retained
scaled flow preserves that chart and all its vertical monomials,
so it preserves those centres in all coefficient orders and lifts
to their normalized charts.  The selected centre map is local.
If the visible coefficient is $D_e(f)$ for $f$ in the old ring,
the same $f$ is regular in the new ring and the same coefficient
remains a unit.  If it is $D_e(m)/m$ for an old vertical monomial,
that monomial remains a vertical monomial on the refinement and
the same coefficient again remains a unit.  This already proves
visibility in the monomial form used for the return lemma.
If a later statement requests a witness among new coordinate
generators, expand the old monomial and old regular generators
in the new chart.  Were every positive-order coordinate and
log-coordinate coefficient in the new maximal ideal, the complete
Leibniz and inverse-series identities would put the displayed old
unit coefficient in that maximal ideal as well, a contradiction.
Thus the finite post-E3 refinement preserves the actual designated
visible axis, including the required finite witness.

\begin{lemma}[Algebraizing preservation on a marked good chart]
\label{val:marked-carrier-upgrade}
Let $B\subset K$ be a normal finite-type $V$-model, with an actual
algebraic family $\tau$ and its prescribed inverse and finite
composition identities. Fixed auxiliary variables may already
have been adjoined to $B$. Let $C\subset K$ be a good local
centre chart containing $B$ and having monomial denominators
over $B$. Suppose the generic expansion and its inverse have
all their coefficients in $C$ on every element of $C$ and fix
$V$. Then the finite affine diagram representing $C$ can be
chosen with actual two-sided carriers for these expansions,
retaining the section, identities and canonical boundary.
All assertions concern finite affine diagrams and their centre
germs, constructed from the stated denominator and coefficient
conditions.
\end{lemma}

\begin{proof}
We first obtain the boundary unit ratios before constructing
the new carrier. If $m$ is a canonical boundary monomial of $C$,
choose $a\in C$ with $ma=\pi^N$. At a height-one valuation
localization of $C$, the expansions of $m$ and $a$ are bounded
series, and their product is the constant $\pi^N$.
The coefficient supremum is multiplicative on bounded series:
apply the usual multiplicative Gauss norm at radii $r<1$ and
let $r$ increase to one. Since each supremum is at least the
norm of the constant coefficient, their product identity gives
\[
 \sup_\alpha |D_\alpha m|=|m|,
 \qquad \sup_\alpha |D_\alpha a|=|a|.
\]
Thus every coefficient of $\tau(m)/m$ belongs to each of these
valuation localizations. Lemma~\ref{val:rank-one-detection}
puts it in $C$. Its constant term is one. Formal inversion is
integral, so $\tau(m)/m\in C[[U]]^\times$. The same argument
applies to the inverse family. In particular all the finite
relative boundary generators have these unit ratios.

Choose finite affine generators $g_i$ for a model whose centre
local ring is $C$. By the denominator hypothesis, write
$g_i=a_i/b_i$ with $a_i,b_i\in B$ and $b_i$ a canonical
boundary monomial on $C$. Base change the old carrier by its
first projection to $C$ and retain its normal identity branch.
The transformed numerators $t(a_i)$ and denominators $t(b_i)$
are actual functions on this first-\'etale carrier. Their expansions
satisfy
\[
 \tau(b_i)=b_i W_i,\qquad
 \tau(a_i)=b_i W_i\tau(g_i),\qquad
 W_i\in C[[U]]^\times,\quad W_i(0)=1.
\]
Hence all coefficients of each of these two actual functions
lie in the \emph{fixed} principal ideal $(b_i)\subset C$.
Lemma~\ref{val:coefficient-module}, applied to their finite
coefficient modules, gives actual functions $A_i,W_i'$ on a
section neighbourhood with
\[
             t(a_i)=b_i A_i,\qquad t(b_i)=b_iW_i',
             \qquad \sigma(W_i')=1.
\]
Invert the finitely many $W_i'$. Then $t(g_i)=A_i/W_i'$
is an actual regular function. The generic field identities
imply all relations among these generators on the identity
branch. They define the second map on a finite affine centre
algebra. Every coefficient and denominator used in this finite
construction belongs to one centre-unit localization of the
chosen affine model. Include that localization, and invert its
transformed denominator, whose section value is a unit. This
spreads the construction to a finite affine diagram; arbitrary
localization at the centre is taken only afterwards.

The first map is \'etale over the source polynomial algebra. The
second map fixes the parameters and is the identity modulo their
ideal. Under the first formal completion, its extension to
$C[[U]]$ is therefore a continuous automorphism, with inverse
constructed successively in total parameter degree. The same
argument holds on the finite affine diagram just constructed.
Descend that diagram and its common section to a Noetherian
coefficient ring. Completion further at each section point
gives an isomorphism on completed local rings. The
completed-local-ring criterion for \'etaleness
\cite[Tag 039M]{Stacks} makes the second map \'etale there.
The \'etale locus is open. A further section-unit restriction
therefore gives an actual two-sided carrier near the entire
identity section of this finite affine diagram.

Apply the same construction to the inverse and the finite
compositions. Their prescribed identities hold as identities
of rational functions on the common identity branches and
are retained. For each of the finitely many relative boundary
generators, apply Lemma~\ref{val:coefficient-module} to the
fixed principal ideal generated by it. The unit-ratio expansion
proved above then makes its actual transformed function equal
to itself times an actual unit after a section-unit restriction.
The finitely many restrictions are made simultaneously. This
preserves the canonical boundary and completes the construction.
\end{proof}

\begin{lemma}[Boundary divisibility at an actual generic translate]
\label{val:generic-translate-boundary}
Let $(Z,\mathfrak m)$ be a normal local domain in a field $F$,
obtained by localizing a finite-type normal $V$-model. Let
$0\ne\delta\in Z$, and let an actual two-sided algebraic carrier
with common identity section have expansion
$\phi:Z\to Z[[U]]$. Suppose it carries $\delta$ to itself
times an actual unit. Let $e$ be the point of the carrier
specified by
\[
 E\longrightarrow Z[[U]]\longrightarrow
 \kappa(\mathfrak m)[[U]]\longrightarrow
 \operatorname{Frac}\kappa(\mathfrak m)[[U]],
\]
and put $\mathfrak q=t^{-1}(e)\subset\mathfrak m$ and
$C=Z_{\mathfrak q}$. Then
\[
 C\cap Z[1/\delta]=Z.
\]
Writing $M_Z=Z\cap Z[1/\delta]^\times$ and
$M_C=C\cap C[1/\delta]^\times$, the natural map
\[
                  M_Z/Z^\times\longrightarrow M_C/C^\times
\]
is an isomorphism. In particular every actual boundary monomial
of $C$ has a representative which is an actual element of $Z$.
Every $m\in M_Z$ satisfies
$\phi(m)=mV_m$ with $V_m\in Z[[U]]^\times$ and $V_m(0)=1$.
\end{lemma}

\begin{proof}
We explain the finite normal reduction used for each of the
assertions. Descend the two finitely presented \'etale maps, their
common section, the unit ratio for $\delta$ and its inverse,
and the finitely many elements and identities under consideration
to a finitely generated coefficient domain $A_0\subset Z$.
Its normalization $A$ in $\operatorname{Frac}A_0$ is finite:
$A_0$ is excellent. It is contained in $Z$, because $Z$ is
normal. The normalization of the descended identity-branch
carrier is its \'etale base change along $A_0[U]\to A[U]$
for either projection. Both maps therefore extend to the same
normal carrier. Explicitly, a new element of $A$ is a fraction
of elements of $A_0$ integral over $A_0$; its transformed fraction
is integral over the old carrier and hence belongs to its
normalization. The two sections agree on their common fraction
field, and hence agree. Localize $A$ at $\mathfrak m\cap A$;
centre-unit restrictions of the carrier retain its entire
identity section. This gives a normal Noetherian local ring
$A\subset Z$ with an actual descended carrier. Its residual-series
point $e_A$ is the image of $e$, and its second centre is
$\mathfrak q_A=\mathfrak q\cap A$. Enlarging the initial finite
diagram includes any further finite fraction or identity needed
below. All Noetherian arguments are made on these coefficient stages.

Every height-one prime $\mathfrak p$ of $A$ containing $\delta$
is stable under every coefficient of $\phi$. To prove this,
localize at $\mathfrak p$. Formal inversion extends $\phi$
to the DVR $A_{\mathfrak p}$. The ideal $(\delta)$ is stable,
so its radical is stable: reduce a power of the relevant formal
series modulo the prime and use that a power-series ring over
a field is reduced. This radical is the maximal ideal
$\mathfrak pA_{\mathfrak p}$. Contracting every coefficient
back to $A$ proves the assertion. The same argument applies
to the inverse carrier. The coefficient-module lemma therefore
makes the two actual pullbacks of each such prime ideal equal
on one section neighbourhood. Only finitely many primes occur.

Since $\mathfrak p\subset\mathfrak m\cap A$, the reduced
expansion of every member of $\mathfrak p$ is zero. The
point $e_A$ consequently satisfies
\[
          \mathfrak p\subset\mathfrak q_A
          \quad\text{for every height-one }\mathfrak p\mid\delta.
 \tag{GB1}
\]
Now let $a/\delta^n\in C$, with $a\in Z$. Choose
$s\in Z\setminus\mathfrak q$ and $c\in Z$ such that
$sa=\delta^nc$, and include this finite identity in $A$.
At every height-one prime of $A$ above $\delta$, $s$ is a
unit by (GB1). At every other height-one prime, $\delta$
is a unit. Thus $a/\delta^n$ belongs to every height-one
localization of the normal Noetherian ring $A$, and belongs
to $A$. Its image in $Z$ proves the intersection assertion.
This also shows that the displayed map of monoids modulo units
is injective: a ratio of two members of $M_Z$ lies in
$Z[1/\delta]$, and the intersection applies to both that ratio
and its inverse whenever it is a unit of $C$.

We prove surjectivity on actual boundary monomials. Given $g\in M_C$, choose $n$ and expressions
\[
          g=a/s,\qquad \delta^n/g=c/t,
          \qquad a,c,s,t\in Z,\quad s,t\notin\mathfrak q.
\]
Include them and $ac=\delta^nst$ in a normal finite stage $A$.
Then $g$ is a boundary monomial on $A_{\mathfrak q_A}$.
By (GB1) the effective boundary Weil divisor
\[
 D=\sum_{\mathfrak p\mid\delta}
          \operatorname{ord}_{\mathfrak p}(g)[\mathfrak p]
\]
on $\Spec A$ satisfies $0\leq D\leq n\operatorname{div}(\delta)$.
Let $I_D=\OO_A(-D)\subset A$ be its finite rank-one reflexive
ideal. At $\mathfrak q_A$ it is the principal ideal $(g)$:
all its height-one multiplicities are those of $g$, including
zero multiplicity away from the boundary.

The actual two carrier pullbacks of $I_D$ agree. Indeed the
pullbacks of its finitely many boundary primes agree by the
coefficient argument above. Both projections are polynomial
followed by \'etale, so the boundary divisor multiplicities are
unchanged. A finite reflexive module remains reflexive under
these flat maps, and on a normal Noetherian domain reflexive
rank-one modules are determined by their height-one localizations
\cite[Tags 0AUY and 0EBK]{Stacks}. Hence the two pulled-back
ideals coincide on a section neighbourhood. This neighbourhood
contains $e_A$: the residual-series point is a generization of
the closed identity-section point.

Via $t$, the ideal is invertible at $e_A$, because $I_D$ is
principal at $\mathfrak q_A$. Its identical pullback via $s$
is therefore invertible there. The local map
$A\to\OO_{E_A,e_A}$ is faithfully flat; finite presentation
and flatness descend \cite[Tag 03C4]{Stacks}. Thus $I_D$ is a
finite projective rank-one module over the local ring $A$ and
has a generator $m\in A$. Since $\delta^n\in I_D$, we have
$\delta^n/m\in A$. Hence $m\in M_Z$, and
$g/m\in A_{\mathfrak q_A}^\times\subset C^\times$.
This proves actual monomial surjectivity in the original field.

Finally choose a finite stage containing $m$ and an identity
$mb=\delta^n$. In each height-one localization, either $m$
is a unit or the preceding stable-radical argument gives its
unit ratio. Normal intersection puts every coefficient of
$\phi(m)/m$ in $A$, and the constant coefficient is one.
This proves the last assertion, including its inverse.
Applying the same finite argument after pointed \'etale
extensions, whose carriers lift uniquely along the identity
section, gives the corresponding statement on geometric
characteristic monoids. The actual representative $m$ lies in
the original source field.
\end{proof}

\begin{lemma}[Return from an actual Gauss translate]
\label{val:gauss-return}
Let $R$ be a normal local ring essentially of finite type over the
fixed $V$, in a specified generic field $F$. Let $w$ be a bounded
semivaluation centred on $R$, and let $w_+$ be a field valuation
on $F$ centred there. Retain a finite chain of actual two-sided
algebraic carriers on $R$, one of which has Taylor map $\phi$.
Suppose
\begin{equation}\label{val:return-gauss}
 |f|_{w_+}=\max_\alpha|D^\phi_\alpha f|_w
 \qquad(f\in R).
\end{equation}
Let $\delta\ne0$ be the retained principal boundary, with
$|\delta|_w>0$, which every carrier carries to itself times an
actual unit. Assume $\pi$ divides a power of $\delta$ in $R$,
and that $\delta$ is a canonical vertical monomial on $C$ as
specified below. Let $C\subset F$ be an actual good local chart centred at
$w_+$, containing $R$, preserving the same chain, and having
monomial denominators over $R$. Assume every monomial denominator
used in this chart divides a power of $\delta$ in $C$.

There is a finite stable admissible normalized blowup of $R$ whose
centre ring $Z$ at $w$ is good, such that $Z\subset C$, $C$ is a
localization of $Z$, and
\begin{equation}\label{val:return-unit-test}
 a\in Z\text{ is a unit in }C
 \quad\Longleftrightarrow\quad
 D^\phi_\alpha a\text{ is a unit in }Z
 \text{ for some }\alpha.
\end{equation}
Their canonical characteristic monoids agree under this
localization. In particular every monomial of $C$ is a monomial
of $Z$ times a unit of $C$. Every element of $Z$ has a
denominator $b\in R$ which is a canonical boundary monomial
on $Z$ and divides a power of $\delta$ there. Moreover
\begin{equation}\label{val:return-saturation}
                         C\cap Z[1/\delta]=Z.
\end{equation}
All the retained carriers, their inverse and composition
identities, and the original generic field are preserved.
Here admissibility means a centre containing a power of the
retained boundary; on a valued cubical annulus this is the
prescribed admissible boundary ideal.
\end{lemma}

\begin{proof}
Choose a finite affine algebra inside $C$ whose localization at
the indicated centre is $C$. Let $g_1,\ldots,g_a$ be its finite
generators over $R$. By the monomial-denominator hypothesis choose
one nonzero monomial $b\in R$ such that $bg_i\in R$ for every
$i$. Increasing $N$ gives $\delta^N/b\in C$. The ideal
\[
                    J=\{f\in R:f/b\in C\}
\]
is stable under every retained carrier. Indeed, if
$\tau(b)=bU_b$ with $U_b\in C[[S]]^\times$ and $f/b\in C$,
then
\[
              \tau(f)=bU_b\tau(f/b)
\]
has every coefficient in $bC$. Its coefficients also belong to
$R$. This argument uses both actual directions and works for
every ordered coefficient word.

Take the finite stable hull $I$ of
\[
                 b,\ bg_1,\ldots,bg_a,\ \delta^N
\]
inside $J$, by Lemma~\ref{val:stable-hull}. Since $b\in I$
and $I\subset bC$, we have $|I|_{w_+}=|b|_{w_+}$. Stability
under $\phi$, boundedness on $R$, and
\eqref{val:return-gauss} give
\[
                         |I|_{w_+}=|I|_w.
\]
Choose a member $j$ of a finite generating set of $I$ attaining
$|I|_w$. Its norm is positive since $\delta^N\in I$. The
constant term inequality and the preceding equality imply
\[
 |j|_w\leq |j|_{w_+}\leq |I|_{w_+}=|I|_w=|j|_w.
\]
Consequently $j/b$ is a unit of $C$.

Let $S$ be the normalization of the actual Rees chart $R[I/j]$
in $F$. The field valuation $w_+$ has its unique centre on $S$.
For the supported $w$, choose any bounded prolongation to $S$,
which exists by integral valuation extension. The argument below
applies to every such prolongation. The inclusion
$R[I/j]\subset C$ follows from $I\subset bC$ and the
unit $j/b$; normality of $C$ extends it to $S\subset C$.
At the centre of $w_+$, the element $b/j$ is a unit. Since
$bg_i/j\in S$, that local ring contains every $g_i$.
All elements inverted in the chosen presentation of $C$ have
norm one there. Thus its localization is exactly $C$.

The actual carrier identities lift to this normalized blowup.
For example, on its ordinary $j$-chart,
\[
 \phi(j)=jU_j,\qquad U_j(0)=1,
 \qquad U_j,U_j^{-1}\in R[I/j][[U]].
\]
This is the inverse-series calculation for a stable ideal.
Normalization commutes with the polynomial and \emph{\'etale}
base changes of the carrier, and localization uses the same
unit inverse calculation. Thus the original finite diagrams
and all their identities are retained.

We check the precise relation between the two centres. On $R[I/j]$
the Gauss identity extends from $R$ by the displayed formula
for $\phi(j)$ and multiplicativity of the Gauss norm. It extends
to $S$ as well: write an element of $S\subset F$ as a fraction
of elements of $R[I/j]$, multiply its algebraic Taylor series by
the denominator series, and use that its $w_+$-norm is nonzero.
All these series are bounded on the centred normal chart.
The same argument applies after localization by an element of
$w$-norm one. If $\mathfrak m$ and $\mathfrak q$ are the two
centre primes on $S$, the constant term inequality shows
$\mathfrak q\subset\mathfrak m$. Put $Z=S_{\mathfrak m}$;
then $Z\subset C=S_{\mathfrak q}$ and
\[
                 |a|_{w_+}=
                 \max_\alpha|D^\phi_\alpha a|_w
                 \qquad(a\in Z).
\]
The maximum is attained: the finite
algebraic carrier supplies an algebraic series after passing to
the valued residue field of the support of $w$, and
Lemma~\ref{val:attained-norm} applies. Norm one is equivalent
to being a unit in the actual centre local ring. This proves
\eqref{val:return-unit-test}.

Here is a geometric proof of goodness at the original centre.
Use the lifted actual carrier $E$ for $\phi$, with projections
$s,t$ and identity section. After localizing by a section-unit,
its completed algebra is $Z[[U]]$. Compose its algebra map with
\[
               Z[[U]]\longrightarrow
               \kappa(\mathfrak m)[[U]]
               \longrightarrow
               \operatorname{Frac}(\kappa(\mathfrak m)[[U]]).
\]
This defines an actual point $e$ of $E$. A section-unit remains
nonzero under this map. The first projection sends $e$ to
$\mathfrak m$; by \eqref{val:return-unit-test}, the second
sends it to $\mathfrak q$.

Lemma~\ref{val:generic-translate-boundary}, applied to this
actual residual-series point $e$, proves
\eqref{val:return-saturation}, the isomorphism of actual
characteristic monoids, and the unit-ratio assertion for every
boundary monomial of $Z$. In particular the monomial representative
lies in the original field.

These assertions identify the boundary used here with the
vertical boundary over $V$. Since $\delta$ is a canonical
vertical monomial on $C$, there is an integer $a$ with
$\pi^a/\delta\in C$. This element also lies in $Z[1/\delta]$,
so saturation puts it in $Z$. Conversely $\pi$ divides a power
of $\delta$ already in $R\subset Z$. Hence
\[
                  Z[1/\delta]=Z[1/\pi].
\]
The canonical log structure in the following descent is therefore
the required vertical one, before goodness of $Z$ is asserted.

The two pullbacks of the principal boundary agree on the
carrier. The canonical boundary log structure
$\OO\cap\OO[1/\delta]^\times$ commutes with polynomial
extension and \emph{\'etale} localization; we recall the
local reason before using goodness of $Z$. Over a normal
Noetherian local ring $A$, let $B=A[U]_P$, with
$P\cap A=\mathfrak m_A$. Every height-one prime of $B$
over $\delta$ is the extension of a height-one boundary
prime of $A$. A function in $B$ invertible off $\delta$
therefore has a divisor obtained from such a boundary Weil
divisor on $A$. Its rank-one reflexive divisorial module
pulls back to the corresponding principal module on $B$:
reflexivity commutes with this flat polynomial localization,
and the height-one multiplicities agree. Faithful flatness
then makes the original module invertible, hence principal
on the local ring $A$. The function in $B$ is thus a
boundary monomial of $A$ times a unit of $B$. This proves
the required equality of log-structure stalks. The
\emph{\'etale} assertion follows from the definition on
the \emph{\'etale} site.

For a normal ring over $V$, each finite equation used in
this comparison descends to a normal Noetherian coefficient
subalgebra inside that ring. Such subalgebras form a
directed system: normalize a finitely generated coefficient
algebra inside its fraction field; its normalization is
finite and is contained in the ambient normal ring.
Localize at the selected centre and retain the finite
\emph{\'etale} diagram. Passing to the directed limit
proves the same comparison here. Consequently both carrier
projections
are strict smooth maps for these canonical log structures.
The chart at $t(e)=\mathfrak q$ is good, so $E$ is good at $e$.
Goodness descends through $s$ to $\mathfrak m$. For log smoothness
this is the formal lifting criterion: a strict smooth cover has
sections locally in the \emph{\'etale} topology for the lifting
test, a lift to $E$ composes to a lift to the original scheme,
and finite presentation is retained. Integrality and saturation
are conditions on the characteristic monoid maps, unchanged
by a strict smooth cover. The same argument applies to the
retained finite relative charts over $V$ by finite coefficient
descent.

\paragraph{Finite coefficient meaning of the descended good chart.}
The strict smooth descent here is also a finite-chart assertion.
Choose the finite relative chart and \'etale comparison on the
known good neighbourhood of $t(e)$, and retain the finite
carrier maps and its inverse-image neighbourhood of $e$.
Descend this entire finite diagram, including its base monoids,
to one coefficient stage; normalize the source and carrier
stages as in the preceding proof and prepare the finite base.
The known good chart remains an integral saturated log-smooth
chart at that stage, and both carrier projections are strict
smooth for the canonical boundary structures. Its image under
$s$ is an open neighbourhood of the original centre. The
canonical boundary log structure is integral. Its strict pullback
to the displayed good smooth cover is fine, so it is itself fine
by fppf descent of fineness
\cite[Appendix A, Proposition A.10]{Olsson2003}. Having obtained
fineness, the logarithmic infinitesimal lifting criterion, or
\cite[Theorem 4.6]{Olsson2003} and ordinary smooth descent,
proves log smoothness
there: locally lift a test map to the strict smooth cover, lift
it in its displayed good chart, and compose. Integrality and
saturation are unchanged under this strict smooth cover and
are checked on the same finite characteristic charts. Pulling
this finite prepared diagram back to the actual $V$ gives the
required finite good chart over $V$.

For completeness, the asserted monomial denominators on $Z$
are also actual denominators over $R$. Normality gives
$S\subset R[1/j]$, since $R[1/j]$ is normal and contains
$R[I/j]$. Moreover $\delta^N/j\in S$. An element of
$Z=S_{\mathfrak m}$ is a quotient $a_0/s_0$ with
$a_0,s_0\in S$ and $s_0$ a unit of $Z$. Write
$a_0=a/j^u$ and $s_0=d/j^v$ with $a,d\in R$.
Then $d=j^v s_0$ is a boundary monomial on $Z$, and so is
$j^u d$; both divide a power of $\delta$ there. The expression
$a_0/s_0=aj^v/(j^u d)$ gives the required denominator.
All normalizations, localizations and Rees charts were taken
in the same field $F$.
\end{proof}

\begin{corollary}[Restoring the other actual carriers]
\label{val:return-other-carriers}
In Lemma~\ref{val:gauss-return}, the initial stable hull need
include only the sublist of carriers actually defined on $R$.
Let $\tau$ be an additional algebraic generic-field family
with its inverse and finite composition identities. Suppose
it has an actual carrier on an earlier normal model in the
same field (with the subsequently fixed auxiliary variables
adjoined), preserves $C$ and its canonical boundary, and
every coefficient of $\tau(f)$ for $f\in R$ belongs to
$Z[1/\delta]$. Make the same assumption for the inverse
family. Then $\tau$ and its inverse preserve $Z$ and all
its canonical boundary monomials, and admit actual two-sided
carriers on $Z$ with the given identities.
\end{corollary}

\begin{proof}
For $f\in Z$ choose $b\in R$ with $bf\in R$, where $b$
is a boundary monomial on $Z$ dividing a power of $\delta$.
The same is true on $C$. Write $\tau(b)=bW_b$ on $C$,
with $W_b\in C[[U]]^\times$ and $W_b(0)=1$.
The coefficients of $W_b$ lie in $Z[1/\delta]$, since
$b^{-1}\in Z[1/\delta]$ and the hypothesis applies to $b$.
The proved intersection therefore puts all coefficients of
$W_b$ in $Z$; its inverse has coefficients in $Z$ as well.
The equation
\[
                 \tau(f)=b^{-1}\tau(bf)W_b^{-1}
\]
puts its coefficients in $Z[1/\delta]$, and preservation
of $C$ puts them in $C$. Their intersection is $Z$.
For a boundary monomial $m$ on $Z$, some $\delta^a/m$
lies in $Z$. Thus the same intersection, applied to
$\tau(m)/m$, proves its unit-ratio assertion. Repeat this
argument for the inverse family. This restores all-order
integrality after the initial stable-hull construction.

To recover an actual carrier, base change the earlier
carrier by its first projection to a finite centre algebra
for $Z$, retaining its normal identity branch. Its first
map is \emph{\'etale} over $Z[U]$. Each of the finitely
many new rational generators has transformed expression
$c/b$ in its fraction field, and the preceding calculation
puts its expansion in $Z[[U]]$. Apply
Lemma~\ref{val:section-denominator} to each such fraction.
After one section-unit localization these are actual
functions on the carrier and define the second map. The
finite relations hold because they hold on the identity
branch in the common field of algebraic series.

This second map fixes $U$ and is the identity modulo $(U)$.
Its formal completion is therefore an automorphism of
$Z[[U]]$, with inverse constructed successively in total
degree. Descend this finite diagram to a Noetherian
coefficient algebra. At each identity-section point the
corresponding completed local-ring map is an isomorphism;
the completed-local-ring criterion
\cite[Tag 039M]{Stacks} proves that the second map is
\emph{\'etale} there. The \emph{\'etale} locus is open;
quasi-compactness of the section and one further
section-unit localization retain the entire section.
The same construction applies to the inverse and the
finitely many compositions. Their original identities
remain identities of the rational functions on the
identity branches. Boundary-unit ratios are retained by
applying the same finite section-denominator argument to
the chosen relative monomial generators and their inverses.
This gives the required actual two-sided carrier data.
\end{proof}

\begin{corollary}[Realization by an old-stable blowup]
\label{val:return-stable-realization}
Let $R_0$ be an earlier normal local model in the original
field, carrying the original actual finite family list.
Suppose a good returned local chart $Z$ contains $R_0$,
is centred at the original semivaluation, preserves that
entire list, and has monomial denominators over $R_0$.
Assume its finite denominators divide powers of $\pi$ in
$Z$. Then $Z$ is the centre ring of one normalized blowup
of a finite admissible old-stable ideal on $R_0$.
\end{corollary}

\begin{proof}
Choose finite affine generators $g_i$ for $Z$ over $R_0$
before centre localization and one common denominator
$b\in R_0$ which is a boundary monomial on $Z$, with
$bg_i\in R_0$ and $\pi^N/b\in Z$.
The contraction $\{a\in R_0:a/b\in Z\}$ is stable under
the actual old list by the same unit-ratio calculation
as in the lemma. The finite old-stable hull $I$ of
$b,bg_i,\pi^N$ lies in that contraction. Thus at the
original semivaluation $|I|=|b|>0$. For a finite generator
$j$ attaining this norm, $j/b$ is a unit in $Z$.
The normalization of $R_0[I/j]$ lies in $Z$, and its
localization at the original centre is exactly $Z$, because
$b/j$ is a unit and $(bg_i)/j$ recovers all the $g_i$.
The ideal $I$ contains $\pi^N$ and is old-stable in the
actual earlier ring. Its carriers lift through the
normalized blowup by their exact two-sided ideal identity.
This establishes the required old-stable modification
over the original ring $R_0$.
\end{proof}

\begin{corollary}[Retained finite targets in the return]
\label{val:return-targets}
In Lemma~\ref{val:gauss-return}, let $J_1,\ldots,J_r\subset R$
be finite admissible target ideals. Assume
$|J_i|_w=|J_i|_{w_+}$ and that $J_iC$ is principal monomial.
Then the return can be chosen with every $J_iZ$ principal
monomial.
\end{corollary}

\begin{proof}
Let $H_i$ be the finite $\phi$-coefficient hull of $J_i$.
Since $C$ preserves the principal monomial ideal $J_iC$,
we have $H_iC=J_iC$. The invertible locus of $H_i$ is
invariant under the actual two-sided carrier: its two pullback
ideals agree, and invertibility descends under faithfully flat
local maps. Applying the carrier point $e$ used above shows
that $H_iZ=(h_i)$ is invertible at the original centre.
Its stability gives
\[
 |H_i|_w=|H_i|_{w_+}=|J_i|_{w_+}=|J_i|_w.
\]
A finite generator $f$ of $J_i$ attaining this norm has
$f/h_i\in Z$ of norm one, hence is a unit. Thus
$J_iZ=H_iZ$. Admissibility makes its generator invertible
off the retained boundary, so it is a canonical monomial.
All target comparisons in this corollary are selected before
the push; the chart denominator $b$ is chosen in the later
return construction.
\end{proof}

\begin{lemma}[All-order descent from the generic translate]
\label{val:push-visibility}
Let $R\subset Z\subset Z_1$ be actual local centre rings in the
same field, with $Z_1$ a localization of the normal ring $Z$.
Let $p'$ be their retained principal boundary, and assume
\[
 Z_1\cap Z[1/p']=Z.
\]
Suppose $Z$ and $Z_1$ are good with the same characteristic
monoid, and each element of $Z$ has a monomial denominator
over $R$. Let $q$ be the full relative Taylor map in a finite
separating coordinate tuple $x_i$, with additive or multiplicative
indicators $\varepsilon_i$. Choose $0\ne h\in V$ such that
$x_i\in R$, $h/x_i\in R$ in the multiplicative directions,
and $q(hU)$ preserves $R$ coefficientwise.

The separating field is taken over $C$ together with every fixed
auxiliary variable; both maps below fix this entire coefficient
field. Let $z,v$ be two of those auxiliary variables, and let
$\alpha_0$ be an axis for which $\alpha_0(hS)$ preserves $R$
coefficientwise.
Put $\phi=q(zU)$ and $\alpha=\alpha_0(vS)$, and suppose
\[
 z/h,\quad v/h^4\ \in\mathfrak m_Z.
\]
Assume $\phi$ preserves $Z$ and its monomials, $\alpha$
preserves the good chart $Z_1$, and every coefficient of
$\alpha(f)$ for $f\in R$ belongs to $Z[1/p']$.
Assume also the actual generic-translate criterion
\[
 a\in Z\text{ is a unit in }Z_1
 \quad\Longleftrightarrow\quad
 \text{some coefficient of }\phi(a)\text{ is a unit in }Z.
\]
Then $\alpha$ preserves the whole good chart $Z$ in every
order. If it is visible on $Z_1$, either on an ordinary
generator or on a logarithmic generator, it is visible on $Z$.
\end{lemma}

\begin{proof}
First descend integrality. For $f\in Z$ choose a monomial
$b\in R$ with $bf\in R$. On $Z_1$ write
$\alpha(b)=bV_b(S)$, with $V_b(0)=1$ and coefficients in
$Z_1$. Since $b$ divides a power of $p'$, the coefficients
of $V_b$ belong to $Z[1/p']$. Formal inversion retains that
ring. The identity
\[
 \alpha(f)=\alpha(bf)b^{-1}V_b(S)^{-1}
\]
puts every coefficient in $Z[1/p']$. It is also in $Z_1$,
by chart preservation there, so the displayed intersection
puts it in $Z$. For any monomial $m\in Z$, the same argument
applied to the coefficients of $\alpha(m)/m$ puts them in
$Z$: a power of $p'$ clears the denominator of $m$, and
the displayed intersection applies again. The inverse scaled
axis is obtained by the substitutions $-S$ in an additive
direction and $-S/(1+vS)$ in a multiplicative direction.
Since $v\in Z$, these substitutions have integral coefficients.
Thus the chart-preservation identities descend in every order.

We give the commutator calculation responsible for visibility.
Use independent blocks $S,U$. There is a unique substitution
$G(S,U)$ satisfying
\[
 \phi_U\alpha_S(f)=\alpha_S\phi_{G(S,U)}(f)
 \quad(f\text{ in the common field}),
\]
where on the right $\alpha_S$ is first applied to the
coefficients of the Taylor map and then $U$ is replaced by
$G$. On an additive coordinate it is
\[
 G_i=\frac{\phi_U\alpha_S(x_i)-\alpha_S(x_i)}{z},
\]
and on a multiplicative coordinate it is determined by
\[
 1+zG_i=\frac{\phi_U\alpha_S(x_i)}{\alpha_S(x_i)}.
\]
For the multiplicative calculation, put
$A_i(S)=\alpha_S(x_i)/x_i$. Then exactly
\[
 G_i-U_i=(1+zU_i)
       \frac{\phi_U(A_i)-A_i}{zA_i}.
\]
The numerator has positive $U$-degree, and $A_i^{-1}$ is
an integral unit series. These formulae have $G(0,U)=U$
and $G(S,0)=0$.
The coordinate identity extends to the finite separable
extension by formal \emph{\'etale} uniqueness. We verify
that $G-U$ has all coefficients in $\mathfrak m_Z$.

Write a nonconstant axis coefficient with total $S$-degree
$b\geq1$ as $v^bh^{-b}r$ in an additive coordinate,
or as $v^bh^{-(b+1)}r$ after dividing by a multiplicative
coordinate, where $r\in R$. Applying a positive Taylor
coefficient of total $U$-degree $a\geq1$ introduces a factor
$z^ah^{-a}$, since $h$ is fixed. After division by $z$,
the two respective expressions belong to
\[
 \left(\frac{v}{h^4}\right)^b
 \left(\frac{z}{h}\right)^{a-1}h^{3b-1}R,
 \qquad
 \left(\frac{v}{h^4}\right)^b
 \left(\frac{z}{h}\right)^{a-1}h^{3b-2}R.
\]
Both are contained in $\mathfrak m_Z$. The multiplicative
formula also divides by the formal unit
$\alpha_S(x_i)/x_i$; its nonconstant coefficients already
belong to $(v/h^4)Z$, so formal inversion has integral
coefficients and preserves the stated congruence. Thus
\[
                         G(S,U)\equiv U\pmod{\mathfrak m_Z}
\]
coefficientwise, in every degree, using integral Hasse
coefficients throughout.

Suppose now that the axis is invisible on $Z$. This means
that every positive-order coefficient of $\alpha(f)$ for
$f\in Z$ lies in $\mathfrak m_Z$, and the same is true for
$\alpha(m)/m$ for every logarithmic monomial $m$.
Reduce the commutator identity coefficientwise modulo
$\mathfrak m_Z$. Since $\alpha$ reduces to the identity on
$Z$ and $G$ reduces to $U$, it shows that every coefficient
of $\phi(D_\beta^\alpha f)$ lies in $\mathfrak m_Z$ for
$\beta\ne0$. The generic-translate criterion makes
$D_\beta^\alpha f$ a nonunit in $Z_1$.

For a logarithmic monomial write
\[
 \phi(m)=mW(U),\qquad \alpha(m)=mV(S),
 \qquad W(0)=V(0)=1.
\]
Divide its commutator identity by $mW(U)$. Modulo
$\mathfrak m_Z$, its right side is $W(U)/W(U)=1$.
Hence every positive-order coefficient of $V$ has all its
$\phi$-coefficients in $\mathfrak m_Z$, and is a nonunit
in $Z_1$. Ordinary fractions by units of $Z_1$ preserve
these conclusions: their constant denominator is a unit,
and every positive-order coefficient is in the maximal
ideal. Finally every monomial of $Z_1$ is a monomial of
$Z$ times a unit of $Z_1$, by the equality of characteristic
monoids. The same quotient calculation proves invisibility
on every ordinary and logarithmic generator of $Z_1$.
This contradicts the given visible coefficient there.
\end{proof}

For the actual returned chart, the coefficient condition on $R$
is checked before invoking the lemma. Its finite generators are
the old ring and Laurent words in the fixed auxiliary variables
and old boundary monomials. The scaled old series have all their
coefficients in that ring after inverting $p'$, and the normalized
localized ring retains the two-sided algebraic carrier. A toric
refinement of the pushed chart marks $v/h^4$ and $z/h$ before
return. The strict radius bounds make them nonunits there.
The first is then in $Z$ by $p'$-saturation, since a power of
$p'$ clears its fixed denominator; its prescribed norm at the
original Gauss extension makes it a nonunit in $Z$. The
$z/h$ chart is selected before return. These checks supply the
two strict smallness hypotheses at the actual original centre.

\begin{lemma}[A common invariant reference for finitely many incoming models]
\label{val:simultaneous-invariant-radius}
Fix a copied chain--Gauss state $w$ and finitely many actual old-stable
incoming good models $\Xi_\gamma$ whose chosen centres lie over the same
original frame. Suppose there is one actual old-stable good reference
$W_0$ at $w$, over that frame, under whose full relative unit Taylor ball
$w$ is invariant. The reference may be one of the $\Xi_\gamma$, or the
good chart furnished by an old unit-radius locus of the frame.

There is an actual finite admissible old-stable modification $W$,
good at the original copied state, which dominates all these incoming
centres, principalizes a prescribed finite list of admissible old-stable
target ideals, and has a universal monomial-root radius certificate relative
to each $\Xi_\gamma$. The certificate holds for every semivaluation
centred on its chosen local ring and every radius in $[0,1]$.
The construction uses full relative HS envelopes, finite
coefficient ideals and monomial refinements.
\end{lemma}

\begin{proof}
Let $I_\gamma$ be finite admissible defining ideals for the incoming
modifications and include all target ideals in a finite list. On the
good domain of $W_0$ take their full relative HS envelopes. They are
finite and old-stable by the coefficient-module and actual-carrier
arguments. At $w$ an ideal and its envelope have the same norm.
Prepare the coefficient ideals on the base and make these envelopes
principal by a monomial refinement of $W_0$. If $H=(a)$ is such an
envelope, some original generator $f$ has $|f/a|_w=1$. Its quotient
is regular and is therefore a unit at the retained centre. Hence
the original ideal itself equals $(a)$ there.

Call the resulting good reference $W_1$. Every $I_\gamma$ is
principal at its chosen centre, so the blowup universal property
gives an actual map to $\Xi_\gamma$ on a neighbourhood of that centre.
For a common global representative, take the normalized product with
the $I_\gamma$-blowups. This does not change that local ring. A finite
composite of admissible projective modifications is represented by
one finite admissible normalized blowup; equivalently retain its
finite exceptional powers when descending its ideal. Write $I_1$
for one such defining ideal of $W_1$ on the original frame. All rings
and maps in what follows are on the specified actual neighbourhoods.

The reference $W_1$ is a log refinement of $W_0$ at the chosen centre.
The two full relative unit Taylor balls are related by mutually
inverse integral substitutions with zero constant term, on the same
relative character group. Thus $w$ is still full-unit-ball invariant
on $W_1$. This fact allows all further finite ideals to be treated
simultaneously, even if $w$ is not full-unit-ball invariant for some
of the incoming $\Xi_\gamma$.

For each $\gamma$, compute on the good incoming chart the cumulative
principal-parts ideals
\[
 C_{\gamma,d}=
  \bigl(D_\alpha^{\gamma}(I_1):|\alpha|\leq d\bigr),
 \qquad C_{\gamma,0}=I_1\OO_{\Xi_\gamma}.
\]
Choose $\nu_\gamma$ there by \eqref{cube:finite-taylor}, before
performing any exceptional-denominator descent. Consequently
\[
 \|I_1\|_{\gamma,r,v}
  =\max_{0\leq d\leq\nu_\gamma}|C_{\gamma,d}|_v r^d
       \quad(0\leq r\leq1)                                      \tag{IR1}
\]
for every semivaluation centred on that incoming chart. Cumulative
ideals give the same maximum as the degree-by-degree formula:
if $e\leq d$, then $r^d\leq r^e$. The bound on omitted higher
orders is already part of the finite coefficient calculation.

Descend this finite list by Lemma~\ref{cube:exceptional-denominator}.
Thus, with actual finite old-stable numerator ideals $D_{\gamma,d}$
and finite exponents $e_{\gamma,d}$, one has
\[
 D_{\gamma,d}\OO_{\Xi_\gamma}
       =C_{\gamma,d}(I_\gamma\OO_{\Xi_\gamma})^{e_{\gamma,d}}.
                                                               \tag{IR2}
\]
Increase finitely many exponents if a common exceptional denominator
is convenient. On $W_1$ each $I_\gamma=(g_\gamma)$ is a vertical
monomial. Hence the actual pullbacks
\[
 B_{\gamma,d}:=C_{\gamma,d}\OO_{W_1}
       =g_\gamma^{-e_{\gamma,d}}D_{\gamma,d}\OO_{W_1}
\]
are finite ideals, with the displayed exceptional factor retained.
They are old-stable because the incoming maps and principal-parts
filtrations are actual and equivariant. In particular
$B_{\gamma,0}=I_1\OO_{W_1}$ is principal.

Let $L$ be a common positive multiple of all positive integers
$1,\ldots,\nu_\gamma$; use $L=1$ if all these lists are empty.
On $W_1$ form the finitely many pairs of finite ideals
\[
 A_{\gamma,0}=B'_{\gamma,0}=\OO_{W_1},\qquad
 A_{\gamma,d}=B_{\gamma,0}^{L/d},\quad
 B'_{\gamma,d}=B_{\gamma,d}^{L/d}\quad(d>0),
\]
and the cross sums
\[
 A_{\gamma,d}B'_{\gamma,e}
             +A_{\gamma,e}B'_{\gamma,d}.
                                                               \tag{IR3}
\]
All are admissible. Take their full relative HS envelopes on $W_1$,
together with those of every $B_{\gamma,d}$ and every remaining
target, and principalize this one finite list by a monomial
refinement. These operations can be represented on the original
frame by the finite exceptional-denominator construction for
this single finite list.

Denote the result by $W$, and its selected local ring by $Z$.
Since $w$ is unit-ball invariant on $W_1$, each actual ideal in
this finite list has the norm of its envelope. The unit-quotient
argument in the first paragraph makes every $B_{\gamma,d}Z$ and
every cross sum in (IR3) actually principal in $Z$. Let
$B_{\gamma,d}Z=(a_{\gamma,d})$; these are vertical monomials.
The principal cross sums order the finitely many ratios
\[
 1,\qquad (a_{\gamma,0}/a_{\gamma,d})^{L/d}
       \quad(1\leq d\leq\nu_\gamma)
\]
by actual divisibility. At the chosen centre select the minimum
and write it $m_{\gamma,1}/m_{\gamma,2}$, with the two $m$'s
nonzero vertical monomials. The same ratio remains the minimum
for every semivaluation centred on $Z$: the quotients expressing
the order are regular elements of $Z$. Substituting the actual
ideal equalities into (IR1), with (IR2), gives
\[
 \|I_1\|_{\gamma,r,v}\leq |I_1|_v
 \quad\Longleftrightarrow\quad
 r^L|m_{\gamma,2}|_v\leq|m_{\gamma,1}|_v.             \tag{IR4}
\]

Finally $W$ is a log refinement of the same actual reference
$W_1$. The unit logarithmic balls of their local rings coincide,
by the same mutually integral Taylor substitutions used above.
This is an identity of algebraic balls at every centred
semivaluation. Thus the incoming ball is contained in the
unit ball of $W$ exactly when it is contained in that of $W_1$.
The normalized-Rees-chart and inverse-series argument in
Lemma~\ref{tr:ring-radius} identifies this containment with the
left side of (IR4), using the retained exceptional denominator.
Equation (IR4) is therefore the asserted certificate for the final
model $W$ relative to every $\Xi_\gamma$.

All defining ideals are old-stable and include the variable-torus
families. The finite good-domain and unit-quotient conditions, and
the final ball identities consequently pass through the
comparison of Lemma~\ref{val:chain-gauss-class} to every required
lift of the same fixed stable-ideal value class. The usual full-HS preparation on the
entire old unit-radius good loci retains admissibility there.
\end{proof}

\paragraph{Uniformity over the original radius cube.}
\label{val:invariant-cube-uniformity}
In the copied-radius application, first multiply the invariant
reference $W_0$ by the actual annuli of all remaining original
variables $\mu$, and include their exact variable tori. For every
independent $\mu$-Gauss extension, with any radius tuple in the
chosen box, this product reference is full-unit-ball invariant:
the old factor is invariant and the new torus Gauss coefficient
formula is exact. Apply the preceding construction on this
single product to the actual transported incoming centre ideals,
the targets and their finite homogeneous coefficient ideals.
The full HS envelopes are finite ideals on this model, independent
of a selected radius tuple. Their norm equalities hold at every
one of these Gauss extensions.

Consequently the same first finite preparation gives one $W_1$
good at all required tuples, with all original incoming ideals
principal there. Only after this common $W_1$ and its defining
ideal $I_1$ have been chosen, compute the finite coefficient
ideals $C_{\gamma,d}$ on the actual transported $\Xi_\gamma$.
A finite good-chart cover supplies uniform finite Taylor bounds.
Their exceptional numerators, pullbacks to $W_1$, HS envelopes
and cross sums are one finite list. The second monomial refinement
therefore works at every tuple simultaneously, because every
Gauss state in question is unit-ball invariant on $W_1$.
The finitely many unit-quotient and ordering charts cover all
these centres, and (IR4) is the universal certificate on each.
This proves uniformity over the whole original cube.

\paragraph{Dispatch before the direction construction.}
In the compact-box application this dispatch is made globally:
first ask whether any incoming Gauss point anywhere in the box
is unit-ball invariant. If so, copy that tuple and use the preceding
uniform construction for the whole box. The same global rule
applies to an old non-torus unit radius. Only in their complete
absence is the entire compact box eligible for the uniform
noninvariance bound and finite net. In the pointwise statement,
if any incoming chart is unit-ball invariant, use
Lemma~\ref{val:simultaneous-invariant-radius} for the whole finite
incoming list. The same rule applies if an old non-torus radius
is a unit: the actual good chart on that frame locus and its
submersive torus--family word give a unit-ball-invariant reference
$W_0$, whether or not it was in the initial incoming list.
Only when no such reference is present invoke the direction
construction. Then every incoming chart used for a failing-axis
witness is non-unit-ball invariant, and every old non-torus radius
has norm strictly below one. Within this branch, distinguish a
positive invariant full ball from absence of every positive ball,
as required for the direct E3 entrance and for maximal push and
return respectively.

\begin{proposition}[Local direction charts at the original state]
\label{val:original-state-directions}
In the finite-cell construction, fix a copied chain-Gauss state,
the actual incoming good charts containing it, their relative
axes, and a finite list of admissible target ideals. Assume that
none of these incoming charts is full-unit-ball invariant, and
that every old non-torus radius has norm less than one; the
preceding simultaneous-invariant construction treats all other
cases. The local
direction chart may be chosen at the original state, after
finitely many independent Gauss adjunctions. It has monomial
denominators over the original copied frame, is preserved by
every old family and variable torus, principalizes the target
ideals, and preserves every retained scaled axis in all orders.
For each active incoming chart, a designated axis has a visible
coefficient and the strict comparison margin of the finite cell.
It is realized by an actual finite admissible old-stable
normalized blowup.
\end{proposition}

\begin{proof}
Work only with the incoming charts containing the chosen copied
state. If the charts use different copied radius blocks $v_\gamma$,
replace each chart by its product with the actual annuli of all
other copied blocks. Augment its full ball by the multiplicative
tori of those blocks. These are now full coordinate balls on
one common field over the same coefficient field $C$.
The added axes are unit-ball invariant at the common Gauss state,
and remain so under the supported push by its old-family clause.
A failing axis is therefore one of the original chart's relative
axes. Later homogeneous transport assigns scale one to
these added torus directions. Only these augmented actual charts
are used in the common-field comparisons.
 Take the local ring $R$ of their normalized product
blowup. Each chosen incoming ring is a subring of $R$ with the
same fraction field. The product need not itself be good. Its
finite rational generators have denominators dividing powers
of the old exceptional generators, and those generators divide
a power of $\pi$. Choose one incoming good chart $A$ and its
full relative Taylor map $q$. The old families preserve $A$
and its canonical vertical log structure.

The coefficient calculation preceding the return construction
allows one ground scalar $h=\pi^M$ to clear every finite
denominator simultaneously, for $q$ and all incoming axes.
Regularize the multiplicative coordinate characters by ground
scalars; then all coordinates lie in $R$ and $h/x\in R$
for each multiplicative coordinate. Multiplication by such a
scalar does not change a multiplicative axis. Increase $M$
so that $h$ belongs to every prescribed admissible target.
Every relative map fixes $h$, a fact used in the visibility
descent. These choices are made before any pushed chart is
constructed.

There are two cases. Suppose first that the state is invariant
under some positive full relative ball. Lemma
\ref{val:full-ball-support} and the determinant estimate give
a full field valuation in the original field. On the finitely
many active non-unit-ball-invariant incoming charts, let $m<1$
and $D>1$ be the constants of
Proposition~\ref{cube:finite-cells}, with $mD^3<1$.
Choose $D^2m<c<1$ and $1<g<c/(D^2m)$.
Construct the exact flow configuration above at this valuation
and apply Proposition~\ref{val:marked-gauss} with cap $c$
and allowance $g$. A selected failing axis has true capped
radius $r_l<m$, hence its scale $v_l$ satisfies
\[
                   D^2|v_l|<D^2g r_l<c.
\]
It is below the cap, so has the required visible coefficient.
The nonunit controlled-carrier argument supplies the old parameter
families; a unit old non-torus radius would have placed the state in
the separate full-unit-ball branch. Mark the target generators and all finite bounded input
algebra generators as specified in the marked theorem's proof.
Apply Lemma~\ref{val:marked-carrier-upgrade} to the old families
and the retained scaled axes before refining this output.
Use a finite monomial ordering refinement to make each target
principal. For every new exact-radius or output Gauss variable $b$,
choose $N_b$ with $\pi^{N_b}/b$ regular on this marked chart
and $|\pi|^{N_b}<|b|$; this is possible because $b$ is a
canonical vertical monomial. The actual finite annuli and their
normalizations preserve the retained families and visible units.
The output has monomial denominators over this common annular
model, and those denominators divide ground powers. The
old-stable realization below is therefore $\pi$-admissible and
applies directly to this original-state chart.

Suppose next that no positive full ball is invariant at the
original state. Apply Lemma~\ref{val:supported-maximal-push}
and its all-axis comparison, with the explicit smaller cap
$c<|h|^4$ and radius $r$ displayed above. All old families
remain invariant at the full pushed field valuation, and the
norms of the preselected target ideals are unchanged. Adjoin
the independent variable $z$ of radius $r$ and retain the
actual two-sided family $\phi=q(zU)$. Adjoin the exact capped
axis-radius variables and construct their common parameter
configuration. The marked-Gauss theorem is now used only at
this full field valuation, with allowance $2$.

Before applying the marked theorem, include among the marks all
nonzero finite bounded generators of the incoming common product
algebra and its already chosen annuli, every incoming denominator,
and every target generator. Write $C$ for the good output chart.
Adaptedness and boundedness put those generators in $C$;
centre-unit localization gives inclusion of the incoming local
ring. The denominator-expression part comes from the marked
conclusion. Apply Lemma~\ref{val:marked-carrier-upgrade} to the old
families, $\phi$, and the retained scaled axes, using their earlier
actual carriers and these monomial denominator chains. This
supplies actual two-sided carriers on a finite affine representative
of $C$ before any return hull is formed. The finite refinements
involving the newly produced $u_i$ and their annuli are chosen
at this stage.
Monomial ordering makes the targets principal on
$C$. Once the new variables and selected scales are known,
make the finite monomial refinement adapting $z/h$ and each
designated $v_l/h^4$. Its local centre map preserves the
original visible unit coefficient. Every retained scaled
axis preserves this monomial refinement. The bounds above
give $|z/h|<1$ and $|v_l/h^4|<1$.

Put all auxiliary variables in actual annuli by retaining
$\pi^{N_b}/u_b$ with $|\pi|^{N_b}<|u_b|$; do the same for
$z$ and for the exact-radius variables. These finite monomial
adjunctions and their normalizations preserve the old families
and $\phi$. On the incoming annular ring $R'$, the original
Gauss extension $w'$ and the pushed Gauss extension $w'_+$
have the exact identity
\[
       |f|_{w'_+}=\max_\alpha|D_\alpha^\phi f|_{w'}.
\]
For a polynomial in the auxiliary variables it is the two
successive Gauss maximum formulas. The normalized annular
rings are handled by multiplicativity and the fraction
argument in Lemma~\ref{val:gauss-return}, with the original and
pushed Gauss valuations retained separately.

Use as boundary the product of $\pi$ and the finite auxiliary
monomials, including the displayed ratios. It divides a power
of $\pi$ on the annulus. The marked chart has monomial
denominators over $R'$; each finite such denominator divides
a power of that boundary on $C$. Lemma~\ref{val:gauss-return}
gives a good local ring $Z$ at the original $w'$, with $C$
its generic-translate localization, the exact unit criterion,
and boundary saturation. Corollary~\ref{val:return-targets}
principalizes every original target on $Z$ because its norm
was retained before pushing. The required coefficient rings
of the old relative axes lie in $Z[1/p']$: their initial
finite rational denominators are vertical, and their complete
inverse-series recursions introduce only powers of those
denominators. Lemma~\ref{val:push-visibility} therefore
returns all-order integrality and every designated visible
coefficient to $Z$. Its hypotheses $z/h,v_l/h^4\in\mathfrak m_Z$
follow from boundary saturation and the prescribed original
Gauss radii.

In both cases the monomial denominator chains go back to the
original copied frame. Corollary
\ref{val:return-stable-realization} supplies its actual
old-family-and-variable-torus-stable finite admissible centre.
On the entire old unit-radius loci, full-HS coefficient
preparation makes this centre monomial before blowing it up,
so the admissible-frame condition is retained there as well.
Every incoming chart in this direction branch is active.
The finite cover retains the preceding dispatch, using the
simultaneous invariant construction whenever it applies.
The subsequent homogeneous transport and monomial ordering
are performed on these original-state rings. Their exact
identities, followed by the chain-Gauss comparison, apply to
every lift of the original stable value class.
\end{proof}

\begin{lemma}[The chain Gauss point and stable value classes]
\label{val:chain-gauss-class}
The ordered torus-and-family word of an admissible frame defines a
bounded semivaluation $\eta(w)$, independent of its finite carrier
atlas. It is invariant under every old family. For every finite old
stable ideal $I$ one has $|I|_{\eta(w)}=|I|_w$.
The values of all finite stable admissible ideals determine
$\eta(w)$. After adjoining independent annulus variables, all
lifts of a fixed stable value class with prescribed variable radii
have the same extended chain Gauss point.
\end{lemma}

\begin{proof}
On an affine carrier chart, apply the complete ordered word and
take the coefficient Gauss seminorm at unit parameter radii.
Its coefficients are bounded. Multiplicativity follows first at
parameter radii less than one, where maximal coefficient terms
exist, and then by passage to their supremum as the radii increase
to one. Constant coefficients show that it dominates the original
seminorm and is bounded on that chart. Inverting a centre unit
has Gauss norm one, by constant-term inverse recursion. Hence these
local definitions agree on overlaps.

Slide one further family through the retained ordered word using
the triangular commutation identities of the frame, and combine
its repeated occurrence by its complete group law. Every resulting
parameter substitution has regular coefficients and zero constant
term, and has parameter Gauss norm at most one. It follows that
appending this family cannot increase the complete word's norm.
Taking constant coefficients gives the reverse inequality. This
proves invariance under every family; iteration treats every
coefficient word. If $I$ is stable, its coefficient words remain
in $I$, so its norm is unchanged.

More explicitly, let $J$ be any finite coherent ideal on the frame
and put $H_a=\mathcal H_{\rm old}(J+(\pi^a))$. This is a finite
stable admissible ideal by the finite-carrier hull lemma. On a
carrier chart, the preceding invariance gives
\[
 |H_a|_w=\max\{|J|_{\eta(w)},|\pi|^a\}.
\]
Indeed the coefficients of the complete word on generators of $J$
are in $H_a$, giving one inequality; all coefficient words have
norm at most $|J|_{\eta(w)}$, giving the other. These are local
ideal equalities and therefore apply to sheaves on the finite
atlas. Letting $a$ increase recovers every coherent-ideal norm at
$\eta(w)$. Such norms determine its centre, support and valuation:
finite ideals distinguish centres, and, on an affine neighbourhood
of the common centre, extensions of $(f,\pi^a)$ recover the value
of each regular function. Finite extension of these local ideals
uses the same exceptional-denominator construction as the model
calculus, so the argument covers the full original class across
the finite atlas.

The added variable tori replace a Laurent polynomial by its
coefficientwise maximum with the prescribed variable weights.
For ordinary polynomials this is the Gauss isometry of the integral
substitutions $Z\mapsto1+U$ and $U\mapsto Z-1$; inversion of the
Laurent monomials gives the Laurent case. Multiplicativity gives
the rational case whenever the resulting support is zero. The old
families fix the newly adjoined variables. Thus the extended word
norm is determined by $\eta(w)$ and the variable radii, proving the
last assertion, including lifts that were not initially Gauss.
\end{proof}

\subsection{An arbitrary chain-Gauss field point}

Here $K/C$ is finitely generated, $C$ is perfect of characteristic
$p>0$, and $\eta$ is a real-valued \emph{field valuation} on $K$.
Let $\mathcal P$ be a finite list of $C$-linear algebraic formal deformations
$\tau:K\to K[[U_\tau]]$, each with constant term the identity.
Retain their actual two-sided \'etale carrier diagrams and finite
composition data. Assume
\[
 |[U_\tau^\alpha]\tau(f)|_\eta\leq |f|_\eta
 \quad(f\in K,\ \alpha\geq0).
 \tag{LC1}
\]
The list may include the torus and all old controlled presentations.
In the applications, $V$-linearity implies $C$-linearity because
$C=V[1/\pi]$.
Zero radii are allowed. For a chain-Gauss field point, (LC1)
is its invariance under the complete retained word. The following
construction produces an old-family-stable good chart. Points with
nonzero support are treated by Proposition~\ref{val:horizontal}.

\begin{lemma}[Invariant coordinates and a finite orbit word]
\label{val:invariant-coordinate-preparation}
Put $F=\{f\in K:\tau(f)=f\text{ for every }\tau\in\mathcal P\}$.
There are tuples $q=(q_1,\ldots,q_a)$ in $F$ and
$v=(v_1,\ldots,v_e)$ in $K$, all of norm at most one, such that
$K/C(q,v)$ is finite separable, $q,v$ are algebraically independent
over $C$, and a finite word $\omega$ in $\mathcal P$ has
$\omega(v_1),\ldots,\omega(v_e)$ algebraically independent over
the coefficient copy of $K$. Moreover $\omega$ satisfies (LC1).
\end{lemma}

\begin{proof}
We first give the coefficient-vector argument, including its
positive-characteristic step. If $f_1,\ldots,f_s$ are linearly
independent over $F$, take all vectors
\[
 (D^w_\alpha f_1,\ldots,D^w_\alpha f_s)\in K^s
 \tag{LC2}
\]
for finite words $w$ in the given list and all coefficient indices.
Their $K$-span is $K^s$. Indeed, otherwise choose a nonzero vector
$c$ annihilating them with the least possible nonempty support,
and normalize one nonzero coordinate to one. Applying a family
$\tau$ to each annihilating equation and taking a coefficient of
degree $d$ shows inductively that every positive-order coefficient
$D^\tau_\alpha c$ is again in this annihilator: in the Leibniz
sum the term with no derivative on $c$ is zero since derivatives
of (LC2) are again word coefficient vectors, and the positive
lower-degree terms are zero by induction. The normalized
coordinate of $D^\tau_\alpha c$ is zero. Its support is strictly
smaller than that of $c$, so minimality makes this vector zero.
Thus every coordinate of $c$ belongs to $F$. The constant
coefficient of the empty word gives $\sum c_if_i=0$, a
contradiction. The same proof works for any nonempty collection
of words closed under prepending another word: every such word
still has constant term the identity.

If $\sum a_i f_i^p=0$ with $a_i\in F$, apply all words and take
coefficients of multi-degree $p\alpha$. This gives
\[
             \sum_i a_i(D^w_\alpha f_i)^p=0.
\]
The solutions $z\in K^s$ of $\sum a_i z_i^p=0$ form a
$K$-linear subspace. By (LC2) it contains $K^s$, so every
$a_i=0$. Hence $F$-linear independence is preserved by taking
$p$th powers.

For completeness, this last property implies that $K/F$ is
separably generated. First, $F/C$ is finitely generated: choose
a finite transcendence basis $q_0$ of $F/C$ and a transcendence
basis $t$ of $K/C(q_0)$. The relative algebraic closure $L$ of
$C(q_0)$ in $K$ has
$[L:C(q_0)]=[L(t):C(q_0)(t)]\leq[K:C(q_0)(t)]<\infty$;
thus $F\subseteq L$ is finite over $C(q_0)$.
The power-independence property makes $F$ and $K^p$ linearly
disjoint over $F^p$. To see this directly, take
$a_i\in F$ independent over $F^p$ and a relation
$\sum a_i x_i^p=0$. Write the finitely many $x_i$ in an
$F$-basis $y_j$ of their span. Power-independence of the $y_j$
gives $\sum_i a_i b_{ij}^p=0$ for each coefficient column;
independence of the $a_i$ makes every $b_{ij}$ zero.
If $n=\trdeg_CK$ and $m=\trdeg_CF$, the perfectness of $C$
therefore gives
\[
 [K:FK^p]=[K:K^p]/[FK^p:K^p]=p^{n-m}.
\]
Choose a relative $p$-basis $v_1,\ldots,v_{n-m}$ for this
exponent-one extension; their differentials are independent in
$\Omega_{K/F}$. They are algebraically independent over $F$.
In fact, a polynomial relation of least positive total degree
either has a nonzero partial derivative, contradicting this
differential independence, or has all exponents divisible by $p$.
In the latter case its lower-degree monomials are $F$-linearly
independent by minimality, and power-independence gives a
contradiction again. Since their number is $\trdeg_FK$, the
extension $K/F(v)$ is finite algebraic. Its relative
differentials vanish, so its minimal polynomials are separable.
Choose a separating transcendence basis $q$ of the finitely
generated extension $F/C$. This makes $K/C(q,v)$ finite
separable. Replacing individual coordinates by their inverses
when their norms exceed one retains all these properties.

It remains to obtain a finite word with the required independence.
For a word $w$, let $J_w$ be the prime kernel of
$K[X_1,\ldots,X_e]\to K[[U_w]]$, $X_i\mapsto\omega_w(v_i)$.
Prepending a word only decreases this prime. Choose $w_0$
for which its height is minimal. Every prepended word then has
exactly the same prime kernel: a strict inclusion of primes in
the finite-dimensional polynomial ring strictly increases height.
If a nonzero polynomial lay in this kernel, its coefficients
would annihilate the word coefficient vectors of its finitely
many distinct monomials $v^\nu$, for all words ending in $w_0$.
These monomials are independent over $F$. The coefficient-vector
argument just proved, for that nonempty prepend-closed word
collection, forces every coefficient to vanish. Thus $J_{w_0}=0$.
Finally, repeated coefficientwise application of (LC1) proves
the same inequality for every finite word.
\end{proof}

\begin{lemma}[A positive invariant fibre ball]
\label{val:positive-invariant-fibre-ball}
Let $B$ be the separating coordinate Taylor map for $(q,v)$:
$B(q_i)=q_i+X_i$ and $B(v_j)=v_j+Y_j$. Under the preceding
hypotheses, there is $r>0$ such that
\[
       |[Y^\beta]B(f)(0,Y)|_\eta r^{|\beta|}
          \leq |f|_\eta \qquad(f\in K).
 \tag{LC3}
\]
This fibre ball fixes the invariant coordinates $q$.
\end{lemma}

\begin{proof}
Let
$\mathscr B$ be the ring of formal series in the finitely many
word parameters with bounded coefficients, with its Gauss norm.
This norm is multiplicative. One can verify multiplicativity
first at radii strictly less than one, where maximal terms exist,
and then let those radii increase to one. Embed its fraction field
isometrically in an algebraically closed valued field $\Omega$.
There are two copies of $K$ in this field: the coefficient copy
$\iota_0$, and $\iota_\omega(f)=\omega(f)$. The latter is
isometric by (LC1) and the constant coefficient identity.
Write $t_1,\ldots,t_s$ for the images of the word parameters
and $y_j=\iota_\omega(v_j)$. The $t_i$ are algebraically
independent over $\iota_0K$, and so are the $y_j$. Each $y_j$
is separably algebraic over $\iota_0K(t)$: this follows from
the two actual \'etale carrier maps, and persists under a finite
composition of carriers.

Transcendence-basis exchange chooses $s-e$ of the $t_i$, indexed
by $I$, such that $t_I,y$ are algebraically independent and the
remaining tuple $t_J$ is algebraic over
$K'=\iota_0K(t_I,y)$. Choose one power $Q=p^b$ killing the
inseparable parts of these finitely many algebraic elements.
Then $\beta_j=t_{J_j}^Q$ is separably algebraic over $K'$.
Moreover $y_j^Q$ is separably algebraic over
$\iota_0K(t_I,\beta)$: take the $Q$th power of the coefficients
of a separable equation for $y_j$ over $\iota_0K(t)$.

There is a unique Taylor homomorphism $\nu$ on
$\iota_0K(t_I,y,\beta)$ fixing $\iota_0K(t_I)$ and sending
$y_j$ to $y_j+Z_j$. Its values on the finitely many $\beta_j$
have a common positive convergence radius $\rho$ on which
$\nu(\beta_j)-\beta_j$ has norm at most one. This assertion is
only the finite simple-root calculation: write a separable
polynomial for each $\beta_j$, clear its finitely many rational
coefficient denominators, and expand at $Z=0$. All those
denominators have nonzero constant term, and the derivative at
$\beta_j$ is nonzero. Choose a nonzero scale $c$ of norm at most
one so that after writing the root as $\beta_j+cW$, every
quadratic and higher coefficient divided by the linear
coefficient has norm at most one. Shrink the $Z$ radius so that
the constant term and the nonconstant part of the linear
coefficient have norm strictly less than one in this normalized
equation. Coefficient recursion, or its successive substitution,
then gives the unique solution with all $W$ coefficients bounded
by one. Finitely many equations allow one common positive
$\rho$.

Write $\nu(\beta_j)-\beta_j=\sum_\alpha c_{j\alpha}Z^\alpha$
and set $\varphi_j(Z)=\sum_\alpha c_{j\alpha}^{1/Q}Z^\alpha$
in the perfect field $\Omega$. Thus
\[
 \varphi_j(Z)^Q=(\nu(\beta_j)-\beta_j)(Z^Q),
 \qquad \|\varphi_j\|_{\rho^{1/Q}}\leq1.
\]
Translate a bounded formal series in the $t_i$ by zero in the
$I$ coordinates and by $\varphi_j$ in the $J$ coordinates.
This operation is defined by its Hasse derivatives in the
original formal parameters, followed by the displayed
substitution. Every Hasse derivative has norm at most the
original Gauss norm, since its binomial coefficients have norm
at most one. The substitution has zero constant term, so each
new coefficient involves only finitely many derivative terms.
It defines a homomorphism $\Theta$ on $\mathscr B$, extends to
its fraction field, and satisfies
\[
       \|\Theta(G)\|_{\rho^{1/Q}}\leq\|G\|
                     \qquad(G\in\mathscr B).
 \tag{LC4}
\]
It fixes $\iota_0K(t_I)$ and sends $\beta_j$ to
$\nu(\beta_j)(Z^Q)$. The two images of $y_j^Q$ under
$\Theta$ and under $\nu(-)(Z^Q)$ have the same constant term
and solve the same separable polynomial. Formal simple-root
uniqueness makes them equal. Frobenius is injective, so
$\Theta(y_j)=y_j+Z_j^Q$.

Consequently the two deformations
$\Theta\circ\iota_\omega$ and
$\iota_\omega\circ B(0,Z^Q)$ agree on $C(q,v)$ and have
the same constant term on $K$. Finite separability gives equality
on $K$. Apply (LC4) to $G=\omega(f)$ and compare the coefficient
of $Z^{Q\beta}$. Since $\iota_\omega$ is isometric, this is
(LC3), with $r=\rho$. All fields used in this coefficient proof
are auxiliary normed fields; the conclusion is about the
original valuation on the original field $K$.
\end{proof}

\begin{lemma}[Small full pushes preserve the old families]
\label{val:arbitrary-old-family-push}
Suppose $S$ is a local domain at $\eta$, with fraction field $K$,
and every old family preserves its coefficients. Let $A$ be a
finite affine model at $\eta$ such that $S$ lies in its
localization at the centre of $\eta$. Suppose $H\ne0$ and
$B(HX,HY)$ preserves $A$. Then every sufficiently small full
coordinate Gauss push $\eta_\mu$ constructed on $A$ is invariant
under every old family. Its valuation is full. It has the same
centre on the chosen ordinary chart, and preserves the norms of
all its prepared boundary monomials, when $\mu$ is also below
the finite smallness bounds in the elementary Gauss-push lemma.
\end{lemma}

\begin{proof}
Put $h=|H|_\eta>0$. Each $g\in S$ can be written $a/b$ with
$a,b\in A$ and $|b|_\eta=1$. Therefore $B(g)$ has norm at most
one on the full ball of radius $h$: this holds first on $A$ by
coefficient preservation and then for such inverses by the
constant-term inverse recursion.

Fix one old family $\tau$, and write $v_j=n_j/b_j$ with
$n_j,b_j\in S$, $b_j\ne0$. Set
\[
 \mu_0=\frac{h}{1+\sum_j|b_j|_\eta^{-1}},\qquad
 C_\tau=1+\sum_j\max(|b_j|_\eta^{-1},|v_j|_\eta),
 \qquad
 \mu_\tau=\mu_0\min(1,r/C_\tau).
 \tag{LC5}
\]
These numbers are positive, including when the tuple $v$ is
empty. Write $X=(X_q,X_v)$ and define
\[
 \Delta_j(X,U)=B_X(\tau_U(v_j))-\tau_U(v_j).
\]
On $|X|\leq\mu_0$, $|U|\leq1$, the numerator
$B_X\tau_U(n_j)$ is bounded by one. In the denominator
$B_X\tau_U(b_j)$ the terms of $X$-degree zero are bounded by
$|b_j|_\eta$ by (LC1), and the terms of positive $X$-degree are
bounded by $\mu_0/h\leq|b_j|_\eta$. Its constant term is
$b_j$, so the inverse has norm at most $|b_j|_\eta^{-1}$.
It follows that $\Delta_j$ is bounded by
$\max(|b_j|_\eta^{-1},|v_j|_\eta)$. It has no term of
$X$-degree zero. Rescaling from $\mu_0$ to
$0<\mu\leq\mu_\tau$ therefore bounds it by $r$.

For $f\in S$ the pushed norm is exactly
$|f|_{\eta_\mu}=\|B_X(f)\|_\mu$; the unit denominators in
the representation of $S$ justify this equality. This formula
is used on $S$ and its centre-unit fractions. Because $\eta$
is invariant under the fibre ball (LC3), the series $B(f)$ on
the mixed polydisc $|X_q|\leq\mu$, $|X_v|\leq r$ is bounded
by $|f|_{\eta_\mu}$. To check this, first set $X_v=0$ and
use the definition of the pushed norm, then apply the invariant
fibre Taylor map to all coefficients. The additive coordinate
law identifies the resulting double series with this mixed
Taylor series. Applying $\tau$ coefficientwise retains the
bound, by (LC1).

The separating-coordinate identity is
\[
 B_X\tau_U(f)=
  \left.\tau_U B_Z(f)\right|_{Z_q=X_q,\ Z_v=\Delta(X,U)}.
 \tag{LC6}
\]
It holds on every $q_i$ because $\tau$ fixes it and on every
$v_j$ by the definition of $\Delta_j$. Finite separability
extends it to $K$. The mixed-polydisc bound and (LC5) bound the
right hand side by $|f|_{\eta_\mu}$. Every coefficient
$D^\tau_\alpha f$ belongs to $S$, so applying its exact pushed
norm formula gives
$|D^\tau_\alpha f|_{\eta_\mu}\leq|f|_{\eta_\mu}$.
Constant-term inversion extends this coefficient inequality
from $S$ to its fraction field. Take the minimum of the finitely
many positive bounds (LC5) to treat all old families.

The elementary coordinate Gauss-push construction supplies a
positive full coordinate ball invariant at $\eta_\mu$.
The determinant estimate following
Lemma~\ref{val:full-ball-support} makes its logarithmic chart
constant positive. Thus this argument supplies exactly the
fullness premise of Proposition~\ref{val:marked-gauss}.
The additional same-centre and monomial-norm assertions are the
finite smallness conclusions of the elementary push construction,
with the preparation and its denominators fixed before the later
chart output.
\end{proof}

\begin{proposition}[A local chart for an arbitrary field class]
\label{val:arbitrary-class-entrance}
Let $J$ be a finite stable admissible ideal on a level-zero
valued frame. Suppose the common chain-Gauss point of a whole
stable-ideal value class has zero support. There is a finite
stable admissible model seeing $J$ on a norm neighbourhood of
that whole class. The construction preserves the actual
admissible-frame conditions and changes no generic source field.
Temporary independent Gauss variables are removed by finite
constant-wall slices.
\end{proposition}

\begin{proof}
Let $\eta$ be the common chain--Gauss valuation of the class.
Lemma~\ref{val:chain-gauss-class} supplies its old-family invariance,
and the invariant-coordinate and fibre-ball lemmas above apply to
its $C$-linear family list.

\paragraph{Preservation of all unit-radius loci.}
Every stable modification in the class-chart construction is
prepared on the union of the \emph{whole} unit-radius good loci. There are finitely many radii,
and these good opens admit one finite coefficient diagram.
On each of them, stability under the old word implies stability
under the full relative Taylor map by the submersivity condition.
Apply full-coefficient preparation to each finite centre ideal on
this entire union. Over the fixed valuation ring this is a
preparation of its finite coefficient diagram; it retains the
actual source and total ideal images. The resulting centre is
monomial there. Its normalized blowup and finite toric preparation
are log modifications of the good charts, so they remain good.
Their relative log tangent modules are pulled back unchanged;
therefore the old unit-radius submersivity minors stay units.
This applies first to $J$, and later to the final contracted
old-family-and-variable-torus-stable ideal $I$ on the cube.
It also applies whenever such a stable centre is inserted in a
rounded frame. For the new radius in a rounded frame, the
$T$-unit description in the ball-adjoining construction already
identifies its ring with a log refinement of the incoming good
chart; the additional submersivity determinant is a unit power
of $T$. Thus the strengthened frame condition is retained by the
actual constructions.

The restriction steps retain this condition as well. On a
horizontal support the ground field is present, so every nonzero
vertical radius would be a unit. Full-ball submersivity and
Lemma~\ref{val:full-ball-support} then exclude a nonzero invariant
support; all surviving unit-radius conditions in that lower frame
are consequently vacuous. For the vertical residue construction,
its separator $\varphi$ is a unit on the open $U$ containing every
old unit-radius locus. At a residue-frame point where an induced
old radius is a unit, locality gives the same property upstairs,
hence $\varphi$ is a unit there. The point lies in the retained
smooth open stratum $Y_\varphi$, where restriction of the complete
Taylor substitution to the surviving stratum coordinates retains
submersivity. The valued insertion is the identity on $U$.
The restriction is taken on this specified smooth open stratum.

\paragraph{The unit-radius branch.}
At the start of the class-chart construction, blow up the
prescribed stable ideal $J$. If an old non-torus controlled radius is a unit at the
original chain-Gauss centre, the good relative log coordinates
in the unit-radius condition of
Definition~\ref{val:admissible-frame} give a good chart there.
Formal inversion expresses its whole relative Taylor map as
a regular substitution in the torus-and-family word. Thus every
old stable ideal is stable under this full Taylor map on that
locus. Its finite coefficient preparation over $V$ is monomial,
so its normalized blowup is a log modification and remains good.
In particular, the centre on the blowup of $J$ is good. The
stable-bad-ideal test and the nearby refinement in the final
paragraph below then give the whole class a norm neighbourhood,
using the actual good chart in the frame's unit-radius condition.

Consequently the E3 branch below has $|T|_\eta<1$ for every old
non-torus controlled presentation, including $T=0$.
Their residue-rationality constructs the Henselization comparison
below.

\paragraph{Constructing the ordinary preparation.}
We work on the normalized blowup of $J$ just specified, and take
$S$ to be its original local ring at the chain-Gauss centre.
Its retained identity-section carriers give coefficient
preservation of $S$, after choosing the finitely many
presentations covering that centre. Adjoin the bounded $q,v$
and use a finite standard separable presentation of $K/C(q,v)$.
E2 gives an \emph{ordinary} marked chart $C_0$ dominating this
finite model. To retain denominators over the original affine
ring $D$, choose before this call a nonzero $d\in D$ with the
enlarged finite model contained in $D[1/d]$, and include $d$ in
the marks. Clause (iii) of Hypothesis~\ref{hyp:marked-lu} gives
monomial denominators over the enlarged input ring. Multiplying
by appropriate powers of the now marked monomial $d$ gives
monomial denominators over $D$ itself. This is part of the
stated ordinary E2 conclusion.
Mark also the finitely many presentation denominators,
the common denominators from $S$ of its affine generators, the
initial target, all nonzero old radii, and a sufficiently small
ground scalar. A finite
affine neighbourhood $A$ of $C_0$ can be chosen with these
denominators monomial. Multiply these monomials by a ground factor divisible by $\pi$.
This gives a monomial $h\in A$ with $h/\pi\in A$ and
$h/x_i\in A$ for every
boundary coordinate of $C_0$. In particular
$C=V[1/\pi]\subset A[1/h]$, as required by the full-push
lemma. Standard \'etale coefficient recursion first gives an integer $N_0$ such that
$B(h^{N_0}U)$ preserves $A$. Now put $N=N_0+1$ and $H=h^N$.
If further affine generators are needed,
repeat this finite denominator multiplication before choosing
$N_0$. This is the finite ordinary preparation already used in
the axis construction. Old-family preservation is supplied by
the subsequent push and return.

The all-order assertion in this preparation follows from a
finite denominator bound, as follows. On a finite standard
separable presentation over $C(q,v)$, clear its coefficient
denominators and its nonzero Jacobian determinant by a single
$h_0$. The simple-root coefficient recursion shows, after a
fixed power of $h_0$ is chosen, that a coefficient of degree
$d$ has denominator dividing $h_0^{cd}$, for one integer $c$.
The finitely many affine generators subsequently taken from
$C_0$ lie in that prepared ring with denominators powers of
one additional marked monomial $b$. For a generator $g/b^k$,
the inverse-series recursion gives denominators dividing
$h_0^{cd}b^{k+d}$ in positive degree $d$. Replacing the scale
by a sufficiently large power of $h_0b$ clears these
denominators simultaneously for all $d\geq1$ and all the
finitely many generators. Adding the boundary coordinates and
the monomial-unit expressions to this list, and making $h$
divisible by every boundary coordinate, gives the same
estimate for their normalized expansions. This proves both
coefficient preservation and the required boundary unit
ratios for the scaled ball in every coefficient order.

The extra exponent in $N=N_0+1$ gives the boundary assertion:
if
$d=|\alpha|>0$, then
\[
 \frac{H^dD_\alpha(x_i)}{x_i}
   =\frac{h^d}{x_i}\,
           h^{N_0d}D_\alpha(x_i)\in A,
 \qquad
 \frac{H^dD_\alpha(h)}h
   =h^{d-1}h^{N_0d}D_\alpha(h)\in A.
\]
The first membership uses $h/x_i\in A$, and the second uses
the already established coefficient preservation for $h$.
Thus, for $\psi=B(zU)$, all normalized positive coefficients
belong to $A[z/H]$ and have a factor $z/H$. Consequently
$\psi(h)/h$ is an integral unit series there, and
\[
 \frac{\psi(z/H)}{z/H}=(\psi(h)/h)^{-N}
\]
is an integral unit series as well. This proves that the
scaled presentation preserves the incoming ring
and the prescribed $h(z/H)$ boundary before its stable
hull is taken.

\paragraph{The actual carrier for the arbitrarily prepared ball.}
The Taylor map $B$ in this construction is defined by the separating
coordinates $x=(q,v)$; it need not be the full logarithmic Taylor
map of $C_0$. We construct its scaled carrier explicitly.
Before the E2 call, choose a primitive element $\theta$ for
$K/C(x)$, scaled by a nonzero ground element so that it is bounded,
and include it in the bounded input algebra. Clear the finitely
many rational coefficient denominators of a separable equation
for $\theta$, and scale that equation over $C$, obtaining
\[
 F(x,T)\in V[x,T],\qquad F(x,\theta)=0,\qquad
 d=\partial_TF(x,\theta)\ne0.
\]
Its coefficients may be taken bounded by the ground scaling.
The element $d$ is bounded, and is included among the marks before
E2. It is consequently a monomial on $C_0$. In choosing the finite
affine neighbourhood $A$ and the product $h$ above, include $x$,
$\theta$, $d$, and arrange $h/d\in A$. Take $N_0\geq1$ and
$N=N_0+1$; then $H=h^N$ has $H/d^2\in A$.

Write $R_1=A[\zeta]$, where $z=H\zeta$. This is the actual
ring $A[z/H]$, with $z$ still an independent element of its
fraction field. Introduce a variable $W$ and set
\[
 G(U,W)=\frac{F(x+zU,\theta+(z/d)W)}{z}.
\]
This expression is a polynomial in $R_1[U,W]$. Indeed its
constant term in $W$ is divisible by $z$ since
$F(x,\theta)=0$; its linear coefficient is
$1+(z/d)E(U)$ for a polynomial $E$; and a term of degree
$k\geq2$ in $W$ has a factor
\[
 \frac{z^{k-1}}{d^k}
   =\left(\frac z{d^2}\right)^{k-1}d^{k-2}\in R_1.
\]
Here $z/d^2=\zeta(H/d^2)$ is regular. In particular
$G(0,0)=0$ and $\partial_WG(0,0)=1$.
The algebra
\[
 E_1=\bigl(R_1[U,W]/(G)\bigr)_{\partial_WG}
\]
is therefore \emph{\'etale} over $R_1[U]$ on its selected
identity branch, with section $U=W=0$. Its unique formal root
gives
\[
       x\longmapsto x+zU,\qquad
       \theta\longmapsto\theta+(z/d)W.
\]
Over the common fraction field this is exactly $B(zU)$, by
separability and equality of the constant terms. If necessary,
retain the normal identity component of this finite carrier;
the selected branch embeds in $K(z)[[U]]$.

Every one of the finitely many generators of $A$ is a rational
function of $x,\theta$ over $C$. Clear its ground coefficient
denominators before writing it as a quotient. The transformed
numerator and denominator are actual functions in the carrier
just constructed. The all-order scale choice proves that their
quotient has its formal expansion in $R_1[[U]]$.
Lemma~\ref{val:section-denominator}, applied separately to
these finitely many fractions, makes each quotient an actual
regular function after one section-unit localization. The same
argument applies to
$\psi(\zeta)=z/\psi(H)$, whose expansion is integral by
$\psi(h)/h\in R_1[[U]]^\times$.
These images define an actual second map $R_1[U]\to E$.
All finite algebra relations hold because they hold on the
identity branch in the common field of algebraic series.

This second map fixes $U$ and is the identity modulo $(U)$.
Its completed map is a formal automorphism of $R_1[[U]]$:
successive total-degree recursion constructs its inverse.
Descend this finite diagram, including its section, to a
Noetherian coefficient ring. At every point of the identity
section the further completed local-ring map is an isomorphism.
The completed-local-ring criterion for \emph{\'etale} maps
\cite[Tag 039M]{Stacks} makes the second map \emph{\'etale}
near that section. One further section-unit localization retains
the whole section. The inverse and group identities are the
identities of the same generic Taylor map, so they hold on the
actual identity branches. The boundary-unit ratios of $h$ and
$z/H$ already proved above are algebraized by the same finite
section-denominator argument. Thus the actual two-sided
$\psi$-carrier is available before its stable hull is taken.

Choose the full push radius $\mu$ smaller than (LC5) for every
family and smaller than the ordinary-push centre and divisor
bounds. Adjoin one Gauss variable $z$ with $|z|=\mu$, shrink
further so that $|z/H|<1$, and set $\psi=B(zU)$, fixing $z$.
The identity-section algebraization of this scaled ball is
carried on the local ring of $A[z/H]$. Both the original Gauss
extension $\eta(z)$ and the pushed extension $\eta_\mu(z)$
have this centre. The latter is full and is invariant under
$\psi$, all old families, and the $z$-torus. If
$\trdeg_CK>0$, $\psi$ supplies an actual nonempty parameter
tuple. If $\trdeg_CK=0$, then $K=C$ and all such deformations
are the identity; the empty case is supplied by E2 directly.

The old radii still have their original values, since they were
marked monomials and the push preserves all prepared monomial
norms. To check the Henselization premise of the E3 parameter
families, evaluate an actual controlled carrier at its generic
unit Gauss parameter. Every carrier coefficient is integral on
the original centred local ring, so this evaluation has a centre
on that carrier. Its prime contains $T$ because $|T|<1$.
The complete group law and its inverse
$U_i\mapsto-U_i/(1+\varepsilon_iTU_i)$ give the Gauss
norm comparison in both directions on the parameter field;
their denominators have norm one in this nonunit-radius
branch. Thus the two projection fields carry the specified isometric Gauss
valuations.
Both residue field maps are therefore isomorphisms by the
radius-zero residue-rationality condition. Localize the two
\'etale projections at this prime. An \'etale local map with this
specified identical residue field is the selected simple branch
in the henselization of its base. Applying this fact to both
projections identifies their selected henselizations in the
common valued overfield. More explicitly, a finite standard
\'etale presentation has a polynomial and a simple residue root;
the root is supplied by the displayed residue field
isomorphism, and its derivative is a unit by \'etaleness. Formal
Hensel recursion supplies the unique lift with that residue.
This proves the required comparison in both directions. The
torus carriers are rational and satisfy it directly. The new
$\psi$ has its scaled simple identity branch with $|z/H|<1$,
so the same finite Hensel argument applies to it. This verifies
the residue premise for every retained family.

\paragraph{The protected tuple for the ordinary E3 call.}
For this call take the entire original field $K$ as $K_0$, and
use only the newly adjoined independent variable $z$ as the
protected Gauss tuple. All old families and the new ball $\psi$
fix $z$; its torus is included. Any intrinsic old torus variables
remain inside $K_0$, with their actual torus families in the old
list, with their specified action under the separating coordinate
ball $B$. The flow list for this ordinary class-chart call is empty.

Apply Proposition~\ref{val:marked-gauss} at the pushed
extension, with the old families, $\psi$, and the required
variable tori and the empty auxiliary flow list. Mark $h,z/H,\pi$, all nonzero finite bounded generators of
the prepared incoming algebra, and all finite monomial denominator
data. Adaptedness puts those generators in the output, and
centre-unit localization gives its required inclusion of the
incoming local ring. Its additional Gauss variables are denoted $u_i$.
Here the denominator chains already compose on the output $C$.
The generator marks give $A\subset C$, and the same-centre
property of the push makes every unit of $C_0$ a unit of $C$.
Each boundary coordinate of $C_0$ divides the marked $h$, so it
is a canonical boundary monomial on $C$. Thus the E2 monomial
denominators over the original old-stable ring $D$, the denominator
$H$ of $z/H$, and the marked output's denominators over $A[z/H,u]$
compose to give monomial denominators over $D[z,u]$. The new
$\psi$ has its actual carrier on $A[z/H]$ itself.
Lemma~\ref{val:marked-carrier-upgrade}, applied to each earlier
actual carrier with these denominator chains, upgrades the marked output's formal stability
and its monomial denominators to actual two-sided carriers
on a finite affine representative. This algebraization precedes
the return. Use
\[
                   p'=h(z/H)\prod_i u_i.
 \tag{LC7}
\]
Choose the ground factor in $h$ divisible by $\pi$; then
$\pi$ divides $p'$ on the incoming ring. On the marked output,
$p'$ is a canonical vertical monomial and hence divides some
power of $\pi$. Boundary saturation in the return transfers
that divisibility to the returned ring before good-chart descent.
Thus the returned $p'$-log structure is exactly its vertical
$\pi$-log structure. The element $p'$ has norm less than one. It is a
unit multiple of itself under $\psi$, under the old families,
and under every variable torus. For $\psi$ this follows
already on the incoming ring from the displayed normalized
coefficient calculation. For an old family, the assertion
is made on the marked good output chart, where $h$ is a
boundary monomial; its quotient is
$(\tau(h)/h)^{1-N}$, because $z,u_i$ are fixed. Every denominator
marked in the ordinary preparation
becomes invertible after inverting $p'$.

\paragraph{The old coefficients before return.}
For each finite generator $g_i$ of $A$, compose the E2 monomial
denominator expression with the initial denominator transfer to
write $g_i=a_i/b_i$, with $a_i,b_i$ in the original old-stable
affine ring $D$ and $b_i$ a monomial on $C_0$. Include the
finitely many $b_i$ in the product defining $h$ before the push.
For an old family $\tau$ both $\tau(a_i)$ and $\tau(b_i)$
have coefficients in $D$. The formal inverse of $\tau(b_i)$
has coefficients in $D[1/b_i]$, by the constant-term inverse
recursion. Hence
\[
                 \tau(A)\subset A[1/h][[U]].
\]
The same assertion holds for the inverse family. The formula
$\tau(z/H)=z/\tau(H)$, with fixed $z$, then puts all
coefficients of the old families on $R_1$ in
$R_1[1/h][[U]]$. Localizing at a centre unit introduces its
inverse in the returned local ring $Z$ and no new boundary pole.
Since $h$ divides the retained $p'$, these coefficient rings
are contained in $Z[1/p']$. This verifies the precise
meromorphic-coefficient hypothesis of
Corollary~\ref{val:return-other-carriers}.

Lemma~\ref{val:gauss-return} and
Corollary~\ref{val:return-other-carriers} now apply in the
meromorphic old-family form: only $\psi$ must preserve the
incoming $A[z/H]$; old families have coefficients in the
localization at $p'$. It returns a good old-family-stable chart
at $\eta(z,u)$, with monomial denominators over the original
finite affine model with the Gauss variables. Its saturation
$C\cap Z[1/p']=Z$ is the step that controls the unknown
denominators of the marked output.

\paragraph{Removing the Gauss tuple by constant-wall slices.}
The prescribed stable ideal $J$ has already been blown up, so
its transform is invertible on the whole frame. Choose an integer $L$ with
$|\pi|^L<|z|,|u_i|<1$. A finite stable toric refinement of
the returned chart makes every $\pi^L/z$ and $\pi^L/u_i$
integral. Thus the chart belongs to the actual finite cube
with these annulus variables. Its monomial denominators and
finite coefficient hull realize it on the normalized blowup
of one finite old-family-and-variable-torus-stable ideal on
that cube. The following contraction construction is applied
after the chart has been returned.

Here is the exact contraction and denominator check. The
returned local ring $Z$ contains the prepared $C_0$ and the
incoming cube model. Each original $C_0$ boundary coordinate
$x_i$ divides $p'$ in $Z$, since $h/x_i\in A$; hence
the definition of the canonical boundary log structure makes it
a boundary monomial of $Z$. This uses the actual divisor relation
with $p'$. Units of $C_0$ remain units. Thus every marked
$C_0$ monomial remains a $Z$ monomial. The finite monomial
denominator chains from $D$ through the preparation, through
$A[z/H]$, and through the return now compose. They give
monomial denominators over the actual original cube ring
$D_{\rm cube}$.

Choose finitely many $g_i\in Z$ generating an affine
neighbourhood whose localization is $Z$. Choose a common
nonzero denominator $b\in D_{\rm cube}$, a boundary monomial
of $Z$, with $bg_i\in D_{\rm cube}$. A sufficiently large
$a$ has $\pi^a/b\in Z$: the boundary of $Z$ is the vertical
boundary, and its finite monomial exponents are dominated
by a power of the fixed ground element $\pi$. The module
\[
                    M=D_{\rm cube}\cap bZ
\]
is stable under every old family and variable torus. Indeed,
these preserve $D_{\rm cube}$ and $Z$, and their expansions
of $b$ divided by $b$ are unit series in $Z$.
Take the finite simultaneous stable hull $I$ of
$b,bg_i,\pi^a$ inside $D_{\rm cube}$. It stays in $M$, and
at the retained field valuation $|I|=|b|$. Extend this finite admissible ideal from the chosen affine cube
open to the whole cube, retaining $\pi^a$, and take its global
old-chain-and-torus hull. Finite ideal extension and localization
of the hull keep its restriction equal to $I$; the already proved
local chart is unchanged. Its normalized
$b$-chart is contained in the normal ring $Z$ and contains
all the $g_i$; localization at the valuation centre is
therefore exactly $Z$. The presence of $\pi^a$ makes $I$
admissible. This constructs an actual old-stable model
centre on the original cube.

By Lemma~\ref{val:chain-gauss-class}, all lifts of the original
stable value class with these fixed radii have the same full
chain-Gauss point. Indeed stable
hulls of $(f,\pi^a)$, for each $a$, recover the chain-Gauss
norm of every affine function $f$ by letting $a$ increase.
The variable tori then give the coefficientwise maximum
formula in the added variables. Consequently all these lifts
have good centres on this one cube model. To see the last
assertion at the non-Gauss points as well, use a finite stable
ideal defining the complement of the invariant good open:
its norm is unchanged by the chain Gauss operation, and being
one is equivalent to the centre lying in that open. The ideal
$J$ remains principal, hence is controlled at all these centres.

Apply Corollary~\ref{val:nearby} to the invariant
quasi-compact good domain now present on this cube model.
This domain supplies its entrance hypothesis. The separator
construction includes the required
unit-radius loci and uses only E4 over the residue field and
the stated E1 stable resolution theorem. It makes all the
fixed-radius lifted class lie in a strict norm neighbourhood
of good centres. The already principal $J$ is controlled
throughout that neighbourhood.

Project the compact complement of this neighbourhood to the
finite auxiliary-radius box, restricting the base to the
original compact class. Its image misses the selected tuple.
Choose a nearby tuple whose radii have the form
$|\pi|^{a_i/M_i}$, with $a_i,M_i$ positive integers and all
ratios strictly inside their annuli. On each wall
$|\mu_i|^{M_i}=|\pi|^{a_i}$ the model controls $J$, the
constant ideal $(\pi^{a_i})$, and the unit ideal at every
lift. Apply Corollary~\ref{cube:slicing} successively to
these constant walls. Compact-complement projection gives the
germ assertion after each slice. The final model therefore
sees $J$ on a genuine norm neighbourhood of the original
whole level-zero class.

The geometric wall-slicing proof uses full-envelope preparation
and torific wall descent. Adding the temporary torus variables
leaves the degree-zero dimension unchanged, and the explicit
constant-wall quotients remove them at this same stage of the
construction. This supplies the ordinary class-chart entrance
for the zero-dimensional case of Lemma~\ref{cube:class-fill}
and for Theorem~\ref{val:whole-family}.

\end{proof}

\subsection{Horizontal restriction with zero-radius families}

\begin{lemma}[Normalized quotient carriers]\label{val:quotient-carrier}
Let $A$ be a finite-type flat $V$-algebra with a controlled
algebraic presentation in Definition~\ref{val:admissible-frame},
and let $I$ be a stable prime with $I\cap V=0$.
The presentation induces an algebraic presentation on the
normalization $S$ of $A/I$ in its own fraction field.  It retains
the identity section, inverse, complete group law, and every
coefficient identity in the original chain.  If its radius becomes
zero, the two projections near the identity section are open
immersions.
\end{lemma}

\begin{proof}
The quotient $R=A/I$ is torsion free over $V$, hence flat and
finitely presented by \cite[Tag 053E]{Stacks}.  Consequently $I$
is finite.  Lemma~\ref{val:stable-hull} gives a section
neighbourhood on which the two pullbacks of $I$ agree exactly.
Their common quotient $D$ is \'etale over $R[U]$ by both maps.
Lemma~\ref{val:normalization} makes $S/R$ finite.  Normalization
commutes with smooth base change \cite[Tag 03GV]{Stacks}, so
\[
 D^\nu=D\otimes_{s,R[U]}S[U]
       =D\otimes_{t,R[U]}S[U].
\]
The two lifted sections agree after passing to $\Frac R$, where
normalization is the identity; their values belong to the same
subring $S\subset\Frac R$, so they agree on $S$ itself.  Retain
all normal components meeting this section.  The full expansion,
its inverse, and the given identities descend coefficientwise
and extend uniquely to the fraction field.

The residue-field clause of an algebraic presentation is imposed
at every prime where its radius vanishes.  If the radius is zero
in $R$, apply that clause at the generic point of each selected
carrier component.  Both projections are birational and \'etale.
A separated birational \'etale map to a normal scheme is an open
immersion.  The same clause after an arbitrary residue-field base
change follows from
$\kappa(q)\otimes_{\kappa(p)}\kappa(p')=\kappa(p')$.
\end{proof}

An old radius can therefore specialize to zero while the complete
additive action survives.  Its law becomes $U+W$; the inverse
substitution $-U/(1+TU)$ becomes $-U$.  These substitutions use
only power series with invertible constant coefficient.

\begin{lemma}[The conormal ideal]\label{val:conormal}
Suppose a stable horizontal closure has been made a smooth
ordinary-coordinate cut on $D(\pi)$, of codimension $c>0$.
Let $D$ be the finite fractional module generated by the
conormal $c$-minors of a finite set of its ideal generators on
the normalized closure $S$.  Put
\[
 D^{-1}=\{z\in\Frac S:zD\subset S\},\qquad
 \Delta=DD^{-1}\subset S.
\]
Then $\Delta$ is a finite stable admissible ideal.  Where it is
invertible, actual members of the original ideal give a conormal
basis.
\end{lemma}

\begin{proof}
Finite-presentation algebras over a valuation ring are coherent
\cite[\S2, Proposition 2.1]{AntieauMathewMorrow2022}.  Clear
one common denominator in $D$.  Its dual is the kernel of a map
between finite modules, so $D^{-1}$ and $\Delta$ are finite.  On
$D(\pi)$ the cut is smooth, its determinant module is invertible,
and $DD^{-1}=S$.  Finite generation and rank-one cofinality then
give a power of $\pi$ in $\Delta$.

Let $y_1,\ldots,y_c$ be regular parameters at the generic cut.
The full chain expansion has
$\tau(y)=U(\mathbf T)y$ modulo the square of the cut, with
$U(0)=1$.  Put $u=\det U$ on the closure.  Cauchy--Binet says
that every coefficient of $u\tau(D)$ belongs to $D$.  To obtain
the dual assertion, take $zD\subset S$.  For $d\in D$, expand
\[
 (\tau(z)u^{-1})(u\tau(d))=\tau(zd).
\]
Induct on the total parameter degree.  The coefficient of degree
$\alpha$ in the left first factor, multiplied by $d$, is the
coefficient of degree $\alpha$ in the right side minus terms of
lower degree.  The latter terms belong to $S$ by induction.
Thus every coefficient of $\tau(z)u^{-1}$ belongs to $D^{-1}$.
Multiplication proves stability of $DD^{-1}$.

If $DD^{-1}$ is principal at a local point, its generator is a
finite sum of products of the displayed minors and their duals.
At least one summand divided by that generator is a unit.  That
minor generates the determinant module there.  Cramer's rule
then expresses every conormal column in the corresponding
selected $c$ columns with regular coefficients.  The chosen
columns come from the original finite ideal generators, and
give the required basis.
\end{proof}

\begin{proposition}[Horizontal local improvement]\label{val:horizontal}
In an admissible valued frame, let the chain-Gauss point have a
nonzero horizontal support.  The local improvement and
whole-class neighbourhood required by
Theorem~\ref{cube:abstract-synthesis} follow from strictly smaller
inner frames, with the whole zero-radius subchain retained.
\end{proposition}

\begin{proof}
At a horizontal support prime, $\pi$ is invertible.  A nonzero
old radius is a boundary monomial, hence a unit there.  The
unit-radius submersivity condition of a frame would then make a
proper stable support invariant under the full ordinary Taylor
ball.  The Taylor expansion at that smooth generic point is
injective, as in Lemma~\ref{val:full-ball-support}, a contradiction.
Thus each old radius is zero at this support.  Keep its full
presentation using Lemma~\ref{val:quotient-carrier}.

The stable Fitting ideal of the relative cotangent module cuts
out the nonsmooth locus of the horizontal closure.  Its
stability follows from the two \'etale pullback descriptions of
that module.  Add $\pi^a$, multiply by the prescribed target
ideal, and blow up.  The strict inequality selecting the Fitting
chart makes the target principal and puts the cut in the
situation of Lemma~\ref{val:conormal}.  Apply the smaller-frame
induction to the normalized cut, with $\Delta$ and the finitely
many original marks.

Here is the exact decrease.  If $n$ is the degree-zero field
dimension, $j$ the torus rank, and the cut has ordinary
codimension $c>0$, its restricted frame satisfies
\[
 n'\leq n,\qquad n+j=c+n'+j'.
\]
Either $n'<n$, or $n'=n$ and $j'<j$.  In the second case the
old codimension bound is retained: full words descend through
the carrier, coefficient norms are preserved by their residue
expansions, and finite polynomial relations lift through the
residue valuation ring.  This is the residue-codimension
implication in the external generic calculus, with no division
by an old radius.  The order is the lexicographic order on
$(n,m,j)$ used in Theorem~\ref{cube:abstract-synthesis}.

We give the weighted calculation, including its two finite-module
estimates.  Work on one affine chart $A$ and write
$\xi=A_{\mathfrak p}$ for the regular generic local ring of the
horizontal cut.  Thus $\pi$ is invertible in $\xi$.  Put
\[
 I=A\cap\mathfrak m_\xi,\qquad
 A_*=A/I,\qquad S=\operatorname{Nor}(A_*),\qquad
 N_0=I\cap\mathfrak m_\xi^2,
\]
where the intersections take place in $\xi$.  The quotients
$A/I\subset\kappa(\xi)$ and
$I/N_0\subset\mathfrak m_\xi/\mathfrak m_\xi^2$ are torsion
free over $V$, and hence $V$-flat.  The module $I$ is finite.
Moreover $I/N_0$ is a finite $A$-module and is therefore finitely
presented by \cite[Tag 053E]{Stacks}.  The kernel of a composite
finite free surjection onto $I/N_0$ maps onto $N_0$, proving that
$N_0$ is finite as well.

The prepared generic cut is a closed immersion between smooth
$C$-schemes.  Its conormal module is locally free.  Consequently
the kernel of the map from that conormal module to its generic
fibre is zero, and
\[
 (N_0)_C=(I^2)_C.
\]
Finite generation gives an integer $a\geq1$ such that
$\pi^aN_0\subset I^2$.  Similarly, finite normalization and the
normality of $(A_*)_C$ give $c\geq0$ with
$\pi^cS\subset A_*$. This is the required finite conductor bound.

Let the fixed lower modification be the normalized blowup of
the stable ideal $\mathfrak a$ on $S$.  Take a sufficiently
divisible degree $d$ in its finite normalized Rees algebra and
write $a_d$ for that degree piece, viewed as an ideal of $S$.
Its Veronese is generated in degree one, so
\[
 Y_1=\operatorname{Bl}_{a_d}S
\]
is the prescribed lower normal model.  For $s\geq a+c$, the ideal
$\pi^s a_d$ is contained in $A_*$ and remains an $S$-ideal.
Define
\[
 H=\operatorname{preimage}_{A\longrightarrow A_*}
       (\pi^s a_d).
\]
It is finite, contains $I$ and a power of $\pi$, and is stable
by the exact two-sided carrier identities and smooth
compatibility of the normalized Rees algebra.  The conductor
bound also gives
\[
 H\subset I+\pi^a A,\qquad HN_0\subset I^2.                 \tag{H1}
\]

Apply Lemma~\ref{val:saturated-ar} to the pairs $(A,I)$ and
$(I,N_0)$ with respect to $H$.  Their quotient flatness was
checked above.  We obtain integers $s_0,s_1$ such that
\[
 H^q\cap I\subset H^{q-s_0}I\quad(q\geq s_0),\qquad
 H^qI\cap N_0\subset H^{q-s_1}N_0\quad(q\geq s_1).       \tag{H2}
\]
Choose $e\geq s_0+s_1+1$ and put $b=2e$.  For
\[
 W=H(H^eI+H^{3e})
\]
the ordinary chart with denominator $j^{3e+1}$, where
$j\in H\setminus I$, is exactly
\[
 B_0=A[W/j^{3e+1}]=A[H/j,I/j^b].                         \tag{H3}
\]
The first inclusion follows by dividing the two summands of
$W$ by $j^{3e+1}$.  Conversely, use the numerators
$h j^{3e}$ and $j^{e+1}f$, for $h\in H$ and $f\in I$.
All these rings map to $\xi$, since $j$ is a unit there.

The image of $A[H/j]$ in $\kappa(\xi)$ is
\[
 D=A_*[\overline H/\bar j].
\]
For every $z\in S$, the element $z\bar j$ belongs to
$\overline H=\pi^s a_d$.  Thus $z=(z\bar j)/\bar j$ belongs
to $D$, and
\[
 D=S[a_d/(\bar j/\pi^s)].                               \tag{H4}
\]
This is exactly a chart of the fixed lower normal model.

Put $P_0=(I/j^b)B_0$.  We claim
\[
 \ker(B_0\longrightarrow\kappa(\xi))=P_0,
 \qquad B_0/P_0=D.                                      \tag{H5}
\]
Indeed, an element in the kernel of
$A[H/j]\to\kappa(\xi)$ has the form $f/j^q$ with
$f\in H^q\cap I$.  Increase $q$ if necessary so that
$q\geq s_0$.  The first estimate in (H2) puts this element
in $(I/j^{s_0})A[H/j]\subset P_0$.  Every element of $B_0$
is, modulo $P_0$, represented by an element of $A[H/j]$;
the reverse containment in the kernel is immediate.
This proves both equalities in (H5).

Now localize at an arbitrary point of the strict cut on this
chart and write $B$ for that local ring, $D_{\mathfrak q}$
for its quotient in (H5), and $P=P_0B$.  The principalization
of the determinant trace ideal supplies actual
$f_1,\ldots,f_c\in I$ whose conormal columns generate all
columns of $I$ over $D_{\mathfrak q}$.  Put
$Q=(f_1/j^b,\ldots,f_c/j^b)B$.  For any $f\in I$, clear
the finitely many denominators of its conormal expression
over $D_{\mathfrak q}$.  Since that ring is a localization
of $A_*[\overline H/\bar j]$, this gives an integer $N$ and
$\sigma,\alpha_1,\ldots,\alpha_c\in H^N$ such that
$\sigma/j^N$ is a unit of $B$ and
\[
 w=\sigma f-\sum_l\alpha_lf_l\in N_0\cap H^NI.
\]
Multiplying by $j^{s_1+1}$ and applying the second estimate
in (H2), followed by (H1), gives
\[
 j^{s_1+1}w\in H^{N+1}N_0\subset H^NI^2.
\]
Divide this inclusion by $j^{N+b+s_1+1}$.  Since
$b\geq s_1+1$, its right side belongs to
$j^{b-s_1-1}P^2\subset P^2$.  Hence
\[
 (\sigma/j^N)(f/j^b)
       -\sum_l(\alpha_l/j^N)(f_l/j^b)\in P^2,
 \qquad P\subset Q+P^2.
\]
The ideal $P$ is finite and contained in the maximal ideal
of $B$.  Nakayama applied to $P/Q$ therefore proves
\[
 P=Q=(f_1/j^{2e},\ldots,f_c/j^{2e})B.                    \tag{H6}
\]
We use (H6) to construct the relative chart. The preliminary
exponent $a$ in (H1) was chosen at least one. The subsequent estimates
hold for every sufficiently large $e$. Set $b=2e$, and retain the
fixed ring $A_H=A[H/j]$ and its quotient $D$ from (H4).
All additional data below belong to $A_H$ or a fixed localization
of it, and are chosen before the final increase of $e$.

At a point of the lower good model choose a finite relative toric
chart
\[
 T=V[c_i\chi^{m_i}:1\leq i\leq q]\subset C[M],
 \qquad D\text{ \'etale over }T[y_1,\ldots,y_d],
 \qquad T_C=C[M],
\]
where $M$ is a finite free abelian group and the $m_i$ generate it.
On the lower normal chart we may take a connected component of its
étale neighbourhood, so that $D$ remains a normal domain; this is
an open-and-closed restriction of that already normal chart.
An \'etale localization needed for this chart lifts from $D$ to
$A_H$ by lifting a standard \'etale presentation. Retain the whole
lifted \'etale algebra at this stage. All subsequent calculations
commute with this flat
localization. Its pullback to the weighted chart is $V$-flat and has
smooth generic fibre, because an admissible blowup is the identity
on the generic fibre. It is therefore reduced, and each of its
generic components has the original relative dimension $n$.
These \'etale neighbourhoods test goodness of the modification
in its original generic field.

Write $\bar x_i$ for the image of $c_i\chi^{m_i}$ in $D$.
Each $\bar x_i$ is vertical. Choose $N_i\geq0$ and
$\bar x_i'\in D$ with $\bar x_i\bar x_i'=\pi^{N_i}$.
The finite chart, these complementary elements, and its smooth
coordinates have lifts $x_i,x_i',y_l$ to a fixed localization of
$A_H$. Denominators whose images are units at the selected lower
point stay units near the corresponding strict-transform point.

Let $P=(I/j^b)B$ on the local weighted chart. The first estimate in
(H2) gives, for every fixed element $z$ of the kernel of $A_H\to D$,
\[
                              z\in j^{b-s_0}P.
\]
The same statement holds after the fixed localizations just made.
Furthermore $j/\pi$ is regular near the strict transform. Indeed,
write $j=i+\pi u$ using $H\subset I+\pi A$. Then
\[
 i/j=j^{b-1}(i/j^b)\in P,\qquad j(1-i/j)=\pi u.
\]
The factor $1-i/j$ reduces to one on the cut. Consequently, for
each fixed integer $N$, increasing $b$ puts every fixed kernel
error under consideration in $\pi^NP$.

Apply this first to $x_ix_i'-\pi^{N_i}$. For large $b$,
\[
                x_ix_i'=\pi^{N_i}(1+p_i),\qquad p_i\in P.
\]
Thus every $x_i$ is an actual vertical monomial near the cut:
its inverse is a regular element divided by a fixed power of $\pi$.

To impose all monoid relations exactly, take an integral splitting of
\[
 0\longrightarrow L\longrightarrow\ZZ^q
       \xrightarrow{\ e_i\mapsto m_i\ }M\longrightarrow0
\]
and a finite basis of $L$. Put $\xi_i=x_i/c_i\in B[1/\pi]$.
The complementary identities make these elements invertible there.
For a basis relation $\ell=(\ell_i)\in L$, the Laurent word
$u_\ell=\prod_i\xi_i^{\ell_i}$ has residue one in $\Frac D$.
Clear its finitely many negative monomial powers and ground
denominators. Its numerator minus denominator is a fixed kernel
element of $A_H\to D$. Since $C=V[1/\pi]$, the inverse of
each of the finitely many ground scalars has the form $d/\pi^N$
with $d\in V$, by rank-one cofinality.
The complementary identities similarly give
$x_i^{-1}=x_i'/\bigl(\pi^{N_i}(1+p_i)\bigr)$.
Thus each inverse denominator is a regular numerator divided by
a power of $\pi$ and a unit. The error estimate therefore gives,
after one further increase of $b$,
\[
                              u_\ell\in1+P.
\]
This holds simultaneously for the chosen basis and its inverses.
Thus $\ell\mapsto u_\ell$ is a homomorphism $L\to B^\times$
congruent to one modulo $P$. If $r:\ZZ^q\to L$ is the projection
from the splitting, replace $x_i$ by
\[
                          \widetilde x_i=x_i/u_{r(e_i)}.
\]
These are unit multiples of the original regular lifts and have
the same images in $D$. The map $e_i\mapsto\widetilde x_i/c_i$
kills $L$ and factors through $M$. Evaluation gives an actual
homomorphism $T\to B$, with all toric relations exact and with
the prescribed reduction $T\to D$. The correction uses only
integer powers of units in the original source ring.

Put $z_l=f_l/j^b$ for the conormal generators of (H6). The map
\[
                    T[y_1,\ldots,y_d,z_1,\ldots,z_c]\to B
\]
reduces modulo $P=(z_1,\ldots,z_c)$ to the chosen \'etale map
$T[y]\to D$. The conormal exact sequence gives
\[
                         \Omega_{B/T[y,z]}\otimes_BD=0.
\]
The differential module is finite, so Nakayama makes the map
unramified near the chosen point. For $n=\trdeg_C\Frac A$ the
lower chart has $\rk M+d=n-c$. On each generic component this
yields $n\leq\rk M+d+c=n$. A nonzero kernel on that component
after extending to $C$ would lower the transcendence degree of
$C[M][y,z]$. Hence the map into each generic component is
injective; $V$-torsion-freeness of $T[y,z]$ proves injectivity
before extending to $C$.

Here $T$ is the inherited integral saturated target of the
lower good chart; it is already log smooth. Adjoining the
smooth $y,z$ coordinates preserves these properties. Thus
the target is normal by Proposition~\ref{tor:valuation}. Factor
the unramified map locally as $B=E/J$, where $E$ is \'etale over
the target \cite[Tag 0395]{Stacks}. The reducedness just checked
makes $J$ radical. On each generic component of $B$, the preceding
dimension argument makes the corresponding prime of $E$ lie over
zero in the target. Flat going-down and the zero-dimensional generic
fibre of $E$ make that prime minimal. There are no additional vertical
components of $B$: its injection into its generic fibre follows from
$V$-flatness, and the finitely many generic minimal primes therefore
contract to all its minimal primes. The normal algebra $E$ has
finitely many disjoint normal components. Hence $J$ is the intersection
of a subset of their minimal primes, and $E/J$ is an open-and-closed
union of those components. It is \'etale over the target.
The lifted ordinary weighted chart is therefore normal and good.
These properties descend through the \'etale neighbourhood used
to test them. Normalization of the original weighted chart is an
isomorphism near the selected point, covering every normalization
point above that neighbourhood.

The lower model and strict transform have finite quasi-compact
chart covers. Only finitely many complements, lattice relations,
smooth coordinates, and localization denominators were used.
Taking their maximum error bound chooses one $e$. The pure-power
charts (H3) cover the whole strict transform because the image of
$W$ on the cut is $\overline H^{3e+1}$. We have therefore proved
goodness along the entire specified strict transform, on every
normalization branch, in the original generic source fields.

Let $K$ be its finite stable closure ideal plus $(\pi)$ on the
final model.  At the chain-Gauss point $|K|=|\pi|<1$.
Descend $K$ after an exceptional twist.  The inequality that its
descended norm is smaller than the corresponding exceptional
norm forces every selected centre into that strict closure:
away from the closure its ideal is the unit ideal.  Together
with the strict Fitting-chart inequality, this gives a
neighbourhood of the entire old stable-ideal value class.
All norm functions used are values of stable finite ideals,
so they agree on that class.
\end{proof}

\subsection{Vertical closed supports}

The following construction uses the ordinary residue-field input
$\mathrm{FieldExtensionProperty}(k_0)$ at the effective dimension
of its residue frame.  It is independent of the dimension of a
finite base on which $V$ may later be realized.

We first record the finite normal data used in the vertical insertion.
Start with the finite Zariski monoid charts of the good domain. Extend
each of their finitely many original principal monomial ideals to the
good domain, retaining a power of the vertical boundary, and take its
full relative coefficient envelope. Its prescribed principal restriction
is unchanged. Extend it to the source and take its finite old-chain
hull. The normalized blowup of the product makes these finitely many
ideals $J_q$ invertible. All operations on the good domain are monomial.
The valuation-base interpretation uses the finite coefficient diagrams
of Proposition~\ref{tor:valuation}. This preparation is performed before
the unit locus for the following insertion is fixed.

Every generator on a new normalized monomial chart is a unit times
$c\prod_q q^{m_q}$ in the original character group. It therefore has
the fractional Cartier carrier
\[
                  F=(c)\prod_qJ_q^{m_q}.
\]
There is a finite stable integral representative $E\subset F$ which
equals $F$ on its selected chart and contains a power of $\pi$.
Indeed extend the effective restriction inside $F\cap\OO_X$, include
$\pi^NF\subset\OO_X$, and choose $M$ with $\pi^M\OO_X\subset F$.
The seed then contains $\pi^{N+M}$. The full coefficient hull on the
good region stays inside $F$ by its multiplicative linearization;
after extension, the old-chain hull has the same restriction. The
coefficient ideal $K=EF^{-1}$ is finite and stable. Apply the same
construction to each needed complementary carrier
$(\pi^a)F^{-1}$. A complement which is a unit along the selected
stratum is retained among the unit-relation data. This construction uses the finite original group of
characters even when normalization adds positive monoid generators.

\begin{proposition}[A whole strict residue transform]\label{val:vertical}
Let $Y$ be the closure of an original vertical stratum of a prepared
good domain in a normal valued frame. Retain its induced chain and
finite normal-carrier data. Let $\phi$ be a stable invertible separator
whose restriction to $Y$ is nonzero, such that $Y_\phi$ is the smooth
open stratum cut out by the complete normal monoid ideal. Suppose the
previously treated deeper strata have been removed. Retain also a stable invertible ideal $\Sigma$ with
$(\phi)\subseteq\Sigma$, whose nonunit locus is good. The protected
overlap is the entire open on which $\Sigma=(\phi)$, equipped with
its given good charts. On the normalization of the selected residue
closure, the trace of the nonunit locus of $\Sigma$ is the selected
normal logarithmic face trace, and the finite normal-carrier
coefficient and complementary-carrier marks are monomial there.
The separator blowup in the caller below produces this
principal-enlargement datum.
There is a finite admissible stable modification on
which the entire specified strict transform of $Y$ is good. Its centre
is monomial on the protected overlap and is the unit ideal on the
designated $\phi$-unit locus. The specified generic source fields are
unchanged.
\end{proposition}

\begin{proof}
The actual carriers base-change by $V\to k_0$ and retain both
\'etale projections. The residue stratum ideal is finite. Restrict
using \eqref{val:two-sided-ideal} and normalize. Minimal primes of a
reduced residue algebra are stable: if $f\in P$, choose $c\notin P$
with $cf=0$ and reduce $\tau(c)\tau(f)=0$ in
$\Frac(B/P)[[U]]$. The nonzero constant coefficient of $\tau(c)$
permits cancellation. The same actual-carrier argument preserves
sums, intersections and the normalization conductor.

Let $\overline Y\to Y$ be the normalization and $\mathfrak c$ its
conductor. Its boundary ideal is $(\bar\phi)$, and put
$\sigma_Y=\Sigma\OO_{\overline Y}$. The exact two-sided carrier
identities make $\sigma_Y$ stable and invertible. Wherever
$\sigma_Y$ is not the unit ideal, the selected face trace is log
regular by Lemma~\ref{tor:face}; the conductor is a unit and all
the finitely many coefficient and complementary-carrier marks are
monomial. First take the normalized blowup of the product of those
marks. On this trace it is a monomial log blowup, so it preserves
log regularity. Every factor is now invertible. Retain the actual
pullbacks of $\sigma_Y$, $(\bar\phi)$, the conductor, every mark,
and every carrier on this model. Set $J_Y^{\rm mark}$ equal to
the product of the conductor and all the marks. It is stable and
is principal wherever $\sigma_Y$ is nonunit. Thus all the premises
of the fixed ordinary statement \texttt{ExistsStableSncModel}
hold: the residue frame has \texttt{ExistsIdealSeeingOnRegion}
by $\operatorname{FieldExtensionProperty}(k_0)$ at its own effective
dimension; $J_Y^{\rm mark}$ is stable; $\sigma_Y$ is stable and
principal; and its nonunit locus is log regular with principal
target. Apply that statement with exactly these data. The output
$Y_1$ is regular with SNC total $\bar\phi$-boundary, and
principalizes every factor of $J_Y^{\rm mark}$. Its normalized
centre is monomial wherever $\sigma_Y\subseteq(\bar\phi)$.
This includes the whole protected overlap, where these ideals
are equal. The centre is admissible for $(\bar\phi)$, hence is
the unit ideal throughout $Y_\phi$. Replacing it by the finite
Veronese or conductor presentation below preserves these actual
monomial ideal identities. These are ordinary-field applications
over $k_0$.

A sufficiently divisible Veronese of the finite normalized Rees
algebra represents the composite by $Y_1=\Bl_{a_n}\overline Y$.
Put $J_Y=\mathfrak c a_n\subset\OO_Y$. On a nonempty $g$-chart,
every $b\in\OO_{\overline Y}$ belongs to $\OO_Y[J_Y/g]$, since
$bg\in J_Y$. The conductor is invertible on $Y_1$; the blowup
universal properties therefore give
\begin{equation}\label{val:conductor-blowup}
                         \Bl_{J_Y}Y=Y_1.
\end{equation}
Multiply $J_Y$ by a common invertible $\phi$-power so that every
required lower boundary occurs positively in each retained local
denominator. Its ordinary blowup is unchanged.

Work on a finite affine cover and write
$I_\infty=\ker(A\to\OO_Y)$. This ideal contains
$\mathfrak m A$ and need not be finite. Choose a finite stable lift
$H_0$ of $J_Y$. For every generator $j$ whose residue is nonzero,
the map of finite-type residue algebras
\[
 (A[H_0/j])\otimes_V k_0\longrightarrow
                 B_j=\OO_Y[J_Y/\bar j]
\]
has a finite kernel. Freeze generators, clear their fixed
$j$-denominators and put their numerators in a finite seed inside
$I_\infty$. Include the finite stratum generators, witnesses for
$H_0\subset(\phi)+I_\infty$, and the finitely many boundary and
relation errors used below. Their number is fixed before any weight
is chosen.

Here is the annihilator needed for the finite thickening. Modulo the
genuine normal ideals on the special fibre, $Y_\phi$ is an open
component. Localize at $\bar\phi$, split off this open-and-closed
component, and write its idempotent with a finite denominator.
A sufficiently high power of the resulting numerator annihilates
the finitely generated residual kernel. Thus there is a residue
element $\bar a$ whose restriction to $Y$ is $\bar\phi^n$ and which
annihilates that kernel. Lift it to $a$ and add $a-\phi^n$ to the
seed. Take the finite stable hull. For its finitely many generators,
the annihilator relations contain only finitely many coefficients
from $\mathfrak m$. Choose one nonzero $\epsilon\in\mathfrak m$
dividing all these coefficients and all the other fixed lifting
errors. Set $I$ equal to this hull plus $(\epsilon)$.

In the indexed normal ideals include the separate fixed-base ideal
$E_\epsilon=(\epsilon)$, with its own weight. It contributes no
relative character. With $E=\sum_iE_i$ and $H=H_0+I$ the actual
relations are
\[
 aI\subset E,\qquad a-\phi^n\in I,\qquad
 H\subset(\phi)+I.
\]
In particular
\begin{equation}\label{val:finite-kernel-relations}
             \phi^nI\subset E+I^2,\qquad
             j^nI\subset E+I^2\quad(j\in H).
\end{equation}
Choose $v\geq n$, $w_i\geq v+n$, and
$K\geq\max(v,w_i)$, and put
\begin{equation}\label{val:weighted-centre}
 W=H\left(\sum_iE_iH^{K-w_i}+IH^{K-v}+H^K\right).
\end{equation}
The $j^{K+1}$-chart is exactly the subalgebra
\begin{equation}\label{val:weighted-chart}
              A_j=A[H/j,E_i/j^{w_i},I/j^v]
                    \subset\Frac A.
\end{equation}
Each displayed fraction is a blowup ratio, and every ratio of a
generator of $W$ is a product of those fractions. The image of $W$
on $Y$ is $J_Y^{K+1}$; hence these pure-power charts cover the
entire ordinary strict transform $Y_1$. New generators from $I$
have zero residue and add no charts meeting that transform.

Let $L=(I/j^v)A_j$ and $M=\sum_i(E_i/j^{w_i})A_j$.
Division of \eqref{val:finite-kernel-relations} by $j^{v+n}$ gives
\[
                    L\subset M+j^{v-n}L^2\subset M+L^2.
\]
At every point of $Y_1$, $L$ lies in the maximal ideal. The finite
module $(L+M)/M$ equals its product by $L$, so Nakayama gives
$L\subset M$ near that point. Choose $v$ larger than the already
fixed residue-kernel denominator degrees. Modulo
$\mathfrak m A_j+L+M$, only $A[H_0/j]$ remains and every one of
its chosen residue-kernel generators has been killed. Therefore
\begin{equation}\label{val:exact-residue-quotient}
                         A_j/(\mathfrak m A_j+M)=B_j
\end{equation}
on a neighbourhood of the whole strict transform.

On a finite SNC chart of $Y_1$ write
$\bar j=\bar u\prod_l\bar v_l^{\alpha_l}$ with all
$\alpha_l>0$. The lifting difference has a frozen kernel
numerator. Increase $v$ past its denominator exponent plus one.
It then equals $j\ell$ with $\ell\in L$, and
\[
                 j(1-\ell)=u\prod_l v_l^{\alpha_l}.
\]
The factor $1-\ell$ is a unit along $Y_1$. Every finite lower
monomial denominator divides an
actual power of $j$. Increasing the weights puts each remaining
divided error in $L$. The coefficient marks consequently give
$E_i=F_i(v^{\beta_i})$ as actual ideals near the strict transform,
with an original coefficient a unit wherever the corresponding
residue coefficient was a unit.

We construct the toric map as follows. Let $r$ be the original relative normal-character
rank. The subgroup represented by ground constants is saturated
in the finite normal-carrier group: if $f^a=c u$ at the normal
stratum local ring, choose an $a$th root of $c$ in $C$; both
$f/c^{1/a}$ and its inverse are integral and hence units.
An integral splitting gives relative fractional Cartier
generators $z_1,\ldots,z_r$.

The finitely many relation units are units along $Y_\phi$.
Clear each one's poles and those of its inverse with a function
whose residue is a $\phi$-power. Such a function exists because
the finitely many height-one pole closures miss $Y_\phi$.
A common positive power clears their valuations, and normality
gives regular numerators. The product of the two residue
numerators is a $\phi$-power. Their divisors on $Y_1$ are
therefore supported on its SNC boundary. Include their finitely
many monomial lifting errors in the seed used above. The positive
$j$-identity then makes each relation unit an actual unit times
a Laurent monomial in the $v_l$.

Thus every scaled normal generator, required complement, lower
$v_l$, and $\epsilon/j^{w_\epsilon}$ is a unit times
$c_i z^{a_i}v^{b_i}$. Let $M_0$ be the subgroup of
$\ZZ^{r+b}$ generated by these exponent vectors and define
\[
               D=V[c_i\chi^{m_i}]\subset C[M_0],
                  \qquad\rk M_0\leq r+b.
\]
Evaluation at the actual Laurent words gives a homomorphism
$D\to A_j$: each generator differs from a regular weighted
generator by a unit. The relations hold because this is the
restriction of a homomorphism from the Laurent group algebra.

Choose the weights so that each normal/complement pair, after
multiplication by a nonnegative lower monomial, has product
$\pi^a$. The scaled $\epsilon$ generator and the positive
$j$-identity similarly invert every lower $v_l$ after extending
to $C$. These are finitely many coordinatewise inequalities.
They imply $D_C=C[M_0]$. The algebra $D$ is torsion free over
$V$, hence flat and finitely presented by \cite[Tag 053E]{Stacks}.

At a point where $b$ lower boundary parameters vanish, put
$J_0=\mathfrak m A_j+M+(v_1,\ldots,v_b)$. Equation
\eqref{val:exact-residue-quotient} identifies its quotient with
the smooth boundary-origin stratum of $B_j$. If $n$ is the
generic relative dimension, that stratum has dimension
$d=n-r-b$. Lift $d$ \'etale coordinates to $y_1,\ldots,y_d$.
Each non-base generator of $J_0$ is a unit times an image from
$D$, so its differential vanishes modulo $J_0$ relative to
$D[y]$. Ground scalars have zero differential. The conormal
sequence therefore gives
\[
                \Omega_{A_j/D[y]}\otimes_{A_j}A_j/J_0=0.
\]
This module is finite, so Nakayama makes the map unramified on
a neighbourhood of the point. That open contains the generic
point of $A_j$, and hence
\[
                 n\leq\rk M_0+d\leq r+b+n-r-b=n.
\]
Equality forces the generic evaluation
$C[M_0][y]\to(A_j)_C$ to be injective; a nonzero prime kernel
would lower transcendence degree. Torsion-freeness of $D[y]$
then proves injectivity before inverting $V$.

First apply Lemma~\ref{tor:monomial-entrance} to a finite
coefficient diagram for the actual algebra $D$. Its same-group
normalization supplies the already log-smooth entrance. Now
prepare that diagram by Propositions~\ref{tor:finite-preparation}
and~\ref{tor:valuation}, retaining its normal main component
and the same valued field. This is a base operation on the
already log-smooth monomial target. The unramified map
remains unramified after its ordinary base changes. Locally
factor it as $A_j=E/\mathfrak p$ with $E$ \'etale over the
target \cite[Tag 0395]{Stacks}. The prime $\mathfrak p$ lies
over zero. Flat going-down and the zero-dimensional generic
fibre make it a minimal prime. Normalization commutes with
\'etale base change \cite[Tag 03GV]{Stacks}; the finitely many
normal components are open and closed. The component
corresponding to $\mathfrak p$ is the normalization of $A_j$
and is \'etale over the normal toric target. This proves
goodness at every normalization point above the chosen
neighbourhood, and hence along the whole strict transform.

For the protected overlap, choose the finite thickening with its
prescribed monomial residue lift. If two finite ideals have the
same residue image, finite generator expressions on a finite
cover involve only finitely many errors in $\mathfrak m$.
The same choice of $\epsilon$ makes their sums with
$(\epsilon)$ equal. Apply this simultaneously to the closure,
$H$, and the carrier representatives. Their weighted centre is
therefore monomial on the whole protected overlap. The finite
thickening has $V(I)=Y$: it has the correct residue ideal and
$\sqrt{\epsilon V}=\mathfrak m$. Outside $Y$ the ideal $I$ is
the unit ideal. At a point of $Y_\phi$, the image $J_Y$ of $H$
is the unit ideal, so $H$ itself contains a local unit.
Consequently $H=\OO$ on the entire $\phi$-unit region, and
$W=\OO$ there because it contains $H^{K+1}$.

The preceding exact quotient shows that each whole inserted
support is locally $R_i=V(\mathfrak m A_j+M)$, where the generators
of $M$ are actual vertical toric monomials up to units. Thus $R_i$
is a closed union of logarithmic faces; its ordinary smooth
coordinates remain free. The further origin ideal used above only
specifies its lower strata. The prescribed toric preparations retain
these face descriptions, and the specified strict transforms select
whole face components.

Here is a global construction of the finite stable monomial
thickenings used in the insertion. On an invariant quasi-compact
good neighbourhood $G_i$ of $R_i$, choose a finite ideal with zero
set $R_i$ and include one nonzero $\epsilon\in\mathfrak m$.
Its full relative HS envelope has the same zero set: the radical
face ideal is full-HS stable and contains the seed, while the seed
already cuts out $R_i$. The finite coefficient preparation of
Section~\ref{hs:section}, on the fixed valuation pullback, makes the
envelope monomial and preserves the entire good neighbourhood.
It is the unit ideal on $G_i\setminus R_i$. It therefore glues
exactly with the unit ideal on $X\setminus R_i$, giving a global
finite ideal $K_i$. Old carriers preserve the face and factor
through the full Taylor map on $G_i$, so $K_i$ is old-chain stable.
The common finite preparation retains all earlier supports and
their good charts.

For the successive insertion, retain the entire chosen invariant
good domain $U$, containing all old good centres under consideration
and all required unit-radius loci. After the initial monomial
preparation, the separator $(\phi)$ is the unit ideal on $U$.
Index the finitely many original strata of $U_{k_0}$ in decreasing
normal rank. Apply the preceding construction to each whole earlier
support, obtaining finite stable monomial thickenings
$K_1,\ldots,K_s$ on the current model.
Put $K_{\rm old}=\prod_iK_i$ (the empty product is the unit ideal).
On the normalized blowup of $K_{\rm old}+(\phi)$ retain
\[
                     \Sigma=(K_{\rm old}+(\phi))\OO.
\]
It is a stable invertible ideal and contains $(\phi)$. Its nonunit
locus lies over $V(K_{\rm old})$, where the earlier supports are
good. The two ideals used in this separator blowup are monomial
there, so the same locus remains good after the permitted toric
preparation. Its entire $\phi$-denominator open is the equality
region $\Sigma=(\phi)$. The $K_{\rm old}$-denominator open misses
every whole earlier strict closure: any open meeting such an
irreducible closure would contain its generic point, where $\phi$
is a unit and $K_{\rm old}$ is not. Thus all earlier strict closures
are contained in the protected equality region.

The selected new closure is a face trace on this good region for
a specific reason. Every preceding insertion is the identity on
the whole fixed open $U$. The canonical divisorial identification
in Proposition~\ref{tor:valuation} makes $U\hookrightarrow G_{\rm cur}$
a strict open immersion into the current good locus, which contains
all earlier supports. An original irreducible stratum label $S$
is therefore a nonempty open, hence a dense open, in the corresponding
stratum component of $G_{\rm cur}$. Its closure satisfies
\[
 \overline S^{\,X}\cap G_{\rm cur}
       =\overline S^{\,G_{\rm cur}}.
\]
In the retained finite toric charts the right side is exactly the
face closure carrying that label; the ordinary smooth coordinates
are free. The initial geometric labels and fan preparation specify
its normal branches. Deleting the previous deeper closures commutes
with this open restriction. Thus, on $V(\Sigma)\subset G_{\rm cur}$,
the new closure is the selected normal face trace, and its conductor
is a unit.

Prepare every new finite coefficient and complementary-carrier mark
on this entire current good locus $G_{\rm cur}$, including all earlier
supports. The actual fractional Cartier carriers
$F=(c)\prod_q J_q^{m_q}$ are vertical and hence monomial on
$G_{\rm cur}$. Repeat the construction of $E\subset F$ there:
take the full relative coefficient hull inside $F$, retain its
prescribed restriction on each selected chart, and extend by the
finite old-chain hull to the whole model. Apply the finite
coefficient preparation to these representatives and their
complementary carriers, together with the previously retained marks.
Its total-image assertion makes every resulting mark monomial on
$G_{\rm cur}$. These are base-only preparations of the common finite
coefficient diagram; on the fixed valuation pullback they keep the
same good model and its specified open $U$, on which the source
map remains the identity.
Restricting $\Sigma$ to the normalized new residue closure supplies exactly
the principal-enlargement datum in the proposition, with its
normal face trace and finite monomial marks. The preceding
ordinary-SNC call therefore controls every point of the whole
protected overlap. The weighted centre and its finite
monomial lifts extend across that overlap; full relative HS
preparation preserves its ideal identities there. Every insertion
is the identity on $U$. Consequently each original old good centre
stays on the strict transform of the closure of its own original
stratum. Each original label is treated once, and the final finite
union of good closed supports contains every old good centre in
$U$.
\end{proof}

The entrance just used is the one required by the nearby-model
construction. After the permitted initial monomial preparation,
retain a quasi-compact invariant good domain $U$ containing all
the old good centres under consideration and the unit-radius
loci required by the frame. Principalize a finite stable bad
ideal whose unit locus is $U$, retaining a power of $\pi$;
its invertible total image is the separator $(\phi)$.
This blowup is unchanged over $U$. Use the finitely many
original strata of $U_{k_0}$ as labels. At each insertion the
separator removes the complete closures of the already treated
deeper labels, so the remaining $Y_\phi$ is precisely the
smooth open stratum with constant normal rank. Thus the finite
annihilator entrance holds. Every later centre is the unit
ideal on $U$, so each old good centre belongs to the strict
transform of its original stratum closure. The finite union
of the resulting good closed supports therefore contains all
of them, as used in Corollary~\ref{val:nearby}. The initial
monomial preparation preserves their relative good charts;
identity on $U$ is required only after that preparation.

\begin{corollary}[A norm neighbourhood of the whole good locus]
\label{val:nearby}
The valued-frame closed-support construction yields the strong
nearby refinement hypothesis of
Theorem~\ref{cube:abstract-synthesis}.  It protects all old good
centres simultaneously.
\end{corollary}

\begin{proof}
After Proposition~\ref{val:vertical}, choose finite stable
thickenings of the current strict closed supports.  Include a
nonzero $\epsilon\in\mathfrak m$ in each.  Since
$\sqrt{\epsilon V}=\mathfrak m$, their zero sets are exactly
those supports.  The product $K$ satisfies $|K|<1$ precisely
at centres on their union.  Every such centre is good, and
the designated identity regions ensure that the union
contains all old good centres that the construction protects.
If $J$ is the fixed modification centre, a sufficiently large
exceptional twist descends $K$ to a finite stable ideal $D$
with
\[
 D\OO_{X'}=K(J\OO_{X'})^a.
\]
Consequently $|D|<|J|^a$ is one strict norm neighbourhood of
the whole protected locus.  The exceptional factor is retained
in this inequality.
\end{proof}

\subsection{The whole valued family}

\begin{proposition}[Cubical radius models over the fixed valuation ring]
\label{val:fixed-p8}
For the fixed $V$, the finite homogeneous-cell data of
Lemma~\ref{cube:finite-cells} admit one stable cubical model
with the whole-centre-tube radius property of
Lemma~\ref{tr:ring-radius}, simultaneously on every required
radius cell and every lifted member of the original
stable-ideal value class.
\end{proposition}

\begin{proof}
First make a dichotomy on the entire compact radius box,
before choosing a noninvariance bound or a finite net.
If some incoming Gauss point at any tuple in the box is
full-unit-ball invariant, choose and copy that tuple as the
reference. The same branch applies if an old non-torus radius
is a unit at any required state. Apply
Lemma~\ref{val:simultaneous-invariant-radius} and
Paragraph~\ref{val:invariant-cube-uniformity} to the entire
incoming list. The common reference, multiplied by the actual
annuli of the original variables, treats the whole original
box in one finite HS construction.

Otherwise the whole compact box contains no such invariant
reference. Proposition~\ref{cube:finite-cells}(iv) therefore
supplies a uniform $m<1$ and a finite weight-comparison net
on that entire box. Copy the finitely many radius variables at the selected net
tuples, retaining these strict comparisons.

At every copied state in this second branch apply
Proposition~\ref{val:original-state-directions} to the actual
incoming good charts, their relative axes and the finite marks.
It gives a good local ring $R$ at the original copied state,
integral scaled axes, the designated visible coefficients,
and an actual finite old-stable admissible realization.
The proposition includes both the direct full-field case and
maximal push followed by its geometric return. The following
direction-branch calculation uses this returned $R$.

For varying original variables $\mu$, homogeneous
transport changes the finite scales to
$u_{\ell(\gamma,l)}\mu^{e_{\gamma l}}v^{-e_{\gamma l}}$.
The actual maps and their unit witnesses are transported by
the torus correction in
Paragraph~\ref{cube:homogeneous-torus-correction}.
Adjoin scale one for the remaining variable-torus
directions.  One monomial ordering blowup makes these
finitely many scales comparable.  Fix an incoming chart $\gamma$ and let $h=h_\gamma$ be the
smallest regular scale among its own axes and the added scale-one
torus directions. Then $h_\gamma$ divides all scales for that
chart. The common ordering is made once, but this minimum and
its visible witness are selected separately for each $\gamma$.  The
integral series $\tau(h)/h$ absorb scale changes
during composition, so the full ball at scale $h$
is integral; the designated minimizing axis retains
its positive-order unit coefficient.  The proof of
Lemma~\ref{tr:ring-radius} is algebraic over this $V$
and gives the radius for every centred semivaluation.
The product with the incoming centres and their finite
homogeneous coefficient corrections is monomial on
the theta chart, so preserves goodness and actual
centre domination for every tuple in the cell.

In the simultaneous-invariant branch, use the common product
reference with all original variable annuli described in
Paragraph~\ref{val:invariant-cube-uniformity}. Its full unit-ball
invariance holds for every independent Gauss radius tuple, and
the one finite HS preparation treats the actual transported
incoming ideals simultaneously. The monomial ordering gives
the separate certificates
of Lemma~\ref{val:simultaneous-invariant-radius}; the relative
unit balls are unchanged by its final log refinement.
Lemma~\ref{val:chain-gauss-class} and the actual ball substitutions
pass both branches to every lifted member of the stable value class.
Every construction in this proof is over the
fixed $V$.
\end{proof}

\begin{lemma}[Recognition of protection over the fixed valuation ring]
\label{val:protected-recognition}
Let $G$ be a quasi-compact invariant good open in a normal valued
frame $X$, containing its generic fibre. Let $I$ be a finite stable
admissible ideal. Suppose its normalized blowup is equivalent to
the unit model at every normalized tube state whose centre on $X$
lies in $G$. After finite coefficient preparation, the same
normalized blowup has a finite stable admissible defining ideal
which is monomial on the whole of $G$. All preparations are made
over the fixed $V$ and in the original generic source fields.
\end{lemma}

\begin{proof}
Put $Z=\operatorname{Nor}\Bl_I X$ and work componentwise in the
specified generic fields. On all of $G$ let
$H=\mathcal M_{G/V}(I)$ be the full relative logarithmic
Hasse--Schmidt envelope. It is finite: descend the finite charts,
Taylor carriers and generators to one Noetherian coefficient
diagram, take its coefficient hull, and use
Lemmas~\ref{val:coefficient-module}, \ref{val:stable-hull} and
\ref{hs:localization}. The full Taylor coefficient algebra is
closed under composition: in the coordinates of
\eqref{cube:relative-taylor} this follows from the additive and
multiplicative formal group laws, and the same identities extend
uniquely through the \emph{\'etale} comparison. Hence the norm of
$H$ is exactly the full Gauss norm of $I$ in
\eqref{cube:ps}. The second predicate in $\Eq(Z,\mathbf1)$ is
$\PS(\mathbf1,I)$; it therefore implies
\begin{equation}\label{val:protected-norm-equality}
                         |I|_w=|H|_w
\end{equation}
for every tube state centred anywhere in $G$.

We verify that this equality gives equality of integral closures
on the entire $G$. On a
normal affine blowup chart
above $G$, write $I\OO_Z=(i)$, and let $h$ be a local generator
of $H$. The rational function $h/i$ is regular on the generic
fibre: both admissible ideals are the unit ideal there. If $h/i$
were not regular at some point of this chart, the normal
intersection assertion of Lemma~\ref{val:rank-one-detection}
would give a divisor valuation detecting a pole. No horizontal
divisor can do so, by generic regularity. A detecting divisor is
therefore vertical, and its local ring is a real rank-one
valuation ring extending $V$. Normalize its absolute value by
$|\pi|=e^{-1}$. Its centre lies over $G$, and it gives
$|h|>|i|=|I|$, contradicting
\eqref{val:protected-norm-equality}. Consequently
\[
                         H\OO_Z=I\OO_Z
                         \quad\hbox{over }G.
\]
The valuative criterion for integral closure now gives
$\overline H=\overline I$ on $G$. Indeed every valuation ring
over a local ring of $G$ has a centre on the proper blowup, where
the displayed equality gives its ideal-value equality. This last
use of arbitrary valuations follows from the established
regular ideal identity.

Apply Theorem~\ref{hs:preparation} to the finite coefficient
diagram for $H$ on the entire $G$, retaining every chart and
overlap. Its base modification lifts to $\Spec V$ by properness;
any finite coefficient-field extension used in
Proposition~\ref{tor:finite-preparation} is embedded in the
already algebraically closed $C$. After pullback the coefficient
base is still $V$ and its field is still $C$. By
Proposition~\ref{tor:valuation}, the ordinary pullback of the
already good $G$ is its original normal model, with its canonical
vertical log structure. This preparation makes $H$ monomial on
all of $G$ without changing that fixed valued model.

Choose an actual finite defining ideal as follows. The normalization
\[
                  T=\overline{\OO_X[Iu]}
\]
in the prescribed generic graded algebra is finite by
Lemma~\ref{val:normalization}. Choose a common positive divisible
degree $d$ such that $T^{(d)}$ is generated in degree one. Its
finite degree piece $T_d$ is a stable admissible ideal on $X$,
and $\Bl_{T_d}X=\Proj T=Z$. Exact stability follows by applying
the two-sided carrier identity to the Rees algebra and its
normalization and then taking the degree piece. Each actual
carrier projection factors through polynomial extension followed
by an \emph{\'etale} map; normalization commutes with polynomial
extension and with \emph{\'etale} base change, so the same identity
holds on both sides. On $G$ this piece equals the degree-$d$
piece of the normalized monomial Rees algebra of $H$, since
$\overline I=\overline H$. In the retained toric charts these
degree pieces are monomial ideals: normalization saturates the
graded monoid, and the finite coefficient preparation and
Proposition~\ref{tor:valuation} retain these actual monomial
ideal identities after pullback to $V$. Thus $T_d$ is the
required finite defining ideal on the whole $G$. The construction
is sheafwise and uses a common $d$ on the finite atlas.
\end{proof}

\begin{theorem}\label{val:whole-family}
Assume the external input package.  Let $X$ be a separated,
quasi-compact, normal finite-type flat $V$-scheme with smooth
generic fibre, equipped with an admissible valued frame and
its finite actual presentation atlas.  Suppose $\Gamma_C$ has
finite rational rank.  For every finite list of admissible
stable ideals there is a finite projective admissible stable
modification of $X$, in the same generic function fields,
which is good everywhere and makes all those ideals
invertible.  Every required original family and all its
coefficient identities are retained.
If $G\subset X$ is a specified quasi-compact invariant good open
containing the generic fibre and every target ideal is monomial
on $G$, the modification can be represented by a single finite
stable admissible normalized blowup whose defining ideal is
monomial on the entire $G$. This applies in particular when all
the target ideals are already invertible on $G$.
\end{theorem}

\begin{proof}
It is enough to make the product of the finitely many target
ideals invertible.  A product of finite nonzero ideals that
is invertible in a local domain makes each factor
invertible: divide a product of generators by a local
generator of the product, choose a unit summand in an
expression for that generator, and use its factor ratios.

Apply the pure cubical synthesis theorem
\ref{cube:abstract-synthesis} to stable admissible normal
models over the fixed $V$.  Finite stable hulls and exact
carrier transport are Lemmas~\ref{val:coefficient-module}
and~\ref{val:stable-hull}; normalization and the horizontal
saturated module calculation are
Lemmas~\ref{val:normalization} and~\ref{val:saturated-ar}.
Proposition~\ref{val:arbitrary-class-entrance} supplies the
zero-support class-chart input, including its old-family
invariance, actual finite realization, all fixed-radius lifts
and removal of the temporary Gauss tuple. It constructs the
old-family-stable chart from an ordinary E2 chart by push and return.

Proposition~\ref{val:horizontal} supplies the supported
branch with its strict inner decrease.  Proposition~\ref{val:vertical}
and Corollary~\ref{val:nearby} supply the strong nearby
refinement.  The fixed-$V$ cube-radius assertion uses the
actual relative axes: its ring certificate is
Lemma~\ref{tr:ring-radius} below, whose proof is algebraic
and applies over $V$.  The finite homogeneous cells and
single-theta construction of Section~\ref{sec:cube} use
Proposition~\ref{val:fixed-p8}, whose local direction charts
have been returned to the original states; their finite-base
graph-lifting step is unnecessary over the fixed reference
$V$.  The wall quotient and finite slices are the purely
graded arguments in that same section.

For a fixed level-zero frame of degree-zero transcendence
degree $n$ and torus rank $j$, put
$D=\dim_{\QQ}(\Gamma_C\otimes\QQ)+n+j$.
The relative Abhyankar inequality bounds the rational rank
of every supported state by $D$.  This bound belongs to the
fixed frame; a recursive frame obtains its own bound.
The inner order is $(n,m,j)$: a horizontal cut lowers $n$
or, at equal $n$, lowers $j$ with the retained codimension
bound $m$; the ball-adjoining call lowers $m$ first.
Corollary~\ref{val:nearby} is strong enough to supply the
rank-refinement premise for every $D$.

Thus the abstract theorem, with the coefficient and
lower-defect calculus of Lemma~\ref{cube:local-calculus},
gives one finite stable model on
the whole bounded tube.  Its compactness follows by putting
bounded seminorms in the closed multiplicativity subset of
$[0,1]^A$ on a finite separated affine cover.  Proper
admissible modifications give the same tube by unique
valuation centres.  To detect a vertical point, take
finitely many residue equations for its closure, lift
them, and add $\pi$.  On the normalized blowup of this
finite ideal, the exceptional Cartier divisor maps
onto that closure.  It has finitely many irreducible
components, so one dominates the closure.  Its generic
local ring is a real rank-one valuation ring extending
$V$ \cite[Propositions 2.2--2.3]{GublerSoto2015}, and its
centre on the original model is the chosen point.
Hence tube control implies goodness at every vertical point.
Horizontal points are unchanged and smooth. To obtain
principalness, let $J$ be the product target and take its
finite full relative logarithmic envelope $H_J$ on this
entire good model. Prepare its coefficients over the same
$V$ and take its monomial blowup. The new model remains good.
At every tube centre the old control equality is
$|J|=|H_J|$. Once $H_J=(h)$, a finite generator $j$ of
$J$ attaining this norm has $|j/h|=1$. The quotient is
regular, because $J\subset H_J$, and is a unit in that
centre ring. Thus $J=(h)$ there. Apply the same normal
rank-one centre detection on the new normal model to obtain
this equality at every vertical point; on the generic fibre
$J$ is already the unit ideal. Each target factor is therefore
invertible. The final preparation and blowup are monomial
on the whole good source, so they preserve every relative
equivalence sector supplied by the abstract theorem.
All operations were finite
admissible blowups and finite normalizations; the temporary
Gauss variables are removed by the wall quotient.  The
resulting modification is projective in the original
generic fields.

We prove the additional protection assertion. The preceding
fixed-$V$ argument verifies the hypotheses of
Theorem~\ref{cube:abstract-synthesis}, including its relative
sector conclusion, for ordinary stable models. We first complete
that ordinary well-founded argument for the valued frames. Its
relative conclusion is therefore available before the protected
induction, finite-base transfer and outer local-buffer construction.

Put $J=\prod_iJ_i$. Choose a finite stable admissible ideal
$B_{\rm bad}$ whose unit locus is exactly $G$. Such a finite
ideal exists even though $V$ need not be Noetherian. The
underlying space of a finite-type $V$-model is Noetherian: its
generic-fibre open and its special-fibre closed subset are
Noetherian. Choose a finite ideal with the required zero set,
add $(\pi)$, and take its finite actual stable hull.
Invariance of the complement under the two-sided carriers makes
its radical stable, so the hull has the same zero set. Equivalently
one may make this construction on a common finite coefficient
diagram and pull it back.

Before taking either of the next two blowups, include every
prescribed good unit-radius locus in the finite good-chart
diagram. On such a locus the frame's submersivity clause expresses
the full relative Taylor ball as a regular substitution in its
old word. Stability under that word therefore makes both
$B_{\rm bad}$ and $J$ full-Hasse--Schmidt-stable there. On $G$,
$B_{\rm bad}$ is the unit ideal and $J$ is already monomial.
The simultaneous full-coefficient preparation on the union of
these good opens makes both ideals monomial there, over the same
$V$. Thus both following blowups preserve all the required
unit-radius good loci as well as the entire $G$.

Normalize the blowup of $B_{\rm bad}$. It is the identity on $G$.
Write $X_0$ for this model and
$B=B_{\rm bad}\OO_{X_0}$ for its invertible total image, which
we retain throughout the construction. We identify its
unchanged open with $G$.

Next take the normalized blowup of $J$ on $X_0$, including its
finite toric preparation. This is monomial on all of $G$ by the
compatibility assumption, and the total image of $J$ is now
invertible \emph{everywhere} on the new frame. Apply the
closed-support construction of Proposition~\ref{val:vertical}
and Corollary~\ref{val:nearby} to a quasi-compact invariant good
domain containing the entire pullback of $G$ and the required
unit-radius loci. That construction begins with monomial
preparation on the whole chosen domain and its later insertions
are the identity there. Its resulting model $s_0$ is thus a log
refinement over the whole original $G$, and there is a genuine
strict norm-open neighbourhood $N$ of \emph{every} state centred
in $G$ on which $s_0$ is good. The powers and exceptional factors
in that strict inequality are retained as in
Corollary~\ref{val:nearby}.

This neighbourhood also supplies the needed \emph{target}
control. Both $J$ and $B$ are globally invertible admissible
ideals on $s_0$. On any canonical-log good chart an invertible
admissible ideal is generated by a vertical monomial: its local
generator divides a power of $\pi$, and
Proposition~\ref{tor:valuation} identifies the vertical log
structure. Consequently every state of $N$ controls $J$, $B$
and the unit ideal. Since $N$ is open,
\begin{equation}\label{val:protected-seeing-neighbourhood}
 N\subset\See(s_0,J)\cap\See(s_0,B)\cap\See(s_0,(1)).
\end{equation}
Let $L$ be the entire compact normalized tube of $X_0$, and put
\[
 C_G=\{w\in L:|B|_w=1\},\qquad
 \psi=\ell_{(1)/B}=-\log|B|.
\]
Because $B$ is invertible with unit locus $G$, $C_G$ is exactly
the set of \emph{all} tube states centred in $G$, and $C_G\subset
N$. If $L\setminus N$ is nonempty, compactness and continuity
give $\max_{L\setminus N}|B|<1$. Choose $0<x'<x$ so small that
\[
                         \{\psi\leq x\}\subset N.
\]
If the complement is empty, any positive strict pair will do.
These cutoffs may be chosen rational. Apply the already proved
ordinary fixed-$V$ relative synthesis to $K=L$, target $J$,
cutoffs $(1),B$, and predecessor $s_0$. The hypotheses follow
from \eqref{val:protected-seeing-neighbourhood}. Its output $s$
sees $J$ on all of $L$ and satisfies
\[
                  \{\psi\leq x'\}\subset\GEq(s,s_0).
\]
Every point of $C_G$ lies in this smaller sector. Since $s_0$ is
a log refinement of the unit model there, $s$ is equivalent to
the unit model at \emph{every} state centred anywhere in $G$.
Lemma~\ref{val:protected-recognition} replaces its defining ideal
by one monomial on the entire $G$, without changing its normalized
blowup or any of its seeing predicates.

Finally turn this seeing conclusion into simultaneous
principalness. Normal rank-one centre detection, as in the
ordinary argument, first shows that $s$ is good at every vertical
point; the generic fibre was retained. On its entire
good model take the finite full logarithmic envelope $H_J$ of
the total image of $J$, prepare its coefficients over the same
$V$, and take its monomial blowup. This retains goodness
everywhere and is monomial on the entire pullback of $G$. At
every tube centre the old control equality is
$|J|=|H_J|$. Once $H_J=(h)$ is principal, some generator $j$ of
$J$ has $|j/h|=1$. The regular quotient is a unit in that centre
ring, so $J=(h)$ there. Apply normal rank-one centre detection on
this normal output to obtain the same equality at every vertical
point. On the generic fibre $J$ is the unit ideal. Hence $J$,
and therefore every $J_i$, is invertible everywhere.

All the constructions are finite. Exceptional descent represents
their composite by a single finite stable admissible normalized
blowup. Geometrically this composite is a log refinement over
the whole original $G$: the first blowup is the identity there,
the recognized synthesis model has a monomial centre there, and
the final envelope blowup is monomial on its whole good source.
Apply Lemma~\ref{val:protected-recognition} once more to this
finite composite. It supplies a defining ideal monomial on all
of the original $G$. The coefficient preparations lift through the same
$V$; all source
normalizations and the wall quotients use the specified original
generic fields. Every centre is admissible, so the whole
$D(\pi)$ part is unchanged. This proves the protection assertion
in the original generic fields.
\end{proof}
\section{Transfer to a finite base}\label{sec:transfer}

We distinguish the function field of a finite base from the residue
field of a supported base state.  Let $B$ be an integral finite-type scheme over
an algebraically closed field $k$, let $K_B=k(B)$, and let $X\to B$
be smooth over $D(t)$ for a nonzero boundary function $t$.  Write
$F$ for a selected generic source field.  At a supported state,
choose a regular centre ring $A=\OO_{B,p}$, its residue field
$l=\kappa(p)$, and a rank-one valuation ring $R\subset l$.  The
composite local ring is
\begin{equation}\label{tr:composite-ring}
 O=A\times_lR.
\end{equation}
Here $t$ is a unit in $A$ and its nonzero residue $\bar t$ is a
nonunit in $R$.  Extending the residue valuation to an algebraic
closure gives $V\subset C$ as in Section~\ref{sec:valued}.
This setup includes every complete supported state after a finite
base stage. Indeed, its actual algebraically closed residue field
$C_v$ has finite transcendence degree over $k$. Choose a finite
transcendence basis, invert any members needed to make them
bounded, and lift these finitely many elements of $V_v$ through
the composite state ring $O_v\to V_v$. Include the lifts at one
finite base stage, resolve that stage, and take the support centre
$p$, the contraction of $\mathfrak p_v$ to that stage, equivalently
the centre of the coarsening $(O_v)_{\mathfrak p_v}$.
Its residue field $l$ contains this basis,
so $C_v/l$ is algebraic. Since $C_v$ is already algebraically
closed, it is an algebraic closure of this $l$, and $V$ may be
taken to be the actual $V_v$. In particular every subsequent
finite residue coefficient list lies in a finite extension
$l'/l$. The construction retains the actual valuation ring $V_v$ and its
value group.
The supported generic fibre is
\begin{equation}\label{tr:supported-fibre}
 X_C=X_p\times_lC.
\end{equation}
It is the entire smooth fibre and may have several components.
The original $F$-valued chain is retained on the finite base;
only its actual finite carrier diagram is used in forming
\eqref{tr:supported-fibre}.

\subsection{One ordinary centre for all generic components}

\begin{lemma}[Removal of base torsion in a blowup]
\label{tr:torsion-blowup}
Let $A_0$ be any ring, let $\pi\in A_0$, and put
\[
 A=\im(A_0\longrightarrow A_0[1/\pi])
   =A_0/(0:\pi^\infty).
\]
For every finite ideal $I\subset A_0$, with image $J=IA$,
there is a canonical isomorphism
\begin{equation}\label{tr:torsion-isomorphism}
 \Bl_{\pi I}\Spec A_0\simeq\Bl_J\Spec A.
\end{equation}
\end{lemma}

\begin{proof}
Choose generators $i_1,\ldots,i_q$ of $I$.  On the standard
Rees chart with homogeneous denominator $\pi i_k u$, the
degree-zero ring embeds in $A_0[1/(\pi i_k)]$.  Indeed, if
the image of a degree-zero fraction is zero, some power of
$\pi i_k$ annihilates its numerator, which is the same
vanishing relation in the localized Rees algebra.  In this
ambient localization each $\pi$-power torsion element
vanishes.  If $\bar i_k=0$ in $A$, some $\pi^n i_k=0$;
then $(\pi i_k)^n=0$ after increasing $n$, so this chart is
empty.  The corresponding $\bar i_k$ chart on the right is
also empty.

For all other charts use the common ambient localization
\[
 A_0[1/(\pi i_k)]
 =A[1/\pi][1/\bar i_k].
\]
The images of $A_0$ and $A$ agree, and
\[
 \frac{\pi i_j}{\pi i_k}
 =\frac{\bar i_j}{\bar i_k}.
\]
Thus their actual degree-zero subrings are equal:
\[
 A_0[(\pi I)/(\pi i_k)]
 =A[J/\bar i_k].
\]
The latter embeds first in $A[1/\bar i_k]$ and then in
the displayed ambient ring, since $A$ is $\pi$-torsion free.
Their overlaps localize the same ratios, so these
isomorphisms glue as identifications of the actual degree-zero
subrings of the common localization.
\end{proof}

\begin{proposition}[A single ordinary stable centre]
\label{tr:ordinary-centre}
Let $X_0$ be a finite-presentation separated $V$-scheme with
smooth generic fibre and its finite algebraic presentation
atlas.  Suppose each normalized generic-component closure
has a prescribed finite admissible stable normalized
blowup, with all original families retained.  There is one
finite admissible stable ideal on $X_0$ whose ordinary
blowup is the disjoint union of those prescribed models.
It is the identity on the entire generic fibre.
\end{proposition}

\begin{proof}
On an affine chart put
$A=\im(A_0\to(A_0)_C)$.  It is a finite-type torsion-free
$V$-algebra, hence flat and finitely presented.  Since
$A_C$ is smooth, it is normal and is a finite product of
normal domains.  Its normalization closure is
\[
 \bar A=\prod_i\bar A_i\subset A_C,
\]
finite by Lemma~\ref{val:normalization}.  The prescribed
centres on the disjoint components form one finite ideal
$a\subset\bar A$, containing a common $\pi^e$.

Finite composites may first be written as one normalized
blowup using an exceptional twist.  Form the normalized
graded algebra
\[
 S=\bar A[au],\qquad
 T=\overline S^{\,A_C[u]}.
\]
The algebra $S$ is finite type and flat over $V$, and
$S_C=A_C[u]$ is normal.  Lemma~\ref{val:normalization}
makes $T/S$ finite.  Its grading satisfies $T_0=\bar A$.
On a finite affine cover choose a common sufficiently
divisible $n>0$ such that $T^{(n)}$ is generated by its
degree-one part.  This is the finite graded Veronese
construction.  The module $T_n\subset A_C$ is finite over
$A$ and is closed under multiplication by $\bar A$.
Choose a common $M$ clearing its finite denominators, and put
\begin{equation}\label{tr:ordinary-ideal}
 J=\pi^M T_n\subset A.
\end{equation}
This construction is sheafwise.  It satisfies
$\pi^{M+en}\in J$ and $J_C=A_C$.

For a generator $b$ of $T_n$, the chart with denominator
$\pi^Mb$ is calculated inside $A_C[1/b]$.  This permits
$b$ to vanish on some of the generic components.  For
$\beta\in\bar A$, the element $\beta b$ belongs to
$T_n$, whence
\[
 \beta=(\beta b)/b\in A[T_n/b].
\]
Therefore
\begin{equation}\label{tr:all-component-chart}
 A[J/(\pi^Mb)]
 =A[T_n/b]
 =\bar A[T_n/b].
\end{equation}
These are the degree-one charts of $\Proj T^{(n)}$ and
cover all of $\Proj T$.  The equalities respect overlaps,
giving $\Bl_J\Spec A=\Proj T$.

The formal presentations fix each generic idempotent:
an idempotent has a unique lift through a nilpotent
extension with fixed constant term.  Thus they retain all
components.  Lemma~\ref{val:stable-hull} algebraizes this
statement near the full identity section.  Exact
two-sided equality for $a$, smooth compatibility of
normalization, and preservation of degree pieces show
that $J$ is strictly stable.

Choose finite lifts of generators of $J$ to $A_0$ and
include an actual $\pi^s$ whose image lies in $J$.
Take their finite stable hull $I$ inside the stable
preimage of $J$.  Its image is exactly $J$ and it
contains $\pi^s$.  Lemma~\ref{tr:torsion-blowup}
identifies $\Bl_{\pi I}\Spec A_0$ with $\Bl_J\Spec A$.
Both centres are admissible and strictly stable.  The
finite atlas construction glues, and $J_C=A_C$ proves
the assertion about the whole generic fibre.
\end{proof}

\subsection{Exact flat closure and preservation of the chain}

\begin{lemma}[Uniqueness of a closed flat generic closure]
\label{tr:flat-closure}
Let $D$ be a domain and $Y\subset Z$ a closed subscheme
flat over $D$, with $Y_\eta=Z_\eta$.  Its ideal is
\[
 \ker\bigl(\OO_Z\longrightarrow
          \OO_Z\otimes_D\Frac D\bigr).
\]
In particular two such closed flat subschemes are equal.
\end{lemma}

\begin{proof}
Write $Q$ for the ideal of $Y$ on an affine chart.  Since
the generic fibres agree, every element of $Q$ vanishes
after fraction-field localization.  Conversely the flat
$D$-module $\OO_Z/Q$ is torsion free and injects into its
fraction-field localization.  Thus every element in the
displayed kernel lies in $Q$.
\end{proof}

\begin{lemma}[Finite protection of the old good region]
\label{tr:protection}
Let $H$ be a finite stable ideal at a finite base stage
whose image in the valued reference is $J$.  Let $G$ be
the whole old good region and let $B_{\rm bad}$ be a
finite stable ideal with unit locus $G$.  Suppose $H$
already has its required monomial image on $G_V$.  After
a later finite base stage there is a finite stable
$H_{\rm pr}$ with image $J$ and with full relative
HS envelope on all of $G$.
\end{lemma}

\begin{proof}
On $G$ take the full relative logarithmic HS envelope
$M(H)$.  Extend it and take its original-chain stable
hull $K$, containing $H$, with $K|_G=M(H)$.
The finite module $Q=K_V/H_V$ vanishes on $G_V$.
Write $B_{\rm bad}=(b_1,\ldots,b_r)$.  Finite
generation gives $b_i^{n_i}Q=0$ for suitable $n_i$.
For $N=1+\sum_i(n_i-1)$, every monomial of degree $N$
contains one of those powers; hence $B_{\rm bad}^NQ=0$.
Set
\begin{equation}\label{tr:protected-ideal}
 H_{\rm pr}=H+B_{\rm bad}^NK.
\end{equation}
Its valued image is $J$, and on $G$ it equals $M(H)$.
The finitely many annihilator identities hold at one
later finite stage.  Keep the already chosen finite
$H,K,N$ under that base change.  Theorem~\ref{hs:preparation}
then prepares its restriction on the whole $G$ by
base changes alone.
\end{proof}

We recall how finite residue data are realized in a
finite extension of $K_B$.  A monic irreducible
polynomial over $l$ has a monic lift over the normal
local ring $A$.  If the lift factored over $\Frac A$,
its monic factors would have coefficients integral
over $A$ and hence in $A$; reducing them would
contradict irreducibility.  The selected local
factor after extension has maximal ideal generated
by the old regular parameters and has the same
dimension, so it remains regular.  This argument
also permits purely inseparable residue extensions.
A coefficient section for a final finitely
generated residue field is obtained by lifting a
separating transcendence basis and then lifting
the finite separable part through the selected
\'etale branch.  Only that finite residue diagram
is lifted.

\begin{proposition}[Exact valued reference at a finite stage]
\label{tr:exact-reference}
Fix the complete base state \eqref{tr:composite-ring}
and a finite admissible stable normalized modification
on every generic-component closure of
\eqref{tr:supported-fibre}. It may be equipped with
good charts only on specified quasi-compact opens.
There is
a finite base stage and a flat finitely presented
ordinary source model $Y$ whose base change to
the selected residue valuation ring is exactly
that reference.  The original two-sided carrier
diagrams, group laws, inverse maps, and all
zero-radius families are preserved exactly.
If its centre is monomial on the valued pullback of
an old good region, the construction protects that
whole region. A reference supplied by
Theorem~\ref{val:whole-family} is a special case.
\end{proposition}

\begin{proof}
Use Proposition~\ref{tr:ordinary-centre} to express
the prescribed valued reference by one ordinary
stable centre.  Descend the centre, ordinary
blowup, its isomorphism with the reference, all
finite marks and charts, and both sides of the
carriers to a finitely generated residue
subfield $l'\subset C$ and its valuation ring
$R'=V\cap l'$.  The map $R'\to V$ is local
and faithfully flat.  Ordinary blowup commutes
with this flat base change; finite-presentation
identities and flatness descend along it.
Realize the finite residue field by a finite
base extension as above.

Lift the finite centre to a finite subring of
$O$ and take its actual stable hull.  Finite
word generation in Lemma~\ref{val:stable-hull}
shows that its valued image is exactly the
chosen centre.  Apply
Lemma~\ref{tr:protection} before freezing it in the protected
case, where the stated monomiality hypothesis on the valued
pullback of the old good region supplies its premise.
Let $Z$ be its ordinary blowup.

The finite-presentation flattening theorem
\cite[Tag 0815]{Stacks}, applied to $\OO_Z$
over the smooth open $D(t)$, gives a
$t$-admissible base blowup with a closed flat
strict transform $Y$.  This theorem applies
to quasi-compact locally finitely presented
sources.  The map $\Spec O$ lifts to the
chosen base blowup: choose among its finite
centre generators one with minimal nonzero
residue value.  It is a unit in $A$, and
each generator divided by it belongs to $A$
with residue in $R$, hence belongs to $O$.
The corresponding blowup chart contains
the whole $O$-map.

The fixed valued ordinary reference and
$Y_R$ are closed $R$-flat subschemes of
the same $Z_R$.  Their generic fibres are
the entire supported smooth fibre.
Lemma~\ref{tr:flat-closure} makes them
equal as closed subschemes.  Apply the
same lemma to the two pullbacks along
each \'etale carrier: they are flat and
have the same entire generic fibre.
Their defining ideals coincide, so both
projections factor through the same
quotient carrier, remain \'etale, and
retain the identity section.  The old
identities are exact before any
finite-precision comparison is made.
\end{proof}

\subsection{Conductor bounds and the entire closed fibre}

We use the completed naive cotangent complex
$\widehat{NL}_{E/D}$ for a finite-type algebra
over a Noetherian ring.  A \emph{$t$-conductor
exponent} is an integer $c$ such that $t^c$
annihilates
$\operatorname{Ext}^1(\widehat{NL}_{E/D},M)$
for every module $M$.  Smoothness after
inverting $t$ gives such an exponent, and
the same exponent survives completed base
change \cite[Tags 0GAH, 0GAJ, 0GAK, 0GAL]{Stacks}.

\begin{lemma}[Lifting with a fixed conductor]
\label{tr:conductor-lifting}
Let $D$ be Noetherian, let $E$ be a
finite-type $D$-algebra with a
$t$-conductor exponent $c$, and let
$Q$ be a $t$-adically complete
$D$-algebra on which $t$ is a
nonzerodivisor.  If $N>2c$, an
approximate $D$-map $E\to Q/t^NQ$
lifts to a formal $D$-map $E\to Q$
agreeing with it modulo $t^{N-c}$.
\end{lemma}

\begin{proof}
For a map at precision $n>2c$,
the square-zero lifting obstruction
lies in
\[
 \operatorname{Ext}^1
 (\widehat{NL}_{E/D},t^nQ/t^{2n}Q).
\]
Put $m=n-c$.  Reduce the old map
modulo $t^m$.  The induced kernel
map toward precision $2m$ is,
using $t$-regularity,
\[
 Q/t^nQ\longrightarrow Q/t^mQ
 \xrightarrow{\ t^c\ } Q/t^mQ.
\]
It kills the obstruction by the
conductor property.  Thus a new
map exists modulo $t^{2m}$ and
agrees with the previous one
modulo $t^m$.  Iterating gives
\[
 n_{q+1}=2(n_q-c),\qquad
 n_q=2c+2^q(N-2c).
\]
Both the precision and the
agreement precision tend to
infinity.  Completeness gives
the asserted limit map.  This
is the square-zero obstruction
calculation of \cite[Tag 0GAN]{Stacks}
with the displayed regularity
identifications.
\end{proof}

\begin{theorem}[Whole-fibre finite-base transfer]
\label{tr:whole-fibre}
For a fixed complete base state,
the valued reference of
Theorem~\ref{val:whole-family}
is realized by a finite base
alteration and a projective
birational source modification
which is good on an open
containing the entire geometric
closed fibre at the selected
coarse centre.  All prescribed
stable marks and the original
chain are retained. If an invariant old good region $G$
containing the generic fibre is specified and the target
ideals to be principalized are monomial on its valued
pullback, the whole $G$ is protected. In particular this
applies when those target ideals are already invertible
there; other finite marks need only be transported.
\end{theorem}

\begin{proof}
In the protected case use the compatible protection clause
of Theorem~\ref{val:whole-family}, so its defining centre is
monomial on the entire valued pullback of $G$.
Apply Proposition~\ref{tr:exact-reference}.
Keep its actual flat model $Y$
fixed.  Descend the now fixed
valued reference, including its
finite chart cover and gluing
maps, to a finite residue
coefficient algebra.  Choose
one common conductor exponent
$c$ for this finite diagram.
Only then choose $N>\max(2c,1)$.

Let $s:l\to A$ be the chosen
coefficient section on the
finite residue field and let
$d_1,\ldots,d_r$ be the finite
base coefficients in the
diagram.  Adjoin to a later
finite subring of $O$ the
elements
\begin{equation}\label{tr:coefficient-errors}
 \frac{d_i-s(\bar d_i)}{t^N}.
\end{equation}
They belong to $\mathfrak m_A$
because $t$ is a unit in $A$;
their residues are zero, so
they lie in $O$.  For
$\tau=s(\bar t)$ this gives
$\tau=t(1-t^{N-1}r)$.
The factor in parentheses is
a unit of $O$, since $\bar t$
has positive valuation.  Include
its inverse in the finite
diagram.  Thus $(\tau)=(t)$,
and the original boundary
and the chosen conductor
remain the same.

The two coefficient maps now
agree modulo $t^N$.  This gives
one isomorphism of the entire
finite glued diagram modulo
$t^N$.  The actual model
remains flat under the later
ordinary base changes, so
$t$ remains regular.
Lemma~\ref{tr:conductor-lifting}
gives formal comparison maps
from each fixed reference
chart to the corresponding
actual chart.  The finite base
is of finite type over a field
and is a G-ring.  The
G-ring algebraization theorem
\cite[Tag 0ALU, Lemma 88.6.4]{Stacks}
approximates each comparison
by a map into an \'etale
neighbourhood, with the same
reduction modulo $t$.

At a point of the closed
fibre, the comparison on that
fibre is \'etale.  The target
and source are flat over the
same base.  The fibre
flatness criterion
\cite[Tag 00MP]{Stacks}
makes the comparison flat
there; its finite relative
differential module vanishes
by Nakayama.  It is therefore
\'etale on a neighbourhood of
that point.  The reference
charts cover the entire
closed fibre, so these
comparisons give good charts
at every point, on every
geometric branch.  The
finite-toroidal preparation
of Proposition~\ref{tor:finite-preparation}
puts the base boundaries in
one common regular SNC form;
the canonical divisorial
log structures agree on
overlaps.

The resulting good open is
normal.  Normalize the actual
source in its specified
generic fields only at this
stage.  Normalization is an
isomorphism on that open and
thus on the entire selected
fibre.  Exact carriers
transport through this
canonical normalization by
\'etale compatibility.  The
prior full-HS preparation
preserves the whole old good
region.  The resulting
arrows are projective
modifications and finite
base alterations, as claimed.
\end{proof}

The same comparison proof applies to any prescribed finite
collection of good opens on a flat reference from
Proposition~\ref{tr:exact-reference}. In that form its conclusion
is good charts near the retained points of those opens: restrict
the finite chart diagram and its conductor calculation to those
opens. The flat-closure identity retains the entire ordinary
reference, including each selected reference local ring.

The conclusion of Theorem~\ref{tr:whole-fibre} concerns a source
open containing the whole fibre.
The closed-support construction
in Section~\ref{sec:outer}
will produce the required norm
neighbourhood over the base.

\subsection{Actual coordinate maps and their radii}

\begin{lemma}[Integral scaled balls]\label{tr:ring-radius}
Let $C_B$ be a normal local ring on an actual source
model, let $y\subset C_B$ be the dominated local ring
of an incoming good model, and let $\tau$ be its full
relative Taylor ball, fixing the base.  Let $m_1,m_2$
be nonzero vertical monomials and suppose
$h=m_1/m_2\in C_B$.  Assume
\[
 \delta(f)=\tau(f)(h\mathbf U)\in C_B[[\mathbf U]]
 \quad(f\in C_B),\qquad
 \delta(m)/m\in C_B[[\mathbf U]]^\times
\]
for every vertical monomial $m$.  Suppose some
positive-order coefficient of $\delta(f)$ or of
$\delta(m)/m$ is a unit.  Then, for every real
semivaluation $w$ centred on $C_B$ with $|t|_w>0$,
the largest incoming-ball radius contained in the
unit logarithmic ball of $C_B$ is $|h|_w$.
If $W$ is the actual model centre, this is equivalent
to
\begin{equation}\label{tr:radius-certificate}
 \|W\|_{\tau,r,w}\leq |W|_w
 \quad\Longleftrightarrow\quad
 r|m_2|_w\leq|m_1|_w,
 \qquad 0\leq r\leq1.
\end{equation}
\end{lemma}

\begin{proof}
A vertical monomial divides a power of $t$ up to a
unit.  Its value is therefore nonzero at every such
$w$.  Since $h\in C_B$, one has $0<|h|_w\leq1$.
For $r\leq|h|_w$, every coefficient bound for
$\delta$ remains bounded by one after rescaling
by $r/|h|_w$.  The same holds for each logarithmic
expansion.  This proves containment of the ball.

For the reverse inequality, let $e>0$ be the total
degree of a unit coefficient.  It has norm one at
every centred valuation.  In the ordinary case
\[
 |h|_w^e|D_\alpha f|_w=1;
\]
in the logarithmic case replace $D_\alpha f$ by
$D_\alpha(m)/m$.  At $r>|h|_w$ the corresponding
coefficient has norm greater than one.  The ball
cannot be contained in the unit logarithmic ball.

For \eqref{tr:radius-certificate}, write the local
model as a normalization of the chart
$A[W/j]$, localized at its centre.  The bound on
$\tau(W)$ is equivalent to integrality of its
ratios, using the inverse series of $\tau(j)/j$.
For normalization, first use normality of the incoming ring
$A$ to place the normalized Rees chart inside $A[1/j]$.
Writing a normalized element as $a/j^N$ gives a finite bound
for its Taylor series: the incoming series of $a$ is bounded,
and the inverse of $\tau(j)/j$ is bounded. Its monic integral
equation over the Rees chart then forces this finite Gauss
bound to be at most one. Thus integral dependence extends
the bound to normalization; denominators with unit constant
coefficient extend it to the local ring.  In the
other direction $j$ is vertical, and the ring
bound together with its logarithmic bound
recovers the inequality for every generator of
$W$.  This proves the equivalence.
\end{proof}

\begin{lemma}[Vertical logarithmic linearization]
\label{tr:vertical-linearization}
Let $R$ be a normal Noetherian domain and let
$\tau:R\to R[[\mathbf U]]$ have identity constant
term and fix $t\ne0$.  If $m,q\in R$ satisfy
$mq=t^a$, then
\[
 \tau(m)/m,\quad\tau(q)/q\in R[[\mathbf U]]^\times.
\]
\end{lemma}

\begin{proof}
At a height-one prime not containing $t$, both
$m$ and $q$ are units.  At a height-one prime
containing $t$, use its DVR valuation and, for
$0<r<1$, the bounded Gauss norm.  The coefficients
of $\tau(m)$ and $\tau(q)$ are integral there.
Their constant coefficients give lower bounds
$|m|$ and $|q|$ for their Gauss norms, while
\[
 \tau(m)\tau(q)=t^a
\]
and multiplicativity force both lower bounds to
be equalities.  Letting $r$ tend to one shows
that every coefficient of $\tau(m)/m$ and
$\tau(q)/q$ is integral in this DVR.  Intersect
all height-one DVRs to recover $R$.  Both
constant coefficients are one, giving units.
\end{proof}

For valued normal chart rings the same conclusion
holds with their height-one intersection
description \cite[Proposition 2.3]{GublerSoto2015}:
horizontal local rings are DVRs,
and vertical generic local rings are rank-one
valuation rings.  Equivalently, ground values
approaching the value of $m$ from below show
that each coefficient of $\tau(m)$ has value at
least that of $m$.  The finite normal-model
intersection recovers the same coefficient
membership.

\begin{proposition}[Lifting the prescribed rational maps]
\label{tr:graph-carrier}
Fix an ordinary flat finite-base model $Y$
and its valued reference, together with
finitely many scaled coordinate axes on the
reference.  Suppose each axis is the
restriction of a specified rational axis on
an incoming finite-base chart $\Xi$, and
$Y\to\Xi$ is an isomorphism on $D(t)$.
If the reference axis has a two-sided
\'etale carrier on its selected normal local
ring, then, after a later base stage, the
same prescribed rational axis has a
two-sided \'etale carrier near the retained
finite-base identity section.  Its
coefficients, cap, and inverse are unchanged.
\end{proposition}

\begin{proof}
Pull the source projection of the old axis
carrier back to $Y$.  This gives an actual
source-étale algebra $D$ over $Y[\mathbf U]$.
Its other projection to $\Xi[\mathbf U]$ is
the prescribed old map.  The target morphism
$Y[\mathbf U]\to\Xi[\mathbf U]$ is an open
immersion on $D(t)$, hence its completed
naive cotangent complex has a conductor
$t^c$.  Freeze this model and this exponent.

Include the finite reference carrier, its
source and target factorizations through
$\Xi$, the inverse, and the identity section
in the coefficient comparison of
\eqref{tr:coefficient-errors}.  Choose one
$N>2c$, also large enough for the independent
geometric comparison conductor.  The result
is an approximate factorization of the
\emph{original} target map through $Y$
modulo $t^N$, as a $\Xi[\mathbf U]$-map.
The pulled-back source remains $t$-torsion
free.  Lemma~\ref{tr:conductor-lifting}
gives an exact formal factorization over
$\Xi[\mathbf U]$.

Every affine coordinate of $Y$ is a fixed
rational function $a/b$ in the old generic
field.  If $\varphi$ is this formal
factorization and $t_{\rm ax}$ the fixed
target map, its $\Xi$-linearity gives
\begin{equation}\label{tr:prescribed-map-equation}
 t_{\rm ax}(b)\varphi(a/b)=t_{\rm ax}(a).
\end{equation}
At a retained point over $t=0$, the
Noetherian local source has faithfully
flat $t$-adic completion.  Principal-ideal
membership in
\eqref{tr:prescribed-map-equation} descends
to that source.  On each selected generic
carrier component $t_{\rm ax}(b)$ is a
nonzerodivisor, since the original rational
axis is a field embedding.  Thus the
resulting element is exactly the
prescribed quotient
$t_{\rm ax}(a)/t_{\rm ax}(b)$.
Finitely many coordinates give an actual
rational target map on a common
neighbourhood.  It already exists on
$D(t)$; together these neighbourhoods
contain the retained identity section.

Modulo $t$ this target map is the
reference \'etale map.  The flatness
criterion and the finite differential
module argument from
Theorem~\ref{tr:whole-fibre} make it
\'etale near that fibre.  Carry out the
same construction for the inverse.
The inverse and section identities
hold in the generic rational fields,
and hence on the actual integral
carriers.  These are the original
axis and inverse.  Their formal
expansions agree coefficientwise,
so the cap and all chosen scales
are retained.

After this algebraization, canonical
normalization and the common
base-only toroidal preparation
transport the now actual \'etale
correspondences.  The fixed conductor
has been used only for the fixed
ordinary target.  Subsequent
monomial refinements preserve the
action by its integral logarithmic
expansions.
\end{proof}

\begin{lemma}[Visibility under a change of log coordinates]
\label{tr:visibility}
Let an integral base-fixing formal map on
a normal local ring preserve its vertical
log structure.  Whether it has a visible
coefficient on the residue ring or on
the vertical characteristic group is
independent of the representatives of
the log generators.  A visible
coefficient on the retained valued
chart gives a visible coefficient on
the finite-base chart, in a finite
positive degree.
\end{lemma}

\begin{proof}
If there is no ordinary visible
coefficient, every positive
coefficient of $\tau(f)$ belongs
to the maximal ideal, for every
$f$ in the local ring.  For a unit
$u$ this also holds for
$\tau(u)/u$.  Replacing a log
representative $m$ by $um$ leaves
the nonconstant reduction of
$\tau(m)/m$ unchanged.  A fixed
base monomial contributes the
constant series one.

Under integral saturated log base
change, the new vertical
characteristic group is generated
by the old one and fixed base
characters, with positive powers
allowed in representatives.
In a residue-field power series
domain a series $a$ with
$a(0)=1$ and $a^n=1$ equals one:
write $n=p^eq$ with $(q,p)=1$,
use Frobenius injectivity, and
then compare the first nonzero
coefficient for the $q$th power.
Thus invisibility on the old
finite generators would imply
invisibility on all new log
generators.  Formal \'etale
uniqueness gives the same
conclusion on their \'etale
algebra generators.  This
contradicts the valued visible
witness.  Hence one of the
finite-base generators has
a positive coefficient outside
the maximal ideal.  It is a
unit because the comparison
map of retained centres is
local.
\end{proof}

\subsection{A finite-base radius model}

The finite homogeneous cell construction
in Proposition~\ref{cube:finite-cells} supplies
actual relative toric and smooth charts
over the finite base.  Their
multiplicative axes have weight zero;
an additive coordinate $g\mu^e$ has
weight $e$. The homogeneous coefficient identities extend to the
actual \'etale charts by formal uniqueness. Complete transport of
the maps is given in
Paragraph~\ref{cube:homogeneous-torus-correction}.

\begin{theorem}[Finite-base cubical radius construction]
\label{tr:finite-p8}
For a fixed finite family of incoming
good models, a compact positive
radius box, and one whole
stable-ideal value class, there
is a finite stable cubical model
which is good and principalizes
the prescribed marks on every
required lifted point.  At each
selected centre it dominates the
incoming centre, and its ball
radius is a ratio of vertical
monomials, possibly after one
fixed positive integral power.
The radius identity holds for
every semivaluation centred
there and every $r\in[0,1]$.
\end{theorem}

\begin{proof}
First inspect the entire compact radius box. If an incoming
Gauss point at any tuple is full-unit-ball invariant, or an old
non-torus radius is a unit at any required state, copy such a
tuple and use the common invariant reference of
Lemma~\ref{val:simultaneous-invariant-radius} with
Paragraph~\ref{val:invariant-cube-uniformity}. Its product with
the original-variable annuli supplies the simultaneous HS
construction for the whole box. Transfer that one finite
diagram as described below.

Only if no such point exists anywhere in the box invoke
Proposition~\ref{cube:finite-cells}(iv). Its uniform $m<1$
and finite net apply to this entire compact noninvariant box.
Copy the old
radius variables, fixing their
radii at a cell's chosen tuple.
Apply Proposition~\ref{val:original-state-directions}
after realizing the complete coefficient state over $V$.
Use all actual relative axes, the prescribed mark $J_0$,
and the finitely many homogeneous coefficient ideals $J_e$.
It supplies a good local ring $C$ at the original copied
state, with integral scaled axes and the designated visible
coefficients. All these marks are principal in $C$.
This particular returned ring, with its finite stable admissible
realization, is the valued reference at the original copied state.
It is good on a finite neighbourhood of that centre.

Before transfer, form the
normalized product blowup of
the copied incoming centres,
$J_0$, and the $J_e$.  Its
base change to $\Spec C$ is
the identity: each factor is
invertible there, and $C$ is
normal.  Thus the selected
local ring remains exactly
$C$. Apply Proposition~\ref{tr:exact-reference} to this
particular reference relative to the fixed product, followed
by its local good-chart comparison just proved. For this
application the protected open can be $D(t)$, where the
centres are units. Throughout this comparison the retained
reference local ring is $C$. The resulting
finite-base model has actual
maps to every incoming model
and makes all these marks
invertible.

The original axes have
carriers on $C$.  Pull their
source projections to $C$;
Lemma~\ref{val:section-denominator},
applied to the actual rational
coordinate functions and then
to the inverse, gives a
two-sided carrier on a whole
section neighbourhood.
Proposition~\ref{tr:graph-carrier}
now algebraizes these same
rational axes on the fixed
finite-base model.  Lemmas
\ref{tr:vertical-linearization}
and~\ref{tr:visibility}
give logarithmic integrality
and a finite positive-degree
unit witness at its retained
local ring $C_B$.

The centre is admissible for
the original base boundary.
Indeed, if $p_0$ generates
its pulled-back boundary,
the old copied variables
$v_a$ satisfy $p_0/v_a\in C$.
For the new Gauss variables
$u_b$, include
$p_0^{N_b}/u_b$ with
$|p_0|^{N_b}<|u_b|$.  Then
\[
 p_0^{1+\#a+\sum_bN_b}
 =\left(\prod_a\frac{p_0}{v_a}
          \prod_b\frac{p_0^{N_b}}{u_b}\right)
      p_0\prod_av_a\prod_bu_b.
\]
The theta centre contains a
power of the last product,
and therefore a power of
$p_0$, which is associated
to the original $t$.

Adjoin the independent
original-radius variables
$\mu$.  On each old cell
$\gamma$, homogeneous
transport gives the actual
scale for its axis $l$:
\begin{equation}\label{tr:transported-scales}
 \rho_{\gamma l}
 =u_{\ell(\gamma,l)}
   \mu^{e_{\gamma l}}
   v^{-e_{\gamma l}}.
\end{equation}
The actual maps and their unit witnesses are transported by
the torus correction in
Paragraph~\ref{cube:homogeneous-torus-correction}.
These are ratios of vertical
monomials.  The remaining
variable-torus directions
have scale one.  Order the
finite set $\{1,\rho_{\gamma l}\}$
by a monomial blowup: clear
one common monomial
denominator and use the
product of all pairwise
two-generator sums.  On
each resulting local chart,
every pair is comparable
by actual divisibility.

Fix an incoming chart $\gamma$. At a selected point choose
$h_\gamma$ with minimum norm among $1$ and the scales of this
chart's own axes. Write $h=h_\gamma$ in the following calculation;
then $|h|\leq1$. The ordering is common to all charts, but each
$\gamma$ has its own minimum and its own visible witness.
If initially only $h^{-1}$
is regular, it has norm
one and is a centre unit,
so $h$ is also regular.
The same argument gives
$h/\rho_{\gamma l}\in C_B$
for every $l$.  Each axis
therefore remains integral
after scaling by $h$.
While composing the axes,
the scale $h$ may move;
the factors $\tau(h)/h$
and their inverses have
integral coefficients by
logarithmic linearization.
They absorb every change
of scale in the formal
composition.  Thus the
full product ball at
scale $h$ is integral.
The finite cell inequalities
choose a visible old axis
attaining the minimum;
setting the other
parameters to zero
retains its unit witness.
Lemma~\ref{tr:ring-radius}
proves the radius identity
on the entire centre tube.

The combined centre is
one finite product: the
theta centre, the incoming
model times its finite
homogeneous coefficient
correction, and the
ordering ideal.  The
principal $J_e$ make the
second factor monomial on
the theta pullback.
Consequently this product
is a log refinement,
is good for every required
radius tuple, and dominates
both the theta centre and
the incoming centre.

In the simultaneous-invariant branch use the single common
valued reference of Lemma~\ref{val:simultaneous-invariant-radius}.
Use its common product with the original variable annuli as in
Paragraph~\ref{val:invariant-cube-uniformity}, so that its one
finite HS construction works for all radius tuples. Retain its
notation $W_1$, its defining ideal $I_1$ on the original
frame, and the final log refinement $W$. The cumulative coefficient
ideals $C_{\gamma,d}$ are computed on the incoming good model
$\Xi_\gamma$, for the pulled-back ideal $I_1$. Choose their finite
order bounds on $\Xi_\gamma$ before descent. Retain the finite exact identities
\[
 D_{\gamma,d}\OO_{\Xi_\gamma}
   =C_{\gamma,d}(I_\gamma\OO_{\Xi_\gamma})^{e_{\gamma,d}}.
\]
On $W_1$, the pullbacks $B_{\gamma,d}$ are the quotients of
these numerator ideals by the displayed principal exceptional
powers. The full HS envelopes and cross sums are formed on
$W_1$, where the selected state is unit-ball invariant. Their
principalization on the one log refinement $W$ gives actual
ideal equalities $B_{\gamma,d}\OO_W=(a_{\gamma,d})$ and an
actual divisibility ordering of the finite ratios.

Descend this entire finite diagram with the same exact-reference
construction: the actual maps to every incoming model, the finite
coefficient bounds, numerator ideals, exceptional powers,
principal generators and unit quotients, and the final log-refinement
charts. All are finite algebraic data. At a later base stage their
identities hold on the retained finite-base neighbourhoods.
For one common positive multiple $L$ of the relevant degrees, the
finite Taylor formula therefore gives, for every centred state $v$,
\[
 \|I_1\|_{\gamma,r,v}\leq|I_1|_v
 \quad\Longleftrightarrow\quad
 r^L|m_{\gamma,2}|_v\leq|m_{\gamma,1}|_v
       \qquad(0\leq r\leq1),
\]
where $m_{\gamma,1},m_{\gamma,2}$ are the descended vertical
monomials selected by those cross sums. The actual unit-ball
identities for the log refinement $W\to W_1$ identify this with
the radius of the final model relative to each incoming
$\Xi_\gamma$. These universal identities on the centre tube follow
from the finite coefficient ideals and the same retained reference.

All constructions retain
the original stable
chain and the variable
tori.  Points of the
same stable-ideal value
class have the same
chain-Gauss point, and
adjoining Gauss variables
commutes with its
construction.  The full
relative Taylor
substitutions between
the dominated chart
balls transport the
good, principal, and
radius conclusions to
every lifted point of
the class.  This passage
is made after the
universal ring
certificate, so the
radius quantifier
remains the one in
\eqref{tr:radius-certificate}.
\end{proof}
\section{Closed supports over a complete base state}\label{sec:outer}

We work over an algebraically closed field $k$ of characteristic $p$.
The base in this section is an integral variety $B$ equipped with a
nonzero regular function $\pi$. The source is a separated finite-type
normal $B$-scheme, with a fixed smooth generic open over $D(\pi)$.
All source modifications and normalizations use the prescribed main
function field. The finite presentation chains are $B$-linear and
the frames are admissible in Definition~\ref{val:admissible-frame}.
An ideal is called admissible if it contains a power of $\pi$.
The term good means integral, saturated and logarithmically smooth,
with the recorded relative charts and boundary. An inherited good open
is pulled back with these data.

For $b\geq0$, let $\mathcal P(b)$ denote the following assertion for
all such frames with $\dim B\leq b$. Given an invariant good open
$G\subset X$ containing $X_{D(\pi)}$ and an admissible stable ideal
$J$ invertible on $G$, there are a projective alteration of $B$ and a
stable projective modification of the prescribed main pullback of $X$
which is good everywhere, makes $J$ invertible, and is a monomial
modification on the entire inherited $G$. The final modification is
represented by one finite admissible stable ideal. The construction
and the meaning of stability allow zero radii in the old chain.

The result of this section is local in the space of complete base
states, although its preservation assertion concerns all of $G$.
The topological definitions and compactness statements used here are
given in \S\ref{sec:cube}. The order of the argument is
\[
 \{\mathcal P(c):c<b\}
 \ \Longrightarrow\ \mathcal L_b(v)\quad\text{for every }v,
 \qquad
 \mathcal L_b\ \Longrightarrow\ \mathcal P(b).
\]
The second implication will be proved in
Theorem~\ref{cube:principal-protected}.

\subsection{The lower-dimensional trace}

Let $v$ be a complete base state and $z$ its centre on a finite base
model. Write $Z=\overline{\{z\}}_{\mathrm{red}}$. Since
$|\pi(v)|=e^{-1}<1$, we have $Z\subset V(\pi)$ and
\begin{equation}\label{out:dimension}
 \dim Z<\dim B.
\end{equation}
The support of the seminorm can be a different point of $B$. In
particular, the fibre at $z$ and the smooth fibre at the support have
different roles.

\begin{lemma}[Face traces]\label{out:face-trace}
Suppose an inherited good chart has characteristic map
$P=\NN^a\to Q$, integral and saturated, with free relative group.
Let $F\subset Q$ be a face and let $E=P\cap F$. Then
\[
 F^{\mathrm{gp}}\cap P^{\mathrm{gp}}=E^{\mathrm{gp}},
 \qquad E\longrightarrow F
 \text{ is integral and saturated}.
\]
The selected trace, after removing the vanishing base characters, has
the chart
\begin{equation}\label{out:trace-ring}
 \OO_Z\otimes_{\ZZ[E]}\ZZ[F]
\end{equation}
with the original smooth coordinates and \emph{the original} \'etale
factor. Its relative group is free. Full relative Hasse--Schmidt
stability on the ambient chart induces full relative
Hasse--Schmidt stability on this trace.
\end{lemma}

\begin{proof}
For the group intersection, write an equality between two differences
of elements of $P$ and of $F$ as
$p_1+q_2=p_2+q_1$, with $q_1,q_2\in F$.
The integral refinement property for $P\to Q$ expresses the equality
through common summands. The face property forces the summands from
$P$ which occur on the $F$-side to lie in $E$. Subtracting gives an
element of $E^{\mathrm{gp}}$. The reverse inclusion is immediate.
The same refinement, with all terms in $F$, proves integrality of
$E\to F$.

Write $P=E\oplus\NN^{a'}$. For a saturated monoid $E'$ over $E$,
apply saturation of $P\to Q$ after replacing $P$ by
$E'\oplus\NN^{a'}$. The face of the resulting saturated pushout
corresponding to $F$ is $F\oplus_E E'$, so this monoid is saturated.
This proves the assertion about $E\to F$. The group-intersection
identity embeds $F^{\mathrm{gp}}/E^{\mathrm{gp}}$ in the original
free relative group, so it is free. Quotienting by the vanished
characters gives \eqref{out:trace-ring}; smooth factors and \'etale
maps commute with this operation.

It remains to check all Taylor coefficients. Let
$M_T=F^{\mathrm{gp}}/E^{\mathrm{gp}}$ and
$M=Q^{\mathrm{gp}}/P^{\mathrm{gp}}$. In Smith bases, the injection
$M_T\hookrightarrow M$ induces substitutions
\[
 S_i\longmapsto(1+U_i)^{m_i}-1.
\]
Write $m_i=p^{e_i}a_i$ with $p\nmid a_i$. The substitution
$U_i\mapsto(1+U_i)^{a_i}-1$ is an invertible formal substitution,
and the remaining map is $S_i\mapsto U_i^{p^{e_i}}$.
Distinct monomials in the $S_i$ have distinct images under the latter
map. Therefore, for every ideal $A$, membership of all coefficients
in $A$ is reflected by these substitutions. Formal automorphisms
preserve that membership test. The smooth additive parameters are
unchanged. Equality on the monoid algebra extends to the actual
\'etale chart by uniqueness of lifting modulo each power of the
parameter ideal. This proves the full Hasse--Schmidt assertion.
\end{proof}

After the lower base and its finitely many nonzero boundary characters
are prepared, the trace of Lemma~\ref{out:face-trace} is normal.
Its selected dominating branches are open and closed locally in the
normal trace. We always retain these branches and their actual
presentation maps.

\begin{lemma}[Preparation of lower marks]\label{out:lower-marks}
Assume $\mathcal P(c)$ for $c< b$. Let $Y\to Z$ be a selected
integral stratum closure on an open where all deeper selected strata
have been removed. Suppose $\dim Z<b$, and let $T\subset Y$
be its inherited normal good trace. Retain finitely many coefficient
and complementary-carrier ideals, the normalization conductor, and
the Fitting ideals of the relevant conormal maps. These marks admit
a projective lower-base alteration and one ordinary blowup
\[
 R=\Bl_{\mathfrak a}(Y)
\]
such that $R$ is normal and good, every nonzero mark is invertible,
and $\mathfrak a$ is monomial on $T$. The centre is the unit ideal
on the entire generic fibre of $Y/Z$.
\end{lemma}

\begin{proof}
We first verify the hypotheses needed to prepare the marks. For a
fractional invertible carrier $L=(l)$, write its linearization as
$\tau(l)=l u(\mathbf U)$, where $u$ is a formal unit. If a finite
ideal $E\subset L$ is full-Hasse--Schmidt stable, then
$K=EL^{-1}$ is stable: divide the coefficientwise equality by $l$
and multiply by $u^{-1}$. Lemma~\ref{out:face-trace} gives the
corresponding full stability on the trace. This applies to the
complementary carriers as well. The conormal maps are equivariant
maps between their actual finitely presented carrier modules. Their
Fitting ideals are therefore stable, since Fitting ideals commute
with the two base changes. The conductor is the unit ideal on the
normal trace; its chain stability follows from the two \'etale
normalization maps.

By the specified removal of deeper strata, the entire generic fibre
of $Y/Z$ is the smooth open stratum. Each of the nonzero marks is a
unit there. Choose finitely many affine charts. On each chart, the
quotient by a mark becomes zero after tensoring with $K(Z)$.
Clearing denominators for its finite generators gives a nonzero
element of the lower base annihilating the quotient. A finite product
gives one $h\ne0$ with a power contained in every mark. We include
also the finite inverse witnesses for every retained lower boundary
function. Hence all centres and marked boundary functions are units
over the entire generic fibre.

Apply Theorem~\ref{hs:preparation} to these marks on $T$. After a
lower-base modification they are monomial there. Normalize the
blowup of their product. Each factor becomes invertible: if
$I_1\cdots I_s=(a)$ in a domain, then
$a^{-1}\prod_{j\ne i}I_j$ is the fractional inverse of $I_i$.
On $T$ this is a monomial modification. Proposition~\ref{tor:finite-preparation}
retains its integral saturated good structure. Now apply
$\mathcal P(\dim Z)$ with marked ideal $1$, protecting this entire
prepared trace. All the individual marks remain invertible under
pullback, and every operation is the identity over $D(h)$.

We explain the ordinary centre on the possibly nonnormal $Y$.
Let $\nu:\overline Y\to Y$ be its finite normalization, with
conductor $\mathfrak c$. Represent the resulting normal modification
by a normalized blowup of an ideal $\mathfrak d$ on $\overline Y$.
A sufficiently divisible Veronese of its finite normalized Rees
algebra is generated in degree one. For its degree-one ideal
$\mathfrak d_N$, we consequently have
$R=\Bl_{\mathfrak d_N}(\overline Y)$ as an ordinary blowup.
The conductor was included among the marks and is invertible on
$R$. Put
\begin{equation}\label{out:ordinary-centre}
 \mathfrak a=\mathfrak c\mathfrak d_N\subset\OO_Y.
\end{equation}
This is also an $\OO_{\overline Y}$-ideal. On a nonempty standard
chart with denominator $g\in\mathfrak a$, every
$u\in\OO_{\overline Y}$ belongs to $\OO_Y[\mathfrak a/g]$,
because $ug\in\mathfrak a$. Thus $\Bl_{\mathfrak a}Y$ factors
through $\overline Y$. There the product
$\mathfrak c\mathfrak d_N$ is invertible, so both factors are
invertible. The blowup universal properties give maps in both
directions between this scheme and $R$. They are inverse on a dense
open and hence everywhere. This proves the asserted ordinary
equality. On $T$ the conductor is $1$, and all other factors are
monomial, so the same holds for $\mathfrak a$.
\end{proof}

\begin{lemma}[Transport of an ordinary centre]\label{out:ordinary-transport}
Let $Y_2\to Y_1$ be a finite birational morphism of integral schemes
and suppose $R=\Bl_{\mathfrak a}Y_1$ is normal. Then
\[
 R=\Bl_{\mathfrak a\OO_{Y_2}}Y_2.
\]
\end{lemma}

\begin{proof}
The morphism from the normal $R$ to $Y_1$ factors through $Y_2$,
since every element of $\OO_{Y_2}$ is integral over
$\OO_{Y_1}$ in their common function field. Its pullback of
$\mathfrak a\OO_{Y_2}$ is invertible, giving a map from $R$ to
the displayed blowup. The latter has a map to $R$ by the original
blowup property. Both composites are the generic identity. The
schemes are integral and the targets separated, so the composites
are the identity everywhere.
\end{proof}

Lower-base operations can be realized in the ambient base. A blowup
of a nonzero ideal $J$ on $Z$ is lifted by the ambient centre
$I_Z+\widetilde J$. Its strict transform of $Z$ is exactly
$\Bl_J Z$: on the $j$-chart the extra elements $q/j$, $q\in I_Z$,
are set to zero. This centre is a unit at the generic point of $Z$.
For a finite extension of $K(Z)$, prepare the ambient local ring at
that point regularly and lift a monic irreducible polynomial. A
factorization over its fraction field would have integral
coefficients, since the local ring is normal, and would reduce to
a factorization of the residue polynomial. The selected local
extension is a domain with maximal ideal generated by the old
regular parameters and the same dimension, so is regular.
Iterating simple extensions realizes any finite residue extension.
Thus the selected closure changes only by the prescribed field
extension followed by finite birational maps. Lemma~\ref{out:ordinary-transport}
applies after the extension has been made on both sides.

\subsection{A weighted insertion along the whole lower model}

We give the local calculation in a Noetherian domain $A_0$ containing
the current normal coefficient ring $R_B$. Set $K_B=\Frac(R_B)$,
$F_X=\Frac(A_0)$, and $n=\trdeg_{K_B}F_X$. Let $I\subset A_0$
define the integral selected closure $Y$, and let $Q\subset R_B$
define its base image. Thus $QA_0\subset I$.

The finite normal-carrier construction on the original good
stratum supplies integral representatives $E_i\subset I$ in
invertible fractional carriers, their needed complementary
representatives, and the actual coefficient and relation ideals.
To obtain these finite representatives, extend the finitely many
logarithmic normal generators in their fixed fractional carriers,
take the actual chain-stable hull inside each carrier, and retain
the finitely many coefficient generators. On the inherited good
open take the full relative Hasse--Schmidt hull. The multiplicative
linearizations keep it inside the carrier. Complementary carriers
are obtained from the identities $ll^c=\pi^N$ after clearing the
finite generic denominators. A complement which is a unit on the
selected stratum belongs to the unit-relation list. Include the
entire ideal $QA_0$ as one further $E_i$. It is fixed by the
relative action; it adds no relative character.

Put $E=\sum_i E_i$. The complete normal generators, together with
$QA_0$, generate $I/I^2$ on the original good open stratum. A
finite conormal cokernel is consequently killed by a power of an
invertible separator $\phi$. After increasing that power,
\begin{equation}\label{out:conormal-bound}
 \phi^a I\subset E+I^2.
\end{equation}
These are finite modules and actual ideal inclusions.

Let $R=\Bl_{\mathfrak a}Y$ be the model from
Lemma~\ref{out:lower-marks}, and let $H\subset A_0$ be the full
inverse image of $\mathfrak a$. Thus $I\subset H$. Multiplication
of $\mathfrak a$ by an invertible power of $\phi$ leaves its
ordinary blowup unchanged. We make this multiplication before
fixing the weights, so that $H\subset(\phi)+I$.

\begin{lemma}[The weighted quotient]\label{out:weighted-quotient}
For sufficiently large integers $v,w_i,K$ with
$K\geq w_i>v$, the blowup of
\begin{equation}\label{out:weighted-ideal}
 W=H\left(\sum_i E_iH^{K-w_i}+IH^{K-v}+H^K\right)
\end{equation}
contains the whole strict transform $R$. On its standard chart
with denominator $j^{K+1}$, where $j$ is an $H$-generator whose
image $\bar j$ in $A_0/I$ is nonzero, its ring is
\begin{equation}\label{out:weighted-chart}
 A=A_0[H/j,E_i/j^{w_i},I/j^v].
\end{equation}
If $M=\sum_i(E_i/j^{w_i})A$, then, on a neighbourhood of every
point of $R$ in this chart,
\begin{equation}\label{out:exact-quotient}
 A/M=(A_0/I)[\mathfrak a/\bar j].
\end{equation}
\end{lemma}

\begin{proof}
Each generator on the right of \eqref{out:weighted-chart} is the
ratio of an element of $W$ to $j^{K+1}$. Conversely, divide each
summand of \eqref{out:weighted-ideal} by this power; its ratios
are products of the displayed generators. This proves the ring
equality in $F_X$. The image of $W$ on $Y$ is
$\mathfrak a^{K+1}$, so these pure-power charts cover its entire
ordinary blowup. Charts with zero residue denominator miss that
strict transform.

Write $C_0=A_0[H/j]$ and
$B_j=(A_0/I)[\mathfrak a/\bar j]$. The kernel of $C_0\to B_j$
has finitely many generators $f_\ell/j^{N_\ell}$ with
$f_\ell\in I$. Fix these denominators, on all the finitely many
charts, before choosing $v$. If $v\geq N_\ell$ for each $\ell$,
they belong to $L=(I/j^v)A$. Reduction in
$(A_0/I)[1/\bar j]$ defines $A\to B_j$ and kills $L+M$.
Modulo $L+M$ only $C_0$ remains, and its kernel has already been
killed. Therefore $A/(L+M)=B_j$ exactly.

From $H\subset(\phi)+I$ and \eqref{out:conormal-bound} we obtain
$j^aI\subset E+I^2$. Choose $v\geq a$ and $w_i\geq v+a$.
Dividing this actual inclusion by $j^{v+a}$ gives
\[
 L\subset M+j^{v-a}L^2\subset M+L^2.
\]
At every point of $R$, the ideal $L$ lies in the maximal ideal.
The finite module $(L+M)/M$ satisfies
$(L+M)/M=L((L+M)/M)$. Nakayama's lemma makes it zero at every
such point. Its vanishing locus is open, proving
\eqref{out:exact-quotient} on a neighbourhood of the whole $R$.
\end{proof}

We next lift the exact monomial relations. Every chosen lower boundary
function is a unit on the entire generic lower fibre. The finite
inverse witnesses used in Lemma~\ref{out:lower-marks} give a
common lower-base bound $h$. Lift it by the admissible base ideal
$(\widetilde h,\pi^N)$ and include its Cartier image in $\phi$.
It remains a unit at the fixed coarse fibre. Powers of this new
$\phi$ are cofinal for all the finite lower monomial denominators.

Choose local monoid generators $v_1,\ldots,v_s$ on $R$. After
multiplying $\mathfrak a$ by a further Cartier power of $\phi$,
each retained denominator has an expression
\begin{equation}\label{out:positive-denominator}
 \bar j=\bar u\prod_{i=1}^s\bar v_i^{a_i},\qquad a_i>0.
\end{equation}
Lift the finite coefficients and relations once, retaining all
their denominators. Increase $v$ beyond their fixed denominator
bounds. The error in \eqref{out:positive-denominator} is then
$j\ell$ with $\ell\in L$. Hence
\begin{equation}\label{out:corrected-denominator}
 j(1-\ell)=u\prod_i v_i^{a_i}.
\end{equation}
The factor $1-\ell$ is a unit near $R$. Once this equality is
fixed, every other finite monomial denominator divides a power
of $j$, by comparison of the nonnegative exponents in the chosen
free presentation. The remaining finite relation errors can
therefore be divided; their quotients lie in $L$ after increasing
the weights. This ordering proves each division using an already
established equality.

For example, if a coefficient carrier satisfies
$K_i\OO_R=(v^\beta)$, write each of its finitely many generators
as $\bar k_{i\ell}=\bar b_{i\ell}\bar v^\beta$ on $R$.
At each point one $\bar b_{i\ell}$ is a unit. Include the errors
$k_{i\ell}-b_{i\ell}v^\beta$ in the finite relation list.
Equation~\eqref{out:corrected-denominator} permits division by
$v^\beta$, with quotient in $L$. Thus near that point
$K_i=(v^\beta)$ as an actual ideal in the ambient chart, and
the unit coefficient remains a unit. This establishes the
carrier equalities used below.

\begin{lemma}[The relative chart along $R$]\label{out:relative-chart}
The weights in Lemma~\ref{out:weighted-quotient} can be chosen
so that, after a further base alteration and the normal main
pullback, every point above $R$ is good. The operations are
monomial on the entire inherited good open and are the identity
on the fixed coarse fibre.
\end{lemma}

\begin{proof}
Let $r$ be the rank of the relative normal-character group and
$r_0$ the rank of the relative character group of the lower
chart. Base functions remain coefficients. Integral splitting
of the free relative group, together with the exact relations
just proved, gives characters in $F_X^*/K_B^*$ and an algebra
\begin{equation}\label{out:target}
 D_0=R_B[c_i\chi^{m_i}]
       \subset K_B[M_0],\qquad \rk M_0\leq r+r_0,
\end{equation}
and an evaluation homomorphism $D_0\to A$.
The chosen representatives of the characters are the actual
Laurent words in the lifted normal and lower generators. Their
relations hold in $F_X^*/A^*$; the integral splitting absorbs the
resulting unit homomorphism. Thus the homomorphism is defined
on the indicated subalgebra of the group algebra, with all base
relations retained.

We check the generic Laurent algebra. For a normal carrier and
its complement, their scaled product is
\[
 \pi^N v^{\beta_i+\beta_i^c-a(w_i+w_i^c)}.
\]
Choose the weights so that
$a(w_i+w_i^c)\geq\beta_i+\beta_i^c$ coordinatewise.
Multiplication by the remaining nonnegative monomial makes
this product $\pi^N$. Hence both characters become invertible
over $K_B$. The scaled $\pi$ generator and
\eqref{out:corrected-denominator} similarly invert every lower
$v_i$. All inequalities are finite, and can be satisfied after
the finite kernel and relation lists have been fixed.
Consequently $(D_0)_{K_B}=K_B[M_0]$.

Let $J_0$ be generated by $M$ and the nonunit characters of the
chosen lower face. By \eqref{out:exact-quotient}, the quotient
$A/J_0$ is exactly the lower origin stratum. It is smooth over
the lower base stratum of relative dimension
$d=n-r-r_0$. Choose $d$ relative \'etale coordinates on it and
lift them to $y_1,\ldots,y_d\in A$.
Each generator of $J_0$ is an image from $D_0$ multiplied by a
unit. Its relative differential therefore vanishes modulo
$J_0$. The conormal sequence gives
\[
 \Omega_{A/D_0[y_1,\ldots,y_d]}\otimes_A A/J_0=0.
\]
This is a finite module, and Nakayama makes it zero on a
neighbourhood of every point of $R$. The morphism is therefore
unramified on that neighbourhood. Its generic point belongs
to the neighbourhood because $A$ is a domain. A finite-type
unramified morphism is quasi-finite, so $F_X$ is finite
separable over the fraction field of the image of
$D_0[y_1,\ldots,y_d]$. It follows that
\[
 n\leq\rk M_0+d\leq r+r_0+n-r-r_0=n.
\]
Equality proves that the evaluation of the Laurent-polynomial
algebra over $K_B$ has zero kernel: a nonzero prime kernel
would lower its transcendence degree. Since $D_0$ is a
subalgebra of $K_B[M_0]$, torsion-freeness over $R_B$ proves
injectivity before inverting the base.

We now prepare the ambient base and the finitely many numerator
and denominator divisors of the $c_i$. Take $M_0$ to be the
actual lattice generated by the $m_i$; this changes neither the
algebra nor the preceding rank bound. Lemma~\ref{tor:monomial-entrance}
identifies the normalization of $D_0$ as an already log-smooth
monomial target in its existing field, with free relative group
$M_0$. Its generic algebra is the $K_B[M_0]$ just proved.
Proposition~\ref{tor:finite-preparation} therefore applies to
this finite chart diagram. Its normalized main target is integral,
saturated and log smooth over the prepared base, with the same
relative lattice.

All intervening base changes are
ordinary pullbacks followed by the prescribed normal main
pullback. Before this point the base is kept normal; the
normal-base Lemma~\ref{tor:normal-base} keeps the inherited
integral saturated good open normal under those pullbacks.

To pass through the last normalization, use an actual local
factorization of the unramified morphism: locally it is a
closed immersion into a scheme \'etale over the target
\cite[Tag~0395]{Stacks}. After passing to the normal target,
the selected prime of this \'etale algebra lies over zero and
is minimal. Indeed the algebra is flat and its generic fibre
is zero-dimensional. Normalization commutes with \'etale base
change \cite[Tag~03GV]{Stacks}; normal components are open and
closed. The normalization of each retained component is
therefore \'etale over the normal monomial target. This applies
at every point above $R$.

For preservation, the ideal of the selected closure and the
coefficient-carrier ideals are full relative
Hasse--Schmidt stable on the inherited good open. The former
assertion can be checked at its generic stratum: the stable
coefficient maps vanish in its function field, hence vanish
on the integral closure. The full inverse image $H$ of the
stable lower ideal is then stable. Sums, products and powers
show that \eqref{out:weighted-ideal} is stable there. Theorem~\ref{hs:preparation}
makes it monomial on that entire open. Finally $H$ is a unit
off $Y$, since it contains $I$; on the fixed coarse fibre
inside $Y$ it is a unit because $\mathfrak a$ is a unit on
the entire generic lower fibre. The ideal $W$ contains
$H^{K+1}$. Thus this blowup is the identity on the whole fixed
coarse fibre, as are the normalizations on its good neighbourhood.
\end{proof}

\subsection{Finite insertion and a norm neighbourhood}

\begin{theorem}[One complete base state]\label{out:local-buffer}
Assume $\mathcal P(c)$ for all $c<b$. For every finite frame
over a base of dimension at most $b$, every inherited invariant
good open $G$, and every complete base state $v$, there is a
finite projective base alteration and a finite stable source
modification with the following properties. Its good locus
contains a norm-open neighbourhood of the entire
centred source fibre over $v$. Its centre is monomial on the
entire inherited $G$, over every base state. The generic open
and the prescribed source function field are retained.
\end{theorem}

\begin{proof}
Apply the whole-valuation-ring theorem
(Theorem~\ref{val:whole-family}) and its finite whole-family
transfer to the actual supported base ring $V_v$. Their output
is one finite model with a good open containing the entire
coarse fibre of $v$. The transfer retains all generic branches
of the actual supported fibre and the old chain. Its protected
lift is monomial on the entire $G$. Complete the initial
geometric-branch and global-fan preparations at this stage.
Freeze the finite geometric strata of the coarse fibre as
labels.

Let $W_0$ be the good open just obtained. Blow up its stable bad
ideal and retain the invertible total image $(\phi)$.
The $\phi$-unit locus contains the entire coarse fibre.
We process the frozen labels in decreasing relative
characteristic rank. Before each insertion, prepare the finite
ideals of the previously completed good closed supports on
the current inherited good region, and write $\sigma$ for
their product. Thus $\sigma$ and $\phi$ are monomial there.

Normalize the separator blowup of $\sigma+(\phi)$.
Let $M$ be the $\phi$-denominator chart and let $P$ be the
union of the $\sigma$-generator denominator charts. On $M$,
if $\phi$ is a nonunit, all generators of $\sigma$ are
nonunits, so the image belongs to a previous good closed
support. If $\phi$ is a unit, the blowup is unchanged on its
good unit open. Thus $M$ is good. The retained generic point
of any previous labelled closure has $\phi$ a unit and
$\sigma$ nonunit, and hence is absent from $P$. An open
meeting an integral closure contains its generic point.
Consequently $P$ misses its entire strict closure.

Choose the next selected closure $Y$ \emph{inside this $P$}.
Its entire generic fibre over the current closure $Z$ of the
coarse base centre is the remaining smooth open stratum:
every deeper stratum in that fibre has already been removed
by the separator. All normal-carrier marks and all retained
lower boundary functions are therefore units on that whole
generic fibre. Equation~\eqref{out:dimension} permits
Lemma~\ref{out:lower-marks}. Lift its base operations to the
ambient base. Keep that base normal while the ordinary lower
model $R$ is fixed; Lemma~\ref{out:ordinary-transport} retains
it through the resulting finite birational closures.
Apply Lemmas~\ref{out:weighted-quotient} and
\ref{out:relative-chart}. They make the entire retained closed
support good.

The ideal on $P\cap M$ is full relative Hasse--Schmidt stable.
On the $\phi$-unit portion of $M$ it is the unit ideal.
Glue these prescribed ideals on their union, extend them
coherently to $M$, and take the full relative Hasse--Schmidt
hull there. Hull formation commutes with localization and
does not change an already stable restriction. The final
common base preparation makes the resulting centre monomial
on all inherited good regions and all of $M$. It thus
preserves every earlier good support as well as the original
$G$.

Each source centre used here is a unit on the \emph{entire}
designated coarse fibre, by the last paragraph of
Lemma~\ref{out:relative-chart}. Subsequent base operations
only extend its geometric residue field. The frozen geometric
labels and their incidence relations therefore persist.
The later closure of a processed label lies in the full
inverse image of its previous good closed support. It
remains good. Every remaining label is treated at most once;
there are finitely many of them. The unchanged fixed coarse fibre
retains this same finite label set throughout.

Let $C$ be the final finite union of the good closed supports.
It contains the whole coarse fibre and is vertical. Its
finite stable ideal $I_C$ contains a power of $\pi$.
For a centred normalized semivaluation $w$,
\begin{equation}\label{out:closed-support-tube}
 |I_C(w)|<1\quad\Longleftrightarrow\quad
 \operatorname{centre}(w)\in C.
\end{equation}
Indeed the norm is the maximum of finitely many generator
norms, and each generator belongs to the centre maximal
ideal exactly when its norm is less than one. Thus
$U_C=\{|I_C|<1\}$ is a norm-open set of good centres
containing every centred source state above $v$.

The source tube is compact Hausdorff even for a nonproper
frame, by its finite separated affine cover; see
Lemma~\ref{cube:tubes}. Its projection $q$ to the base tube
is continuous and closed. Therefore
\[
 N_v=L_B\setminus q(L_X\setminus U_C)
\]
is an open neighbourhood of $v$ and $q^{-1}(N_v)\subset U_C$.
The monomial property on $G$ holds on every base state,
because each preparation was on the entire inherited open.
Every operation involved finitely many algebraic data. The
finite-stage lemma, Lemma~\ref{cube:finite-stage}, places
the final diagram and all its open witnesses at one finite
base stage.
\end{proof}

For $b=0$, the generic preparation is already smooth and an
admissible vertical ideal contains a nonzero scalar. This
supplies the initial assertion $\mathcal P(0)$. The theorem
above uses only smaller base dimensions. In particular the
whole-valuation-ring theorem and its transfer precede this
outer induction.
\section{Compact synthesis and protected principalization}\label{sec:cube}

The first three subsections give a compact synthesis argument which
applies both over a fixed rank-one valuation ring and over a tower of
finite base alterations. The algebraic realization and the protected
base-dimension induction follow afterwards.

\subsection{Tubes, models, and finite witnesses}

For a finite set $S$ of auxiliary variables, choose positive integral
annulus bounds $N_s$. Its normalized tube consists of bounded real
semivaluations with centres on the frame, including nonzero supports,
such that
\[
 |\pi|=e^{-1},\qquad e^{-N_s}\leq|\mu_s|\leq1\quad(s\in S).
\]
The norm of a finite ideal $J$ at a centred point is the maximum of
the norms of any finite generating set at its centre. We write
$\ell_J=\log|J|$. Admissibility makes this a finite real-valued
function. Products, sums, and positive rational powers satisfy
\begin{equation}\label{cube:ideal-operations}
 \ell_{IJ}=\ell_I+\ell_J,
 \qquad \ell_{I+J}=\max(\ell_I,\ell_J),
 \qquad \ell_{I^q}=q\ell_I.
\end{equation}
Rational powers mean the corresponding normalized Veronese ideal
data; only the indicated functions and their actual finite
representatives are used. A quotient function is
$\ell_{a/b}=\ell_a-\ell_b$. Equation~\eqref{cube:ideal-operations}
represents finite rational affine combinations, maxima, and minima
of quotient functions by actual numerator and denominator ideals.

A finite model consists of a stable admissible ideal $I_Z$, its
normalized blowup $Z$, a specified quasi-compact good open $U_Z$,
and its finite relative charts. The good open is part of the data.
For a mark $J$, define
\begin{equation}\label{cube:ps}
 \PS(Z,J)=\{w:\operatorname{centre}_Z(w)\in U_Z,
       \ |J|_{\eta_Z(w)}=|J|_w\},
\end{equation}
where $\eta_Z(w)$ is the full relative logarithmic and additive
Gauss transform in the recorded chart. Its invariance under changes
of the recorded chart follows from the full Taylor calculus.
Put
\[
\begin{aligned}
 \See(Z,J)&=\operatorname{int}\PS(Z,J),\\
 \Eq(Z,T)&=\PS(Z,I_T)\cap\PS(T,I_Z),\\
 \GEq(Z,T)&=\operatorname{int}\Eq(Z,T).
\end{aligned}
\]
The full coefficient ideal is finite, so every predicate in
\eqref{cube:ps} is represented at a finite stage.

The elementary rules needed below follow coefficientwise from the
Gauss transform. Control of a product is equivalent to control of
both factors; control of both summands implies control of their sum;
positive powers preserve control. Every good model controls its
defining ideal, $\pi$, and the auxiliary monomials. If $T$ controls
$I_Z$ and $Z$ controls $J$, then $T$ controls $J$.
The same rules hold for interiors. In particular $\GEq$ is
transitive wherever the displayed models are good. Pullback to
additional annulus variables preserves all these inclusions.

\begin{lemma}[Compact tubes]\label{cube:tubes}
The normalized tube of a quasi-compact separated frame is compact
Hausdorff. Coherent ideal norms are continuous. The inverse limit
over finite projective base alterations and the prescribed normal
main pullbacks is compact Hausdorff, and all its projections to
finite stages are onto. An admissible projective source modification
induces a homeomorphism of normalized tubes.
\end{lemma}

\begin{proof}
On $\Spec A$, bounded multiplicative seminorms form a closed subset
of $[0,1]^A$: multiplication, the ultrametric inequality, and the
specified values of $0,1$ are closed conditions. The normalization
and annulus conditions are closed as well. For a finite affine
cover, intersections are finite unions of localization tubes, on
which the relevant denominators have norm $1$. Their graphs are
closed. The separatedness condition gives a unique common centre;
the finite gluing is therefore compact Hausdorff. On each chart an
ideal norm is a finite maximum of continuous evaluations. These
functions agree on overlaps and are continuous on the finite closed
chart cover.

A transition between retained integral main source models is
proper and dominant, hence surjective. Over a valued residue-field
point of the earlier model, choose a closed point in its nonempty
finite-type fibre. Its residue field is finite over the given
residue field. Extend the valuation to that field and use the
valuative criterion of properness for the centre. A finite extension
has finite value-group index, so the rank-one real valuation extends
with its specified values. This proves surjectivity of the tube
map, including supported points. Compact inverse-limit theory now
gives the first assertion for the limit and its projections.

For an admissible source modification, the support of any point
with $|\pi|>0$ lies in $D(\pi)$. Its generic lift is unique there.
Properness gives a unique centre, so the tube map is bijective.
A continuous bijection between compact Hausdorff spaces is a
homeomorphism.
\end{proof}

We use every finite projective base alteration with field embedded
in one fixed algebraic closure $\overline K$ of $K(B)$, and all
further projective birational base modifications. For a complete
base state $v$, let $c_\alpha$ be its centres and set
\begin{equation}\label{cube:coefficient-state}
 O_v=\bigcup_\alpha\OO_{B_\alpha,c_\alpha},\qquad
 \mathfrak p_v=\ker|\cdot|_v,\qquad
 V_v=O_v/\mathfrak p_v,
 \qquad C_v=\Frac(V_v).
\end{equation}
The union is local and directed. For $z\in\overline K^*$, put
$z$ in a finite field stage and blow up a two-generated ideal
representing $(1,z)$. At the chosen centre either $z$ or $z^{-1}$
is regular. Hence $O_v$ is a valuation ring. If $|a|=1$, then
$a$ is a unit at a finite centre containing it. Consequently the
maximal ideal of $V_v$ is precisely $\{|a|<1\}$. If an element
of $\Frac(V_v)$ of norm at most $1$ were outside $V_v$, its
inverse would be a nonunit of norm at least $1$, a contradiction.
Thus $V_v$ is the actual nontrivial rank-one valuation ring of the
induced norm. The field $C_v$ is the residue field of
$(O_v)_{\mathfrak p_v}$ and is algebraically closed. Indeed a monic
residue polynomial lifts to this valuation ring, and a root in
$\overline K$ is integral over, hence belongs to, that ring.

Let $L(S)$ denote the complete source tube with variables $S$ and
let $p:L(S)\to L(\varnothing)$ forget them. A whole value class is
\begin{equation}\label{cube:value-class}
 [w]=\{w':\ell_J(w')=\ell_J(w)
                  \text{ for every indexed stable ideal }J\}.
\end{equation}
It is compact. A set is saturated if it is a union of these classes.
Every whole value class fixes the complete base state in
\eqref{cube:coefficient-state}. To see this, use every coherent
ideal on every finite base stage, pulled back to the source.
Relative linearity makes it stable. The ideals $(a,\pi^N)$ have
norm $\max(|a|,e^{-N})$, and their values for all $N$ determine
$|a|$, including its zero value. Coherent ideals distinguish
centres by being proper at one and a unit at the other. These
tests recover every finite-stage centre, support, and exceptional
ratio.

\begin{lemma}[Finite stages and whole classes]\label{cube:finite-stage}
Let $T=\varprojlim T_\alpha$ be a compact Hausdorff inverse limit
with onto projections $p_\alpha$. For any $A\subset T_\alpha$,
\begin{equation}\label{cube:interior-limit}
 \operatorname{int}p_\alpha^{-1}A
 =\bigcup_{\beta\geq\alpha}
       p_\beta^{-1}\operatorname{int}(p_{\beta\alpha}^{-1}A).
\end{equation}
A compact set satisfying finitely many open conditions defined by
finite-stage predicates has one finite stage witnessing all of
them. If continuous functions $f_i$ define a whole class $[w]$,
then every open neighbourhood $N$ of $[w]$ contains a neighbourhood
given by finitely many strict inequalities
$|f_i-f_i(w)|<\epsilon$.
\end{lemma}

\begin{proof}
Continuity proves the right-to-left inclusion in
\eqref{cube:interior-limit}. For the other inclusion, choose a
basic cylinder contained in the left side. Combine its finitely
many indices and $\alpha$ into $\beta$, so that the cylinder is
$p_\beta^{-1}V$ with $V$ open. Onto-ness implies
$V\subset p_{\beta\alpha}^{-1}A$. This proves the equality.
A finite cylinder subcover of a compact set, followed by a common
upper index, proves the second assertion.

For the last assertion, each point of $T\setminus N$ differs
from $w$ on some $f_i$. Choose a strict positive gap at that
point. Finitely many such gaps cover the compact complement.
Reduce their minimum to a positive $\epsilon$. The indicated
finite inequalities then miss the complement. All functions
used in this argument occur at one finite stage.
\end{proof}

Finite rational adjustments of the constants in the last lemma,
together with \eqref{cube:ideal-operations}, give a quotient
function $\beta$ such that $\beta<0$ on $[w]$ and
$\{\beta\leq0\}\subset N$. We call such a $\beta$ a bump
function. This construction uses the whole class before choosing
its finite list of tests.

\begin{lemma}[A fixed wall bound]\label{cube:rank-bound}
For one fixed finite-type level-zero frame with function field
$F_A$ over trivially valued $k$, the rational rank of every finite
list of log-ideal differences at a complete state is at most
$D_A=\trdeg_kF_A$. For a fixed rank-one coefficient field of
rational rank $q$ and a frame of relative degree-zero
transcendence degree $n$ with $j$ intrinsic torus variables, one
may instead use $D_A=q+n+j$.
\end{lemma}

\begin{proof}
Represent the finite list at one finite stage. Each ideal norm
is attained by a finite generator. Clearing rational powers
expresses every difference as a rational multiple of the value
of a rational function in the supported residue field. If $r$
such values are rationally independent over the trivial ground
field, the functions are algebraically independent: distinct
polynomial monomials have distinct values, so a nonzero polynomial
cannot cancel. Their number is at most the transcendence degree
of the supported residue field, which is at most $D_A$. Finite
algebraic base extensions do not increase this bound. Over a
valued coefficient field, first quotient by its rational value
span and use the same argument; this adds at most $q$.
\end{proof}

The bound belongs to the fixed level-zero frame. Variables
introduced temporarily by the wall induction do not change it.
A separate recursive call on a frame with additional intrinsic
variables has its own bound.

\subsection{An abstract finite synthesis theorem}

We state the topological part in terms of the preceding control
calculus. It only uses compact Hausdorff spaces $L(S)$, continuous
log functions closed under \eqref{cube:ideal-operations}, and model
predicates satisfying the elementary control rules.

The following four finite operations will be used.

\begin{enumerate}[label=(\roman*)]
\item \emph{Gluing.} If $x<y$, a model $s$ controls $a,b$ on
$C\cap\{\ell_{a/b}\leq y\}$, a model $t$ controls them on
$C\cap\{\ell_{a/b}\geq x\}$, and they are equivalent on the
overlap, one model is equivalent to $s$ on the first sector
and to $t$ on the second. The assertion is pointwise for every
specified set $C$.
\item \emph{Bounded slicing.} For one added annulus variable
$\mu$ and a quotient function $m$ satisfying
$-N_\mu<m<0$ everywhere, a model controlling the pullbacks of
$a,b,J$ on every lift of the wall $\log|\mu|=m=\ell_{a/b}$
descends to a model controlling $J$. If on all these lifts it
is equivalent to either of two specified old models which
control $a,b$, the corresponding equivalence descends too.
\item \emph{Finite compatible domination.} Let
$K_0,K_1,\ldots,K_s$ be saturated compact sets, let
$\psi=\ell_{a/b}$, and let $x'<x$. Suppose
\[
 K_i\subset\See(s_i,a)\cap\See(s_i,b)\qquad(0\le i\le s)
\]
and
\[
 K_i\cap\{\psi\leq x\}
 \subset K_0\cap\GEq(s_i,s_0)\qquad(i>0).
\]
For any mark $I$ there are models $t_0,\ldots,t_s$ such that
\[
 \begin{split}
 K_i&\subset\See(t_i,I)\cap\See(t_i,I_{s_i}),\\
 K_i\cap\See(s_i,I)&\subset\See(s_i,I_{t_i}),\\
 K_i\cap\{\psi\leq x'\}&\subset\GEq(t_i,t_0)
                  \quad(i>0).
 \end{split}
\]
\item \emph{Class charts and class-cube filling.} Every whole
level-zero class has one model seeing any specified mark on
that class. For a finite closed box of radii strictly inside
the annuli, and a boundary model seeing $J$ on the entire
boundary over a whole class, there is one model seeing $J$
on the entire class cube and openly equivalent to the given
model along its boundary.
\end{enumerate}

Bounded pointwise slicing yields the corresponding germ slicing
on compact sets. If $-N<m<0$ on a compact $K$, choose rational
$-N<l<m(K)<h<0$ and replace $m$ by
\begin{equation}\label{cube:clamp}
 m'=\max(l,\min(h,m)).
\end{equation}
It is globally bounded and agrees with $m$ on a neighbourhood
of $K$. The numerator and denominator are supplied by
\eqref{cube:ideal-operations}. The all-lifts wall over $K$ is
compact. An open condition holding on it holds over a
neighbourhood of $K$: project the compact complement of that
open from the closed wall to $L(S)$ and take its complement.
This proves the stated germ slicing, including simultaneous
comparisons on two compact subsets. The pointwise gluing
operation similarly gives germ gluing by applying it to
compact neighbourhoods contained in the input open conditions
and reducing the strict gap between the two thresholds.

\begin{theorem}[Finite compact synthesis]\label{cube:abstract-synthesis}
Suppose the compact control calculus has operations
\textup{(i)--(iv)} and a finite level-zero wall bound $D$ as
in Lemma~\ref{cube:rank-bound}. For every saturated compact
$K\subset L(\varnothing)$ and every mark $J$, one finite
model sees $J$ on all of $K$. Moreover, if $x'<x$ and $s_0$
sees $J,a,b$ on $K\cap\{\ell_{a/b}\leq x\}$, the output
can be chosen openly equivalent to $s_0$ on
$K\cap\{\ell_{a/b}\leq x'\}$.
All constructions use finitely many models and finitely many
new variables.
\end{theorem}

\begin{proof}
We give the finite induction. A compact saturated $K$ has
$k$ independent walls if there are quotient functions
$\psi_1,\ldots,\psi_k$ constant on $K$, with respective
values $c_1,\ldots,c_k$, such that
$1,c_1,\ldots,c_k$ are linearly independent over $\QQ$.
It is empty if $k\geq D$. For a box
$B=\prod_{i=1}^d[\alpha_i,\beta_i]$ with
$-1<\alpha_i<\beta_i<0$, denote by $K\times B$ the
corresponding inverse image with those radius inequalities,
and by $\partial(K\times B)$ the union of its faces.
These symbols include every lift with the prescribed radius
inequalities.

First we prove the following implication. If every boundary
problem for a $(d+1)$-cube over a compact set with $k+1$
walls can be filled, then two $d$-cube models can be joined
across a quotient-function sector over a set with $k$ walls.
Suppose $s$ sees $J,a,b$ below $y$, $t$ sees them above
$x<y$, and they are openly equivalent along the cube boundary
in the overlap. Choose $c\in(x,y)$ outside the rational span
of the existing wall constants and $1$. The set
$K_c=K\cap\{\ell_{a/b}=c\}$ has $k+1$ walls.

Introduce one new radius interval $[\alpha,\beta]$.
On the boundary of $K_c\times B\times[\alpha,\beta]$,
put the pullback of $s$ at the lower face and the pullback of
$t$ at the upper face. On the lateral faces they agree
openly. Gluing at the two intermediate levels
$(2\alpha+\beta)/3$ and $(\alpha+2\beta)/3$ supplies one
boundary model. Apply the assumed filling with the finite product
mark $Jab$. It gives a model $\Xi$ seeing $J,a,b$
on the whole cylinder, equal to $s$ and $t$ at the two ends
and to $s$ on its lateral boundary.

Compactness gives $\delta>0$, with
$x<c-\delta<c+\delta<y$, for which the same seeing and
end comparisons hold whenever
$|\ell_{a/b}-c|\leq\delta$, with end collars of width
$\delta$. Choose rational $A>0$, $v$, and rational interior
levels $\alpha<\alpha'<\beta'<\beta$ so that
\[
 m=\max(\alpha',\min(\beta',A\ell_{a/b}+v))
\]
lies in the lower collar for
$\ell_{a/b}\leq c-\delta/2$ and in the upper collar for
$\ell_{a/b}\geq c+\delta/2$. Such choices exist by first
taking $A\delta>\beta'-\alpha'$ and then choosing $v$
in the resulting nonempty interval. The numerator and denominator
of this clamped function use $a,b,\pi$ by products, sums and
positive powers, so $\Xi$ and the comparison models control them.
Slice $\Xi$ along this globally bounded wall. The resulting model controls $J$
on the middle slab, equals $s$ near its lower end and on
the old cube boundary, and equals $t$ near its upper end.
Two applications of gluing attach $s$ and $t$ outside that
slab. This proves the joining assertion, with strict
thresholds $x<c-\delta/2<c+\delta/2<y$.

Next suppose joining is known for $d$-cubes over $k$-wall
sets. Class-cube filling and finite compatible domination
then fill every $d$-cube boundary problem over such a set.
For each whole class choose its class filling. Project the
compact complements of its seeing locus and boundary
equivalence locus to $L(\varnothing)$. Lemma~\ref{cube:finite-stage}
and the bump construction give a quotient function
$\beta_w<0$ on the class so that the filling works on the
closed piece $K\cap\{\beta_w\leq0\}$. Choose a finite
subcover of $K$ by
\[
 \{\beta_w<\beta_w(w)/2\}.
\]
This fixes the finite list before any domination or gluing.

Multiply $J$ by the numerators and denominators of these
finitely many bumps. Choose a closed collar of the original
cube boundary on which every relevant class filling is
openly equivalent to the old boundary model. A finite
maximal-coordinate quotient function describes such a
collar; shrinking the box gives a parallel inner boundary.
Choose the numerator and denominator of this collar function using
only the cube monomials and $\pi$, by the finite ideal operations
above. Every good model controls these two ideals. Each selected
class filling already sees the original $J$ on its closed piece,
and the original boundary model sees $J$ on the chosen collar.
These seeing neighbourhoods consist of good centres and hence
are also seeing neighbourhoods for both collar cutoffs. Thus the
open predecessor hypotheses of operation~(iii) hold before the
mark is enlarged by the bump factors.
Finite compatible domination applied to this collar and
the selected closed pieces gives outputs which see the
enlarged mark and are mutually equivalent to one collar
model on that inner boundary.

Join the selected pieces by induction on their finite
number. For the piece $\{\beta\leq0\}$, its strict member
of the selected cover is $\{\beta<b\}$ with $b<0$.
Apply the induction hypothesis to the remaining pieces
on $K\cap\{\beta\geq b\}$. The joining assertion just
proved, with sector $(b,0)$, joins this output to the
new piece. On the cube boundary both are equivalent to
the collar model, so all joining comparisons hold.
A final gluing with the original boundary model restores
the outer collar. This proves filling for $d$-cubes.

The two implications form a descending wall induction.
For $k\geq D$ every wall set is empty. Inductively, filling
of $(d+1)$-cubes on $(k+1)$-wall sets gives joining of
$d$-cubes on $k$-wall sets; joining and the finite class
cover give filling on those $k$-wall sets. Formally one
uses the natural number $D-k$, increasing the cube
dimension by one when passing to $k+1$. Each branch has
length at most $D$, and every union induction is finite.
Thus joining is available in dimension zero and with no
walls.

Use the local class charts and bump functions to cover
$K$ by finitely many closed pieces with strict interiors
covering $K$. Apply finite compatible domination with unit cutoffs $a=b=(1)$,
$x'=-2<x=-1$, and empty reference compact set. The overlap premises
are then empty. Each predecessor sees the original $J$ on its
piece, so its good seeing neighbourhood also sees both unit
cutoffs. With the enlarged mark, operation~(iii) makes each piece
see $J$ and all the required bump factors. The
zero-dimensional joining and gluing argument above joins
them by finite-set induction. This proves global seeing.

For the relative conclusion, first construct a model on
$K\cap\{\ell_{a/b}\geq x'\}$ seeing $J,a,b$.
Join it to $s_0$ across $(x',x)$. Joining gives an
intermediate threshold strictly between the two. The
last gluing with $s_0$ then preserves the entire sector
$\{\ell_{a/b}\leq x'\}$ and covers $K$. All seeing and
equivalence loci used here are interiors, so the required
equivalence is open.
\end{proof}

\subsection{Local class-cube filling}

The following construction supplies operation~(iv), with the
quantifiers needed for the protected system.

\begin{lemma}[Refinement over one class]\label{cube:class-refinement}
Suppose a geometric model calculus admits, for the good
controlled compact set under consideration, a refinement
good on a norm-open neighbourhood of that set
and monomial on the entire old good open. This hypothesis
is supplied either by an entire-centred-fibre neighbourhood
at the coefficient state or, over a fixed valuation ring,
by strong nearby refinement of the entire old good locus.
If $C\subset\PS(Z,J)$ is compact and all
its points have the same coefficient state, there is $Z'$
such that
\[
 C\subset\See(Z',J),\qquad
 \PS(Z,J)\subset\Eq(Z',Z).
\]
Hence if $D\subset C\cap\See(Z,J)$ is compact, then
$D\subset\GEq(Z',Z)$.
\end{lemma}

\begin{proof}
On the good open of $Z$, take the full relative Taylor
envelope of $J$, prepare its coefficients on the base,
and take its monomial blowup. At an old controlled
centre, $J$ has the same norm as that envelope. After
the envelope is principal, a finite generator of $J$
attains its norm, so its quotient by the principal
generator is a unit. Thus $J$ itself is principal
there. Take also the blowup of $J$, making it
principal on the whole new frame.

Apply the assumed protected norm-neighbourhood refinement
to this frame, protecting its entire good open. The normalized
tube is unchanged by the admissible modifications, by
Lemma~\ref{cube:tubes}. Therefore its good open
neighbourhood contains the transported compact $C$.
The mark $J$ remains principal there and is controlled.
Descend the finite centre with its actual exceptional
factor. On every old point of $\PS(Z,J)$, on every
coefficient state, the three monomial comparisons give
\[
 Z'\sim (Z_1\cdot J)\sim Z_1\sim Z.
\]
This proves the second inclusion. Taking interiors
proves the last assertion.
\end{proof}

For two stable model
ideals $t,W$ and a centred state $z$, write $\rho(t,W;z)$ if there
are a normal affine chart $R$ of the normalized blowup of $W$
containing the centre of $z$, a chart $S$ of the normalized blowup
of $t$ dominated by $R$, and the following data. The chart $R$ has
good relative log coordinates, $S$ has a full relative log Taylor
map $\tau$, and there are nonzero vertical monomials $m_1,m_2\in R$
and an integer $N>0$ such that, for \emph{every} bounded state $w$
centred on $R$, one has $|m_1|_w\leq |m_2|_w$ and
\begin{equation}\label{cube:universal-radius-predicate}
 \begin{gathered}
 |[\mathbf U^\alpha]\tau(f)|_w r^{|\alpha|}\leq |W|_w
 \quad\hbox{for all }f\in W S\hbox{ and all }\alpha\\
 \Longleftrightarrow\quad r^N|m_2|_w\leq |m_1|_w
 \qquad(0\leq r\leq1).
 \end{gathered}
\end{equation}
Here domination is an actual inclusion of chart rings in the same
function field; $W S$ is the total image of the original ideal.
The Taylor map fixes the entire current base. Thus the certificate
specifies both centre rings and controls all states on the target
chart, including states obtained after further base or cube lifts.
The notation $\rho(t,W)$ on a set means this predicate at every
point of that set, together with goodness of the specified
$t$-centre; the target-centre quantifier is retained throughout.

\begin{lemma}[Removing auxiliary radii]\label{cube:class-fill}
Suppose finite local cube coverage has the universal
radius conclusion proved in the valued and finite-base
chart constructions. Suppose also that a new-variable
extension has the following three bands. For models
$t,W$ and a compact class-supported $K_0$ where
$\rho(t,W)$ holds, there are a new variable $\lambda$,
levels $-N<\alpha<\alpha_1<-1$, and a model $X$ such
that:
\begin{enumerate}[label=(\alph*)]
\item above $K_0$ and $\log|\lambda|\geq\alpha$, $X$
controls the defining ideal of $t$;
\item above an open neighbourhood of the entire
level-zero class, and at good $t$-centres with
$\log|\lambda|\geq-1$, it is equivalent to $t$;
\item above $K_0$ and
$\alpha\leq\log|\lambda|\leq\alpha_1$, it is
equivalent to $W$.
\end{enumerate}
Together with bounded slicing and
Lemma~\ref{cube:class-refinement}, these assertions give
class-cube filling in every finite dimension.
\end{lemma}

\begin{proof}
Let $A$ be the closed cube over one whole class and
$D$ its boundary. Its boundary model $\Xi$ sees $J$
there. Choose a collar of $D$ on which it still sees
$J$. The zero-dimensional case is the local class
chart, so assume the box has a coordinate. If its
intervals are $[l_i,h_i]$, compactness gives
$\delta>0$ such that the part with
$\min_i(r_i-l_i,h_i-r_i)\leq\delta$ lies in the
collar. Choose rational $0<\epsilon<\delta/4$,
$l_i<l_i'<l_i+\epsilon$, and
$h_i-\epsilon<h_i'<h_i$. The function
\[
 F(r)=\epsilon^{-1}
       \min_i\{r_i-l_i',h_i'-r_i\}
\]
is a continuous ideal-quotient cutoff. It is less
than one on the boundary, and $F\leq3$ implies
that the original face distance is less than
$4\epsilon<\delta$. These are the required
separated collar levels. Finite local cube
coverage gives auxiliary variables $U$, fixed interior
radii $c_u$, and a model $W$ controlling $J$ on the
whole lifted class cube. Its radius certificate relative
to $\Xi$ holds on the compact collar required for the
next operation. The certificate quantifies over every
valuation centred at its target ring, so all further
lifts are included.

Apply the three-band construction to
$K_0=C_1\cap\{F\leq3\}$, where $C_1$ is the fixed-radius
lifted class cube. Shrink the collar by the level-zero
open in band~(b). This retains the entire class boundary
and all its auxiliary lifts. Choose rational
$\alpha<a<\alpha_1$ and interpolate the new radius by
\[
 m=\max\bigl(a,\min(-\tfrac12,
           -\tfrac12+(a+\tfrac12)(F-1))\bigr).
\]
This function lies in the fixed strict interval
$[a,-1/2]$. If $F<1$, then $m=-1/2$ and
band~(b) applies. If $F\geq2$, then $m=a$ and
band~(c) applies. Throughout $F\leq3$ one has
$m\geq a>\alpha$, so band~(a) applies.
Bounded slicing, followed by the gluing
operation on the overlap of the bands, gives a model
$Z_0$ controlling $J$ on $C_1$ and equivalent to
$\Xi$ on the full inverse image of the boundary collar,
with all auxiliary $U$-radii allowed there.

Let $D_1$ be the fixed-radius lift of $D$. The full
inverse image of the collar is open and is contained
in $\PS(Z_0,J)$, by transitivity. Thus
$D_1\subset\See(Z_0,J)$. Apply
Lemma~\ref{cube:class-refinement} to $C_1,D_1$ in all
the variables at once. It gives $Z_1$ seeing $J$ on
$C_1$ and openly equivalent to $Z_0$, hence to
$\Xi$, on $D_1$.

Project the compact complements of these two open
sets to the finite cube of auxiliary radii. Their
images miss the tuple $(c_u)$. Choose a nearby
rational tuple in the complementary neighbourhood.
Every radius is still strictly inside its annulus.
Iterative constant bounded slicing removes all $U$.
The resulting model sees $J$ on $A$ and is openly
equivalent to $\Xi$ on $D$.
\end{proof}

Over a fixed valuation ring the protected norm-neighbourhood
input in Lemma~\ref{cube:class-refinement} is the strong
nearby refinement of Corollary~\ref{val:nearby}, applied
to the good controlled compact set after the two preliminary
blowups. Over a finite-dimensional base the stronger
entire-centred-fibre input is Theorem~\ref{out:local-buffer}.
Thus the abstract theorem
has the same proof in the two settings, with distinct
geometric inputs.

\subsection{Relative Taylor coefficients and the defect}

We now construct the algebraic operations used above. All
the constructions in this subsection fix every local
function on the current base. For a finite base this
means the actual current base, including the exceptional
ratios introduced by earlier base modifications. For a
valuation base it means the prescribed valuation ring.
If a chart has an integral saturated characteristic map
$P\longrightarrow Q$ with free relative group
$M=Q^{\rm gp}/P^{\rm gp}$, choose a basis of $M$ and
ordinary relative \'etale coordinates $y_1,\ldots,y_s$.
Its full relative Taylor map is the \'etale extension of
\begin{equation}\label{cube:relative-taylor}
 x^q\longmapsto x^q\prod_{a=1}^{\rk M}(1+U_a)^{\chi_a(q)},
 \qquad y_b\longmapsto y_b+U_{\rk M+b},
 \qquad a\longmapsto a\quad(a\in\OO_B).
\end{equation}
Here $\chi_a$ is zero on $P^{\rm gp}$. Negative binomial
exponents are interpreted in the power-series ring;
the corresponding rational maps are defined on the
actual open where the finitely many $1+U_a$ are units.
Pulling an \'etale chart back by the moved and unmoved
standard-chart maps gives an actual two-sided \'etale
carrier and its identity section. Its completion along
that section is \eqref{cube:relative-taylor}. These
descriptions also prove its inverse and composition
laws. A change of such coordinates gives mutually
inverse substitutions with integral coefficients and
zero constant terms. Consequently the full Taylor
Gauss norm on every ball of radius at most one is
independent of this choice.

For a coherent ideal $I$ on a good chart, write
\[
 T_\nu(Z,I,w)=\max_{|\alpha|\leq\nu}|D_\alpha(I)|(w),
 \qquad
 N(Z,I,w,r)=\sup_\alpha |D_\alpha(I)|(w)r^{|\alpha|}.
\]
The maximum for an ideal includes a finite set of its
generators; replacing that set has no effect. Finite
relative logarithmic principal parts give coherent
coefficient ideals for $T_\nu$. Their formation is
natural under the actual old relative carriers, so
they are stable under the old chain. This assertion
uses the full principal-parts filtration in every order. On a Noetherian good chart the
ascending ideals of all Taylor coefficients stabilize.
A finite good-chart cover therefore supplies one
integer $h$ for which
\begin{equation}\label{cube:finite-taylor}
 N(Z,I,w,r)=\max_{|\alpha|\leq h}
             |D_\alpha(I)|(w)r^{|\alpha|}
 \quad(0\leq r\leq1).
\end{equation}
Indeed every coefficient of larger degree belongs to
the ideal generated by coefficients of degree at most
$h$; its factor $r^{|\alpha|}$ is no larger than the
factor of any such generator. In the valuation-ring
setting one first descends the finite carrier and its
finite coefficient modules as in
Lemma~\ref{val:coefficient-module}; the same finite
calculation gives \eqref{cube:finite-taylor} using integral
Hasse--Schmidt coefficients.

\begin{lemma}[Coherent exceptional denominators]
\label{cube:exceptional-denominator}
Let $f:Y\longrightarrow X$ be a finite normalized
blowup of a coherent nonzero ideal $I$ on a normal
Noetherian scheme, and put $L=I\OO_Y$. For a coherent
ideal $C$ on $Y$, there are $d\geq0$ and a coherent
ideal $D$ on $X$ such that
\[
 D\OO_Y=C L^d.
\]
If an actual finite family of two-sided \'etale
carriers lifts to $Y$ and preserves $I$ and $C$, $D$
can be chosen stable under the same family. On the
normalized tube,
\[
 |C|=|D|/|I|^d.
\]
The assertion also holds on a specified invariant
quasi-compact good open of $Y$ after taking a stable
coherent extension of $C$.

The assertion also holds for normal finite-type flat models over the
fixed valuation ring $V$, with finite quasi-coherent ideals in place
of coherent ideals.  If $I$ and $C$ are admissible, the descended
ideal $D$ may be chosen admissible.
\end{lemma}

\begin{proof}
The invertible ideal $L$ is relatively ample: it is the
pullback of the tautological relatively ample ideal
on the ordinary blowup by a finite map. Relative
generation therefore gives a surjection
$f^*f_*(C L^d)\longrightarrow C L^d$ for sufficiently
large $d$, chosen uniformly on a finite affine cover
of $X$. Proper birationality and normality give
$f_*\OO_Y=\OO_X$. For example, on an affine normal
open every regular function on its inverse image lies
in each height-one valuation ring of that open, by
the valuative criterion; their intersection is the
original normal ring. Thus $D=f_*(C L^d)$ is a coherent
ideal and the displayed evaluation map proves the
ideal equality.

For one carrier with flat projections $s,t:E\rightrightarrows
X$ (each is a polynomial projection after an \'etale map),
flat base change for this proper direct image
identifies $s^*D$ and $t^*D$ with the pushforwards of
$s_Y^*(C L^d)$ and $t_Y^*(C L^d)$ on the common lifted
carrier. These sheaves are equal by the two prescribed
stability identities. The same proof treats the finite
family simultaneously. On an invariant good open,
extend $C$ coherently and take the finite old-chain
stable hull. Its restriction is still $C$; exact
algebraic preservation follows from the carrier
algebraization lemma. Apply the preceding construction
to this extension. Finally, at a centre where $L=(a)$,
the ideal equality gives $|D|=|a|^d|C|$ and
$|a|=|I|>0$.

For the valuation-ring assertion, use relative ampleness and finite
quasi-coherent subideals. The normalized blowup is finite over the ordinary blowup by
Lemma~\ref{val:normalization}; hence $L$ is relatively ample.
Relative generation for a finite-type quasi-coherent sheaf gives,
for a sufficiently large $d$, a surjection
\[
 f^*P\longrightarrow C L^d,
 \qquad P=f_*(C L^d).
\]
This is the usual characterization of ampleness, applied on a finite
affine cover of $X$, and valid over arbitrary rings
\cite[Tag 01Q3, part (7)]{Stacks}.  The direct image $P$ is
quasi-coherent because $f$ is quasi-compact and quasi-separated
\cite[Tag 01XJ]{Stacks}.  Proper birationality and the valuative
criterion give $f_*\OO_Y=\OO_X$: a regular function above an affine
normal open belongs to every valuation ring of its function field
containing that open's coordinate ring, since each such valuation
has its unique proper lift.  The intersection of these valuation
rings is the normal coordinate ring.  Thus $P\subset\OO_X$
is a quasi-coherent ideal. Its finite subideal is chosen as follows.

A quasi-coherent module on a quasi-compact quasi-separated scheme is
the directed union of its finite-type quasi-coherent submodules
\cite[Tag 01PG]{Stacks}.  Since $C L^d$ is of finite type and $Y$
is quasi-compact, one such finite ideal $D_0\subset P$ already
surjects onto $C L^d$ after pullback.  For the admissibility
assertion, choose $c,n$ with $C\supset\pi^c\OO_Y$ and
$L=I\OO_Y\supset\pi^n\OO_Y$.  Then
$\pi^{c+nd}\OO_Y\subset C L^d$, so the base section
$\pi^{c+nd}$ belongs to $P$.  Include it in $D_0$.
If stability is prescribed,
the two-sided carrier identities for $C$ and $L$, together with
flat base change for quasi-coherent direct images
\cite[Tag 02KH]{Stacks}, make $P$ stable under the actual old
chain.  Take the finite stable hull $D=\mathcal H(D_0)$ of
Lemma~\ref{val:stable-hull}.  Then
\[
 D_0\subset D\subset P,\qquad D\OO_Y=C L^d.
\]
This proves the same exact denominator identity over $V$.
On a prescribed invariant quasi-compact good open, extend the finite
ideal inside the relevant quasi-coherent ideal and take its finite
stable hull before applying this argument; finite-type extension is
\cite[Tag 01PF]{Stacks}.  All exceptional powers are retained as
in the Noetherian case.

\end{proof}

The same lemma applied to each finite principal-parts
ideal realizes every Taylor norm by a stable coherent
numerator and a power of the defining exceptional
ideal. Increasing the exponent permits the same
denominator for any prescribed finite list. All
subsequent comparisons keep these powers.
The order here is precise. First take the bound $h$
of \eqref{cube:finite-taylor} on the incoming actual
good chart, where its coefficient ideals are
ordinary coherent ideals. Only then descend the
finite list $C_0,\ldots,C_h$ of coefficients of
orders at most $0,\ldots,h$. If the common exponent
is $d$ and the defining exceptional ideal is
$I_\Xi$, choose $D_q$ with
$D_q\OO_Y=C_q(I_\Xi\OO_Y)^d$. For every centred
state and $0\leq r\leq1$ the exact identity is
\begin{equation}\label{cube:finite-taylor-denominator}
 |I_\Xi|^d N(\Xi,J,w,r)
   =\max_{0\leq q\leq h}|D_q|(w)r^q.
\end{equation}
With cumulative coefficient ideals, the right
side has this same value: a coefficient of
degree $a\leq q$ multiplied by $r^q$ is bounded
by its degree-$a$ term, and the latter occurs
when $q=a$. The common exceptional exponent is chosen
for this finite coefficient list.
Ordinary localization only inverts elements
which are units at the retained centre; their
Taylor expansions and inverse expansions are
bounded there. A nonunit exceptional factor
is instead kept on the left side of
\eqref{cube:finite-taylor-denominator}. This
identity is the uniform finite-order input
in both radius constructions, including the
monomial branch of local cube coverage.

The local invariant for the relative codimension is defined as follows. Let $A$ be the local ring at a
centre and $H=\kappa(A)$ its \emph{entire} residue
field. For an actual finite word $\tau$ in the old
carriers, choose pairs of monomials and local
functions for which the normalized expansions
\[
 F_i=\frac{\tau(n_i u_i)}{n_i},\qquad
 G_i=\frac{\tau(n'_i u'_i)}{n'_i}
\]
are integral and $\overline G_i\ne0$. We call
$\overline F_i/\overline G_i$ a leading fraction.
The rank of this word is at least $\rho$ if $\rho$
such fractions are algebraically independent over
$H$. At every relevant centre we retain an actual
word witnessing
\begin{equation}\label{cube:defect-invariant}
 d\leq\rho+m,
 \qquad d=\trdeg_C F=n+j.
\end{equation}
Here $C$ is the coefficient field of the complete
base state, $F$ is the source field at that state,
$j$ is the number of split source torus variables,
and $n$ is the degree-zero relative transcendence
degree. Neither the transcendence degree of $C$ nor
its rational value rank contributes to $\rho$.
This invariant is stronger than its consequence for
normed Gauss points.

\begin{lemma}[Persistence and a visible appended direction]
\label{cube:defect-drop}
The invariant \eqref{cube:defect-invariant} is
preserved by permitted base extension, stable
localization, and stable normalized blowup. Adding
$s$ independent split cube variables increases $d$
and an available $\rho$ by $s$, leaving $m$ unchanged.
Suppose that, on a good relative chart, one appends
the full relative ball at a scale $T$. Assume the
rounded chart has a principal ideal $E=(g)$ which
bounds the relevant expansion for every centred
valuation, and that a positive-order ball coefficient
attains $|g|$ at its centre. On the branch where $T$
is not a unit, the appended chain has defect at most
$m-1$. On the unit branch the full relative chart
has defect zero.
\end{lemma}

\begin{proof}
The normalized monomial expansions used here are
elements of the actual carrier. To see this before
any reduction, let $B$ be its pointed \'etale algebra,
localized at the section. Its parameter completion
is $A[[U]]$, and $B/(U)=A$. If every coefficient of
$\tau(n)$ belongs to $(n)$, faithful flatness of this
completion contracts the ideal $(n)$, giving
$\tau(n)=n b_n$ in $B$. The section sends $b_n$ to
$1$, so $b_n$ is a unit near the section. In the
valuation-base case the finite divisibility witnesses
are first descended to a Noetherian carrier. Thus
$b_n$ remains meaningful even when $n$ has zero image
after passing to a supported coefficient state.

A dominating local ring gives an injective map on
residue fields, and all these normalized series map
coefficientwise. Algebraic independence is preserved
by that coefficient extension. More explicitly, for
each finite box of monomials in the leading fractions,
linear independence of the resulting series is
certified by a nonzero finite coefficient minor.
That minor remains nonzero over any field extension.
An algebraic coefficient-field extension also leaves
$d$ unchanged. For new split variables the leading
fractions $1+V_1,\ldots,1+V_s$ are independent over
the old series fraction field, proving the assertion
about cubes.

There is a finite neighbourhood certificate for the
chosen independent tuple. Invert its finitely many
denominators in the actual pointed carrier $B$ and
consider its morphism to $\mathbb A_H^\rho$. At the
generic point of the selected fibre branch this map
is flat, since its coordinate map is the injection
of a polynomial algebra into a field. The carrier is
flat and finitely presented over the centre ring.
The fibrewise criterion for flatness therefore makes
the morphism flat near that generic point. Choose a
principal open in this flat locus. Retain one nonzero
Taylor coefficient of its defining numerator and of
each denominator. Their nonvanishing ensures that
the selected fibre branch still meets that open.
Its coordinate algebra is then a nonzero flat module
over the polynomial algebra over the new residue
field, so that polynomial algebra injects. This
finite certificate supplies the required shrinking.

For the nonunit append, use parameters $U$ for the
old word and $V$ for the new ball. Every positive
$V$-coefficient of a previously normalized monomial
is divisible by $T$. Hence the old reduced leading
fractions are unchanged in $H[[U]]$.
The universal bound on $E$ gives actual divisibility
by $g$. Indeed the quotient is regular after
inverting $\pi$. If it had a pole in the normal local
ring, a height-one boundary divisor, followed by a
real monomial valuation centred at the chosen point,
would detect it. Choosing positive weights on the
other boundary parameters and normalizing the
$\pi$-value gives a retained centred valuation,
contrary to the assumed bound. Equivalently this is
the normal local valuation-intersection criterion,
with the pole detector taken in the retained tube.
Thus the chosen source function is $gh$ in the
actual local ring. The positive coefficient which
attains $|g|$ becomes a unit after division by $g$.

If $h$ is a unit, take the new normalized pair with
quotient $g^{-1}\tau(gh)$. If it is not a unit, use
\[
 F_0=g^{-1}\tau(g(h+1)),\qquad
 G_0=g^{-1}\tau(g).
\]
Its denominator has unit constant term and the
quotient is $\tau(h+1)$. Bounded changes of the old
parameters do not remove the visible positive
$V$-coefficient. With a superscript $0$ denoting
$V=0$, visibility states precisely
\[
 \overline G_0^0\ne0,
 \qquad
 \overline{F_0G_0^0-G_0F_0^0}\ne0.
\]
Consequently $\overline F_0/\overline G_0$ is a
nonconstant element of $L[[V]]$, where
$L=\Frac(H[[U]])$. Any such element is transcendental
over $L$: if its monic irreducible polynomial over
$L$ existed, setting $V=0$ would give a root in $L$,
forcing the polynomial to be linear. It is therefore
independent of the old $\rho$ fractions. This adds
one to $\rho$ and proves the strict defect decrease.
If $T$ is a unit, the appended map is the actual full
relative Taylor chart; its $d$ independent coordinate
motions give defect zero directly.
\end{proof}

The inequality $\rho\leq d$ used in this argument has
a separate elementary proof. An alleged larger tuple
of source fractions has a polynomial relation over
$C$. Homogenize in the chosen numerators and
denominators and divide its finitely many nonzero
coefficients by one of maximal norm. The old chain
fixes $C$. Reduction of this relation gives a nonzero
polynomial relation over the full centre residue
field between the leading fractions. This contradicts
their independence. Thus $\rho$ counts relative directions
over the fixed coefficient field $C$.

\begin{lemma}[The zero-defect endpoint]
\label{cube:defect-zero}
At defect zero, on an already good relative chart,
the chain Gauss norm of every old-chain stable ideal
equals its full relative Taylor norm. Thus the chart
controls every such ideal at every centre in its
certified good domain.
\end{lemma}

\begin{proof}
Write the chain as the substitution
$T\mapsto\Psi(U)$ in the full relative Taylor chart,
where the coordinates of $\Psi$ are bounded,
zero-constant, and algebraic in an actual pointed
\'etale carrier. A full-rank leading tuple consists
of fractions algebraic over $H(\Psi)$. Since its
rank is $d$, the $d$ coordinates $\Psi_i$ are
algebraically independent over $H$.

We verify injectivity of the induced formal
substitution, including in positive characteristic.
Let $A=H[T_1,\ldots,T_d]_{(T)}$ and let $B$ be the
selected local algebraic carrier for $\Psi$. Then
$A\hookrightarrow B$. Put $Q=\Frac B$ and
$\widehat A=H[[T]]$. Flatness of $\widehat A$ over
$A$ injects $B\otimes_A\widehat A$ into
$Q\otimes_A\widehat A$. The latter is flat over
$\widehat A$, because $Q$ is a vector space over
$\Frac A$; in particular it is torsion free. Localize
the former algebra at its selected maximal ideal.
It is a nonzero Noetherian algebra, remains torsion
free over $\widehat A$, and hence receives an
injection from $\widehat A$. Its completion is the
completion of $B$: on finite quotients this is the
identity $\widehat A/(T)^r=A/(T)^r$, together with
$(T)^rB\subset\mathfrak m_B^r$. Faithful flatness of
local completion therefore injects $H[[T]]$ into
$\widehat B=H[[U]]$ by the required substitution.

For a nonzero Taylor expansion choose an attained
maximal coefficient, whose existence is
Lemma~\ref{val:attained-norm}, and divide by it.
The reduced series is nonzero. Its image under the
injective reduced substitution is nonzero as well,
so the norm cannot decrease. Boundedness gives the
opposite inequality. If the original norm is zero
both norms are zero. Finally, chain stability bounds
the chain expansion by the original ideal norm; the
constant coefficient gives the reverse bound. This
proves the assertion through the full formal substitution.
\end{proof}

\subsection{Homogeneous relative charts and finite radius cells}

\begin{proposition}[Finite homogeneous cells]
\label{cube:finite-cells}
Let a finite split cube torus act on an actual
normal good relative model, fixing its entire
base. Assume its relative characteristic maps
are integral and saturated, primitive on groups,
with free relative group quotient. Fix a
semivaluation of the old coefficient field and
vary finitely many independent Gauss radii in
a compact box inside their annuli. After the
finite preparation of
Proposition~\ref{tor:finite-preparation}, the following
data can be chosen finitely and on actual charts:
\begin{enumerate}[label=(\roman*)]
\item homogeneous relative monoid charts which
restrict exactly to the chosen base chart, and
homogeneous ordinary relative \'etale coordinates;
\item finitely many possible Gauss centre primes
on a finite homogeneous affine cover;
\item integer weight lists for full relative
coordinate axes, with exact homogeneous-shift
identities when radii are copied;
\item on any compact radius set containing no
unit-ball-invariant Gauss point, one uniform
$m<1$ at which some coordinate axis is
noninvariant, and a finite net for all the
weight comparisons required by the copied-radius
construction.
\end{enumerate}
These assertions apply to arbitrary such relative fs charts
and their relative cones.
\end{proposition}

\begin{proof}
At a cube-Gauss point its centre prime is
homogeneous: the norm of a sum of different
cube weights is the maximum of their norms,
so membership in the centre prime is a
termwise condition. The finite fan preparation
gives invariant characteristic labels. A
connected torus acts trivially on their finite
set. Work first in the homogeneous localization
at that homogeneous prime. The lifts of a fixed
characteristic element form an equivariant
invertible module. Graded Nakayama over the
graded residue field supplies a homogeneous
generator. One homogeneous denominator puts
this generator on an actual invariant
neighbourhood, using the invertible modules of characteristic lifts.

The relations in the monoid need to be imposed
before its base restriction is corrected.
Choose an integer basis of the free lattice
$Q^{\rm gp}$. Express its elements as differences
of positive elements of $Q$, choose homogeneous
lifts of that finite positive list, and take
their quotients. Defining their images on the
basis gives a group homomorphism
$Q^{\rm gp}\longrightarrow M_X^{\rm gp}$, so it
respects all relations. An element of $Q$ maps
into $M_X$: it has the required characteristic
and differs from any local positive lift by an
ordinary unit. After shrinking by finitely
many homogeneous denominators this is an actual
monoid chart on an invariant neighbourhood.
Homogeneous shrinking at an ordinary local ring is justified
by the following denominator argument. If a homogeneous fraction $f$
is regular at a homogeneous prime, decompose
a denominator outside that prime into its
homogeneous components. A component still
outside the prime has $f$ times it in the
original homogeneous ring. Invert that
component.

Compare the chart on $P^{\rm gp}$ with the
specified base chart. Their quotient is a
homogeneous unit homomorphism on $P^{\rm gp}$.
Primitivity gives an integral splitting of
$P^{\rm gp}\hookrightarrow Q^{\rm gp}$.
Extend this unit homomorphism by one on the
complement and divide the chart by it. The
corrected chart agrees exactly with the base
chart, while preserving every internal monoid
relation. The corrected lifts remain in the original source field.
The strict smooth map to this toric chart has
an equivariant locally free ordinary relative
cotangent module. Differentials of finitely
many homogeneous algebra generators generate
it. A nonzero homogeneous maximal minor
selects a basis near the chosen prime, giving
homogeneous ordinary \'etale coordinates.
Every resulting homogeneous rational function
in $F(\mu_1,\ldots,\mu_j)$ is of the form
$g\mu^e$, with $g\in F$ and $e\in\ZZ^j$.

Choose finite homogeneous algebra generators
$v_i=g_i\mu^{e_i}$ on one such affine chart.
At a radius where the chart contains the
centre all $|v_i|$ are at most one. Let $S$
be the subset for which $|v_i|=1$. A polynomial
term involving any other generator vanishes
in the residue. Among monomials in $S$ of the
same cube weight, divide by any one of them.
The remaining coefficient ratios belong to
the fixed old valued field, so their residue
cancellation is independent of the varying
radii. Terms of different weights cannot
cancel under the Gauss norm. Thus $S$, together
with the fixed old-field reduction, determines
the entire centre prime. There are at most
$2^q$ choices if the chart has $q$ generators.
A finite homogeneous affine cover gives the
claimed finite list. Such a cover exists by
using homogeneous generators of the stable
blowup ideals and of their finite
normalizations; invariant good opens have
finite covers by homogeneous basic opens.

Choose a basis of the free relative character
group. Its multiplicative directions and the
ordinary additive coordinates give precisely
\eqref{cube:relative-taylor} and its actual
two-sided carriers. A multiplicative direction
has shift exponent zero. An additive coordinate
$y=g\mu^e$ has shift exponent $e$: copying the
old radius variables to an independent block changes its
scale by the corresponding monomial ratio. These homogeneous
coefficient identities hold on the standard chart and then on
the \'etale chart by unique formal lifting. The complete-series
map, including the correction on the copied variables, is
specified in the next paragraph. All maps fix the base functions. Membership and
unit-generator conditions are the finite
inequalities $|g_i|r^{e_i}\leq1$ and their
equality faces. Their common subdivision
provides the required finite cells and
integer lists.

\paragraph{The torus correction in homogeneous transport.}
\label{cube:homogeneous-torus-correction}
Write $v=(v_1,\ldots,v_s)$ for the copied block and
$\mu=(\mu_1,\ldots,\mu_s)$ for the independent original block. Let $\alpha_v$ and $\alpha_\mu$
be the copied and original versions of an axis of weight shift $e$.
Let $u$ be its selected scale; it is an auxiliary variable fixed by
the axis and by the tori of the copied block. Put
\[
 A_U=\alpha_v(uU),\qquad
 \rho=u\mu^e/v^e,\qquad
 B_U=\alpha_\mu(\rho U),
\]
where $B$ fixes the copied block and all other auxiliary variables.
Let $D_k$ denote the degree-$k$ coefficient of $\alpha_\mu$.
The weight calculation gives
\[
 D_k(f\mu^n)(\mu^e)^k=g_{f,n,k}\mu^n
 \quad(f\in F,\ n\in\ZZ^s,\ g_{f,n,k}\in F).
\]
It follows first on the homogeneous chart, and then by formal
\'etale uniqueness, from conjugating an additive coordinate shift
by the grading torus; a multiplicative shift has $e=0$.
Thus $A$ and $B$ agree on $F$, and if
$A(v_b)=v_bF_b(U)$, then
\[
 B(\mu_b)=\mu_bF_b(U),\qquad B(v_b)=v_b.
\]
We correct the action on the copied block as follows.

Let $Z$ be the retained local ring on which $A$ is integral and
logarithmic, and on which the exact copied-variable tori are
integral and logarithmic. Hence $F_b\in1+UZ[[U]]$.
Write $\Theta_{\mathbf V}$ for their commuting product, and put
$c_b=F_b^{-1}-1\in UZ[[U]]$. Extend $A$ coefficientwise to
the series $\Theta_{\mathbf V}(f)$, fixing its formal variables,
and only afterwards substitute $V_b=c_b(U)$. In notation,
\[
 \Phi_U(f)=
 \left.A_*\bigl(\Theta_{\mathbf V}(f)\bigr)
                 \right|_{V_b=c_b(U)}.
\]
Each fixed coefficient order is a finite sum: all $c_b$ have
zero constant term. This is a ring map and has coefficients in
$Z$. Applying $A$ before substitution allows the $F_b$ to depend
on every old or copied variable. In particular
\[
 \Phi(v_b)=A(v_b)(1+c_b)=v_b,
 \qquad \Phi(f)=A(f)\quad(f\in F).
\]
It also fixes the remaining auxiliary variables. Consequently
its extension to the source field equals $B$ on the embedded
copy of $Z$. A logarithmic monomial $m$ satisfies
$\Theta(m)=mG_m(\mathbf V)$ with $G_m(0)=1$ and integral
coefficients. The same formula shows
$\Phi(m)/m\in Z[[U]]^\times$. The identities for $\mu_b$
give the corresponding logarithmic bounds for the new annular
generators and their vertical complementary generators.

Finally suppose $A$ has a positive-order unit coefficient,
either on an ordinary element or in a logarithmic ratio.
If a positive-order coefficient of some $F_b$ is a unit,
the identical coefficient of $B(\mu_b)/\mu_b$ is the required
visible coefficient. Otherwise every $F_b-1$, and hence every
$c_b$, has all coefficients in $\mathfrak m_Z$. The displayed
substitution then gives
\[
 \Phi(f)-A(f)\in\mathfrak m_Z[[U]],\qquad
 \Phi(m)/m-A(m)/m\in\mathfrak m_Z[[U]].
\]
Thus the original unit coefficient remains a unit. This proves
all-order integrality, logarithmic integrality and visibility
for the transported axis, with its actual scale $\rho$.
The remaining exact variable-torus axes retain scale one.

Coherent ideals give uniform noninvariance across the finite
chart cover. At a radius $r_0$
where the full unit ball is noninvariant, choose
an admissible ideal witnessing it. Replace it
by its finite old-chain stable hull $J$; its
norm at the old-chain Gauss point is unchanged,
and its full Taylor norm cannot become smaller.
A coefficient of finite degree $h$ witnesses
the strict failure already at some radius
$0<\rho<1$. Apply
Lemma~\ref{cube:exceptional-denominator} to the
order-$h$ principal-parts ideal. It gives a
global coherent stable ideal $D$ and an
exponent $d$ with
\[
 T_h(\Xi,J,\eta_r)=
       |D|(\eta_r)/|I_\Xi|(\eta_r)^d.
\]
Consequently
\begin{equation}\label{cube:coherent-witness}
 r\longmapsto
 \frac{|D|(\eta_r)\rho^h}{|I_\Xi|(\eta_r)^d}
                  -|J|(\eta_r)
\end{equation}
is continuous on the entire radius box and is
positive at $r_0$. Admissibility keeps its
denominator positive. Every high-order
coefficient in this comparison is controlled
by the same finite coefficient ideal and the
same exceptional power as the centre changes.

A finite open cover of the compact
noninvariant set by positive loci of
\eqref{cube:coherent-witness}, followed by the
maximum of its finitely many $\rho$'s, gives
one $m<1$ witnessing failure everywhere.
The full ball is the product of its coordinate
axes. If every axis preserved the relevant
norm at $m$, successive full coefficient
expansions would preserve it for the product,
contrary to the witness. Thus one axis is
noninvariant. Choose $D_0>1$ with $mD_0^3<1$.
For the finite integer exponent lists the
functions $r\mapsto r^e$ are uniformly
continuous and positive on the compact box.
A finite net can therefore ensure that the
ratio between corresponding monomials at a
point and its chosen net point lies between
$D_0^{-1}$ and $D_0$. The three successive
comparisons in copying, transporting and
ordering the radii are then bounded by
$D_0^3$. This is the desired strict common
margin. Finally, a homogeneous ideal has a
finite decomposition into cube weights.
After one common monomial clears the negative
weights, its coefficient ideals form a finite
stable list. This proves all four assertions.
\end{proof}

\subsection{Actual gluing and wall descent}

\begin{lemma}[Two-model gluing]\label{cube:two-model}
Let $C$ be any subset of a normalized tube. Let $s,t$
be stable models and $a,b$ stable admissible ideals.
Fix $x<y$. Suppose $s$ controls $a,b$ on
$C\cap\{\log|a|-\log|b|\leq y\}$, $t$ controls
them on $C\cap\{\log|a|-\log|b|\geq x\}$, and
the models are equivalent on the overlap. There is
one finite stable model equivalent to $s$ on the
first region and to $t$ on the second region.
All its alterations are base alterations, and all
its source modifications are normalized blowups
in the retained source field.
\end{lemma}

\begin{proof}
For a good-domain model $s$ and a stable ideal $J$,
let $R(s,J)$ be the following operation. Take the
full relative Taylor envelope of $J$ on the whole
certified good open of $s$, apply
Theorem~\ref{hs:preparation}, and blow up the resulting
monomial ideal. Extend its ideal to the original
source with the exceptional factor of
Lemma~\ref{cube:exceptional-denominator}. This is a
finite stable model; on the old good domain it is
exactly the stated log blowup. If $s$ controls $J$
at a point, $J$ and its envelope have the same norm.
Once the envelope has generator $h$, a generator of
$J$ attains $|h|$ and its quotient by $h$ is a local
unit. Hence $J$ itself is principal there.

Apply the following four refinements, with their actual bases:
\[
 A_s=R(s,I_t),\quad A_t=R(t,I_s),\qquad
 B_s=R(A_s,I_{A_t}),\quad B_t=R(A_t,I_{A_s}).
\]
Suppose $s$ and $t$ are equivalent at a centred state.  The
full-envelope unit-quotient argument makes $I_t$ principal at the
$A_s$-centre, and makes $I_s$ principal at the $A_t$-centre.
Thus there are actual local dominating morphisms $A_s\to t$ and
$A_t\to s$.  On the good open of $t$, the total defining ideal of
$A_t=R(t,I_s)$ is a vertical principal exceptional factor times
the monomial ideal which defines its log blowup.  Pulling it back
along $A_s\to t$ gives a monomial ideal at the good $A_s$-centre.
Here a dominating morphism between good vertical charts is a log
morphism: a function invertible off the base boundary remains so
after pullback, and the vertical log structures are canonical.
Consequently the full relative envelope of $I_{A_t}$ on $A_s$ is
the ideal itself.  The $B_s$-centre is exactly the centre on the
normalized blowup of $I_{A_t}$ over $A_s$.  The symmetric assertion
holds for $B_t$.  Both local constructions are therefore the
normalized blowup of $I_{A_s}I_{A_t}$ in the same original source
field.  Their centre rings are equal.  The simultaneous base-only
preparation preserves this equality by
Proposition~\ref{tor:finite-preparation}.

This construction has a finite simultaneous version with one
reference model $s_0$ and any finite list $s_1,\ldots,s_r$.
Process the pairs $(s_0,s_i)$ in order.  Whenever an operation
$R(s_0,J)$ is applied to the current reference model, apply the
same operation $R(-,J)$ to every previously matched companion.
At a centre where its ring and the reference ring were equal,
their full envelopes of the same ideal $J$ are equal; the two
new normalized blowup rings therefore remain equal.  Exceptional
extension factors are principal at these centres and have no
effect on this assertion.  The new companion receives the
symmetric two refinements in the displayed construction.  Every
model remains a log refinement of its original model on its
whole original good domain.  Induction gives finite models
$s'_0,s'_1,\ldots,s'_r$ such that
\begin{equation}\label{cube:finite-common-centres}
 w\in\Eq(s_0,s_i)\quad\Longrightarrow\quad
       \OO_{s'_0,c(w)}=\OO_{s'_i,c(w)}
\end{equation}
inside the retained field.  This construction is independent of
the subsequently selected point.  All operations are the actual
stable full-envelope operations, and all base preparations are
performed on the complete finite diagram.

We give the ideal that makes the two cutoffs. In
this paragraph replace $x,y$ by their positive
exponentials. Choose nonnegative integers $N,U,U'$
with
\[
 x^N e^{-U'}\leq e^{-U-1},\qquad
 e^{-U}\leq y^N e^{-U'-1}.
\]
Such a choice exists: take $N$ with
$N(\log y-\log x)>2$ and then choose the integer
$U'-U$ in the resulting interval, increasing both
$U,U'$ if necessary. Put
$\alpha=a^N\pi^{U'}$ and $\beta=b^N\pi^U$.
Use $R$ to principalize the cutoff factors and the
sums $\alpha+\pi\beta$ and $\beta+\pi\alpha$ on
the required sides. At an outer low-side centre the
first norm inequality now implies the actual ideal
inclusion $\alpha\subset\pi\beta$: the larger
summand generates their principal sum, since its
ratio has norm one and is a unit. The high-side
inclusion is symmetric. Thus the principal sum and its
unit quotient turn the norm inequality into actual divisibility.

Perform the four refinements on these models, and
write $B_1,B_2$ for their stable defining ideals.
Choose $M$ with $\pi^M\subset B_1,B_2$ and set
\begin{equation}\label{cube:glued-ideal}
 I=B_1\beta^M+B_2\alpha^M.
\end{equation}
On the low outer region,
$\alpha^M\subset\pi^M\beta^M\subset B_1\beta^M$,
so the second summand is absorbed. Thus the
normalized blowup of $I$ is equivalent to the low
model. The high outer region is symmetric. On the
overlap the centre rings of $B_1,B_2$ agree, and
all factors in \eqref{cube:glued-ideal} are monomial
there. Its normalized blowup is a log blowup of
that common good ring and retains both comparisons.
These three regions cover the specified $C$.
The finite chart union just constructed supplies
the certified good open of the output.
\end{proof}

\begin{lemma}[Homogeneous-unit quotient]
\label{cube:wall-quotient}
Let $A\subset F(\mu)$ be a normal finitely generated
graded algebra with $\Frac A=F(\mu)$, graded by
$\deg\mu=1$ and $\deg F=0$, the coefficient base being
in degree zero.
Suppose $u=\mu^M b/a$ is a homogeneous unit of positive
degree $M$, where $a,b\in F$. Then for every prime
$\mathfrak p$ of $A$, including nonhomogeneous primes,
\begin{equation}\label{cube:all-prime-comap}
 A_{\mathfrak p}\cap F
   =(A_0)_{\mathfrak p\cap A_0}.
\end{equation}
Finite homogeneous ideals and their normalized
blowups descend on the wall to ordinary finite
ideals in $F$, preserving the stated local-ring comaps.
The construction remains in $F$ for every $M$, including
when the characteristic divides $M$.
\end{lemma}

\begin{proof}
For a homogeneous fraction $c/d$ of degree zero,
where both degrees are $l$, write
\[
 \frac cd=
 \frac{c d^{M-1}u^{-l}}{d^M u^{-l}}.
\]
Both numerator and denominator are invariant.
More generally, for $f\in F\cap A_{\mathfrak p}$,
the denominator ideal $(A:f)$ is homogeneous. One
of the homogeneous components $d_l$ of a denominator
outside $\mathfrak p$ is itself outside
$\mathfrak p$. Then $d_l^M u^{-l}\in A_0$ is
outside $\mathfrak p$ and its product with $f$ lies
in $A_0$. This proves
\eqref{cube:all-prime-comap} for ordinary localization.

Here is the finite normalized-blowup calculation.
On an invariant chart write
$E=\operatorname{Nor}_{F(\mu)}D[u,u^{-1}]$ with
$D\subset F$. If $s_i$ are homogeneous generators
of an ideal, of degrees $l_i$, put
$d_i=s_i^M u^{-l_i}\in D$, enlarging the finite
invariant chart if needed. On its $s_i$-chart,
\[
 (s_j/s_i)^M=(d_j/d_i)u^{l_j-l_i}.
\]
It follows in both directions from integrality
that its invariant normal ring is
$\operatorname{Nor}_F D[d_j/d_i]$. These are the
charts of the normalized blowup of $(d_i)$, or of
its integral closure. The same calculation with
finite homogeneous generators shows that invariant
opens are covered by ordinary invariant basic
opens. It therefore glues the charts and their
local-ring comparisons.

\end{proof}

\begin{lemma}[A relative chart retaining the unit character]
\label{cube:strong-wall-chart}
Let $S$ be a prepared finite logarithmic base, or $\Spec V$ with
the finite coefficient interpretation of Proposition~\ref{tor:valuation}.
Let $X=\Spec A$ be a good relative model with the prepared primitive
relative charts of Proposition~\ref{cube:finite-cells}, with a
$\mathbb G_m$-action fixing all of $S$, and suppose $A$ contains an invertible homogeneous
element of degree $M>0$.  At any selected orbit there is an invariant
affine neighbourhood with an actual relative chart
\[
 T=\Spec B,\qquad
 B=\bigl(R\otimes_{\ZZ[P]}\ZZ[Q\oplus\ZZ H
                    \oplus\NN Z_1\oplus\cdots\oplus\NN Z_c]\bigr)
                    [Y_1,\ldots,Y_d],
 \qquad X\longrightarrow T.
\]
Here $P\to Q$ is the prescribed relative monoid map, with its exact
map from the base; $H$ maps to a unit $h$ of degree $e$, where $e$ is
the positive generator of the homogeneous-unit degree group at the
orbit and $e\mid M$; the $Z_i$ have degrees $l_i$ with
$0<l_i<e$; and the $Y_j$ are invariant.  The ordinary map is
\emph{strongly \'etale}: writing $B_0$ and $A_0$ for its degree-zero
rings, the map $B_0\to A_0$ is \'etale and
\begin{equation}\label{cube:actual-strong-square}
                 A=A_0\otimes_{B_0}B.
\end{equation}
The boundary of $X$ corresponds to $Q$; the divisors $Z_i=0$ are
ordinary relative smooth-coordinate divisors, included in the monoid
only for the torification calculation.  The chart and its strong
square can be retained with any finite list of actual old carriers,
marked ideals, and comparison maps, in the existing source field.
\end{lemma}

\begin{proof}
We first construct the actual relative \'etale map on graded
localizations.  Work in the graded localization at the
selected homogeneous prime.  Its homogeneous maximal ideal has
graded residue ring
\[
                         \kappa_0[\bar h,\bar h^{-1}],
                  \qquad \deg\bar h=e.
\]
Indeed the degrees of its nonzero homogeneous elements form a subgroup
$e\ZZ\subset\ZZ$, and each homogeneous piece is one-dimensional over
the degree-zero field.  The unit of degree $M$ shows $e>0$ and
$e\mid M$.  Bezout applied to a finite set of unit degrees supplies
an actual homogeneous unit $h$ of degree $e$.  Its inverse and all
the finitely many units used here are retained on an invariant affine
neighbourhood.  Such shrinking is legitimate: for a homogeneous
element $f$ of degree $a$, nonvanishing is equivalently nonvanishing
of the invariant element $f^M u^{-a}$.

Choose sharp characteristic charts at the selected source and base
points.  The prepared integral saturated relative map has the
primitive group inclusion used in Proposition~\ref{cube:finite-cells}.
Homogeneous lifts of a group basis give a chart on $Q$; comparison
with the fixed base chart gives a homogeneous unit homomorphism on
$P^{\rm gp}$.  Extend it along the splitting of
$P^{\rm gp}\hookrightarrow Q^{\rm gp}$ and divide the lifts by this
extension.  Thus the chart agrees with the base on every element of
the actual base monoid $P$.  Positivity and the finitely
many relations are retained after shrinking.  This is the usual
relative log-smooth chart construction; its strict ordinary
comparison to
$T_0=S\times_{\Spec\ZZ[P]}\Spec\ZZ[Q]$ is smooth near the selected
orbit.  Choosing the sharp chart makes it central there: $Q^+$
vanishes on that orbit.

Put $\mathcal D=\Omega_{X/T_0}$ and reduce this finite locally free
graded module modulo the homogeneous maximal ideal.  The element
$dh/h$ has degree zero and is nonzero. Map to the
differentials of the graded residue ring to verify this for the
actual extension $\kappa_0/\kappa(s)$.  The map from $T_0$ factors
through its degree-zero coefficient field, since $Q^+$ vanishes.
The summand
$\kappa_0[\bar h,\bar h^{-1}]\,d\bar h/\bar h$ is therefore free
and its displayed generator is the image of $dh/h$.

Differentials of finitely many homogeneous algebra generators span
$\mathcal D$.  For a homogeneous $f$ of degree $qe$ write
$f=h^q f_0$, with $f_0$ invariant.  Then
\[
                df=h^q\,df_0+q h^q f_0\,dh/h.
\]
Consequently the trivial $\ZZ/e\ZZ$-character part is spanned by
$dh/h$ and differentials of invariant functions.  The remaining
character parts are spanned by differentials of homogeneous functions
whose degrees are not in $e\ZZ$; these functions vanish on the orbit.
Multiplication by a power of $h$ puts their degrees in $\{1,\ldots,e-1\}$.
Graded linear algebra now chooses a differential basis consisting of
$dh/h$, some $dZ_i$, and some invariant $dY_j$.  The first vector is
independent of the invariant vectors because its image in the
Laurent-coordinate summand just described is nonzero, whereas theirs
have zero image in that summand.  A homogeneous determinant keeps the
basis on an invariant neighbourhood.  The smooth-coordinate criterion
gives the displayed ordinary \'etale map, with $h$ as one of its
ordinary smooth coordinates.

We next verify the hypotheses which make this map strong.  At the
selected orbit the source stabilizer is the group scheme $\mu_e$:
the stabilizer equations for all homogeneous functions with nonzero
value are precisely $t^a=1$ for $a\in e\ZZ$.  On the target, $Q^+$
and all $Z_i$ vanish, the $Y_j$ have degree zero, and $H$ is an
invertible coordinate of degree $e$.  Its stabilizer is therefore
the same group scheme $\mu_e$, including its infinitesimal part.
All geometric orbits on either side are closed.  Indeed the image
algebra of an orbit map contains $t^M,t^{-M}$ on the source, and
$t^e,t^{-e}$ on the target; the Laurent algebra $k[t,t^{-1}]$ is
finite integral over that image algebra.  The orbit map consequently
has closed image.  In particular the target orbit is special.

For a Noetherian base, apply the local fundamental lemma
\cite[Lemma 5.6.2 and Theorem 5.6.4]{ATLuna2015}.  Equality of the
stabilizers and the special-orbit condition have just been checked.
The ordinary map is \'etale, so both cotangent-complex conditions in
that lemma vanish.  It follows, after an invariant shrinking, that
the map is strongly \'etale, proving
\eqref{cube:actual-strong-square}.  This is also the relative
coordinate form of the chart construction in
\cite[Proposition 3.2.10 and Theorem 3.6.11]{AT2016}.  The lattice
kernel relevant to that construction is $e\ZZ$, which is torsion
free. The argument applies to every positive $e$ and $M$.

Over $V$, descend the \emph{already constructed} finite graded rings,
the actual ordinary \'etale map, its \'etale certificate, $h,h^{-1}$,
the coordinates, and the exact $P\to Q$ map to a finitely generated
degree-zero coefficient ring $R_i\subset V$. Luna's lemma uses the
retained \'etale map, stabilizers and special orbit at this stage.
At the image of the selected point, residue-field injection preserves
the vanishing and nonvanishing of the homogeneous functions.  Their
nonzero weights lie in $e\ZZ$, and the retained $h$ realizes $e$;
the source and target stabilizers at this finite stage are again
exactly $\mu_e$.  Both unit directions and the \'etale certificate
have been retained, so the preceding Noetherian argument applies
there.  Shrink by a degree-zero element not vanishing at the point.
It gives an actual finite strongly \'etale Cartesian square.

For any graded $R_i$-algebra $E$ and any degree-zero base change,
\[
              (E\otimes_{R_i}V)_0=E_0\otimes_{R_i}V,
\]
because tensor product preserves the direct-sum grading.  Therefore
base change of that finite square gives
\eqref{cube:actual-strong-square} over $V$, and base change of its
invariant \'etale map remains \'etale.

All the additional data in the statement are finite algebraic
diagrams.  Include their equations, maps, inverses, ideal-generator
identities and selected component fields at the same coefficient
stage. The actual old two-sided carrier equalities are retained.  Formal
\'etaleness then recovers every coefficient identity after base
change.  The coefficient construction uses the images of the finitely
many homogeneous generators in the fixed source field.  Including
$\mu$ and their degree-zero coefficients records the subfield
$F_i(\mu)$ at every stage; normalization is always taken in this
specified field and in its prescribed composite after base change.
The source field is the indicated composite throughout.
\end{proof}

\begin{proposition}[The stable torific modification of a wall]
\label{cube:torific-wall}
Let $A\subset F(\mu)$ be a good normal wall chart with
$\Frac A=F(\mu)$, $\deg\mu=1$, and all base functions in degree
zero.  Assume $\mu$ is regular and vertical, and
$u=\mu^M b/a\in A^\times$ has degree $M>0$.  Set
\[
       J_l=A\cdot A_l\quad(0\le l<M),
                  \qquad J_{\rm tor}=\prod_{l=0}^{M-1}J_l.
\]
These are finite ideals.  With the old carriers of the cube,
they are strictly stable.  Their normalized blowup, followed by the
prescribed simultaneous base-only toroidal preparation, has good
relative charts on both the source and its degree-zero quotient.
Over a fixed $V$ the same assertion is obtained through finite
coefficient diagrams and the resulting modification is over that
same $V$.  The assertion holds at every centre and in every
characteristic.

The modification is the identity where $\mu$ is a unit.  On a locus
which is already a log refinement of the actual cube pullback of an
old good model, it is a log blowup.  These are the comparison loci
retained in the slicing argument.
\end{proposition}

\begin{proof}
For homogeneous algebra generators $a_i$ of degrees $d_i$,
$a_i^M u^{-d_i}\in A_0$.  Monomials with exponent less than $M$ in
each $a_i$ generate $A$ over $A_0[u,u^{-1}]$.  Taking a fixed
degree and adjusting by powers of $u$ gives a finite $A_0$-generating
set of every $A_l$, over an arbitrary coefficient base.  Invariant rings are finite type as well: lift
the grading to a polynomial presentation and use the finitely
generated monoid of degree-zero monomials; passage to degree zero is
exact for graded modules.

The earlier carriers inherited from $F$ fix $\mu$, so all of
their coefficients preserve the $\mu$-weight.  The added
$\mu$-torus carrier sends $\mu$ to $\mu(1+U)$; it multiplies a
weight-$l$ element by $(1+U)^l$, whose every coefficient again
has weight $l$.  Thus this carrier also preserves the weight
pieces, including negative weights.  Hence every $J_l$ is
coefficient-stable.  Lemmas~\ref{val:coefficient-module} and
\ref{val:stable-hull} turn this into the actual two-sided equality
on its finite algebraic carrier.  The ideals glue because their
definition uses all regular homogeneous rational functions of the
given weight.  This assertion also holds at an ordinary prime
$\mathfrak p$.  If a homogeneous rational function $f$ of degree $l$
is regular there, its homogeneous denominator ideal has a homogeneous
element $d\notin\mathfrak p$, say of degree $k$.  The invariant
denominator $d^M u^{-k}\notin\mathfrak p$ then satisfies
$d^M u^{-k}f\in A_l$.  Thus the intrinsic local weight ideal is
exactly $J_lA_{\mathfrak p}$ at each ordinary prime.  They are admissible: $\mu^l\in J_l$, and the
annulus relation puts a power of the base boundary in $(\mu)$.
Extend $J_{\rm tor}$ from the wall with its actual exceptional
factor.  A principal exceptional factor does not change a local
blowup, so this gives the required global finite stable centre.

Use Lemma~\ref{cube:strong-wall-chart}.  On its neighbourhood,
$A_l=A_0\otimes_{B_0}B_l$, so the weight ideals are the pullbacks
of the monomial weight ideals on the displayed relative chart.
Also $A_{l+e}=hA_l$, whence
\[
             J_{\rm tor}=
                  \left(\prod_{l=0}^{e-1}J_l\right)^{M/e}.
\]
Taking this positive power leaves its normalized blowup unchanged.
Write $P'=Q\oplus\ZZ H\oplus\NN Z_1\oplus\cdots\oplus\NN Z_c$
and let $\chi:(P')^{\rm gp}\to\ZZ$ be the weight map.
The following simultaneous monoid calculation treats all weight
ideals on the same chart.

On a product-generator chart choose a monomial $g_l\in P'$ of
weight $l$ for every $0\le l<e$.  The normalized chart monoid is
the saturation of
\begin{equation}\label{cube:torific-chart-monoid}
 N=P'\bigl[m-g_l:\ m\in P',\ \chi(m)=l,\ 0\le l<e\bigr]
                       \subset (P')^{\rm gp}.
\end{equation}
Only finitely many generators of each monomial ideal are needed
in this formula.  Let $I$ consist of the ordinary indices $i$ for
which every $g_l$ has zero $Z_i$-coordinate.  The strict transform
of $Z_i=0$ can meet this affine chart only for $i\in I$: if a
denominator has a positive $Z_i$-coordinate, this chart misses the
generic point of that horizontal divisor and hence its entire
strict transform.  For $i\in I$ put
\[
                           E_i=Z_i-g_{l_i}.
\]
Every $E_i$ has weight zero.  Set
$Q_I=Q\oplus\ZZ H\oplus\bigoplus_{i\notin I}\NN Z_i$ and let
$N_I$ be obtained from $Q_I$ by adding all the differences
$m-g_l$ with $m\in Q_I$ of weight $l$.  Then
\begin{equation}\label{cube:torific-split}
                  N=N_I\oplus\bigoplus_{i\in I}\NN E_i.
\end{equation}
Indeed, if $m=m_0+\sum_{i\in I}a_iZ_i$ has weight $l$, then
\[
 m-g_l=\sum_{i\in I}a_iE_i+
          \left(m_0+\sum_{i\in I}a_i g_{l_i}-g_l\right),
\]
and the expression in parentheses is a generator of $N_I$.
Conversely all displayed generators belong to $N$.  Directness
follows by projecting to the independent $Z_i$ lattice coordinates.
Saturation preserves this direct product:
\[
                 N^{\rm sat}=N_I^{\rm sat}
                                  \oplus\bigoplus_{i\in I}\NN E_i.
\]
The strict transform of $Z_i=0$ is the coordinate divisor $E_i=0$.
Removing these temporary horizontal divisors from the logarithmic
boundary therefore makes the $E_i$ ordinary \emph{invariant}
smooth coordinates.  Every other ordinary nontrivial character
has been absorbed into the vertical monoid $N_I^{\rm sat}$.
This is the relative form of the integral calculation in
\cite[Lemma 4.5.4]{AT2016}; its base map lands in the first factor
throughout \eqref{cube:torific-split}.

The final boundary is the original vertical boundary together with
the exceptional divisor.  To verify verticality directly, on this
product chart each $J_l$ is generated by its selected homogeneous
generator; that generator divides $\mu^l$.  It is therefore a unit
off the base boundary. Thus the final logarithmic boundary is vertical.

Ordinary \'etale base change commutes with blowup and normalization.
Moreover the strong square remains strong on these charts: if
$B'$ is a normalized monomial chart and
$A'=A_0\otimes_{B_0}B'$, then
\[
              A'_0=A_0\otimes_{B_0}B'_0,
                    \qquad A'=A'_0\otimes_{B'_0}B'.
\]
Thus its invariant ordinary comparison is actually \'etale.
For $Q'=N_I^{\rm sat}$ and $\Lambda=(Q')^{\rm gp}$, the invariant
monoid is
\[
                 Q'_0=Q'\cap\ker(\chi:\Lambda\to\ZZ).
\]
It is fs and saturated in that kernel.  It generates the entire
kernel: if $v=a-b$ has weight zero, write $d=\chi(a)=\chi(b)$;
since $H$ is a unit of weight $e$, both
$a+(e-1)b-dH$ and $eb-dH$ belong to $Q'_0$ and their difference
is $v$.  The base lattice lies in the kernel.  Hence the relative
kernel lattice quotient is a subgroup of the original free
relative lattice quotient, and is free.  Together with the invariant
ordinary coordinates, this is a log-smooth relative quotient chart.
Apply Proposition~\ref{tor:finite-preparation} simultaneously to
the finite source and quotient monoid diagrams to make every
relative map integral and saturated.

Over $V$, perform these finite monoid operations on a coefficient
diagram and apply Proposition~\ref{tor:valuation}.  The resulting
normal chart is finite over the actual ordinary blowup, is
birational in the specified source field, and makes the same finite
ideal invertible; it is therefore the normalization of that blowup
in that field.  All preparation is in the degree-zero coefficient
base, whose finite extensions are embedded in the already fixed
algebraically closed field $C$.  Ordinary pullback to $V$ has the
same base and the same prescribed generic fields.  The finite
strong square, the monoids, the \'etale comparisons and all retained
carrier identities are pulled back together from this finite
coefficient diagram.

These constructions cover every homogeneous orbit.  An arbitrary
prime is treated through its homogeneous prime and an invariant
neighbourhood; the subsequent local-ring comparison is the
all-prime identity of Lemma~\ref{cube:wall-quotient}.  A finite
subcover handles a quasi-compact wall and finitely many requested
comparison loci.

Finally, when $\mu$ is a unit, every $J_l$ contains the unit
$\mu^l$, so the modification is the identity.  On an actual cube
pullback of an old good model, old ordinary coordinates have weight
zero and all nonzero weights lie in the annulus monoid.  The weight
ideals are consequently generated by vertical monomials.  This
description persists under its log refinements and under the
simultaneous base preparation.  There the torific modification is
a log blowup and retains the required Taylor equivalence.
For an arbitrary incoming good wall ring, goodness of the output
and principalness of its retained incoming centre give forward
domination.
\end{proof}

\paragraph{Geometric wall descent.}
To obtain good quotient charts, apply
Proposition~\ref{cube:torific-wall} before taking the quotient,
and retain its finite stable centre with the exceptional factor
specified there.  Lemma~\ref{cube:strong-wall-chart} and
\eqref{cube:torific-split} provide actual strongly \'etale relative
charts after this modification.  Their degree-zero charts use the
\emph{kernel} of the character map and invariant ordinary
coordinates.  Prepare the finite source and quotient diagrams
together.  The all-prime identity applies to these final charts and
identifies their local rings with the required comaps in $F$.
The comparisons retained are identity on the $\mu$-unit locus and
log-refinement equivalence on each prescribed pullback-good locus,
as in Proposition~\ref{cube:torific-wall}.  This proves the geometric
wall descent in the original field $F$, for every positive $M$.

\begin{proposition}[Pointwise simultaneous wall slices]
\label{cube:pointwise-slicing}
Fix one annulus variable $\mu$, a positive integer $M$, and a
finite list $(\Xi_i,a_i,b_i)$ of stable model and wall-ideal data.
Choose index zero as reference.  There are finite stable slice
models $r_i$, chosen before any centred state, with the following
properties.  Write $p$ for the cube projection and put
\[
 \mathcal W_i(u,w)\quad\Longleftrightarrow\quad
 p(u)=w,\quad |\mu|_u^M|b_i|_w=|a_i|_w,\quad
 u\in\PS(\Xi_i,p^*a_i)\cap\PS(\Xi_i,p^*b_i).
\]
If $\mathcal W_i(u,w)$ holds, then $r_i$ is good at $w$, controls
$a_i,b_i$ there, and $p^*r_i$ controls $I_{\Xi_i}$ at $u$.
Consequently every control assertion
$u\in\PS(\Xi_i,p^*J)$ implies $w\in\PS(r_i,J)$.
In addition,
\[
 \mathcal W_0(u,w),\quad\mathcal W_i(u,w),\quad
 u\in\Eq(\Xi_0,\Xi_i)
       \quad\Longrightarrow\quad w\in\Eq(r_0,r_i).
\]
The reverse assertion
$u\in\PS(\Xi_i,p^*I_{r_i})$ holds if $|\mu|_u=1$, or if
$\Xi_i$ is the actual cube pullback of an old model good at $w$.
Thus the statement includes the upper annulus endpoint.
\end{proposition}

\begin{proof}
Put $L_i=p^*a_i+\mu^M p^*b_i$.  Apply the full-envelope refinement
to $p^*a_i\,p^*b_i\,L_i$ on $\Xi_i$.  At every point satisfying
$\mathcal W_i$, this product is controlled: a good model controls
the vertical monomial $\mu$, and control is preserved by products
and by sums whose summands are controlled.  Thus each factor
becomes principal.  Since the two summands of $L_i$ have equal
norm at a wall centre, their quotients by a generator of $L_i$
both have norm one, hence are units.  This gives the actual
homogeneous-unit wall charts.

Perform \eqref{cube:finite-common-centres} on this finite list
before torifying.  These further log refinements preserve every
principal factor and every control assertion.  They make the
pre-torific centre rings of inputs zero and $i$ equal wherever
the two wall conditions and their input equivalence hold.
Torify each prepared wall as in Proposition~\ref{cube:torific-wall}.
On an equal pre-torific local ring the intrinsic ideals
\[
                 J_l=\langle f\in R:\ f\text{ has weight }l\rangle_R
\]
are identical.  The exceptional factors used for extending the
centres are principal there.  Hence the two normalized torific
blowups have the same centre ring in $F(\mu)$.  Their degree-zero
comaps in $F$ are equal by Lemma~\ref{cube:wall-quotient}.
The common-ring refinements therefore prove simultaneous slice
equivalence for the original equivalent models.

For the remaining assertions, choose a final invariant affine
graded wall chart $A'$ and put $D=A'_0$.  After an invariant
shrinking around the selected centre, the total ideals $a_i,b_i$
are principal with generators among the old generators in $F$.
Indeed all the required ratios lie in the centre ring intersected
with $F$, and the all-prime denominator identity puts these
finitely many ratios on one invariant affine neighbourhood.
They are therefore principal in $D$ as well.  On this affine
chart one has
\[
             A'=\operatorname{Nor}_{F(\mu)}D[u,u^{-1}],
                         \qquad u=\mu^M b_i/a_i.
\]
The algebraic quotient calculation realizes $D$ as a chart of
$r_i$, and realizes $A'$ as the corresponding unit-ratio chart
of the normalized blowup of $L_i$ on the good cube pullback
$p^*r_i$.
The latter is a log blowup of the good cube pullback $p^*r_i$:
$a_i,b_i$ are vertical principal monomials on $D$, and $\mu$
is an annulus monomial.  Consequently it is Taylor-equivalent
to $p^*r_i$ at this centre.  At an ordinary prime $\mathfrak p$
of $A'$ the two centre rings used here are
$A'_{\mathfrak p}$ and
$D_{\mathfrak p\cap D}=A'_{\mathfrak p}\cap F$.
The displayed affine normalization identity is localized at
these ordinary primes.

The final model is good and dominates $\Xi_i$, whose defining
ideal has become a vertical principal monomial.  It therefore
controls $I_{\Xi_i}$.  The preceding log-blowup comparison passes
this control to $p^*r_i$.  Transitivity and cube restriction give
the assertion for every $J$.  If $\mu$ is a unit, torification
is the identity and all earlier steps are log refinements of
$\Xi_i$; hence the reverse comparison holds too.  If $\Xi_i=p^*s$
with $s$ good, all its preparation steps are log refinements of
that actual pullback, so its torific ideal is monomial and the
same reverse comparison follows.  This is precisely the
restricted comparison in Proposition~\ref{cube:torific-wall}.
\end{proof}

\begin{corollary}[Bounded slicing with old-model comparisons]
\label{cube:slicing}
Suppose $m=(\ell_a-\ell_b)/M$ lies in a fixed strict subinterval
of the auxiliary annulus.  Given a cube model $\Xi$ and finitely
many specified old models $s_j$, there is one finite stable slice
$r$ with the following all-lifts conclusion.  If, on every wall
lift of $w$, $\Xi$ controls $p^*a,p^*b,p^*J$, then $r$ controls
$J$ at $w$.  If in addition $s_j$ is good at $w$ and
$\Xi\sim p^*s_j$ on every such lift, then $r\sim s_j$ at $w$.
Equivalently one may explicitly retain the old controls of $a,b$
as in the abstract slicing axiom; under the displayed equivalence
they follow already by transitivity.  Compact germ slicing follows
by the stated clamping and compact-complement projection argument.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{cube:pointwise-slicing} simultaneously to
the reference input $(\Xi,a,b)$ and the additional \emph{actual}
pullback inputs $(p^*s_j,a,b)$. At a comparison point,
$p^*s_j$ controls $p^*a,p^*b$ by transitivity from the reference
input, so it satisfies the same wall-detection condition.
Its preparation is a log refinement of that actual pullback;
its torific ideal is monomial.  Its own slice $r_j$ is therefore
equivalent to $s_j$, by the forward and restricted reverse
assertions of the proposition and cube restriction.  The
simultaneous common-ring argument gives $r\sim r_j$, hence
$r\sim s_j$.

This also explains geometrically why the reference torification
is harmless on the required comparison locus: its prepared
centre ring equals that of the companion, which is an actual
log refinement of $p^*s_j$.  This conclusion is obtained by the
four finite refinements from the given equivalence hypothesis.  All companions and their stable
centres are included in one finite diagram.  The all-lifts
hypotheses now give the asserted pointwise conclusions, and
their compact versions give the required open neighbourhoods.
\end{proof}

\subsection{Finite-order principalization and the added variable}

\begin{proposition}[Local relative calculus]
\label{cube:local-calculus}
Fix $n$ and suppose sector extension has been proved
for every frame of degree-zero dimension $n$ and
defect strictly smaller than $m$, with arbitrary
finite torus rank. Then the following operations
exist for every frame of defect at most $m$.

First, for every integer $\nu\geq0$, stable models
$s_0,s_1,\ldots,s_r$, stable marks $a,b,I$, and
$x'<x$, there are stable models $t_0,t_1,\ldots,t_r$
with the following \emph{universal} pointwise
conclusion. Put $\psi=\log|a|-\log|b|$ and
\begin{align*}
 O_\nu(s,w)\quad\Longleftrightarrow\quad&
 w\in\PS(s,a)\cap\PS(s,b),\qquad
 T_\nu(s,I,w)=N(s,I,w,1),\\
 \operatorname{Out}(s,t,w)\quad\Longleftrightarrow\quad&
 w\in\PS(t,I)\cap\PS(t,I_s),\qquad
 \bigl(w\in\PS(s,I)\Longrightarrow w\in\PS(s,I_t)\bigr).
\end{align*}
For every normalized state $w$, one has
\begin{equation}\label{cube:p2-universal}
\begin{split}
 O_\nu(s_0,w)&\Longrightarrow
       \operatorname{Out}(s_0,t_0,w),\\
 O_\nu(s_l,w),\quad
 [\psi(w)\leq x\Rightarrow w\in\Eq(s_l,s_0)]
 &\Longrightarrow
 \operatorname{Out}(s_l,t_l,w)\\
 &\qquad{}\land
 [\psi(w)\leq x'\Longrightarrow w\in\Eq(t_l,t_0)].
\end{split}
\end{equation}
The outputs are chosen simultaneously for all normalized states.

Second, the ordinary three-band added-variable
operation of Lemma~\ref{cube:class-fill} exists,
with its high-band equivalence on the entire good
domain of $t$. Its defect-reducing calls occur
before the wall quotient. The zero-defect cases of
both assertions require no extension hypothesis.
\end{proposition}

\begin{proof}
We first record how a smaller-defect sector theorem
is used with a pointwise conditional premise. Given
$J,a,b,I_0$ and $x'<x$, choose powers of $a,b$ and
$\pi$ with a strict gap at $(x'+x)/2$, as in the
proof of Lemma~\ref{cube:two-model}; call them
$\alpha,\beta$. Refine $I_0$ by the envelope of
$Jab(\alpha+\beta)$ and blow up its product with
$\alpha+\beta$. In this model retain the union
of the open where $\beta\subset\alpha$ and the
open where the model is good and $Jab$ is
principal. This is an actual stable localization
of the same degree-zero dimension and defect.
Every state satisfying the conditional assertion
``if $\log|a|-\log|b|\leq x$, then $I_0$
controls $J,a,b$'' has a centre in this union:
on the outer side the first chart applies, and
on the remaining side the envelope refinement
makes $Jab$ principal. In the strict inner sector
$\alpha<\beta$, the first alternative is
impossible. The strict inequality supplies a
norm-open tube neighbourhood in the localization
where the unit model controls $Jab$. Apply the
smaller-defect sector theorem on that localized
frame and extend its finite centre back with
its exceptional factor. The result has the
required pointwise conditional conclusion for
every original state; on the inner sector its
equivalence to $I_0$ follows from the envelope
comparison. This construction justifies the
pointwise uses of the smaller-defect theorem
below.

We next give the finite radius algebra before the
induction. Suppose $\nu\geq1$. On the good domain
of $s$ set
\begin{equation}\label{cube:gamma}
 \gamma(s,I,\nu,w)
 =\max_{0\leq q<\nu}
   \left(\frac{T_q(s,I,w)}{N(s,I,w,1)}\right)^{1/(\nu-q)}.
\end{equation}
Admissibility makes this positive, and it is at
most one. Let $L=\nu!$. Use
Lemma~\ref{cube:exceptional-denominator} to give the
finitely many coefficient ideals and the full
coefficient ideal a common exceptional denominator.
Write their numerators as $C_q$ and $C_\infty$.
Then \eqref{cube:gamma} is the positive root of
\begin{equation}\label{cube:gamma-ideals}
 \gamma^L|b_\gamma|=|a_\gamma|,
 \qquad
 a_\gamma=\sum_{q<\nu}
   C_q^{L/(\nu-q)}C_\infty^{L-L/(\nu-q)},
 \quad b_\gamma=C_\infty^L.
\end{equation}
The ideals are actual stable coherent ideals.
After increasing a common exceptional power, put
$H=I I_s^d$ and choose $c_\gamma$ whose norm is
$N(s,H,w,1)$. A principal monomial factor has a
normalized formal unit with bounded inverse, so
this twist changes both sides of every Taylor
comparison by the same norm. In particular it
does not alter $\gamma$.

At a point where $T_\nu=N(1)$, elementary comparison
of the finitely many terms in
\eqref{cube:finite-taylor} gives
\begin{equation}\label{cube:gamma-tie}
 N(s,H,w,\gamma)=|c_\gamma|(w)\gamma^\nu,
 \quad
 T_q(s,H,w)\gamma^q=|c_\gamma|(w)\gamma^\nu
 \text{ for some }q<\nu.
\end{equation}
Indeed the definition bounds all terms of degree
less than $\nu$ by the right side, a maximizing
$q$ gives equality, and terms of degree at least
$\nu$ are bounded by $N(1)\gamma^\nu$. Above
$\gamma$ the norm strictly increases, unless
$\gamma=1$ leaves no larger allowed radius. If
$s$ already controls $I$, $T_0=N(1)$ and
$\gamma=1$.

The localization on which these are radius data must be chosen
before appending the ball. We make that choice explicitly. Choose
the common exceptional exponent above so that
\[
 |c_\gamma|=|I_s|^dN(s,I,w,1),\qquad
 |D_\nu|=|I_s|^dT_\nu(s,I,w),
 \qquad c_\gamma=C_\infty,
\]
where $D_\nu$ is the numerator of the cumulative order-$\nu$
coefficient ideal. The extension and direct image in
Lemma~\ref{cube:exceptional-denominator} can be chosen compatibly
with the inclusions of coefficient ideals. Thus
$C_q\subset c_\gamma$ and $D_\nu\subset c_\gamma$ on the old
good domain. Put $p=ab$, where $a,b$ are the original sector
cutoff marks, and use the specific finite stable ideal
\begin{equation}\label{cube:gamma-preparation-ideal}
 E=p\,c_\gamma D_\nu I_s(D_\nu+c_\gamma).
\end{equation}
Let $s'=R(s,E)$. Retain the invariant quasi-compact open $V$
where $s'$ is good, dominates the old good open, $E$ is
principal, and
\begin{equation}\label{cube:gamma-order-open}
 c_\gamma\subset D_\nu.
\end{equation}
The last condition is an actual ideal inclusion in the local
ring. It is an open condition because, on the principal locus
of $E$, both ideals and their sum are principal. All these
conditions are preserved by the old carriers.

This open contains every state satisfying $O_\nu(s,w)$.
Indeed, if $\eta_1$ denotes the full relative unit-ball Gauss
transform at $w$, the composition identity gives
\[
 N(s,I,\eta_1,1)=N(s,I,w,1),\qquad
 |I_s|(\eta_1)=|I_s|(w).
\]
Consequently $s$ always controls $c_\gamma$. At a state with
$T_\nu(s,I,w)=N(s,I,w,1)$ it also controls $D_\nu$, since
\[
 T_\nu(s,I,\eta_1)\leq N(s,I,\eta_1,1)
   =T_\nu(s,I,w).
\]
The constant coefficient supplies the reverse inequality.
The two cutoff marks and $I_s$ are controlled there as well,
so $s$ controls every factor of
\eqref{cube:gamma-preparation-ideal}, and hence $E$.
The full-envelope refinement therefore makes $E$ principal
at the lifted centre. The equality
$|c_\gamma|=|D_\nu|$, together with principality of
$D_\nu+c_\gamma$, implies
\eqref{cube:gamma-order-open}: a generator attaining the norm
of this principal sum has unit quotient at the centre.

Conversely, every centred state on $V$ satisfies
$T_\nu(s,I,w)=N(s,I,w,1)$. In fact,
\eqref{cube:gamma-order-open} gives the inequality
$N(s,I,w,1)\leq T_\nu(s,I,w)$ after cancelling the positive
factor $|I_s|^d$, and the opposite inequality is automatic.
Thus \eqref{cube:gamma-tie} holds at every centred state of
this single open. The relative Taylor norms of $s$ and $s'$
are equal on $V$, since $s'$ is a log refinement there.

The three radius ideals are bounded on the entire
$\gamma$-ball, as follows. Write
$\eta_\gamma$ for its Gauss transform. The full additive
and multiplicative Taylor laws and their inverses give
\begin{equation}\label{cube:gamma-gauss-composition}
 N(s,I,\eta_\gamma,r)
   =N(s,I,w,\max\{r,\gamma\})\qquad(0\leq r\leq1).
\end{equation}
This proves that the norms of $c_\gamma$ and
$b_\gamma=c_\gamma^L$ do not change. The finite Taylor
formula also gives the two elementary equivalences
\[
 \begin{aligned}
 T_\nu=N(1)&\Longleftrightarrow
 N(r)\geq N(1)r^\nu\text{ for every }0\leq r\leq1,\\
 N(r)\leq N(1)r^\nu&\Longleftrightarrow\gamma\leq r
 \quad(0<r\leq1),
 \end{aligned}
\]
the second under the first condition. The first equivalence
in the reverse direction follows by taking $r<1$
sufficiently close to one in the finite maximum.
Equation~\eqref{cube:gamma-gauss-composition} shows that the
order condition still holds at $\eta_\gamma$, and its value
at $r=\gamma$, together with \eqref{cube:gamma-tie}, gives
$\gamma(s,I,\nu,\eta_\gamma)\leq\gamma(s,I,\nu,w)$.
The identity \eqref{cube:gamma-ideals} now proves
$|a_\gamma|(\eta_\gamma)\leq|a_\gamma|(w)$.
This is exactly the required boundedness of all three
ideals; constant coefficients give equality when needed.
Finally $b_\gamma,c_\gamma$ are principal throughout $V$.
If $\gamma=1$, then $a_\gamma\subset b_\gamma$ and their
norms agree, so the same unit-quotient argument makes
$a_\gamma$ principal at that centre as well.

All subsequent rounded opens are taken over this $V$.
In particular their defect bound is a bound at every
centred state of the rounded frame. The localization is fixed
before choosing a compact set or a state $w$.
We describe once the rounded model used for either
radius construction. Add a variable $T$ in a
sufficiently large annulus and, for data satisfying
\[
 \Lambda^M|b|=|a|,\qquad
 N(s,H,w,\Lambda)=|c|\Lambda^e,
\]
take the stable normalized blowup of
\begin{equation}\label{cube:rounded-ideal}
 I_s\,a b c\,(a+T^M b).
\end{equation}
Retain the quasi-compact open over the old good
domain on which $a,b,c$ are principal and
$a/(T^M b)$ is a unit. Its tube consists exactly
of all lifts with $|T|=\Lambda$, by the blowup
universal property. The full relative Taylor ball
scaled by $T$ has the actual carrier obtained from
\eqref{cube:relative-taylor} by $U\mapsto TU$.
Its old and new maps preserve this rounded ring:
the radius inequalities put all normalized
coefficients of its generators in the ring,
while the inverse Taylor identities give the
reverse inclusion.

We verify that appending this ball retains every condition of
Definition~\ref{val:admissible-frame}, including its condition at
every prime over $T=0$. Let $P\subset A_0$ be an old relative
log chart, with $A_0$ \'etale over $P$, and let $A'$ be a
normal affine chart of the rounded model. Its field is
$\Frac(A_0)(T)$, with any already present auxiliary variables
included in $A_0$. Denote the scaled Taylor map by $\tau_T$.
The coefficient bounds just proved say
$\tau_T(A')\subset A'[[\mathbf U]]$.

Inside that series field form the two one-sided carrier rings
\[
 B_s=A'[\mathbf U,(1+TU_i)^{-1},\tau_T(A_0)],\qquad
 B_t=\tau_T(A')[\mathbf U,(1+TU_i)^{-1},A_0],
\]
where the displayed inverses are included only for the
multiplicative coordinates. Their structure maps from
$A'[\mathbf U]$ are respectively the constant map and the
map $a\mapsto\tau_T(a)$. Each is injective, of finite type,
and unramified: the translated coordinate formulas reduce
this assertion to the \'etale inclusion $P\subset A_0$.
An unramified finite-type dominant map of domains over a
normal domain is \'etale. Indeed, locally an unramified map
is a closed immersion into an \'etale scheme; that scheme
is normal, and a dominating integral closed subscheme is
an open-and-closed normal component. Thus both one-sided
structure maps are \'etale.

The fraction fields of $B_s$ and $B_t$ agree, because
$\tau_T$ fixes $T$ and $A'$ lies in $\Frac(A_0)(T)$.
Every generator of $B_s$ has all its coefficients in $A'$:
the translated old generators have coefficients in $A_0[T]\subset A'$, and
the displayed inverses have integral geometric-series expansions.
For $B_t$ the all-centred-state bounds give
$\tau_T(A')\subset A'[[\mathbf U]]$ in every order.
The resulting twisted coefficient automorphism and its recursive
inverse preserve $A'[[\mathbf U]]$. Thus the same integrality
holds relative to either structure map.
Lemma~\ref{val:section-denominator}, applied to the finitely
many algebra generators, with all their coefficients retained,
in both directions therefore gives a common
localization $E$ of $B_s$ and $B_t$ by elements whose section
values are one. It has both \'etale projections and the
entire identity section.

Before taking this common localization, make the following
additional section-preserving localization in each one-sided
ring. Modulo $T$, the two maps from the old chart $A_0$
agree on $P$. In $\Spec(A_0\otimes_P A_0)$ the diagonal is
open and closed, since $A_0/P$ is separated and \'etale.
Remove its off-diagonal inverse image inside $T=0$.
This is a closed set disjoint from the entire identity
section, so it can be removed by a localization with section
value one. On the remaining $T=0$ locus the corresponding
projection is an open immersion over $A'[\mathbf U]/(T)$.
It induces a residue-field isomorphism at every prime there.
Applying this argument to both $B_s$ and $B_t$, and then
taking their common localization, proves the two
residue-field assertions for every prime of $E$ containing
$T$. Localization does not change these residue fields.
The two reduced projections need not be equal: for example,
if $x/T$ belongs to $A'$, the rule $x\mapsto x+TU$ gives
$x/T\mapsto x/T+U$ even modulo $T$.

The radius is the new vertical monomial $T$, which is fixed
by the family. The coordinate formulas give its complete
law $U_i+W_i+\varepsilon_iTU_iW_i$ and its inverse.
For commutation with an old family, work first in the old
chart $A_0$. Since $s$ is an old-chain stable normalized
blowup, the actual old carriers lift to it. Restrict each
lifted carrier to the intersection of the inverse images of
$\Spec A_0$ under its two projections. This still contains
the entire identity section of $A_0$. On a finite
section-preserving affine cover its complete old expansion
therefore takes $A_0$ into $A_0[[\mathbf W]]$.
Write $\sigma_W$ for the old family and $\tau_{T,U}$ for the
scaled full Taylor ball. The conjugate
$\sigma_W^{-1}\tau_{T,U}\sigma_W$ changes the full-ball
coordinates by differences divided by $T$, and in logarithmic
directions also by the corresponding monomial. These differences
are divisible by $T$ coefficientwise because the full ball is
scaled on $A_0$; the normalized monomial factors have unit
constant term. Formal \'etale uniqueness therefore gives
\[
 \tau_{T,U}\sigma_W
   =\sigma_W\tau_{T,g(W,U)},\qquad
 g(0,U)=U,\qquad g(W,0)=0.
\]
Indeed $W=0$ leaves the original full ball, and $U=0$ leaves
the identity conjugate. Applying the inverse old carrier gives
the inverse parameter substitution. Before division by $T$, every
positive $U$-degree carries a positive power of $T$. Thus the
resulting coefficients belong to $A_0[T]\subset A'$, as required.
Separately, the ideal in \eqref{cube:rounded-ideal} is
old-stable, since its factors are old-stable and the old
families fix $T$. Its two exact carrier pullbacks agree,
so those carriers lift to the rounded normal blowup.
The complete conjugation identity consequently acts on
$A'$ itself. Torus conjugation has the same
description, with the extra homogeneous parameter rescaled
by a formal unit. All these are identities of complete
expansions, and hence of the retained identity branches.

If $T$ is a unit, the radius is one and the already proved
principal-ideal comparisons make the rounded ring a full
log refinement of the old good chart. The linear matrix of
the scaled full relative ball in log and ordinary relative
coordinates has determinant a unit power of $T$.
Consequently the new word is logarithmically submersive
there. Old presentations lift through the prescribed stable
normal blowups; their two-sided carriers and residue-field
conditions are preserved by those base changes and by
localization. If an old radius becomes zero on a retained
quotient, Lemma~\ref{val:quotient-carrier} applies. Thus the
rounded chart with the appended ball is an admissible frame,
and the smaller-defect theorem is applied within exactly
that class of frames.

The ideal $T^e c$ is principal on this ring. If
$T$ is not a unit, the strict increase beyond
$\Lambda$ and the finite maximum
\eqref{cube:finite-taylor} give a positive-degree
coefficient equal in norm to this ideal. If every
positive normalized coefficient were a nonunit,
their finite maximum would be strictly less than
one; the same finite norm formula would then
allow a larger radius without increasing the
norm, a contradiction. The all-centred-state
identities give actual divisibility and a unit
coefficient as in Lemma~\ref{cube:defect-drop}.
That lemma lowers the defect by one. If $T$ is a
unit, use its zero-defect branch. The degree-zero dimension
$n$ is unchanged, while the auxiliary torus rank increases.

A stable output on the rounded open extends to
the surrounding cube by stable coherent extension
and an exceptional twist. Its normalized local
centre rings on the rounded open remain exactly
the old rings. This follows from the Rees-chart
identity after the twist, or from
Lemma~\ref{hs:localization}. Consequently its
goodness and all local centre comparisons extend
with it. If $T=1$ in norm the radius-one branch is
a full-chart monomial refinement, giving the
reverse comparison with the old model. At a tie
in \eqref{cube:gamma-tie}, the same bounded Taylor
substitution gives
\begin{equation}\label{cube:order-drop}
 T_{\nu-1}(\sigma,H,w)=N(\sigma,H,w,1)
\end{equation}
on the extended output $\sigma$. To verify this,
write $E(w)=|c|(w)|T|^\nu$. The appended scaled
ball lifts through the stable centre defining
$\sigma$. On its good chart it factors through
the full Taylor map by a bounded zero-constant
parameter substitution. Comparing coefficients
of degree at most $q$ gives
\[
 T_q(s,H,w)|T|^q\leq T_q(\sigma,H,w).
\]
For the reverse bound take a full Taylor Gauss
transform of radius $r<1$ at the good $\sigma$
centre. It has the same centre and preserves
the norms of its vertical monomials. The
principal ideals $a,b,c$ and the annulus
coordinate $T$ are such monomials, so its
restriction is still a point of the same
rounded wall, with the same $|c|$ and $|T|$.
The radius inequality on that entire wall
therefore bounds the norm of $H$ by $E(w)$.
Letting $r$ increase to one in the finite
formula \eqref{cube:finite-taylor} gives
$N(\sigma,H,w,1)\leq E(w)$. The tying equality
now yields
\[
 N(\sigma,H,w,1)\leq E(w)
 =T_q(s,H,w)|T|^q
 \leq T_q(\sigma,H,w)
 \leq T_{\nu-1}(\sigma,H,w)
 \leq N(\sigma,H,w,1).
\]
All are equal, proving \eqref{cube:order-drop}.
The displayed bounded substitution proves this equality on
the output $\sigma$.

\paragraph{Common centres before rounding.}
The same finite preparation is needed in the successor-order
argument before constructing the rounded frames.  After the
individual full-envelope refinements of
\eqref{cube:gamma-preparation-ideal}, apply
\eqref{cube:finite-common-centres} to the reference model and
its finite companion list.  Pull the good opens and their
recorded radius data to these log refinements.  All full and
finite-order Taylor norms are unchanged, and all already
principal $b_\gamma,c_\gamma$ and cutoff factors remain
principal.  At every required equivalence centre there is now
one actual old local ring $R$, shared by both prepared models.
The full Taylor laws on $R$ are identified by integral
invertible parameter substitution, so their radius identities
agree at \emph{every} centred state of $R$.

Here is the resulting rounded-ring comparison.  Suppose the two
recorded radius quotients are $|a_0|/|b_0|$ and $|a_1|/|b_1|$,
with a common exponent $M$, and $b_i,c_i$ are principal on $R$.
For all centred states of $R$ their equality says
\[
                         |a_0|\,|b_1|=|a_1|\,|b_0|.
\]
Let $S_0$ be a selected normal rounded local ring for the first
data, dominating $R$, and write its wall unit as
$u_0=T^M b_0/a_0$.  The regular vertical function
$q=T^M b_1/u_0=a_0b_1/b_0$ then has
$|q|=|a_1|$ at every state centred on $S_0$.
The normal-ring norm criterion makes every generator of
$a_1/q$ regular.  These quotients are regular off the base
boundary.  A remaining boundary pole is detected by a
valuation dominating $S_0$, and the finite strict-condition
argument of Lemma~\ref{val:rank-one-detection}, or its
Noetherian finite-base version, gives a centred rank-one
detector.  Normalizing the boundary value retains an annulus
state, contradicting the displayed norm equality.  This uses
normality of $S_0$.
At the selected centre the ideal $a_1/q$ has norm
one, so one of its finite generators is a unit.  Thus
$a_1=qS_0$ and $a_1+T^M b_1=T^M b_1S_0$.
All factors defining the second rounded modification are
therefore principal on $S_0$, including the old model centre
and $b_1,c_1$.  The normalized-blowup universal property gives
a dominating map to its selected rounded ring $S_1$.
Interchanging the indices gives the opposite inclusion, so
$S_0=S_1$. This uses the equality of radius quotients at every
centre of the actual common old ring.

We now prove \eqref{cube:p2-universal} by induction
on $\nu$. For $\nu=0$, use $t_l=s_l$. The equality
$T_0=N(1)$ is exactly control of $I$, and a good
model controls its defining ideal. The inner
sector implication follows from $x'<x$. For
$m=0$ the same choice works for every $\nu$, by
Lemma~\ref{cube:defect-zero}.

For the successor step write the incoming defect
as $m+1$ and the order as $\nu+1$. Construct the
preceding radius data for all $s_l$ at once.
Their finite admissibility exponents give one
annulus for $T$; align the finitely many character
degrees by a common positive multiple. Apply the finite
common-centre construction \eqref{cube:finite-common-centres}
after the individual radius preparations and before rounding.
These log refinements preserve all Taylor norms and already
principal radius factors. Let $C_l$ be the rounded frames.
Their centre rings agree on the required overlaps by the
preceding whole-centre radius argument. They have defect at most
$m$. On $C_0$, apply the already proved smaller-
defect sector extension with unit cutoffs to
obtain $\sigma_0$, then extend it to the original
cube. Transfer its restriction to each $C_l$
using the exact overlap ring comparison. Choose
$x''$ with $x'<x''<x$ and apply the smaller-defect
sector extension on $C_l$ with thresholds
$x''<x$. This yields $\sigma_l$ agreeing with
$\sigma_0$ on the required overlap.

Extend all these ideals to the original cube,
whose old chain still has defect at most $m+1$.
The order-$\nu$ induction hypothesis is now
applied \emph{on that cube}, with thresholds
$x'<x''$; denote its outputs by $\Xi_l$. The tying identity
\eqref{cube:order-drop} is its order premise. On the rounded
chart, $a_{\gamma,l}$ and $b_{\gamma,l}$ are vertical principal
ideals. The extended output $\sigma_l$ controls them, and
$\Xi_l$ controls $I_{\sigma_l}$, so transitivity gives both
wall-ideal controls on $\Xi_l$.
Finally take the simultaneous slices of
Proposition~\ref{cube:pointwise-slicing} at their respective
$\gamma$-walls. For any normalized $w$ satisfying $O_{\nu+1}$,
choose its Gauss wall lift. The rounded construction and the
smaller-defect output satisfy the wall-detection premises there.
The pointwise proposition therefore gives
$\operatorname{Out}$ at $w$. When the two old
models are equivalent on the outer sector,
their radius functions agree there, so the same Gauss lift
satisfies both wall conditions. The overlap
comparison and simultaneous pointwise slice comparison
give the asserted inner-sector equivalence.
If an old model already controls $I$, its radius
is one; the explicit $|T|=1$ reverse branch gives
the reverse part of $\operatorname{Out}$.
The finite construction is independent of the final state $w$,
so the assertions hold for every $w$.

We finish with the added variable. Choose $e$ with
$\pi^e\subset I_W$ and take a new annulus variable $\lambda$
of exponent $N=e+4$. Set
\[
 \alpha=-(e+3),\qquad \alpha_1=-(e+2).
\]
First take the monomial refinements of the actual pullback of $t$
defined by $(\pi^{e+1},\lambda)$ and $(\lambda,\pi)$.
Write $s$ for this good refinement and put
$g_1=(\lambda)$, $g_2=(\lambda,\pi)$ and
$r=|g_1|/|g_2|$. Both $g_1$ and $g_2$ are vertical principal
ideals on its charts, so their ratio of norms is unchanged by
every incoming Taylor Gauss ball of radius at most one.

Choose a common actual monomial exceptional factor $P$ clearing
the finitely many coefficient denominators and the powers of
$g_2$, and put $H=P I_W$. The finite Taylor formula represents
\[
                    |c|=N(s,H,-,r)
\]
by a finite stable ideal $c$. Further exceptional factors are
included in $P$ throughout. Multiplication by a principal
monomial multiplies every cumulative coefficient ideal by that
monomial: its normalized Taylor series is a unit with bounded
inverse, so the finite coefficient transformation is triangular
and invertible. Thus $P$ can also be chosen so that finite stable
ideals $C_q$ have total images exactly the cumulative order-$q$
coefficient ideals of $H$. The largest radius for which
$N(s,H,-,R)\leq|c|$ is
\begin{equation}\label{cube:lambda}
 \Lambda=\min\left(1,\min_{q>0}
                         (|c|/|C_q|)^{1/q}\right).
\end{equation}
Zero coefficient ideals impose no condition. After a common
multiple $M$ of the finite positive orders and cancellation of
the common exceptional factors, this is an actual ideal quotient
$\Lambda^M|b|=|a|$. One may choose its numerator to be a
positive power of $c$ times a vertical principal factor. With
the preceding exact total-image choices the formula is
\[
 a=c^M,\qquad
 b=c^M+\sum_{q>0}C_q^{M/q}c^{M-M/q}.
\]
Retain these identities, and refine the full envelopes of
$a,b,c,g_2$ and their required cross sums simultaneously.

These are radius data on the whole old good domain. Indeed
$r\leq\Lambda$ and $N(s,H,-,\Lambda)=|c|$. The full Taylor
composition law gives
\[
 N(s,H,\eta_\Lambda(w),R)
       =N(s,H,w,\max(\Lambda,R)).
\]
Since the monomial ratio $r$ does not change, this fixes the norm
of $c$, and hence of $a$, on the $\Lambda$-ball. The same formula
preserves the largest radius on which the norm is at most $|c|$;
the radius equation therefore fixes the norm of $b$ as well.
Thus all three radius ideals have the required coefficient
bounds. If $\Lambda=1$, these are full unit-ball controls, so
the envelope refinements make $a,b,c$ principal at that centre.
If $\Lambda<1$, the finite maximum strictly increases above
$\Lambda$. This verifies every radius hypothesis used in
\eqref{cube:rounded-ideal}, with exponent zero on the factor
$T^e c$ there.

We record the comparison with $W$ on the low sector; it uses the
whole-centre quantifier in $\rho(t,W)$. On
$\log|\lambda|\leq-(e+1)$ one has
\[
 r=|\lambda|/|\pi|\leq |\pi|^e\leq |I_W|.
\]
Every positive-order coefficient of the total ideal $I_W$ on
the incoming good chart has norm at most one. Its weighted
positive-order terms at radius $r$ are therefore at most
$|I_W|$, and the constant terms attain $|I_W|$. Consequently
\begin{equation}\label{cube:lambda-low-norm}
 N(t,I_W,-,r)=|I_W|,\qquad |c|=|P I_W|
\end{equation}
at every centred state of this low-sector chart.

Now fix one of the actual target rings $R_W$ in the retained
finite radius-chart witnesses for $K_0$. It is good, dominates
the incoming $t$-ring, and $I_W$ is principal there. Its
certificate $\rho(t,W)$ says, for every state centred on this
same ring, that the critical radius is a fixed ratio of vertical
monomials after a positive integral power. Enlarge $M$ by a
common multiple of the finitely many certificate exponents.
Here the finite list is chosen before $M$: the actual chart
domains of the radius certificates cover the centre image of
$K_0$. Their ambient model has Noetherian underlying space.
For a finite-type model over a rank-one valuation ring this
follows from its two Noetherian fibres; for a finite-base model
it is immediate. Hence this centre image has a finite subcover.
The quotient $\Lambda^M$ is then an actual ratio of vertical
monomials on this ring. Pull the preceding monomial envelope
refinements to $R_W$. These are log refinements of $W$.

Equation~\eqref{cube:lambda-low-norm} makes $c$ equal to the
principal ideal $P I_W$ on these normal local rings. To see this, divide its
finite generators by a generator of $P I_W$. Every quotient is
regular off the boundary and has norm at most one at every
centred state. The normal-ring criterion and
Lemma~\ref{val:rank-one-detection}, or its finite-base version,
make each quotient regular. Equality of the finite maximum at
the centre makes one quotient a unit. The same argument,
using the chosen numerator formula and then
$|b|=|a|/\Lambda^M$, makes $a$ and $b$ vertical principal
ideals there. In the latter application the comparison
generator may initially be a vertical rational monomial;
regularity of all quotients and one unit quotient show that
this generator itself is regular.

Adjoin $T$ and form the rounded model. Over the preceding good
pullback of $W$, its defining factors are now vertical
monomials, apart from the sum $a+T^M b$, which is a monomial
ideal as well. Its unit-ratio chart is a good log blowup of
that pullback. Conversely, on a normal rounded low-sector
chart the ideal $c$ is principal. The all-centred-state
identity \eqref{cube:lambda-low-norm} and the same normal-ring
argument make $I_W$ principal there. The normalized blowup
universal property gives its actual map to $W$. Inserting this
already invertible factor into the normalized Rees construction
does not change the rounded chart. Thus the two constructions
have the same selected normalized centre ring, and the rounded
model is a log refinement of the actual pullback of $W$ on
the required low-sector locus. The comparison is given by the
actual log blowup just constructed.

Append the scaled full relative ball on the rounded model and
apply the smaller-defect pointwise sector extension, with mark
one, cutoff $\lambda$ against one, and the unit predecessor,
at thresholds
\[
                     -(e+2)<-(e+1).
\]
The preceding comparison supplies its conditional premise over
$K_0$ in the outer low sector: the rounded unit model is good
there and controls both cutoffs. Outside that sector the
conditional premise is empty. The defect-reducing call is
made before any wall quotient. Extend its output $\sigma$
back to the $\lambda,T$ cube with its exceptional factor.
At each required wall lift it controls the vertical principal
ideals $a,b$ and the incoming defining ideal.

Apply Proposition~\ref{cube:pointwise-slicing} with this
reference and the actual old pullbacks of $t$ and $W$ as
simultaneous companions, and let $X$ be its $T$-wall slice.
For each required $\lambda$-lift choose one $T$-Gauss lift at
radius $\Lambda$. The forward rounded comparison and the
pointwise slice give control of $I_t$ when
$\log|\lambda|\geq\alpha$. In the band
$\alpha\leq\log|\lambda|\leq\alpha_1$, the smaller-defect
sector comparison gives $\sigma$ equivalent to the rounded
unit model, which by the preceding log-blowup comparison is
equivalent to the actual pullback of $W$. Transitivity gives
the two wall-ideal controls for this companion, and simultaneous
pointwise slicing gives $X\sim W$.

Finally, at every good $t$-centre with
$\log|\lambda|\geq-1$, one has $r=1$ and $\Lambda=1$.
The full-chart reverse comparison makes $\sigma$ equivalent
to the actual pullback of $t$ there. The unit-endpoint reverse
assertion and the $t$ companion therefore give $X\sim t$ on
the entire stated good domain. This high-band conclusion uses
only goodness of $t$. The strict margins in $e+1,e+2,e+3,e+4$
follow from admissibility for the given real valuation. At defect zero use
Lemma~\ref{cube:defect-zero} in the same finite formulas and
omit the smaller-defect extension. This proves the second
assertion.
\end{proof}

\begin{corollary}[Finite compatible domination]
\label{cube:compatible-domination}
The local calculus supplies operation~(iii) of
Theorem~\ref{cube:abstract-synthesis} for every finite
family of compact saturated sets and every strict
pair of sector cutoffs.
\end{corollary}

\begin{proof}
For the finitely many predecessor models and the mark $I$, choose
one coefficient-order bound $h$ in \eqref{cube:finite-taylor},
after a common exceptional denominator. This bound is valid on
each predecessor's entire recorded good domain. Choose
$x'<y<x$ and apply \eqref{cube:p2-universal} at order $h$ with
thresholds $y<x$. Its outputs are chosen before any pointwise
neighbourhood below.

Put $P_i=\See(s_i,a)\cap\See(s_i,b)$. By the input hypotheses,
$P_i$ is an open neighbourhood of $K_i$. On every $P_i$ the
predecessor is good and controls $a,b$, and the chosen uniform
bound gives $T_h(s_i,I)=N(s_i,I,1)$. Thus $O_h(s_i,-)$ holds
on all of $P_i$.

Fix $i>0$ and $w\in K_i$. If $\psi(w)\leq x$, take the open
neighbourhood $E_w=\GEq(s_i,s_0)$ of $w$. If $\psi(w)>x$,
take $E_w=\{\psi>x\}$. At every point of $P_i\cap E_w$ the
conditional overlap premise in \eqref{cube:p2-universal} holds.
Consequently its conclusion $\operatorname{Out}(s_i,t_i,-)$
holds on this open neighbourhood of $w$. The reference conclusion
holds on all of $P_0$. This proves
\[
 K_i\subset\See(t_i,I)\cap\See(t_i,I_{s_i}).
\]
If also $w\in\See(s_i,I)$, intersect this neighbourhood with
$\See(s_i,I)$ and use the conditional reverse clause of
$\operatorname{Out}$. This proves
$K_i\cap\See(s_i,I)\subset\See(s_i,I_{t_i})$.

Finally, if $w\in K_i$ and $\psi(w)\leq x'$, intersect
$P_i\cap E_w$ with the open set $\{\psi<y\}$. On that
neighbourhood the inner-sector clause gives $\Eq(t_i,t_0)$.
Hence $w\in\GEq(t_i,t_0)$, as required. Compactness and
Lemma~\ref{cube:finite-stage} place the finitely many models,
coefficient witnesses and neighbourhood certificates at one
common finite stage. The displayed open input neighbourhoods
therefore supply each asserted interior inclusion.
\end{proof}

\subsection{Ordinary extension at a fixed base dimension}

\begin{theorem}[Ordinary sector extension]
\label{cube:ordinary-extension}
Fix a base dimension $b$ and assume the protected
principalization theorem in every smaller base
dimension. On every actual finite principal-boundary
frame of base dimension $b$, the conclusion of
Theorem~\ref{cube:abstract-synthesis} holds for
ordinary stable models and marks. In particular,
one finite model sees a prescribed stable mark
on the entire normalized tube. Given a predecessor
seeing the mark and two cutoffs on an outer closed
sector, the output is openly equivalent to it
on any strictly smaller sector.
\end{theorem}

\begin{proof}
Theorem~\ref{out:local-buffer} is available under
exactly the stated lower-dimensional assumption.
It applies to every actual frame and every
complete base state. To obtain a local class
chart for a mark $J$, first take the normalized
blowup of $J$. On this whole frame $J$ is
invertible. A whole stable value class has one
complete base state by the ideal tests preceding
Lemma~\ref{cube:finite-stage}. Apply the local
buffer on this frame and descend its finite
centre with its exceptional factor. Every lift
of the class has a good centre in a norm
neighbourhood, and $J$ is vertical principal
there, hence is controlled. This gives the
class-chart part of operation~(iv).
Lemma~\ref{cube:class-refinement} gives its
boundary comparison from the same local buffer under the
stated lower-dimensional assumption.

We induct on the defect $m$, simultaneously for
all finite values of $n$ and $j$. At zero defect,
Lemma~\ref{cube:defect-zero} gives the terminal
control, and Proposition~\ref{cube:local-calculus}
gives the finite-order and added-variable
operations without an extension call. At a
positive defect that proposition uses only
already proved strictly smaller defects; its
finite-order induction is a separate induction
on $\nu$. The local cube coverage and its
universal centre-tube radius certificate are
Theorem~\ref{tr:finite-p8}; its finite chart
choices are justified by
Proposition~\ref{cube:finite-cells}. The
finite-base construction there uses the
independently derived valued theorem and its
actual finite-model transfer, preceding the present defect
induction.

Now Lemma~\ref{cube:class-fill} gives all finite
class-cube fillings. Two-model gluing is
Lemma~\ref{cube:two-model}; bounded slicing is
Corollary~\ref{cube:slicing}; finite compatible
domination is
Corollary~\ref{cube:compatible-domination}.
Together with the fixed absolute wall bound
of Lemma~\ref{cube:rank-bound}, these verify
all the hypotheses of
Theorem~\ref{cube:abstract-synthesis}. That
theorem proves the desired ordinary extension
at this defect. The initial empty-chain rank
bound is $m=n+j$, so every finite frame occurs
at a finite step. All intermediate diagrams
and neighbourhoods are extracted to a common
finite base stage by
Lemma~\ref{cube:finite-stage}.

Over the fixed valuation ring, the same topological theorem
has the following geometric inputs. It uses the valued horizontal and
closed-residue-support constructions and
Proposition~\ref{val:fixed-p8}, together with the
same local calculus and finite-cell proofs. These establish the
valued theorem first. Its finite-base transfer then enters the
present argument through Theorem~\ref{tr:finite-p8} and the
finite-base local buffer.
\end{proof}

\subsection{Protection of the entire previous good open}

Fix an invariant good open $G$ in the initial
frame, containing $D(\pi)$. Choose a coherent
stable admissible ideal $B$ whose unit locus
is exactly $G$. For example take the radical
ideal of the closed complement and its finite
actual stable hull. The complement is
preserved by the two-sided carriers, so this
hull has the same unit locus. Normalize its
blowup once. This is the identity on $G$.
In what follows $B$ denotes its invertible
total image throughout.

A \emph{protected mark} is an admissible
old-chain stable ideal which is stable under
all relative Hasse--Schmidt operators on
$G$. A \emph{protected model} is a stable
normalized blowup whose defining ideal is
monomial on the entire normal main pullback
of $G$, after a common finite base
preparation. Its certified good open
contains that entire pullback. Such a model
is a log refinement of the unit model on
$G$ and is equivalent to it there for all
centred states. Sums, products, powers and
rational ideal norms preserve the protected
mark class. Every base ideal, made
admissible by adding a power of $\pi$, is
a protected mark, since the relative
operators fix every base function.

\begin{lemma}[Recognition and padding of protected models]
\label{cube:protection}
The protected indices retain the whole complete
base state of each value class. If $r=|B|<1$
on such a class, it is an ordinary whole stable
value class. If $r=1$, all its centres lie in
$G$, and it still has one complete base state.

Suppose an ordinary finite stable model is
equivalent to the unit model at every state
centred in $G$, on every base state. After
one finite base preparation it has a protected
representative with the same normalized
blowup. Moreover, given an ordinary stable
ideal $I$ with $\pi^e\subset I$, the ideal
\begin{equation}\label{cube:padding}
 I^{\rm pad}=I+B^N
\end{equation}
is a protected defining ideal and is a log
refinement of the $I$-model on the strict
level-zero neighbourhood
\begin{equation}\label{cube:padding-open}
 |B|^N<e^{-e}\leq|I|.
\end{equation}
If $r<1$, one $N$ can be chosen so this
neighbourhood contains the whole class.
\end{lemma}

\begin{proof}
The protected base-ideal tests are all the
tests used to recover the base centres,
their exceptional ratios and their supports.
Thus the complete base state is still fixed.
If $r<1$, the protected ideals $I+B^q$ have
norm $\max(|I|,r^q)$. Letting $q$ increase
recovers the norm of every ordinary stable
ideal $I$, including zero norms before
admissible padding. This proves equality
with the ordinary value class. If $r=1$,
the invertible ideal $B$ is a unit at every
centre, which is exactly the condition
of lying in $G$.

Let $I$ define the model in the second
assertion, and take its full relative
Hasse--Schmidt envelope $H$ on $G$.
Equivalence with the unit model gives
$|I|=|H|$ at every centred semivaluation
there. The valuative criterion for integral
closure yields
$\overline I=\overline H$ on $G$. It is
enough to use the finitely many Rees
valuations of these coherent ideals;
their boundary-centred refinements are
retained normalized tube states. Apply
Theorem~\ref{hs:preparation} to $H$.
It becomes a monomial ideal on all of the
normal main pullback of $G$, and integral
closure does not change the normalized
blowup. Exact carrier stability is retained
by its stable extension with the exceptional
factor. This proves the protected
representative assertion, simultaneously
over all base states.

The padded ideal is the unit ideal on $G$,
so it is protected there. At a centre
satisfying \eqref{cube:padding-open}, a
generator $j$ of $I$ attains its norm and
gives the padded chart
\[
 A[I/j,B^N/j].
\]
Its normalization in the same field is
the normalization of the corresponding
chart of the monomial blowup of $(j,B^N)$
over the old normal $I$-chart. At a good
old centre, $j$ and $B$ are vertical
Cartier monomials. It is therefore an
actual log refinement: the retained target ring is a log
blowup of the old target ring. Bounded mutual
Taylor substitution consequently preserves
its control predicates and universal
centre-tube radius certificates. For
$r<1$ choose $N$ with $r^N<e^{-e}$.
Since $B$ is at level zero, the same
strict margin holds on every auxiliary
lift of this neighbourhood.
\end{proof}

\begin{lemma}[Protected finite operations]
\label{cube:protected-operations}
After ordinary sector extension in base
dimension $b$ has been established, the
protected model system satisfies all the
operations of
Theorem~\ref{cube:abstract-synthesis}.
In the added-variable construction its
high-band equivalence is needed and holds
on an open neighbourhood of the entire
level-zero class, with all auxiliary lifts.
\end{lemma}

\begin{proof}
We check the quantifiers of each operation.
For finite compatible domination apply
Proposition~\ref{cube:local-calculus} to
protected predecessor models and protected
marks. At every state centred in $G$,
every predecessor controls all the input
marks, and
$T_0(s,I,w)=N(s,I,w,1)$. Hence
$O_\nu(s,w)$ holds for every $\nu$.
All predecessors are equivalent to the
unit model, so their conditional overlap
premises in \eqref{cube:p2-universal}
hold at every such state, regardless of
the sector. The reverse clauses of
$\operatorname{Out}$ show that each
output is equivalent to its predecessor
on \emph{all} of $G$. This occurs before
any compact subset is chosen. Use the
recognition assertion of
Lemma~\ref{cube:protection} to make the
finite output family protected, and only
then take the compact germ
neighbourhoods. Ordinary sector extension
at all defects has already been proved,
and supplies the smaller-defect calls used here.

For two-model gluing replace its prescribed
set $C$ by
$C\cup C_G$, where $C_G=\{|B|=1\}$.
This is legitimate in
Lemma~\ref{cube:two-model}, which accepts
an arbitrary set. At every added point
both models control the protected cutoffs
and are mutually equivalent. The two
output sectors cover $C_G$ because their
cutoffs have a strict gap. Thus the
output is equivalent to the unit model
on all of $G$, and the recognition lemma
makes it protected. Alternatively,
\eqref{cube:glued-ideal} is visibly
monomial there after the common base
preparation of its finitely many factors.

For bounded slicing, use the two
comparison models allowed in
Corollary~\ref{cube:slicing}, one of them
the unit model on $G$. The input model
on every auxiliary lift of $C_G$ is a
log refinement of that unit model.
The protected quotient-function marks
are full Hasse--Schmidt stable there.
The wall has a lift at every such
point because its radius is globally
strictly inside the annulus. The
all-lifts comparison and
\eqref{cube:all-prime-comap} give
equivalence to the unit model after
the slice at every old-$G$ centre.
Recognition again gives a protected
representative. Thus the bounded
pointwise and germ slicing operations
are both available.

Consider now local charts, local cube
coverage and the added variable on one
protected class. If $r=|B|<1$, it is an
ordinary whole class. Use the ordinary
construction, then pad its finitely
many output defining ideals by one
sufficiently large power of $B$.
On the strict open
\eqref{cube:padding-open} containing
the whole class, all these are actual
log refinements of the ordinary good
outputs. The universal radius
certificate in
Theorem~\ref{tr:finite-p8} is preserved
on the entire target centre tube by
this log refinement, as shown in
Lemma~\ref{cube:protection}. This
proves protected local cube coverage.
For the added-variable output, the
same padding preserves the low and
middle bands on its compact input
set. The high band of the ordinary
construction holds at every good
predecessor centre. Intersect it with
the strict level-zero padding open.
It therefore still holds on an open
neighbourhood of the entire class
and on every auxiliary lift of that
open. This is precisely the high-band
assertion of
Lemma~\ref{cube:class-fill} on the stated neighbourhood.

If $r=1$, every point of the class
is already in $G$. The class may
contain several ordinary classes,
but all have the same complete base
state. The whole-fibre assertion of
Theorem~\ref{out:local-buffer} supplies
its protected local chart and
class-boundary refinement. For local
cube coverage one may use the old
protected model itself: it controls
the protected mark on $G$, and its
radius certificate relative to
itself is the unit-radius identity,
with numerator and denominator one.
For the added variable use its
pullback. The low comparison is
reflexive, the high comparison is
reflexive, and the middle comparison
holds because both protected models
are log refinements of the unit model
on all of $G$.

Finally, the class-boundary operation
of Lemma~\ref{cube:class-refinement}
uses the full-envelope refinement
and product blowup on the whole
old controlled locus. For protected
inputs that locus contains $G$;
all these preliminary modifications
are monomial on $G$. The local
buffer protects the entire resulting
good open on every base state.
Exceptional descent thus remains
monomial on the entire original $G$.
The all-lifts boundary collar in
Lemma~\ref{cube:class-fill} is shrunk
by the level-zero padding open when
$r<1$; since $B$ has no auxiliary
variables, the collar still includes
all auxiliary lifts. This verifies
the last required operation.
\end{proof}

\begin{theorem}[Protected principal-boundary modification]
\label{cube:principal-protected}
Let $B$ be an integral finite-dimensional base
in the prescribed category, with a nonzero
global boundary function $\pi$. Let $X$ be
an actual normal quasi-compact separated
finite-type principal-boundary frame over
$B$, smooth on its prescribed $D(\pi)$
part, with a finite compatible relative
two-sided \'etale chain. Let $G$ be an
invariant open on which the morphism is
already integral, saturated and log smooth,
and which contains the prescribed smooth
part. Let $J$ be a stable admissible ideal
invertible on $G$.

There are a projective base alteration
$B'\longrightarrow B$, its prescribed
normal main pullback $X'$, and one
ordinary coherent stable admissible ideal
$I$ on $X'$ such that the normalized
blowup $Y=\operatorname{Nor}\Bl_I(X')$
is globally integral, saturated and log
smooth over the prepared base $B'$,
and $J\OO_Y$ is invertible. The ideal
$I$ is monomial on the entire normal
main pullback of $G$. All source
normalizations are taken in the
prescribed compositum of the original
source field with the base field
extension. Thus its source map is birational to that main
pullback.
\end{theorem}

\begin{proof}
We induct on $b=\dim B$. For dimension
zero the vertical admissible ideals
are units after the prescribed smooth
generic preparation, so the assertion
is immediate. Assume the theorem in
all smaller base dimensions. The
entire-fibre construction of
Theorem~\ref{out:local-buffer} is then
available. It gives ordinary sector
extension at every defect by
Theorem~\ref{cube:ordinary-extension}.
Only after that ordinary theorem
has been obtained do we pass to
the protected system above.

A vertical invertible ideal on a
normal good chart is a boundary
monomial. Thus $J$ is a protected
mark. Lemma~\ref{cube:protected-operations}
and the unchanged fixed wall bound
verify all assumptions of
Theorem~\ref{cube:abstract-synthesis}.
Use the entire normalized tube for
$K$. Its conclusion gives one finite
protected model seeing $J$ everywhere.
The finite covers were chosen before
the finite gluing induction, and
Lemma~\ref{cube:finite-stage} places
its finitely many charts, ideals,
all-lifts comparisons and open
certificates on one actual finite
base stage. Surjectivity reflects
the asserted predicates to that
stage.

Apply the full-envelope construction
to $J$ on this model's entire
certified good domain. Prepare its
finite coefficient ideals on the
base and take the monomial blowup
of its envelope. At every tube
centre the old control equality
says that $J$ has the envelope's
norm. Once the envelope is
principal, a finite generator of
$J$ divided by its generator has
norm one, and is a local unit.
Hence $J$ is principal there.
This last modification is monomial
on the entire old good open, so
the output is still protected.

Every point of the finite output
over $V(\pi)$ is detected by a
retained real rank-one state. To
see this at a point $z$, localize
the normal scheme at $z$ and take
a divisorial valuation of the
normalized blowup of its maximal
ideal. Its centre is the closed
point of this local scheme,
$\pi$ has positive finite value,
and normalization makes
$|\pi|=e^{-1}$. Extend it
compatibly through the finite
base stages; the compact
surjective transition argument
of Lemma~\ref{cube:tubes} supplies
a complete lift. The certified
good-open predicate, as well as
principality just proved, holds
at its finite-stage centre.
Therefore $z$ is good and $J$
is principal at $z$. The
$D(\pi)$ part was retained smooth
throughout. This proves the
global assertions on the actual
finite scheme.

All source modifications in the
construction are finite products
of stable ordinary centres,
normalized Rees constructions
and log refinements; their
composite is the normalized
blowup of one stable ordinary
centre by exceptional descent.
Each finite field extension
occurred on the base. The
all-prime wall quotient returned
each auxiliary cube to the
original source field over
that base.
The final composite centre is
monomial on the entire pullback
of $G$, as required.
\end{proof}

\begin{corollary}[Global neighbourhood refinement]
\label{cube:nearby}
For a stable model $Z$ and mark $J$ there is
a finite stable model $Z'$ such that
\[
 \PS(Z,J)\subset\See(Z',J),\qquad
 \PS(Z,J)\subset\Eq(Z',Z).
\]
Its centre is monomial on the whole old
controlled locus after the same finite
preparation.
\end{corollary}

\begin{proof}
Take the full-envelope refinement of $Z$
and then the product blowup making $J$
principal everywhere on the new frame.
Every old controlled centre lies in
its good domain, by the norm-one
generator argument. Apply
Theorem~\ref{cube:principal-protected}
to this frame with target the unit
ideal, protecting its \emph{entire}
good open. Descend the resulting
centre with its exceptional factor.
The product comparisons give
equivalence with $Z$ at every old
controlled centre. The final model
is good everywhere and $J$ is
vertical principal, so it controls
$J$ on the entire normalized tube.
That is an open neighbourhood of
every old controlled point.
\end{proof}

The logical order at dimension $b$ is thus
\[
\begin{aligned}
 \bigl\{\mathcal P(c):c<b\bigr\}
 &\Longrightarrow L_b(v)
 \Longrightarrow \text{ordinary extension at all defects}\\
 &\Longrightarrow \mathcal P(b)
 \Longrightarrow \text{global neighbourhood refinement}.
\end{aligned}
\]
The local buffer at dimension $b$ is constructed from the
smaller-dimensional hypotheses before the global neighbourhood
refinement at dimension $b$.
\section{Globalization over a nonprincipal boundary}\label{glob:section}

The principal-boundary conclusion of
Theorem~\ref{cube:principal-protected} applies to quasi-compact bases
on which the boundary has one global equation.  We now remove that
condition.  All source fields in this section are the specified main
component fields.  A normal main pullback means the normalization of
the reduced closure of that generic component.

\begin{lemma}\label{glob:rees}
Let $A$ be a domain, let $I\subset A$ be a nonzero finite ideal, and
let $A'$ be a selected integral main base-change algebra.  Write
$I'=I A'$ for its total image.  Then $\Bl_{I'}(\Spec A')$ is the
reduced dominating closure in the selected component of
$\Bl_I(\Spec A)\times_{\Spec A}\Spec A'$.  Normalizing both in the
same specified fraction field gives the same normal main model.
\end{lemma}

\begin{proof}
There is a degreewise surjection of graded algebras
\[
 \left(\bigoplus_{n\geq0}I^n\right)\otimes_A A'
          \longrightarrow \bigoplus_{n\geq0}(I')^n.
\]
It gives a closed immersion of the latter blowup into the former
pullback.  The latter Rees algebra embeds in $A'[t]$, so its Proj
is integral.  On the dense open where $I'$ is the unit ideal the
closed immersion is the identity of the selected component.  Its
image is therefore exactly that component's reduced dominating
closure.  Integral closure in the same fraction field proves the
last assertion.  This construction is local and the Rees maps
agree on overlaps, so the statement also holds for coherent ideals
on schemes.
\end{proof}

\begin{lemma}\label{glob:alteration-extension}
Let $S$ be normal, integral and quasi-projective over a field, and
let $U\subset S$ be a quasi-compact dense open.  A normal integral
projective alteration $S'_U\to U$ extends to a projective alteration
$T\to S$ whose restriction to $U$ is $S'_U$.
\end{lemma}

\begin{proof}
Put $L=K(S'_U)$ and normalize $S$ in $L$.  The normalization
$S^L\to S$ is finite, since schemes of finite type over a field are
excellent.  Normality of $S'_U$ gives its factorization through
$S^L|_U$.  The schemes $U$ and $S'_U$ are quasi-projective over the
field.  Choose an immersion $S'_U\to\mathbb P^N$.  Its graph over
$U$ is an immersion into $\mathbb P^N_U$, and is proper because
$S'_U$ is proper over $U$ and $\mathbb P^N_U$ is separated over $U$.
It is consequently a closed immersion.  Taking its graph also
with the map to $S^L|_U$ gives a closed immersion into
$\mathbb P^N_{S^L|_U}$.  Normalize its integral scheme-theoretic
closure in $\mathbb P^N_{S^L}$.  The result is projective over $S$,
has function field $L$, and restricts to the given normal scheme
$S'_U$ on $U$.
\end{proof}

\begin{proposition}\label{glob:gluing}
Assume the principal-boundary protected conclusion of
Theorem~\ref{cube:principal-protected} for bases of dimension $b$.
Then its conclusion holds over any separated integral base of
finite type and dimension $b$ with a vertical Cartier boundary.
The resulting source is a projective birational modification of
the specified reduced main pullback, and every finite degree in
the construction is a degree on the base.
\end{proposition}

\begin{proof}
A projective Chow modification first makes the base quasi-projective
\cite[Tag 02O2]{Stacks}.  All subsequent projective alterations and
their quasi-compact opens remain quasi-projective.  Use the initial
generic preparation to choose a dense base open on which the family
is smooth, all retained vertical marks are units, and the retained
log structures are trivial.  Include the base bounds for every
initial finite vertical boundary in its complement.  Such bounds
exist on each finite affine source chart by clearing the inverse
of a boundary monomial on the whole generic fibre.  Absolute base
principalization gives an effective Cartier divisor $D$ containing
this complement.  Fix, once and for all, a finite open cover
\[
                      S=U_1\cup\cdots\cup U_n
\]
on which $\OO_S(-D)$ is generated by one nonzero function $\pi_i$.
On every later base use the full inverse image of these original
opens.  These opens remain quasi-compact and still carry the
pullback function $\pi_i$, which is precisely the hypothesis of
the principal-boundary theorem.

We describe one step.  Let $G$ be the union of the entire previously
completed good opens, together with the initial good open.  Its
actual global log structure is integral, saturated, log smooth
and vertical over the current base.  Let $U$ be the full inverse
image of the next original $U_i$.  Apply the principal-boundary
theorem over $U$ with protection of $G\cap X_U$.  It gives a
projective base alteration $S'_U\to U$ and a finite stable centre
$I$ on the corresponding source, whose normalized blowup is
log smooth everywhere and on which the required marks are
invertible.  The centre is monomial on the entire old good open.

Extend $S'_U\to U$ by Lemma~\ref{glob:alteration-extension} to a
global projective alteration $T\to S$.  The next preparation is
performed before the source centre is fixed on this global base.
Extend to $T$ all the finitely many boundary ideals used on $S'_U$,
together with the old global boundary ideals.  Absolute base
principalization gives a common regular SNC model $T^+$.  It has
actual log maps to both old bases.  Pull $G$ and the completed
local output back as ordinary integral saturated log-smooth
families.  These pullbacks are normal, by log regularity, or by
Lemma~\ref{tor:normal-base}.  Take the prescribed normal main
pullback of the remaining source.  Replace $I$ by its actual
total image on this source over $U$.  Lemma~\ref{glob:rees}, applied
before any envelope is taken, identifies its normalized blowup
with the normal main pullback of the specified local output.
This is the fixed local target for the rest of the step.

The two good structures on the overlap are identified by their
divisorial log structures.  Indeed their common base boundary now
contains all old and local base bounds; the vertical triviality
open is the complement of its inverse image.  An integral
saturated log-smooth source over this log-regular base is log
regular, and its log structure is
\[
                        \OO_X\cap j_*\OO_{X^0}^{\times}
\]
for that common dense triviality open $j:X^0\hookrightarrow X$.
Thus the structures agree on overlaps and on triple overlaps.
In particular $I$ is a monomial ideal, and hence a full
logarithmic coefficient ideal, on $G\cap X_U$ for the common
structure.  From now on write $T$ for $T^+$ and retain this $I$
and $G$.

Extend $I$ coherently from $X_U$ to an ideal $J_0$ on $X$.
Extension of finite ideals from a quasi-compact open is available
on Noetherian schemes \cite[Tag 080J]{Stacks}.  Set
\[
                    M=\mathcal M_{G/T}(J_0|_G).
\]
By Lemma~\ref{hs:localization},
$M|_{G\cap X_U}=I|_{G\cap X_U}$.  Consequently $I$ and $M$ glue to
a coherent ideal on $X_U\cup G$.  Extend it to $X$, then take the
coefficient envelope for the existing finite relative chain.
Call the result $H$.  The ideal $I$ is stable under this old
chain by construction, and $M$ is stable under it by
Corollary~\ref{hs:old-motions}.  Lemma~\ref{hs:localization}
therefore gives the exact identities
\[
                          H|_{X_U}=I,\qquad H|_G=M.
\]
Here the chain is the existing global finite atlas of algebraic
étale carriers, with its invertible parameter changes.  A carrier
introduced in a recursive local frame is used only in that frame;
the returned ideal is stable for the parent chain.  Thus this
extension uses only the parent's existing coefficient envelope.

Admissibility of $I$ and quasi-compactness give an integer $N$ such
that $\OO_T(-ND)\OO_{X_U}\subseteq I$.  Define the global centre
\begin{equation}\label{glob:padding}
                         J=H+\OO_T(-ND)\OO_X.
\end{equation}
It is stable, because its additional summand comes from the base,
and it satisfies
\begin{align*}
 J|_{X_U}&=I,\\
 J|_G&=M+\OO_T(-ND)\OO_G,\\
 J|_{X\setminus f^{-1}D}&=\OO.
\end{align*}
The middle ideal is full-coefficient-stable.  Apply
Theorem~\ref{hs:preparation} to it on the whole good open $G$.
This is a further base change preserving the common boundary.
The centre's total image is now monomial on the entire inverse
image of $G$, and its restriction over $U$ still gives the
specified local output by Lemma~\ref{glob:rees}.

Blow up the centre and normalize in the prescribed main field.
Over $U$ the result is precisely the normal main pullback of the
completed local family.  Over $G$ it is the monomial log blowup
of the already good family.  Use
Proposition~\ref{tor:finite-preparation} on this finite diagram to
restore integrality and saturation of the composites.  It acts
by the normalized main pullback of each specified model, so the
entire completed local output and the entire old good open remain
good.  Every already invertible mark remains invertible.

After the $i$th step, take $G$ to include the complete inverse
images of $U_1,\ldots,U_i$.  The next step preserves all of them.
After the fixed number $n$ of steps those inverse images cover
the base, so the entire family is integral, saturated and log
smooth.  The centres have principalized the prescribed marks.
The finite composition of base alterations is projective and
generically finite.  Source operations are blowups and finite
normalizations in the selected main field.  If the accumulated
base field is $L$, that field is $FL$ after the generic
geometric-integrality preparation.  Thus the source map to the
reduced main pullback is projective birational.
\end{proof}

On $U_i\cap U_j$ the boundary equations differ by a base unit.
A bounded semivaluation centred on this overlap gives every such
unit norm one.  Hence the normalized condition $|\pi_i|=e^{-1}$
used in the principal-boundary theorem is independent of the
chosen trivialization.  It can equivalently be expressed by the
norm of the Cartier ideal $\OO(-D)$.

\section{The semistable scheme endpoint}\label{end:section}

We now start with a projective integral saturated log-smooth
morphism over a regular quasi-projective base with a global SNC
boundary.  The monoidal semistable reduction theorem of
Adiprasito--Liu--Temkin \cite[Theorem 4.4]{ALT2019} is a statement
about finite monoids and cone complexes and applies in every
characteristic at this entrance.  Its base modification is
allowed to be a root stack.  The next lemma realizes the needed
base change by a regular scheme, including nonreduced
diagonalizable stabilizers.

\begin{lemma}\label{end:strict-cover}
Let $\mathcal S$ be a smooth separated algebraic stack of finite
type over an algebraically closed field.  Suppose its inertia is
finite and diagonalizable, its coarse space $M$ is a
quasi-projective scheme, and its boundary is a finite union of
global smooth Cartier divisors with SNC.  Suppose also that
$\mathcal S$ has a vector bundle faithful on each geometric
stabilizer group scheme.  Then there is a smooth quasi-projective
scheme $Z$ and a finite flat surjective map
\[
                            q:Z\longrightarrow\mathcal S
\]
such that the scheme-theoretic pullback of the boundary is
reduced SNC.  With the divisorial log structures, $q$ is strict.
\end{lemma}

\begin{proof}
Let $E$ be a faithful bundle of positive rank $e$, adding a trivial
summand if necessary.  Use the lines convention for projectivization and set
\[
 \mathcal P_0=\mathbb P_{\mathcal S}
                   (\OO\oplus E^{\oplus e}),\qquad d=e^2.
\]
Inside $\mathcal P_0$ take the open where the trivial coordinate
is nonzero and the $e$ resulting vectors form a frame of $E$.
Its stabilizer is the trivial group scheme: a stabilizer fixes
that frame and hence acts trivially on the faithful representation.
In every geometric fibre the complement has dimension at most
$d-1$.  Choose $t>\dim\mathcal S$ and put
\[
 \mathcal P=\mathcal P_0^t\quad\hbox{over }\mathcal S,
 \qquad r=td.
\]
Let $Q$ be the union of the inverse images of the frame open in
the $t$ factors.  Then $Q$ has trivial inertia and
\begin{equation}\label{end:bad-dimension}
        \dim(\mathcal P\setminus Q)
                \leq\dim\mathcal S+t(d-1)<r.
\end{equation}
The map $\mathcal P\to\mathcal S$ is smooth projective of relative
dimension $r$.

We construct its projective coarse scheme.  Finite diagonalizable
groups are linearly reductive, so $\mathcal P$ is tame.  The
coarse-space and local quotient results of
\cite[Theorem 3.2 and Corollary 3.3]{AOV2008}, with
\cite{AOV2014}, apply.  Write $U$ for
its coarse algebraic space.  The relative bundle
$\boxtimes\OO_{\mathcal P_0}(1)$ is ample on the geometric fibres.
Finite inertia on a quasi-compact Noetherian stack has a uniform
bound on its fibre lengths.  A common multiple $a$ of the positive
integers up to this bound kills every stabilizer character on the
line bundle's $a$th power.  By line-bundle descent
\cite[Theorem 10.3]{Alper2013}, that power descends to a line bundle
$A$ on $U$.

Étale locally on $M$, the original stack is $[T/G]$ with $G$ finite
flat linearly reductive and $T$ finite over this part of $M$.
The scheme $\mathcal P_T$ is projective over $T$ and finite
surjective over the corresponding part of $U$.  The pullback of
$A$ is relatively ample.  Finite-surjective descent of ampleness
shows both that this part of $U$ is a scheme and that $A$ is ample
relative to $M$ \cite[Tag 0GFB]{Stacks}.  Relative ampleness and
the resulting scheme property descend étale locally
\cite[Tags 0D35--0D36]{Stacks}.  Hence $U\to M$ is projective.
Twisting by a sufficiently ample bundle from $M$ makes $A$ ample
on the quasi-projective scheme $U$.

The open $Q$ is saturated for the coarse map and is isomorphic to
an open of $U$.  Its closed complement $C$ has the dimension bound
\eqref{end:bad-dimension}.  The scheme $Q$ is smooth, and the
inverse images of the finitely many boundary intersections of
$\mathcal S$ are smooth of their expected codimensions.  Every
geometric fibre of $U\to M$ is pure of dimension $r$: after a
finite quotient presentation it has a finite surjective cover by
a product of $t$ projective $d$-spaces over a zero-dimensional
scheme.

Choose successively $r$ sufficiently ample hypersurfaces in $U$.
At each step require that no positive-dimensional component of
any fibre be contained in the next hypersurface.  This is a
nonempty open condition for sufficiently large degree by the
bounded-family hyperplane lemma
\cite[Lemma 3.1]{KV2004}.  One way to see the uniformity is to
stratify the finite-type base by the Hilbert polynomials of the
fibre components; for a high tensor power the subspace vanishing
on a positive-dimensional component has codimension exceeding
the dimension of its parameter space.  Its incidence image is
therefore a proper closed subset of the section space.  There
are finitely many such bounded families.  Intersect these open
conditions with the requirements that each component of $C$
drop dimension, and with Bertini transversality on $Q$ and all
its finitely many smooth boundary intersections.  These are
again nonempty opens in the sufficiently ample linear system.
The algebraically closed ground field is infinite, so all these
conditions can be met together.

Let $Z\subset U$ be the resulting complete intersection.
Each positive-dimensional projective fibre meets every ample
hypersurface, and each step lowers its dimension.  Thus the
fibres of $Z\to M$ are nonempty and zero-dimensional.  Since
this map is projective it is finite surjective.  Equation
\eqref{end:bad-dimension} and the successive dimension drops give
$Z\cap C=\varnothing$.  Thus $Z\subset Q$ is smooth, and its
scheme-theoretic intersections with all boundary strata are
smooth of the expected codimension.

Since the coarse map is an isomorphism over $Q$, the scheme $Z$
is also the closed complete intersection in $\mathcal P$ cut out
by the pulled-back sections.  The resulting map
$q:Z\to\mathcal S$ is representable and proper.  Its geometric
fibres are zero-dimensional, so it is finite.  After a smooth
atlas $T_0\to\mathcal S$, the ambient $\mathcal P_{T_0}$ is
smooth over $T_0$ of relative dimension $r$.  At a point of a
geometric fibre, the $r$ cutting equations have zero-dimensional
common zero locus in a smooth $r$-dimensional variety.  They form
a system of parameters in a regular local ring, hence a regular
sequence.  The fibrewise complete-intersection flatness criterion
shows that $Z_{T_0}\to T_0$ is flat.  Flatness descends, so $q$ is
finite flat and, as already shown on the coarse space, surjective.

The actual scheme-theoretic pullbacks of the boundary divisors
are the transverse divisors just constructed on $Z$.  They are
reduced and have SNC intersections.  Their divisorial log
structure is therefore exactly the pulled-back log structure,
which is strictness.
\end{proof}

\begin{theorem}\label{end:strong}
Let $k$ be algebraically closed and let $S$ be a regular integral
quasi-projective $k$-scheme with a global SNC boundary.  Let
$X\to S$ be projective, integral, saturated and log smooth, with
smooth geometrically integral generic fibre.  There are a
projective alteration $S'\to S$ with regular integral source and
a projective birational modification $X'\to(X\times_S S')_{\rm main}$
such that $X'$ is regular and $X'\to S'$ is semistable.  Étale
locally, with the logarithmic smooth comparison retained, its
boundary parameters have the form
\begin{equation}\label{end:blocks}
                 t_i=\prod_{j\in I_i}x_j,
\end{equation}
where the nonempty index sets $I_i$ are pairwise disjoint.
If $F=K(X)$ and $L=K(S')$, then $K(X')=FL$.
\end{theorem}

\begin{proof}
Retain the global labels of the SNC components of $S$. They identify
each base cone with a coordinate cone in one fixed $\RR^c$, and the
overlap maps preserve these coordinates. Apply the quasi-local
monoidal construction on this labelled cone complex and descend it
through its strict chart overlaps, as in
\cite[Remark 4.1(i), Theorem 4.2, Theorem 4.4 and \S4.1.4]{ALT2019}.
It gives a projective
monoidal base alteration $\mathcal S\to S$ and a coherent
subdivision
\[
                \mathcal Y\longrightarrow X\times_S\mathcal S
\]
such that both sharp characteristic monoids are free and
$\mathcal Y\to\mathcal S$ is integral and saturated.  The subdivision
changes cones in the existing source lattices.  It is consequently
representable and projective birational; on log-regular charts it
is a normalized ordinary monomial blowup.  The already integral
saturated morphism has ordinary underlying base product, and the
logarithmic chart construction preserves log smoothness.  Thus
$\mathcal Y\to\mathcal S$ is representable projective and log
smooth.  All finite lattice changes occur on the base.

We check the hypotheses of Lemma~\ref{end:strict-cover} for
$\mathcal S$.  Its finite lattice quotients give finite
diagonalizable inertia.  The degree-zero subalgebra of a local
root chart is the algebra of the original lattice.  Its coarse
space is therefore the projective toroidal base modification,
and is quasi-projective. Subdivision refines the same real cones,
and a lattice alteration does not change their real rays. The
label-preserving overlap maps therefore fix every new ray
and keep distinct boundary branches separate on each chart.
The resulting boundary components are global, and each is locally
a single coordinate hyperplane because the final sharp monoids
are free. Thus they are smooth Cartier divisors
$D_1,\ldots,D_c$ with SNC. This assertion uses the fan construction
already performed, which is retained in the scheme-cover
construction below.

These stacks are smooth even when their diagonalizable groups
are nonreduced.  Locally they have the form
$[\mathbb A^a/G]$ with $G$ a diagonal subgroup of
$H=(\mathbb G_m)^a$, together with strict smooth toroidal
factors.  The $H$-torsor
\[
            (\mathbb A^a\times H)/G\longrightarrow
                             [\mathbb A^a/G]
\]
is a smooth presentation: using the invariant ratios of the two
coordinate factors, its source is
$\mathbb A^a\times(H/G)$, a smooth scheme.  This presentation
retains the coordinate SNC boundary.  Finally the bundle
\[
                         E=\OO\oplus\bigoplus_{i=1}^c\OO(D_i)
\]
is faithful on every stabilizer group scheme.  At a point the
characters of the boundary coordinates that vanish there
generate the stabilizer character group; coordinates that are
units have trivial stabilizer character.  These characters are
exactly those carried by the indicated divisor line bundles.

Lemma~\ref{end:strict-cover} now gives a finite flat strict map
$Z\to\mathcal S$ with smooth source and reduced SNC boundary.
Choose a connected component dominating $\mathcal S$.  Since
$Z$ is smooth, its components are open and closed; their finite
flat ranks are locally constant.  The chosen component has
positive rank on the connected base, so it is still surjective.
Denote it by $S'$.  The map $S'\to M$ to the coarse base is finite,
and $M\to S$ is projective, so $S'\to S$ is a projective
alteration.  Set
\[
                    X'=\mathcal Y\times_{\mathcal S}S'.
\]
The resulting algebraic space is projective over the scheme $S'$,
so it is a scheme. It is integral saturated log smooth and
has free sharp characteristic monoids.  The base is log regular,
so the source is log regular.  A log-regular scheme with free
sharp monoids is regular.

Consider a sharp local chart
$\NN^m\to\NN^n$.  The images of the base variables are monomials
$M_1,\ldots,M_m$.  Flatness makes them a regular sequence in the
source polynomial ring.  A monomial regular sequence has
pairwise disjoint supports.  Indeed, if two generators share a
variable, after dividing their common monomial factor one gets
a monomial whose product with the later generator belongs to
the ideal of the earlier generators, although it does not
itself belong to that ideal; this contradicts regularity.
For several generators the same argument is applied successively,
using the already disjoint preceding supports.  Saturation makes
the fibre over the origin reduced.  With disjoint supports, a
monomial ideal $(M_1,\ldots,M_m)$ is radical only if every exponent
in every $M_i$ is one: if an exponent exceeds one, the product of
the variables in that block is outside the ideal but a power of
it is in the ideal.  This proves \eqref{end:blocks}.  Units in
the original chart can be absorbed into one variable in each
disjoint block.  The chart criterion retains the ordinary smooth
comparison, which becomes étale after adding relative smooth
coordinates.  This is the semistable local form.

The monoidal base stack is unchanged over the generic point of
$S$.  Hence $L=K(S')$ is finite over $K(S)$.  The original
geometrically integral generic fibre remains integral over $L$,
and the source subdivision is birational there.  The generic
field of $X'$ is therefore $FL$.  Flatness prevents vertical
irreducible components, so the selected model is the normal main
component and its map to the reduced main pullback is projective
birational, as asserted.
\end{proof}
\section{Proof of the main theorem}\label{sec:main-proof}

\subsection{Geometric preparation of the generic fibre}
We first work over an algebraically closed field \(k\). Put
\(K=k(B)\) and \(F=k(X)\). By Chow's lemma, a projective
birational modification of \(B\) is quasi-projective over \(k\)
\cite[Tag 02O2]{Stacks}. Replace \(X\) by the selected main
pullback and then by a projective Chow modification. The resulting
source \(X_0\) is quasi-projective over the new base. Choose a
locally closed immersion into a relative projective space and take
its closure \(\overline X_0\). The source \(X_0\) is an open
subscheme of \(\overline X_0\), and \(\overline X_0\to B\)
is projective. These modifications preserve \(F\).

Let \(\overline K\) be an algebraic closure of \(K\). The
reduced generic pullback
\((\overline X_0\times_B\Spec\overline K)_{\red}\)
has finitely many irreducible components. Apply the absolute
resolution input to one selected component, obtaining a smooth
projective modification. Its morphism, projective embedding, and
birational inverse over a dense open are finite-presentation data.
Consequently they are defined over a finite extension \(K_1/K\).
After increasing \(K_1\), the resolved generic component and its
image are geometrically integral, and the resolved component is
smooth over \(K_1\). Indeed, geometric integrality and smoothness
of a finite-type scheme descend through the filtered union
\(\overline K=\varinjlim K_1\); the dense-open inverse descends
as a finite collection of morphisms and composition identities.

Normalize \(B\) in \(K_1\). This is finite because \(B\)
is excellent. The chosen generic projective modification extends to
a projective modification of the reduced main pullback: take the
closure of its projective embedding over that pullback and retain
the component containing the specified generic source. Normalize it
in its function field. Its generic fibre is the chosen smooth
resolution, and its function field is \(FK_1\).

The resulting projective morphism has smooth entire generic fibre.
The complement of its smooth locus is closed, and its image is closed
by properness. Removing this image produces a dense open
\(U\subset B\) on which the whole family is smooth. There are
only finitely many generic components, so a common finite extension
and the same construction can be used for all of them when desired.
Subsequent operations are then performed on their disjoint union.

\subsection{A regular base and a vertical boundary}
Apply absolute resolution to the base and take the normal main
pullback of the source. Over the inverse image of \(U\), the
source is the ordinary pullback of a smooth scheme over a regular
base, hence is regular and unchanged by normalization. Let
\(\mathcal I\) be a coherent ideal whose support contains the
complement of this open in the base. Blow up \(\mathcal I\) and
apply the absolute log-resolution input to its total boundary. We
obtain a regular quasi-projective base \(S\), an effective Cartier
divisor \(D\) with simple normal-crossings support, and a normal
projective family \(Y\to S\) whose restriction to
\(S\setminus D\) is smooth. Every field extension so far is a
finite extension on the base, and
\[
 k(Y)=F\,k(S).
\]

Give \(S\) its divisorial logarithmic structure. On
\(G=Y\times_S(S\setminus D)\), give the source the trivial
relative boundary structure. This is an integral saturated
logarithmically smooth open. Take the initial chain of old algebraic
families to be empty and the prescribed target ideal to be the unit
ideal. These data satisfy the entrance of the protected
principal-boundary construction on every member of a fixed finite
cover trivializing \(\OO_S(-D)\).

\subsection{The relative construction and its termination}
Induct on \(b=\dim S\). For \(b=0\), generic smoothness is
already the required good model. Suppose the protected statement is
known for bases of smaller dimension. The closed-support argument of
Section~\ref{sec:outer} applies the lower-dimensional statement only
to the open traces from which all previously treated deeper boundary
strata have been removed. For every complete base state it produces
one finite model good on a neighbourhood of the whole corresponding
source fibre. Its centre is full-Hasse--Schmidt stable on the entire
previous good open.

The whole-valuation-ring construction and its finite-base transfer
provide the other local inputs to the finite cubical gluing theorem.
The abstract finite gluing argument is independent of this induction
on \(b\). At the current \(b\), it is first applied to ordinary
stable centres. The protected application then uses those ordinary
extensions and the closed-support neighbourhoods. This gives
Theorem~\ref{cube:principal-protected} on each principal-boundary
base. Thus every recursive application has either smaller base
dimension or, inside the fixed-base construction, a smaller local
defect; the finite wall induction uses the fixed transcendence-degree
bound of its own frame.

Apply Proposition~\ref{glob:gluing} to the fixed finite cover of
\(S\). At each step all already completed opens are included in
the protected open. The local alteration extends by projective graph
closure. A common preparation of the old and new bottom boundaries
precedes the total-image comparison of centres. The coherent centre
is then extended using its full-Hasse--Schmidt hull and Cartier
padding. The normalized blowup restricts to the previously chosen
local model after normal main pullback. Since there are finitely many
members of the original cover, this yields one projective base
alteration \(S_1\to S\) and a projective modification of the
selected main source whose morphism to \(S_1\) is globally
integral saturated logarithmically smooth.

Theorem~\ref{end:strong} now supplies a further projective base
alteration and a projective birational source modification with
regular source and base and the charts
\eqref{eq:semistable-chart}. Write the resulting base as \(B'\).
The monoidal source operations are subdivisions in the existing
function field; the finite flat scheme cover occurs on the base.
The function field of the final source is therefore precisely the
chosen compositum \(F\,k(B')\). Composing all projective
morphisms gives the projective alteration and modification required
in Theorem~\ref{thm:main}.

\subsection{Restriction to the original nonproper source}
The preceding construction was applied to the projective closure
\(\overline X_0\). Let \(Y'\) be its final semistable model.
Restrict \(Y'\) to the inverse image of the open main pullback of
\(X_0\). Regularity, the logarithmic charts, flatness, and geometric
reducedness are preserved under this restriction. The resulting
morphism to the main pullback of \(X_0\) is projective, because it
is the base change of the projective modification of
\(\overline X_0\). Its composition with the original projective
Chow modification of \(X\) is projective and birational. Hence
this restriction proves the assertion for the original separated
finite-type morphism.

\subsection{Descent to an arbitrary ground field}
Let now \(k\) be any field of characteristic \(p>0\). Choose
compatible reduced geometric components after extension to an
algebraic closure \(\overline k\), and apply the preceding
construction there. Its final schemes and morphisms have finite
presentation. Choose a finite affine cover of both final schemes,
finite projective presentations of the two modification maps, and
finite \(\et\)ale semistable charts covering the source. Include
the overlap maps and their cocycle identities. Include also the
dense-open isomorphism exhibiting birationality to the selected main
pullback and its inverse.

All coefficients in this finite diagram lie in a finite extension
\(k_1/k\) inside \(\overline k\). Enlarging \(k_1\)
descends the finite equations witnessing the compositions, chart
comparisons, and projective embeddings. Flatness and the
\(\et\)ale property descend for finite-presentation morphisms.
The final regular finite-type schemes over \(\overline k\)
are smooth there; smoothness descends after a further finite
extension. The boundary parameters and their smooth intersections
descend with the same diagram. Thus the descended final models over
\(k_1\) have the required regularity and semistable charts.

Compose the descended base alteration with the finite projection from
the selected component over \(k_1\) to \(B\). It is projective,
dominant, and generically finite, hence an alteration. The descended
dense-open inverse identifies the source birationally with the chosen
reduced dominating component of \(X\times_B B'\). Its function
field is that component's compositum with \(F\). The finite
constant extension is part of \(k(B')/k(B)\), so the stated
function-field equality is preserved. This proves
Theorem~\ref{thm:main}.
\qed
\appendix
\section{Fixed-source interfaces}\label{app:interfaces}
The conditional input \(\mathcal E\) refers to the original source
commit
\begin{center}\small\nolinkurl{f9d0f3ea45aac15c4ff1b89bf742a005a3d52b92}\end{center}
All paths in the table are relative to
\path{Desingularization/SemistableReduction/} in that commit.
The file \path{external_interfaces.json}, embedded as comments in the TeX source, records
the complete declarations, the surrounding namespace and section
parameters, and the SHA-256 of each source file. Its SHA-256 is
\begin{center}\small\nolinkurl{96710e243c642b06f47161be7c72e14ef018e6b36af04b1269e7693ba1b361aa}\end{center}
There are 119 declarations in 108 distinct files; repeated
short names in different modules denote distinct interfaces.

\subsection{Resolution and residue-field roots}
The absolute input uses \path{Desingularization/Statements.lean},
\nolinkurl{ResolutionTheorem}, \nolinkurl{StrictLogResolutionTheorem},
\nolinkurl{LogResolutionOfPairsTheorem}, and
\nolinkurl{PrincipalizationTheorem}, restricted to their stated
positive-characteristic finite-type hypotheses. The marked input is
\nolinkurl{PosCharLocalUniformizationMonomialDenominators} in
\path{LocalUniformization/PosCharLocalUniformization.lean}; its
closed root is in
\path{ValuedFields/PosCharLocalUniformization/PosCharLocalUniformization.lean}.

The ordinary residue-field input is
\nolinkurl{fieldExtensionPropertyPosChar} in
\path{LevelModels/SemistableReductionCriteria/FieldExtensionPositiveCharacteristic.lean}.
Its definition in
\path{LevelModels/SemistableReductionCriteria/SemistableReductionImplications.lean}
quantifies algebraically closed fields of characteristic \(p\).
The field-extension property is defined in
\path{LevelModels/SemistableReductionCriteria/LevelSemistableReduction.lean}.
It supplies \nolinkurl{ExistsIdealSeeingOnRegion} for every original
ordinary localized frame, using its own effective dimension.

The stable SNC application retains the additional premises of
\nolinkurl{ExistsStableSncModel} in
\path{SncBlowups/StableSncModelDefs.lean}: the frame has
\nolinkurl{ExistsIdealSeeingOnRegion}, the target ideal \(J\) is
stable, \(\sigma\) is stable and principal, and wherever
\(1\notin\sigma R\), the boundary is log regular and \(J\)
is principal. The output is a stable centre whose normalized blowup
is SNC and principalizes \(J\); its integral-closure centre is
monomial on the specified region \(\sigma R\subseteq\pi R\).
The monomial-target variant is
\nolinkurl{existsStableIdealSncMonomial} in
\path{ResidueCharP/Dilatations/CarrierLevelForms/StableSncMonomialIdeal.lean}.
It retains the same region and local-refinement premise, and uses
monomiality of \(J\) on the prescribed good region. These are
ordinary-field applications.

\subsection{Generic component declarations}
The table gives the precise declarations used from the generic
component package. Their mathematical use is described in
Section~\ref{sec:valued}. In particular, the five inputs to the
Theta construction retain the coefficient and support conditions
\eqref{eq:coefficient-condition}--\eqref{eq:support-condition};
the corank induction retains its finite families, every finite mark,
and all coefficient orders.

\begingroup
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.08}
\begin{longtable}{@{}p{.51\textwidth}p{.46\textwidth}@{}}
\toprule
Module & Declaration (source line)\\
\midrule
\endfirsthead
\toprule
Module & Declaration (source line)\\
\midrule
\endhead
\bottomrule
\endfoot
\nolinkurl{EquivariantFamilies/LargeCompleteField.lean} & \nolinkurl{exists_isometric_algEquiv_extension_of_trdeg_lt} (18)\par \nolinkurl{exists_isGaussTuple_of_not_isRkFinite} (77)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/FormalFlows/InductionDatum.lean} & \nolinkurl{existsInductionDatumAtPushedValuation_of_flowExtension} (13)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/GaussTuples/FormalFlowTransport.lean} & \nolinkurl{transportedSeriesDatumExists_of_formalFlow} (9)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/GaussTuples/GenericSolutions.lean} & \nolinkurl{genericSolutionsCorrespond} (11)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/GaussTuples/NonTightExpansionBallForm.lean} & \nolinkurl{ballFormsOfPushedNonTightExpansion_of_ballMoveTransfer} (11)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/GaussTuples/PushedValuationInduction.lean} & \nolinkurl{inductionCallAtPushedValuation_of_stabilityProperties} (12)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/GaussTuples/TorusCompositeStability.lean} & \nolinkurl{torusStableAtLaterChart_of_stableAtOfTorusComposite} (8)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/HahnSeriesFields/BoundaryParameterPreimage.lean} & \nolinkurl{henselianCommutesWithPoint_of_memHenselization} (38)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/HahnSeriesFields/IntegrallyClosedLocalRingOfPoint.lean} & \nolinkurl{existsIntegrallyClosedLocalRingOfPoint} (67)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/HahnSeriesFields/InverseDynamicsIntoBall.lean} & \nolinkurl{inverseDynamicsMapsIntoBall_of_memHenselization} (12)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/HahnSeriesFields/MonomialChartOverGaussExtension.lean} & \nolinkurl{existsMonomialChartOverGaussExtension} (25)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/HahnSeriesFields/NormOneAtShiftedPoint.lean} & \nolinkurl{normEqOneAtShiftedPoint_of_exists} (19)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/HahnSeriesFields/ResidueTranscendenceDegreeAtCenter.lean} & \nolinkurl{residueTrdegAttainedAtCenter} (9)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/HahnSeriesFields/ShiftedDynamicsMapsInto.lean} & \nolinkurl{shiftedDynamicsMapsInto_of_henselianCommutesWithPoint} (59)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/HenselianFunctions/FamilyPreservesBallNorms.lean} & \nolinkurl{familyPreservesBallNorms_of_genericSolutionsCorrespond} (46)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/HenselianFunctions/GenericPushDynamics.lean} & \nolinkurl{existsDynamics} (29)\par \nolinkurl{existsChartAtCenterOfImage_of_residueTrdegAttained} (41)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/HenselianFunctions/PushMapsBallOfHenselianCommutation.lean} & \nolinkurl{pushMapsBallInto_of_henselianCommutesWithPoint} (15)\par \nolinkurl{pushMapsBallOnto_of_henselianCommutesWithPoint} (19)\\[3pt]
\nolinkurl{FamilyLocalUniformization/LevelModels/LocalUniformization/ShiftedParameters/ShiftedDynamicsOnto.lean} & \nolinkurl{shiftedDynamicsMapsOnto_of_isGaussTuple} (27)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/Charts/GroundFieldGaussExtension.lean} & \nolinkurl{existsUniquePointWithCoordinates_of_isGround} (31)\par \nolinkurl{nearPointsLipschitz_of_isGround} (34)\par \nolinkurl{expNegEpsBoundedMonotoneTendsToOne_of_isGround} (37)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/Charts/GroundFieldHenselization.lean} & \nolinkurl{dualDerivationsExist} (22)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/Charts/GroundFieldLocalUniformization.lean} & \nolinkurl{logJacobianExistsAndMultiplicative_of_isGround} (22)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/Charts/GroundFieldNearPoints.lean} & \nolinkurl{nearPointExtendsToField_of_isGround} (22)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/Charts/GroundFieldToricCharts.lean} & \nolinkurl{existsToricRefinement} (62)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/Charts/NearPointExtension.lean} & \nolinkurl{nearPointExtendsToField_of_pointLiftingAlongRefinement} (14)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/Charts/PointLiftingAlongRefinement.lean} & \nolinkurl{pointLiftingAlongRefinement_of_henselNewtonMultivariate} (18)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/CutOutByMinors/InverseAfterExtension.lean} & \nolinkurl{inverseAfterExtensionEq} (121)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/FormalFlows/InductionDatum.lean} & \nolinkurl{existsInductionDatumAtPushedValuation_of_flowExtension} (13)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/GaussTuples/BaseEmbedding.lean} & \nolinkurl{imageFieldTorusCoordinates_of_torusInvariantValuationIsGauss} (252)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/GaussTuples/CoordinateSeriesEval.lean} & \nolinkurl{ballMoveTransfer_false_of_flowLetterExtensionEvalSeries} (107)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/GaussTuples/FlowLetterExtensionUnitBall.lean} & \nolinkurl{ballMoveTransfer_true_of_flowLetterExtensionEvalSeries} (36)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/GaussTuples/FormalFlowTransport.lean} & \nolinkurl{transportedSeriesDatumExists_of_formalFlow} (9)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/GaussTuples/GenericSolutions.lean} & \nolinkurl{genericSolutionsCorrespond} (11)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/GaussTuples/NonTightExpansionBallForm.lean} & \nolinkurl{ballFormsOfPushedNonTightExpansion_of_ballMoveTransfer} (11)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/GaussTuples/PullbackConclusions.lean} & \nolinkurl{conclusionsExceptAxesOfPullback_of_stabilityProperties} (33)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/GaussTuples/PushedValuationInduction.lean} & \nolinkurl{inductionCallAtPushedValuation_of_stabilityProperties} (12)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/GaussTuples/TightExpansion.lean} & \nolinkurl{ringAlphaBetaOfTightExpansion_of_formalFlowRadiusProperties} (34)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/GaussTuples/ToricHypotheses.lean} & \nolinkurl{existsToricRefinementRingAlphaBeta_of_flowRingFormIffBallForm} (42)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/GaussTuples/ToricRefinementChain.lean} & \nolinkurl{preservedByToricRefinementChain_of_stabilityProperties} (22)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/GaussTuples/TorusCompositeStability.lean} & \nolinkurl{torusStableAtLaterChart_of_stableAtOfTorusComposite} (8)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/GaussTuples/UniformizerTorus.lean} & \nolinkurl{uniformizerTorusExists} (121)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/AdjoinParams.lean} & \nolinkurl{exists_chart_adjoinParams_of_isGaussTuple} (28)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/BoundaryParameterPreimage.lean} & \nolinkurl{henselianCommutesWithPoint_of_memHenselization} (38)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/FamilyGaussExtension.lean} & \nolinkurl{familiesExtendToGaussExtensions} (75)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/HahnFieldAlgClosed.lean} & \nolinkurl{hahnField_isAlgClosed} (110)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/HahnFieldSphericallyComplete.lean} & \nolinkurl{hahnField_sphericallyComplete} (7)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/HenselizationElementsAsHenselianFunctions.lean} & \nolinkurl{henselizationElemIsHenselianFunction} (57)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/HomOfHenselianFunctions.lean} & \nolinkurl{existsHomOfHenselianFunctions} (35)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/IntegrallyClosedLocalRingOfPoint.lean} & \nolinkurl{existsIntegrallyClosedLocalRingOfPoint} (67)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/InverseDynamicsIntoBall.lean} & \nolinkurl{inverseDynamicsMapsIntoBall_of_memHenselization} (12)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/LetterInverses.lean} & \nolinkurl{letterEquivariantLipschitzAnyAlgebra} (88)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/MonomialChartOverGaussExtension.lean} & \nolinkurl{existsMonomialChartOverGaussExtension} (25)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/MoveSystem.lean} & \nolinkurl{existsConcreteSystem} (216)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/NormOneAtShiftedPoint.lean} & \nolinkurl{normEqOneAtShiftedPoint_of_exists} (19)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/NormPreservingSpecialization.lean} & \nolinkurl{existsNormPreservingSpecialization} (13)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/OneParameterWordFlow.lean} & \nolinkurl{existsOneParameterWordFlow} (61)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/ResidueTranscendenceDegreeAtCenter.lean} & \nolinkurl{residueTrdegAttainedAtCenter} (9)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/ShiftedDynamicsMapsInto.lean} & \nolinkurl{shiftedDynamicsMapsInto_of_henselianCommutesWithPoint} (59)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/Specialization.lean} & \nolinkurl{existsSpecialization} (7)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HahnSeriesFields/WordSpecialization.lean} & \nolinkurl{existsWordSpecializationTwoGrounds} (155)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/BallLemmaAcrossValuations.lean} & \nolinkurl{ballLemmaAcrossValuationsFor_of_isGround} (78)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/BallPointsActionOfSpecialization.lean} & \nolinkurl{ballPointsActionExtends_of_specializationOutsideFinite} (51)\par \nolinkurl{ballPoints_mem_model_of_chartCompatible} (172)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/BallPointsExtendAndPreserveNorms.lean} & \nolinkurl{ballPoints_extend_and_preserve_norms} (144)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/BoundsWithDualDerivation.lean} & \nolinkurl{existsChartExpNegEpsEqOne} (275)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/CorankZero.lean} & \nolinkurl{stabilizingGaussExtensionCorankZero_of_existsToricRefinement} (282)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/DenseValueGroup.lean} & \nolinkurl{denseValueGroupOfPositiveCorank_of_isGround} (77)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/EntireFlowFamily.lean} & \nolinkurl{flowFamilyIsEntireLetter_of_isUltrametricDist} (35)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/EventualLocalHenselizationMembership.lean} & \nolinkurl{memLocalHenselizationEventually_of_isAlgClosed} (21)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/FamilyPreservesBallNorms.lean} & \nolinkurl{familyPreservesBallNorms_of_genericSolutionsCorrespond} (46)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/FirstChartOfTower.lean} & \nolinkurl{exists_firstChart_chartTower} (14)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/FlowCoeffsIntegralOfStable.lean} & \nolinkurl{flowCoeffsIntegralOfStable} (6)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/FlowExtensionEvalSeries.lean} & \nolinkurl{flowLetterExtensionEvalSeries} (12)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/FlowGaussExtension.lean} & \nolinkurl{flowExtendsToGaussExtension} (8)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/FlowRingBallForm.lean} & \nolinkurl{flowRingFormIffBallForm} (9)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/FlowTransportAlongEmbedding.lean} & \nolinkurl{flowTransportsAlongEmbedding_of_isUltrametricDist} (8)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/FormalFlowRadius.lean} & \nolinkurl{formalFlowRadiusProperties_of_existsChartExpNegEpsEqOne} (12)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/FramedShiftOfCoordinateShift.lean} & \nolinkurl{existsFramedShiftOfCoordinateShift_of_isAlgClosed} (11)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/GaussBaseField.lean} & \nolinkurl{gaussTuplesOfGaussBase} (54)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/GaussNormRestrictedSeries.lean} & \nolinkurl{gaussNormOfRestrictedSeries} (38)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/GaussPushPoint.lean} & \nolinkurl{exists_pushedEmbedding_isGaussTuple} (58)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/GenericAtIdentityPoint.lean} & \nolinkurl{parametersMemHenselization_of_genericAtIdentityPoint} (15)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/GenericPushDynamics.lean} & \nolinkurl{existsDynamics} (29)\par \nolinkurl{existsChartAtCenterOfImage_of_residueTrdegAttained} (41)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/GradedTrivialExtension.lean} & \nolinkurl{existsGradedTrivialExtension} (11)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/HenselianFunctionValuesInHenselization.lean} & \nolinkurl{henselianFunctionValuesMemHenselization_of_isGround} (11)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/HenselianRestrictedPowerSeries.lean} & \nolinkurl{henselianIsRestrictedPowerSeries} (7)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/HenselizationPointExtension.lean} & \nolinkurl{chartPointsExtendToHenselization_of_isGround} (29)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/JacobianBound.lean} & \nolinkurl{jacobianBoundFor_of_existsJacobianDerivationsOver} (91)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/JacobianDerivationsExistence.lean} & \nolinkurl{existsJacobianDerivationsOver_of_divisorOfMonomialIsMonomial} (20)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/MonomialBoundsOfGenericIdentityPoint.lean} & \nolinkurl{monomialBoundsOfTorusAutomorphisms_of_genericAtIdentityPoint} (28)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/NormalizedRescaledExpansion.lean} & \nolinkurl{hasUnitFlowCoeffOfMonomialWitness} (142)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/ProductChartsResidueCoordinates.lean} & \nolinkurl{existsProductChartSamePi} (117)\par \nolinkurl{existsProductChart} (121)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/PushMapsBallOfHenselianCommutation.lean} & \nolinkurl{pushMapsBallInto_of_henselianCommutesWithPoint} (15)\par \nolinkurl{pushMapsBallOnto_of_henselianCommutesWithPoint} (19)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/SpecializationOutsideFinite.lean} & \nolinkurl{specializationPropertiesOutsideFinite_of_isGaussTuple} (89)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/SpecializationWithCharts.lean} & \nolinkurl{existsSpecializationWithCharts_of_existsSpecializedChart} (27)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/SpecializedChartOfUnitBall.lean} & \nolinkurl{existsSpecializedChart_of_domainEqUnitBall} (14)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/StabilityOfGroundFields.lean} & \nolinkurl{stabilityProperties_of_isGround} (21)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/StableToricRefinement.lean} & \nolinkurl{existsStableToricRefinement_of_familyPreservesBallNorms} (15)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/StableToricRefinementOfProductChart.lean} & \nolinkurl{isGenericParameter_identityPoint} (24)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/ToricFlowRingForm.lean} & \nolinkurl{flowRingFormsOfToricRefinement} (229)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/ToricHenselizationProperties.lean} & \nolinkurl{chartHenselizationIsLocalIdempotent} (25)\par \nolinkurl{existsStableToricRefinement} (36)\par \nolinkurl{existsToricRefinementEventuallyStable} (44)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/ToricRefinementOfBallProperty.lean} & \nolinkurl{output_of_hasBallProperty} (37)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/ToricRefinementPoints.lean} & \nolinkurl{pointsExtendToToricRefinement} (124)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/TorusInvariantValuation.lean} & \nolinkurl{torusInvariantValuationIsGauss_of_isGround} (75)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/TorusStability.lean} & \nolinkurl{stableAtOfTorusComposite} (54)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/TowerOverChart.lean} & \nolinkurl{existsPushTowerOverChart_of_divisorOfMonomialIsMonomial} (10)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/HenselianFunctions/UnitBallDomainOfPushMaps.lean} & \nolinkurl{domainEqUnitBallOfHenselization_of_pushMapsBall} (13)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/ShiftedParameters/ShiftedDynamicsOnto.lean} & \nolinkurl{shiftedDynamicsMapsOnto_of_isGaussTuple} (27)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/Valuations/HenselNewtonMultivariate.lean} & \nolinkurl{henselNewtonMultivariate_of_isAdmissibleBase} (60)\\[3pt]
\nolinkurl{LevelModels/LocalUniformization/Valuations/HenselizationImmediate.lean} & \nolinkurl{henselizationIsImmediateField_of_isAdmissibleBase} (11)\\[3pt]
\end{longtable}
\endgroup
\section{Pointwise instantiation of the Hahn components}
\label{app:e3-instantiation}

This appendix supplies the nested premises in the proof of
Proposition~\ref{val:marked-gauss}. Throughout, $C$ is the field
with actual value group $\Gamma_C$ fixed in
Lemma~\ref{val:hahn}, and
\[
 C\longrightarrow k_0((\Gamma_C))
 \longrightarrow\Omega=\kappa((\mathbb R))
\]
is the embedding of Lemma~\ref{val:hahn}.  In this appendix
$\mathsf S_i$ means the declaration in position $i$, counted from
one, in the fixed list \nolinkurl{external_interfaces.json}.
Thus $\mathsf S_i$ refers to one of the 119 original
declarations in that fixed list.
The common unit-radius parameter tuple is $a=(a_1,\ldots,a_N)$
with $N\geq1$, as in Proposition~\ref{val:marked-gauss}; hence a
parameter index $j_0$ is available for the starting family.

The original predicates \texttt{AtHahnField} and
\texttt{AtTower} are quantified over \texttt{ValuedGround},
whose data include a discretely valued subfield of transcendence
degree one and a rational-support condition in
\texttt{IsHahnEmbedding}. For the present ground we construct
their inner predicates directly at the actual pair $(C,\Omega)$.
The conclusion is
\nolinkurl{StabilizingGaussExtensionExists} at this pair.

\subsection{The actual ground and the ambient extension}
\label{app:e3-ground}

The generic predicate \texttt{IsGround} asks that the restriction
of the real-valued valuation to $C$ be algebraically closed,
nontrivial and countable-valued.  These are precisely our ground
hypotheses.  We obtain \texttt{IsAdmissibleBase} by its
\texttt{IsGround} alternative.  Algebraic closedness also supplies
\texttt{PerfectBaseField C}.  Characteristic $p$ passes from
$k_0$ to $C$ and $\kappa$ and thence to $\Omega$ through the
injective field maps.  The Hahn algebraic-closedness and
spherical-completeness declarations $\mathsf S_{49}$ and
$\mathsf S_{50}$ give an algebraically closed complete $\Omega$.
Completeness enters through the ambient field $\Omega$.

The first Hahn factorization gives the two distinct predicates
required by the word constructions.  For
\nolinkurl{CoeffsInBaseField} at $(k_0,C,\kappa)$, constants agree and
each coefficient of an element of $C$ belongs to $k_0$.
For \nolinkurl{SupportInValueGroup} at $(C,\kappa)$, a nonzero coefficient
at exponent $\gamma$ implies $\gamma\in\Gamma_C$; choose a
nonzero element of $C$ with this actual value. Both predicates
therefore use the actual group $\Gamma_C$
and the fixed coefficient section $k_0$.

We next construct both universally quantified fields of
\nolinkurl{IsLargeExtension} at $(C,\Omega)$.  If $C\subset L\subset
\Omega$ and $\trdeg_C L$ is finite, then
\[
 \trdeg_{k_0}L
 \leq\trdeg_{k_0}C+\trdeg_C L<\infty.
\]
An isometric $C$-embedding $\sigma:L\to\Omega$ is an isometric
$k_0$-embedding.  Declaration $\mathsf S_1$ extends it to an
isometric $k_0$-automorphism $j$ of $\Omega$.  Since $C\subset L$
and $j|_L=\sigma$, this $j$ fixes $C$, as required.
For every finite list of positive real radii,
$\mathsf S_2$ applies to this same finite-transcendence-degree
$L/k_0$ and the infinite transcendence degree of $\kappa/k_0$.
It supplies a Gauss tuple with the prescribed radii.  Its
construction multiplies residue-transcendental constants by Hahn
monomials; finitely adjoining the required monomials consumes
only finite transcendence degree. In particular the radii can be
arbitrary positive real numbers.

Write $\mathcal B$ for the resulting large-extension structure.
It applies to henselizations as well as finitely generated fields,
because its hypothesis is finite transcendence degree.  All uses
below concern a finite number of parameters over a finitely
generated $C$-field, or an algebraic extension of such a field.
Topological closures below serve only in norm comparisons;
the extension operation is applied to the finite-transcendence-
degree fields just described.

\subsection{Chart and Hensel premises}
\label{app:e3-charts}

Let $\mathcal D$ denote the original predicate
\nolinkurl{DivisorOfMonomialIsMonomial}.  Its quantifier is over
every abstract \texttt{ValuationChart}.
Lemma~\ref{val:abstract-chart} identifies
any such chart with an \'etale localization of its standard
semistable coordinate algebra, retaining the indicated
coordinates and $\varpi$.  Lemma~\ref{val:monomial-divisor} then
proves $\mathcal D$ with this full quantifier.

We also construct the precise monogenic form. Retain the actual
normal coordinate ring
$B$ and the bounded affine algebra $A$ used in
Lemma~\ref{val:abstract-chart}, with $R=A_{\mathfrak q}$.
The standard local presentation for an unramified map gives
$f\in A\setminus\mathfrak q$ and a surjection
\[
 (B[Z]/(F))_h\longrightarrow A_f,
\]
where $F$ is monic and $F'$ is invertible in the source
\cite[Tag 0395]{Stacks}.  Let $\vartheta$ be the image of $Z$.
Both $h(\vartheta)$ and $F'(\vartheta)$ have their inverses in
the bounded local ring $R$, so their norms are one.
Every element of $A$ is a polynomial in $\vartheta$ divided
by a power of $h(\vartheta)$.  Conversely $\vartheta\in R$;
localization at the valuation center therefore gives exactly
$R=(B[\vartheta])_{\mathrm{center}}$.

Since $\vartheta$ is integral and $B$ is normal, its monic
minimal polynomial $m$ over $\operatorname{Frac}(B)$ has
coefficients in $B$.  Monic division gives $F=mH$ in $B[Z]$.
At the root,
\[
 F'(\vartheta)=m'(\vartheta)H(\vartheta).
\]
Both factors are in the bounded ring $R$ and their product
has norm one, so $|m'(\vartheta)|=1$.  Monic division also
shows that every $G\in B[Z]$ vanishing at $\vartheta$ is a
multiple of $m$ in $B[Z]$.  We have thus constructed all the
fields of the original standard-presentation predicate:
the same coordinate independence, a monic defining
polynomial over the actual coordinate algebra, the full
principal-kernel assertion, its unit derivative, and the
equality of the valuation-center localizations, retaining
the coordinates and $\varpi$.

Declarations $\mathsf S_{22},\mathsf S_{23},\mathsf S_{25}$ and
$\mathsf S_{26}$ supply unique points with near coordinates,
their Lipschitz estimate, dual derivations and logarithmic
Jacobians.  Declaration $\mathsf S_{24}$, with the actual ground
and $\mathcal D$, gives the chart constants $e(R)\leq1$, their
monotonicity and their convergence to one under refinement of a
full field.

The point-lifting premise in $\mathsf S_{30}$ is universal
in the target valued field.  Given any algebraically
closed target $F$ and real valuation $v$ for which $C$ is an
admissible base, apply $\mathsf S_{119}$ at $(C,F,v)$ and then
$\mathsf S_{118}$ at this same triple.  This defines the required
multivariate Hensel--Newton proof for every such $(F,v)$.
The remaining premises of $\mathsf S_{30}$ are the standard
presentation just established, $\mathsf S_{25}$,
$\mathsf S_{22}$ and elementary monomial properties.  For the
latter, a sufficiently high power of any fixed nonzero small
ground element clears the negative powers in
$\gamma u x^m$, using $x_0\prod x_i=\varpi$, and makes the
remaining ground coefficient small.  Adapted monomials and
ground-maximal-ideal multiples persist under a refinement by
ring inclusion and the preservation of monomials.
We may now use $\mathsf S_{30}$ and then
$\mathsf S_{29}$ with the Lipschitz and Jacobian predicates.
This constructs \texttt{NearPointExtendsToField} in its full
target-field generality from these declarations.

The five higher-order premises of the
Gauss-chart declaration $\mathsf S_{46}$ are constructed as follows.
Abhyankar's inequality follows by taking value-independent
elements and residue-independent elements together: in a
nonzero polynomial, separate exponent groups by their relative
values and then reduce a least-value group.  Distinct relative
values prevent cancellation between groups and residue
independence prevents cancellation within a group.  Finite
transcendence degree also gives the two boundedness clauses in
the original predicate.

For one Gauss variable $t$, its rational-rank and residue-degree
formula is obtained by the same least-term calculation on
rational functions.  If no positive multiple of $v(t)$ is in
$\Gamma_K$, the value group acquires one rational direction and
the residue field is unchanged.  Otherwise, for a least positive
relation choose $h\in K^\times$ of value $n v(t)$; the residue
of $t^n/h$ is transcendental and accounts for the one new residue
direction, while rational rank is unchanged.  Thus a Gauss
adjunction always increases transcendence degree and the sum of
these two invariants by one, and preserves corank.

The predicate \texttt{PerronMultiplicative} in $\mathsf S_{46}$
only requires splitting a finite Laurent-exponent lattice.
For finitely many $u_i\ne0$, the kernel of
\[
 \mathbb Z^m\longrightarrow\mathbb R/\Gamma_C,
 \qquad (n_i)\longmapsto\sum_i n_i v(u_i)
\]
is saturated, since the actual value group of the algebraically
closed $C$ is a rational vector subspace.  A basis of the kernel
extends to a lattice basis.  The other basis directions are
value-independent modulo $\Gamma_C$, and a kernel direction has
the value of an actual element of $C^\times$.  The monomial
change-of-basis formulas give all fields of the predicate.
Whenever positive representatives are needed for finitely many
specified monomials, choose a small rational cone around the
actual weight direction inside their strict positive
half-spaces, take a regular subdivision and use the cone
containing that direction.  After quotienting out the kernel
there are no rational relations, so the direction does not lie
in a proper rational face.  The dual unimodular basis and the
chosen ground scalars give the required positive coordinates.
Only this finite lattice is changed.

Finally we construct \texttt{ChartExtendsSameResidue} and
\nolinkurl{ChartExtendsTranscendentalResidue} on the local rings
in their definitions.  In either case put
\[
 I'=\mathfrak m_V R'+(x'_0,x',y')R'.
\]
In the same-residue case each adjoined generator $s$ is
congruent modulo $I'$ to an old element $s_0\in R$, and
every old maximal-ideal generator belongs to $I'$.
Every $g\in R[s]$ is therefore congruent to some $g_0\in R$.
For a localization denominator $h$ of norm one, its
representative $h_0$ also has norm one, and
\[
 \frac{g}{h}-\frac{g_0}{h_0}
 =\frac{h_0(g-g_0)-g_0(h-h_0)}{hh_0}\in I'.
\]
It follows that $R'/I'=R/\mathfrak m_R$: all small elements
are in $I'$ and the residue-separable description is
unchanged.  A finite affine model is obtained by adjoining
the same finite set to the old affine model.

In the transcendental-residue case the other new generators
belong to $I'$.  The new residue variable $\bar z$ is
transcendental over the old residue field, since that field
is algebraic over $\widetilde C(W)$.  If a polynomial
$H(z)$ with coefficients in $R$ is small, all its
coefficients are small, by reduction modulo
$\mathfrak m_R$ and transcendence.  They therefore belong
to $I'$.  After localization,
\[
 R'/I'=\kappa(R)(\bar z),
\]
which is finite separable over
$\widetilde C(W,\bar z)$, since the old residue field is
finite separable over $\widetilde C(W)$.  This proves the
new maximal-ideal and residue-separability fields.  The
remaining boundedness, value-independence, rank and
dimension fields are the displayed hypotheses of the two
predicates.  Thus both new abstract charts are constructed
from their standard presentations.
All five premises of $\mathsf S_{46}$ are now supplied.
Iteration produces a chart of $K_0(T)$ whose boundary/residue
coordinate field contains the old such field and every $T_i$.

\subsection{Fullness under finite Gauss adjunction}
\label{app:e3-gauss-fullness}

The Gauss adjunctions in the induction preserve both corank
and fullness. Corank preservation was proved above; we now
prove fullness by a uniform bound on dual derivations.

Let $K/C$ be full, choose an old chart $R$ with
$e=e(R)>0$, and let $D_1,\ldots,D_d$ be its logarithmic
dual derivations from $\mathsf S_{25}$.  They take values
in $K$ and form a $K$-basis of $\operatorname{Der}_C(K,K)$.
For a nonzero bounded $f\in K$, apply E2 with the original
affine model $A$ of $R$, marking $f$ and all the old
boundary coordinates.  The output $R_f$ contains $R$,
because it contains $A$ and inverts every old denominator
of norm one.  Its monomial denominators over $A\subset R$
and its marked old boundary coordinates make it a
refinement of $R$, and $f\in R_f$.

Write $d'_j$ for the dual derivations of $R_f$, and let
$\tau_i,\nu_i$ be the old coordinates and logarithmic
scales.  In the transition matrix
\[
 B_{ij}=d'_j(\tau_i)/\nu_i
\]
every entry has norm at most one.  In an ordinary direction
this follows from preservation of the chart ring by
$d'_j$.  In a logarithmic direction the old boundary
coordinate is a ground scalar times a unit times a Laurent
monomial in the new boundary coordinates; its logarithmic
derivative is again in the chart ring.  Moreover
$|\det B|\geq e$ by the definition of the old chart constant.
The adjugate formula bounds all entries of $B^{-1}$ by
$1/e$.  Expressing the old derivations in the new dual basis
and using $d'_j(f)\in R_f$ gives
\[
 |D_i(f)|\leq1/e\qquad(|f|\leq1).
\]
The actual group $|C^\times|$ is dense in
$\mathbb R_{>0}$: a nontrivial divisible real value group
contains all rational multiples of any nonzero value.
Apply the preceding inequality to $cf$ for ground scalars
with $|c|\leq|f|^{-1}$ tending to $|f|^{-1}$.  Since the
derivations kill $C$, it follows that
\[
 |D_i(f)|\leq M|f|\quad(f\in K),\qquad M=1/e\geq1.
\]

Let $L=K(t_1,\ldots,t_m)$ be any finite Gauss extension
with positive radii.  Extend each $D_i$ coefficientwise,
fixing the $t_j$, and append the derivations
$t_j\partial/\partial t_j$.  The Gauss maximum formula for
polynomials gives the same bound $M$ for every extended
derivation, since integer coefficients have norm at most
one.  The quotient rule extends the bound to all of $L$.
These $d+m$ derivations, denoted $E_i$, form an $L$-basis
of $\operatorname{Der}_C(L,L)$.

For any chart $S$ of $L$, with coordinates and scales
$\sigma_j,\lambda_j$, form
\[
 A_S=(E_i(\sigma_j)/\lambda_j)_{ij}.
\]
All entries have norm at most $M$: in a boundary direction
divide the homogeneous bound by $|\sigma_j|$; in an
ordinary direction use $|\sigma_j|\leq1$.
Choose a single such chart $S_0$ by E2.  Its matrix is
invertible because both sets of derivations are bases.
For every refinement $S$ of $S_0$, the chain rule gives
$A_{S_0}=A_S J^t$, where $J$ is the logarithmic
coordinate-change matrix.  Therefore
\[
 |\det J|
 =\frac{|\det A_{S_0}|}{|\det A_S|}
 \geq\frac{|\det A_{S_0}|}{M^{d+m}}>0.
\]
The right side is independent of $S$.  Hence $S_0$ has
positive chart constant and $L$ is full.  Moreover $S_0$
was arbitrary: every chart of this Gauss extension has
positive chart constant.  Taking $m=0$ proves the same
assertion for every chart of the original full $K$.
This proof works also in dimension zero, with the
determinant of the empty old matrix equal to one.

\subsection{A nontrivial starting family}
\label{app:e3-start}

The torus-invariance declaration $\mathsf S_{113}$ with
$\mathcal D$ shows that the protected tuple $T$ is Gauss over
$K_0$.  Apply the preceding construction to an E2 chart of
$K_0$.  In positive corank its resulting chart on $K_0(T)$ has
an ordinary coordinate $y_0$.  Shift this coordinate and hold
all boundary and residue coordinates fixed.  All $T_i$ are
then fixed as well.

Write $R$ for this chart and $Q_b$ for its unique point obtained
by replacing $y_0$ by $y_0+b$.  The other coordinates are fixed.
The $m=0$ conclusion of
Section~\ref{app:e3-gauss-fullness} proves $e=e(R)>0$
for this particular chart with its prescribed boundary
and residue coordinates.  Put $s_0=e^2/2$.  Since
$0<e\leq1$, we have $s_0<e^2$ and $s_0/e<1$.
For $|b|\leq s_0$ the near-point extension gives
$|Q_bf-f|\leq(s_0/e)|f|<|f|$ for all $f\ne0$.
Let $\mathcal S$ be the set of nonnegative radii for which
this strict inequality holds for every nonzero $f\in R$ and
every shift in the closed disc, and put $r=\sup\mathcal S$.
The shift $-y_0$ cannot satisfy it for $f=y_0$, so
$0<s_0\leq r\leq|y_0|<1$.

To treat the closed endpoint, observe that on every
closed disc of radius less than one, $b\mapsto Q_bf$ is a
uniform limit of polynomials in $K[b]$.  Indeed the standard
\'etale root is obtained by Hensel iteration, with unit
derivative and an initial error bounded by that radius;
the errors converge geometrically (or quadratically under
Newton iteration).  Unit denominators are treated by their
uniformly convergent geometric expansions.  For a Gauss
element $u$ of radius $r$, the inequalities on all smaller
discs and continuity of each finite polynomial's weighted
coefficient norm give
\[
 |Q_uf-f|\leq|f|\quad(f\in R).
\]
The constant coefficient, or evaluation at $b=0$, gives the
opposite Gauss bound $|Q_uf|\geq|f|$.  Thus $Q_u$ is
isometric on $R$ and extends isometrically to $K$.

Suppose equality $|Q_uf-f|=|f|$ holds for a nonzero $f$.
Set $z=Q_uf/f$, so $|z|=|z-1|=1$.
The boundary values form a rational basis of the relative
value group; clearing a finite rational relation gives
$m>0$, $\gamma\in C^\times$ and an integral exponent
vector $a$ with
\[
 e_f=\gamma f^m x^a\in K,\qquad |e_f|=1.
\]
The residue coordinates form a transcendence basis of the
residue field.  Consequently there is a polynomial
$H(Z)=\sum_{l=0}^d h_lZ^l$ with $d>0$,
$h_l\in V[W]$, $|h_l|\leq1$, $|h_d|=1$ and
$|H(e_f)|<1$.  The shift fixes $C,x,W$, and its isometric
field extension therefore gives
\[
 Q_u(e_f)=e_fz^m,\qquad |H(e_fz^m)|<1.
\]
Choose a polynomial approximation $\zeta(b)\in K[b]$ to
$Q_bf/f$ on the closed $r$-disc with error at most $1/2$.
All its weighted coefficients have norm at most one.
Since $|z-1|=1$ and $|\zeta(0)-1|\leq1/2$, at least one
positive-degree coefficient has weighted norm exactly one.
Let $i_0>0$ be the largest such index.  In
\[
 \Phi(b)=H(e_f\zeta(b)^m)
\]
the largest index of weighted norm one is $dmi_0$.
Its coefficient cannot cancel: the terms with $l<d$ have
smaller top index, and higher-index terms of $\zeta$ have
strictly smaller weighted norm.  The Gauss identity gives
$|\Phi(u)|\geq1$.  On the unit disc taking powers is
1-Lipschitz; hence
\[
 |\Phi(u)-H(e_fz^m)|\leq1/2,
\]
which contradicts $|H(e_fz^m)|<1$.  We have proved
$|Q_uf-f|<|f|$.  Gauss domination then gives the same strict
inequality for every $|b|\leq r$, so $r\in\mathcal S$.

We next prove that a uniform bound strictly below one fails.
Suppose at a Gauss point of radius $r$ that
$|Q_uf-f|\leq\theta_0|f|$ for all $f\in R$, with
$\theta_0<1$.  Choose
\[
 \theta'=\frac{\max(\theta_0,0)+1}{2},\qquad
 0<\theta'<1,
\]
and, using fullness and $\mathsf S_{24}$, refine to $R'$ with
\[
 e'=e(R')>\frac{1+\theta'}{2}.
\]
Then $\theta'<(e')^2$ and $\theta'/e'<1$.
Express the finitely many coordinates of $R'$, its
complementary boundary coordinate $x'_0$, and a standard
\'etale generator $\vartheta$ as $n/\mu$ with
$n,\mu\in R$ and $\mu\ne0$.  The polynomial approximations
above and continuity of their weighted norms allow a
common $s>r$, $s<1$, on whose closed disc all these finitely
many numerators and denominators satisfy the bound with
$\theta'$ in place of $\theta_0$.

At a Gauss point $u_s$ of radius $s$, the constant-term lower
bound makes $Q_{u_s}$ injective even before isometry is
known.  Extend it to a field map.  The quotient estimate
now bounds the errors of all the displayed elements of
$R'$ by $\theta'$ times their own norms.  In logarithmic
coordinates these are exactly the scale bounds required for
a near point with $\delta=\theta'$.  Unique near-coordinate
lifting followed by the near-point extension theorem,
using $\theta'<(e')^2$, gives a field map $\widetilde Q$ with
\[
 |\widetilde Qf-f|\leq\frac{\theta'}{e'}|f|<|f|.
\]
It remains to identify this map with $Q_{u_s}$.  They agree
on the coordinates of $R'$, and on $x'_0$ because
$x'_0=\varpi'/\prod x'_i$.  The standard monic polynomial
of $\vartheta$ therefore has the same transformed
coefficients under both maps.  Its coefficients change by
less than one, its original derivative is a unit, and both
images of $\vartheta$ are within distance less than one of
$\vartheta$.  Uniqueness of the simple Hensel root identifies
these images, hence identifies the field maps.  Gauss
domination gives the strict inequality on the entire
closed $s$-disc, contrary to $r=\sup\mathcal S$.

Thus the shift is graded-trivial but not uniformly close to the
identity.  These are different requirements in the original
\texttt{StartingFamilyData}.  For the prescribed finite
transcendence degree field $M\vee K(a)$, choose by $\mathcal B$
a Gauss element $u_0$ of radius exactly $r$.

We verify the Henselian-function field of the word
``letter''.  Put $L=K(u_0)$, $B=\mathcal O_L[S]$ and
$I=\mathfrak m_LB$.  Substituting
$y_0\mapsto y_0\pm u_0S$ in the finite standard presentation
gives a finite Hensel system over $(B,I)$: since $|u_0|<1$,
its reduction is the original constant system. Its distinguished
root is congruent to the old standard generator and its
Jacobian modulo $I$ is an invertible constant matrix.
Adjoining inverse variables
handles each denominator which was a unit in the chart.
Consequently the shifted image of every element of the
bounded algebra $R[u_0]$ is a Henselian function.  These
elements generate $L$ as a fraction field.

Here is the division argument needed for relative errors.
Let $h=P(y)$ be a Henselian function over $(B,I)$, represented
by $G(y)=0$ with its specified simple residue root, and let
$0\ne d\in\mathcal O_L$.  Suppose that at a unit Gauss
parameter over $L$ its value satisfies $|h|<|d|$.  Polynomial
Newton iteration gives approximations $y_n\in B^m$ to the
distinguished root, with errors tending to zero in the Gauss
norm.  To keep the iteration polynomial, carry an inverse
Jacobian matrix and update it by the usual Newton inverse
iteration; the initial inverse exists modulo $I$.  All
coefficients stay bounded, and the finitely many initial
error coefficients have maximum norm strictly less than one.
Thus the error norms tend to zero geometrically.

Choose $c\in C^\times$ with $0<|c|<|d|$ and then $n$ so
large that both the root error and $|G(y_n)|$ are less than
$|c|$.  The rescaled system
\[
 H(Z)=c^{-1}G(y_n+cZ)=0
\]
has coefficients in $B$, constant terms in $I$, and the
same invertible Jacobian modulo $I$.  Its distinguished root
has residue zero.  Moreover $|P(y_n)|<|d|$ at the Gauss
point.  The Gauss formula therefore places every coefficient
of $P(y_n)/d$ in $\mathfrak m_L$.  Every coefficient of
\[
 \frac{P(y_n+cZ)-P(y_n)}d
\]
also lies in $I$, because $|c/d|<1$ and $P$ has bounded
coefficients.  The polynomial $P(y_n+cZ)/d$ consequently
defines a Henselian function with residue zero.  Uniqueness
of the simple root identifies its value with $h/d$ at every
isometric base point and every unit-disc parameter.  This
proves the division assertion directly by a finite system.

The graded-trivial shift on $K$ extends to a graded-trivial
map on $L$ fixing $u_0$: the Gauss maximum formula proves
the strict relative inequality for polynomials in $u_0$,
and the quotient formula proves it for rational functions.
For $0\ne f\in R[u_0]$, apply the preceding division
argument with $h=Q_{\pm u_0S}(f)-f$ and $d=f$.
It gives
\[
 Q_{\pm P(u_0)s}(f)=P(f)\,g_f(P,s),
 \qquad g_f\equiv1\pmod I,
\]
where $g_f$ is a Henselian function over $(B,I)$.
Products and the equation $g_fZ-1=0$, with residue root
$Z=1$, give the same assertion for quotients.  Thus it
holds for every $f\in L^\times$.  This is exactly the
\texttt{EntireLetter.hf} field, with constant residue one,
for both signs.  The construction commutes with isometric
base embeddings by uniqueness of its Hensel roots.

The positive and negative shifts by $u_0a_{j_0}$ give inverse letters.  Their
additive law and equivariance follow from uniqueness of the
near-coordinate point and from extension of isometric points
by $\mathcal B$.  They fix $u_0$ and all $T_i$.

The required preservation of the parameter henselization also
holds. Evaluate the finite Hensel systems just constructed at
$S=a_{j_0}$. Since the shifts are graded on $L=K(u_0)$,
the tuple $a$ remains Gauss over their image of $L$.
Extending the field map by fixing $a$ therefore gives an
isometry on $L(a)$, and $\mathcal B$ extends it to an
ambient automorphism $g$. The finite Hensel systems give
$g(L(a))\subset L(a)^h$. The systems for the negative
shift give the same inclusion for the inverse map;
uniqueness of their Hensel roots identifies it with
$g^{-1}$ on this field. Functoriality and uniqueness of
henselization then give $g(L(a)^h)=L(a)^h$.
This is the actual \texttt{ParameterFamily.hens\_eq}
field for the starting family.

Use $\mathsf S_{48},\mathsf S_{78}$ to extend the existing
families and flows fixing $u_0$, and append the $u_0$-torus.
The Gauss invariant formula above preserves corank, and
Section~\ref{app:e3-gauss-fullness} preserves fullness.  Enlarge
the affine input to $A[V[u_0]]$ and the marks to
$\Psi\cup\{u_0\}$.  At the end of the argument, flattening
the tuples, uniqueness of coefficients under this purely
transcendental adjunction and $\mathsf S_{114}$ return the
conclusion for the original configuration.

\subsection{Move systems and the Theta construction}
\label{app:e3-theta}

Put $F=K(a)$ and let $E=F^h\subset\Omega$ be the actual
henselization supplied by $\mathsf S_{119}$.  It is algebraic
and immediate, so has finite transcendence degree over $C$.
The henselization-preserving field of each parameter family
gives a Gauss-point family $T_t$ on $E$.  The structure
$\mathcal B$ extends all its isometric embeddings and realizes
every isometric point of $K$ by an ambient automorphism.

Each $T_t$ has the Henselian shape needed by
$\mathsf S_{64}$.  To see the extra assertion, put a finite
set of bounded henselization elements in a finite separable
subextension and choose a primitive element $\theta$.
Approximate it by $b\in F$ more closely than the distance to
every other conjugate, and choose $q\in F$ of value
$v(\theta-b)$ by immediacy.  The element
$z=q/(\theta-b)$ has norm one and its other conjugates have
norm less than one.  Its monic minimal polynomial has integral
coefficients and unit derivative at $z$.  Choose a sufficiently
close approximate root in $F$.  The localization of
$\mathcal O_F[z]$ at this simple residue root is a local
\'etale domain over the valuation ring $\mathcal O_F$.
This local ring is a valuation ring by the \'etale
valuation-ring lemma \cite[Tag 0ASJ]{Stacks}.
It has fraction field $F(z)$ and is the valuation ring of
the chosen branch.  Every one of the specified bounded
elements therefore belongs to it and is a polynomial in
$z$ divided by an element outside its maximal ideal.
These are exactly the root, approximation and unit-denominator
data in \texttt{HasHenselianShape}.

Choose $n_K\geq\trdeg_C K$ and apply $\mathsf S_{57}$ to
the actual $k_0,C,K,\kappa,p,n_K,E,T_t$, with the two Hahn
predicates constructed above.  It returns a move system $S$
and all five identifications making it an
\texttt{IsAttachedSystem}: the graded-point class, its residue
field, the graded-trivial isometry group, the induced action
on coefficient-zero residues, and realization of legal moves
by actual points.  It also returns
\nolinkurl{ConnectedSubgroupsNilpotent}. This supplies the
nilpotence hypothesis for the word construction.

Extension from $E$ identifies the system's moves with actual
family translates.  Hence the existing family group laws
give composable moves in the point-class quotient.  The
starting family's graded, inverse, additive and uniformly
nontrivial fields give a nonzero additive starting action of
$S$.

We now define the higher-order parameter in $\mathsf S_{60}$.
For every balanced word shape and generic word
flow presented by that declaration, apply $\mathsf S_{64}$
with this $S$, its five attachment identifications, the
Henselian shapes, the equality of the norm absolute value and
the restricted valuation, a nonzero small ground element, and
the actual positive and negative starting letters.  The
balanced and generic premises are exactly those supplied to
this callback.  This realizes every requested word
specialization. The remaining fields are supplied by the infinitude
of $k_0$, the infinite rank of $\kappa/k_0$, and the inclusion
point of $K$.

Declaration $\mathsf S_{60}$ returns finitely many parameters
$\alpha_j\in k_0$, nonvanishing simultaneously at every
point, and additive, nontrivial, commuting residue actions.
Specialize each by the callback and compose the resulting
letters using $\mathsf S_{55}$; compose the inverses in the
reverse order.  The same declaration gives equivariance and
Lipschitz estimates.  Equality of point classes becomes the
required uniform \texttt{IsClose} statement.

Normalize the finite additive systems before choosing a common
Frobenius degree. If both highest matrices are invertible, multiply
by the inverse of the right-hand matrix first, making that matrix
the identity. Let $D$ be the largest of the resulting degrees
$D_t$. Replace every equation of the $t$-th system by its
$p^{D-D_t}$-th power. In characteristic $p$ this preserves both
its zero set and its strict norm-less-than-one test. The right
highest matrix remains the identity; the left highest determinant
still has norm one. Thus all systems now have degree exactly $D$,
with bounded lower coefficients and the required highest matrices.
The attachment identifications put their residue coefficients in
the residue field of $K(a)$; lift them to bounded elements of
that field.  The returned normalized leading matrices give
unit leading determinants, and the positive and inverse
systems have bounded coefficients.  This constructs the
actual systems $\psi$ and all fields of
\texttt{ThetaPushProperties}.  Specialization preserves each
common semi-invariant fixed by the starting family.  Finite
composition therefore fixes every protected $T_i$.  Record
this as the predicate \texttt{Fx} when constructing the tower.

\subsection{Towers and actual pushed families}
\label{app:e3-push}

Enumerate all actual non-tight axes by $\ell_A$.  Declaration
$\mathsf S_{72}$ gives their entire letters, retaining the
series-evaluation identities of $\mathsf S_{77}$.
Take the union of generators of $A$ and one affine model
$B_l$ for each axis, and mark the finitely many denominators
clearing these generators over $A$ and over each $B_l$.
This supplies monomial denominators over all the input models
at once. The assertion for an arbitrary other affine $B'$ with
the same flow localization follows as well. Every coefficient
in $B_l$ is a fraction of elements of $B'$ with denominator
of norm one. For a given numerator and monomial denominator in
$B_l[V[u]]$, clear their finitely many coefficients by one
product of such denominators. That product is a unit of the
final local chart, because it belongs to the flow localization
contained in the chart and has norm one. Multiplying a monomial
denominator by it preserves monomiality and puts both numerator
and denominator in $B'[V[u]]$. Thus the quantifier covers every
affine model defining that same flow ring.

Use $\mathsf S_{73}$ for eventual local-henselization
membership, $\mathsf S_{71}$ with the ground and $\mathcal D$
for the required dense-value property, and $\mathsf S_{115}$
for a push tower.  Declaration $\mathsf S_{89}$ supplies the
graded-trivial extension.  If $q<1$ is the maximum of the
finite list of caps (put $q=0$ for an empty list), choose
$\rho_0=2/(1+q)>1$.  Every old radius times $\rho_0$ is less
than one.  Apply $\mathsf S_{75}$ to the actual Theta letters,
the predicate \texttt{Fx}, all the group laws, the initial
marks and the old non-tight radius elements.  Its quantifiers
give
\[
 \exists C_1,\rho_A>1\quad
 \forall S_2\text{ finite}\quad\exists X,
\]
with $\rho_A|\nu_A|=1$, all $S_2$ adapted in $C_2$, all old
non-tight radius elements divided by $\nu_A$ adapted, and
the group-law approximation.  Later witnesses may thus be
chosen after seeing $\rho_A$.

Declarations $\mathsf S_{91},\mathsf S_{84}$ supply the
restricted-series and Gauss-norm predicates.  Apply
$\mathsf S_{85}$ to $X$, $\mathcal B$, the actual valued
function field $K$, and the prescribed finite-transcendence-
degree field $M$.  We obtain a pushed embedding $Q$, with
center preservation, movement of points over the valuation,
strictly smaller relative corank, and a fresh Gauss tuple
$(u,s',c)$ over $M\vee K(a)$ of radii $(r_u,1,1)$.

The image Gauss assertions require a separate check. Put
$v=s'/u$, $F=K(a)$ and $L=Q(K(u))$. The invertible Laurent-monomial
substitution $(u,s')\leftrightarrow(u,v)$ in the initial
Gauss tuple shows that $(a,u,v,c)$ is jointly Gauss over
$K$, with radii $(1,r_u,r_u^{-1},1)$. The restricted-series
expansion from $\mathsf S_{91}$ writes the value of $Q$ on
$C_3$ as a convergent series in $\nu_4v$, with coefficients
in the closure of $K$; the latter assertion follows also
by Newton approximation of each coefficient's finite
Hensel presentation. Hence
\[
 Q(K)\subset\overline{K(v)}.
\]
The Gauss identity persists over a closure by approximating
the finitely many coefficients of each polynomial.
Consequently $(a,c)$ is Gauss over $Q(K)(u)=L$, and
$(c,u)$ is Gauss over $Q(K)(a)=Q_a(F)$, with radii
$(1,r_u)$, where $Q_a$ is the unique extension of $Q|_K$
fixing $a$. Its existence follows from the Gauss independence
just established. In particular $u$ is Gauss over
$Q(K)(a,c)$. These closures are used only for norm
comparisons; every domain passed to $\mathcal B$ below
has finite transcendence degree.

The remaining fields of \texttt{PushedValuationData} are
constructed as follows.  First, $L=Q(K(u))$ is finitely
generated over $C$, so E2 supplies marked local uniformization
for $L$ and for every subsequent image embedding.
Declarations $\mathsf S_{94},\mathsf S_{93}$ with
$\mathcal D$ give the Jacobian bound.  On a marked chart
$R_1$ of $L$ containing the image of $C_3$ and the monomial
$u$, compare the dual-derivation determinants with those on
any later refinement $R''$.  The bound and the basis-change
identity give
\[
 e(C_1)\leq |J_{R''}|
 =|J_{R_1\to R''}|\,|J_{R_1}|,
 \qquad |J_{R_1}|\leq1.
\]
Thus every later logarithmic Jacobian has norm at least
$e(C_1)>0$, proving that $L$ is full.

Next solve the finite additive systems defining the
transition of each family.  The normalized parameter has
radius $R=r_u^{-1}>1$, and the highest Frobenius terms have
the form
\[
 A s^{p^D}=-v^{p^D}-\text{lower Frobenius terms},
 \qquad |A_{ij}|\leq1,\quad |\det A|=1.
\]
An invertible highest homogeneous matrix makes the polynomial
map finite and dominant and hence surjective; algebraic
closedness supplies a solution.  Since $A^{-1}$ is integral,
a coordinate of maximal norm greater than $R$ would
contradict the highest-term equation.  All solutions are
therefore bounded by $R$.  Terms of smaller Frobenius degree
have norm strictly less than $R^{p^D}$. Here $\overline F$
denotes the topological closure of $F$ in $\Omega$. The tuple
$v$ is Gauss over $\overline F$. Every old family sends
$F$ into $F^h\subset\overline F$, so it is enough to prove
the solution is Gauss over $\overline F$. In the displayed
equation each lower term is strictly smaller than
$R^{p^D}$. Adding these errors to $-v^{p^D}$ preserves
the Gauss identity. Multiplication by $A^{-1}$ preserves
it as well, since both $A$ and $A^{-1}$ are integral.
Thus $s^{p^D}$ is Gauss of radius $R^{p^D}$ over
$\overline F$. For any polynomial $P$ over this field,
$P(s)^{p^D}=P^{(p^D)}(s^{p^D})$; this proves the Gauss
identity for $s$ over this coefficient field. The inverse system,
with coefficients pulled back by the inverse old family,
gives the corresponding Gauss solution over its image of
$F$ by the same argument.

Here is the resulting norm comparison on an arbitrary
product-chart Hensel point $\pi$ extending $Q$ and fixing
$a$. Write $P_0$ for the original inclusion, $\phi_t$ for
the tower move of the old family, and $\Theta_z$ for the
positive Theta move with normalized parameter $z$.
The series for the level-two and level-four Theta maps
agree on the unit polydisc because both represent the
same letter. Evaluating their difference at a Gauss tuple
and using $\mathsf S_{84}$ makes every coefficient zero.
They therefore agree at $v$ wherever both series converge,
which gives $\Theta_v(P_0)=\pi$ on the first product chart.

For a solution $\psi_t(s,v)=0$, the tower's commutator
condition says that
\[
 W=\Theta_v^{-1}\phi_t^{-1}\Theta_s\phi_t(P_0)
\]
is $X.\texttt{Close}$ to $P_0$. More generally any point
so close to an isometric point of $F$ extends isometrically
to $F$: restrict to $C_1$, apply the already constructed
near-point theorem using
$\theta<e(C_1)^4\leq e(C_1)^2$, and extend to $K(a)$
by keeping the Gauss tuple $a$ fixed. The Gauss maximum
and quotient formulas preserve the strict relative error.
In particular the extension of $W$ has the same leading
terms as $P_0$, so $v$ remains Gauss over its image.

The structure $\mathcal B$ now supplies isometries $j_1,j_2$
of $\Omega$: $j_1$ extends this field point and fixes $v$,
whereas $j_2$ extends the old family on $F$ and takes
$v$ to $s$. Equivariance and uniqueness of the Hensel point
give, on the first product chart,
\[
 \Theta_v(W)=j_1\pi,
 \qquad \Theta_s\phi_t(P_0)=j_2\pi.
\]
The exact inverse identities in the tower cancel the
commutator and yield
$\phi_t\Theta_v(W)=\Theta_s\phi_t(P_0)$. For each
element $f$ of that chart whose family image lies in the
specified Henselization this reads
\[
 j_1\bigl(\pi(FF_t(f))\bigr)=j_2\bigl(\pi(f)\bigr).
\]
Taking norms gives $|\pi(FF_t(f))|=|\pi(f)|$.
Applying the inverse system gives the same equality for
$FF_t^{-1}$. Since the first product chart has fraction
field $F$, these equalities extend by quotients to exactly
the field norm comparison used below. This construction
works for every such $\pi$, by unique Hensel-point extension.

Use $\mathsf S_{98},\mathsf S_{92},\mathsf S_{108}$ to form
the product-chart henselization and its unique point $\pi$.
Let $Q_a:K(a)\to\Omega$ extend the new base map and fix $a$.
Evaluation of the old family at $\pi$ gives a map $\sigma_t$
with
\[
 |\sigma_t(f)|=|Q_a(f)|.
\]
The map $\sigma_tQ_a^{-1}$ is therefore isometric on the
image field $Q_a(K(a))$ with its induced valuation. Adjoin the
independent Gauss variables $c,u$,
fix them, and use $\mathcal B$ to extend this map to an
actual automorphism $g_t$ of $\Omega$.  Unique Hensel-point
extension identifies its inverse.  Both directions send
$L(a,c)$ into its henselization, and therefore preserve the
henselization.  This gives the actual parameter families
$FF_1(t)$.  They fix $u$ and satisfy
$g_tQ(f)=\pi(FF_t(f))$ for $f\in C_1$; when the right-hand
side is a parameter rational function this is its $Q_a$
value.  In particular every old torus formula
$T_i\mapsto T_i(1+a_l)$ remains an exact torus formula on
the image coordinates.

For the group laws one still needs a uniform estimate.
The tower has $\theta<e(C_1)^4$.  Fullness of $L$ and
$\mathsf S_{24}$ allow a refinement $R_1$ with
\[
 e(R_1)>\sqrt{\theta/e(C_1)}.
\]
The Jacobian bound gives $|J|\geq e(C_1)$, and
$\mathsf S_{65}$ gives the near-point coordinate error
$\delta'=\theta/|J|$.  Hence
\[
 \delta'\leq\theta/e(C_1)<e(R_1)^2.
\]
The near-point extension constructed above yields, for
every field element at once,
\[
 |P'f-Pf|\leq\frac{\delta'}{e(R_1)}|Pf|,
 \qquad \frac{\delta'}{e(R_1)}<1.
\]
To apply the estimate to every group-law triple, fix the
reference two-block Gauss tuple $(a'_0,a''_0)$ and
intermediate chart $C$ in the tower's group-law
approximation. For arbitrary new Gauss parameter blocks
$\alpha,\beta$ and their three translates, evaluate the
product chart of $C_2$ at the old-coordinate blocks of
$(\alpha,\beta)$ and at $Q$ on $C_2$. This is a centred
point, since these blocks are Gauss over $L$ and $Q$
preserves the centre. Declarations
$\mathsf S_{98},\mathsf S_{92},\mathsf S_{108}$ extend
it uniquely to
\[
 S_*=(C_2[a'_0,a''_0])^h_{\mathrm{centre}}.
\]
The reference three translates of each $f\in C_1$ belong
to $S_*$. For the composite translate this uses both
membership assertions in the approximation:
$FF_t(C_1)\subset(C[a])^h$ and
$FF_t(C)\subset(C_2[a])^h$; local idempotence then puts
the second translate in $S_*$. The direct translate lies
there after substituting
$a'_0+a''_0+c\,a'_0a''_0$. The actual translating
isometries and this centred point agree on the base chart
and the parameter generators. Uniqueness on these
Henselizations identifies their values with all three new
translates, including an arbitrary choice of the ambient
translating isometries.

Evaluate in this common point the strict ring errors and
the normalized coordinate errors of the approximation.
The former stay strictly less than one. The latter have
the form $\varpi\nu_i h_i$, with $h_i\in S_*$,
$\varpi$ a $C_2$-monomial and $|\varpi|\leq\theta$.
This centred point extends $Q$, which preserves the norm
of every $C_2$-monomial, and it bounds $h_i$ by one.
This gives the coordinate error at most
$\theta|Q(\nu_i)|$. Both new field points are isometric
and fix $u$. The ball and near-point construction above
therefore applies. Its extended point is the prescribed
third translate, since they agree on $Q(C_1)$ and $u$,
which generate $L$ as a field. It gives one relative
constant less than one for every element of $L$, as
required by $\texttt{IsClose}$. Apply this to the group-law approximation in the tower.
The transported law coefficients are the images of the old
coefficients, with zero coefficients in the new $c$
directions. This proves all the fields
$FF_1(t).\texttt{HasGroupLaw}$.

The construction of pushed Theta uses the movement-of-points
field of $\mathsf S_{85}$. The preceding uniform
near-point comparison applies to every $Q'$ with the same
field norm as $Q$: the comparison
$Q'Q^{-1}:L\to Q'(K(u))$ is an isometry, so transports
the image chart and all its Jacobian estimates.

Replace $s'$ by $s'+c$. The joint Gauss property is
unchanged by this invertible integral linear substitution,
so movement of points gives a map $Q^+$ with
$|Q^+(f)|=|Q(f)|$ for all $f\in K(u)$ and $Q^+(u)=u$.
On $C_1$ let
\[
 \vartheta(f)=T_2^+\bigl(Q|_{C_2},\,
             Q(\nu_2)c/u\bigr)(f).
\]
The tower's \texttt{close\_add} identity, applied to
$s'/u$ and $c/u$, compares this point with the level-four
point at $(s'+c)/u$, namely $Q^+$. Both parameters are
inside the tower radius since $r_u^{-1}<\rho$.
It gives strict error less than one on $C_1$ and
coordinate error at most $\theta$ times the logarithmic
scale. The uniform near-point comparison therefore extends
$\vartheta$ to $K$ with
\[
 |\vartheta(f)-Q^+(f)|\leq\eta|Q^+(f)|,
 \qquad \eta<1,
\]
so $|\vartheta(f)|=|Q(f)|$.

The invertible integral substitution
$(s',c)\mapsto(s'+c,c)$, followed by the invertible
Laurent substitution $(s'+c,u)\mapsto((s'+c)/u,u)$,
makes $(a,c,u,(s'+c)/u)$ jointly Gauss over $K$.
The level-four series puts $Q^+(K)$ in
$\overline{K((s'+c)/u)}$. Thus $(a,c,u)$ is jointly
Gauss over $Q^+(K)$. Strict relative closeness preserves
this Gauss property over $\vartheta(K)$. Consequently
$\vartheta(Q|_K)^{-1}$ extends by fixing $a,c,u$ to an
isometry on their adjunction to $Q(K)$, and $\mathcal B$
extends it to an actual ambient automorphism $g$.
The inverse formula is exact: the centred product-chart
points of $Q|_K$ and $\vartheta$ are related by the positive
tower move, so the tower's \texttt{m\_inv} field sends
the latter back by the negative move. Applying $g^{-1}$
and using equivariance of the finite Hensel systems gives
\[
 g^{-1}(Qf)=T_2^-\bigl(Q|_{C_2},\,
                 Q(\nu_2)c/u\bigr)(f)
 \quad(f\in C_1).
\]
Both signs are values of finite Hensel systems over
$L(a,c)$, so $g$ and $g^{-1}$ carry this field into its
henselization. They therefore preserve that henselization,
giving the actual parameter family $\Theta_p$ and both
fields of its required evaluation identity.

For additivity, choose a full further unit Gauss parameter
block $(b,d)$ over the finite-transcendence-degree fields
already used, including $K,u,s',a,c,L$ and the image of
$\Theta_p$ on $L$. Movement of points at $s'+c+d$
gives a single comparison map with the same norm as $Q$.
The instance of \texttt{close\_add} at the centred point
of $Q$ compares the successive moves at $c/u,d/u$ with
the single move at $(c+d)/u$. The instance at the original
point compares that single move with the level-four point
at $(s'+c+d)/u$. The ultrametric inequality therefore
gives the same strict ring and $\theta$-scale coordinate
errors for both comparisons with this one map.
The uniform near-point estimate
applies to both comparisons. Taking the maximum of their
two constants, each less than one, gives one relative
bound for their difference on every field element.
The complete pair $((a,c),(b,d))$ is jointly Gauss over
$L$. The structure $\mathcal B$ extends the isometry
fixing $L$ and carrying it to any prescribed pair of
Gauss parameter blocks. Equivariance transports the bound.
Every choice of translating isometry has the same
restriction to the relevant henselization once its base
point and parameter values are fixed, by uniqueness of
Hensel extension. Thus this transported comparison
identifies all three arbitrary translates. This proves
$\Theta_p.\texttt{HasGroupLaw}$, with all law
coefficients zero. The one-step comparison with $Q^+$
also gives the required near-point statement.

The variable $u$ is Gauss over $Q(K)(a,c)$, by the
restricted-series comparison above.
Declaration $\mathsf S_{48}$ supplies its actual torus family
$\tau$ with group law.  The image base is finitely generated
and the required parameter direction exists because the
Theta dimension is at least one.  These families, exact
identities, Gauss properties, fullness, rank equality and
strict corank decrease fill every field of
\texttt{PushedValuationData} at the actual pair $(C,\Omega)$.

\subsection{The universal tower descent premises}
\label{app:e3-tower}

Fix any actual tower $X$ and pushed datum $Y$.  The following
construction supplies all the predicates used by the descent
declaration $\mathsf S_{111}$.  Each composition is evaluated
at this $X,Y$ and at their actual function-field and Gauss
hypotheses.

Take Henselian values from $\mathsf S_{90}$, local
idempotence from $\mathsf S_{108}$, chart-point extension
from $\mathsf S_{92}$, toric-point extension from
$\mathsf S_{112}$, and stability from $\mathsf S_{104}$.
All receive the ground constructed above.  Use
$\mathsf S_{98}$ for product charts and, separately,
$\mathsf S_{97}$ for product charts with the same
$\varpi$.  The latter is the exact premise of
$\mathsf S_{111}$.

The generic identity point is $\mathsf S_{106}$.
Together with local idempotence it gives parameters in the
henselization by $\mathsf S_{86}$, and gives monomial bounds
for torus automorphisms by $\mathsf S_{95}$.
Gauss tuples of the Gauss base are supplied by
$\mathsf S_{83}$.  Use inverse-after-extension
$\mathsf S_{31}$ and center residue attainment
$\mathsf S_{61}$ in $\mathsf S_{88}$ to obtain the chart at
the image center.

The Henselian-functions predicates $\mathsf S_{51}$,
$\mathsf S_{52}$ and the integrally closed local ring
$\mathsf S_{53}$ give norm one at the shifted point through
$\mathsf S_{58}$.  Henselian values give commutation with
the point through $\mathsf S_{47}$ and inverse dynamics into
the ball through $\mathsf S_{54}$.  These and the Gauss
hypothesis give shifted dynamics into the ball by
$\mathsf S_{62}$ and onto the ball by $\mathsf S_{117}$.

The inverse-after-extension identity, the function-field
hypothesis and the Gauss tuple give almost-all
chart-compatible specializations by $\mathsf S_{101}$.
Use this in $\mathsf S_{66},\mathsf S_{67}$ for ball-point
actions and level-six membership; use $\mathsf S_{68}$
for extension and norm preservation.  Then
$\mathsf S_{99},\mathsf S_{100}$ give push into and onto,
and $\mathsf S_{116}$ gives the exact unit-ball domain.
Specialization $\mathsf S_{63}$, norm-preserving
specialization $\mathsf S_{59}$, the center chart and this
domain identity give the specialized chart by
$\mathsf S_{103}$.  Its Henselian values give specialization
with all the charts by $\mathsf S_{102}$.

Use generic-solution correspondence $\mathsf S_{37}$,
product charts, local idempotence, the parameters just
placed in the henselization, point extension and Henselian
values in $\mathsf S_{74}$ to get preservation of ball
norms by every family.  Eventual toric stability is
$\mathsf S_{110}(\mathsf S_{92})$; it and the monomial torus bounds give
tower stable toric refinement through $\mathsf S_{105}$.
Finally $\mathsf S_{87}$ gives dynamics and
$\mathsf S_{56}$ gives the monomial chart over the later
Gauss extension.  This is a finite acyclic construction of
all the higher-order descent inputs.

At a particular call to $\mathsf S_{111}$ one must still
provide the later extension $Z$, its ball property, an index
$j$ with $Z.r_j=Y.r_u$, a selected family set $J$, an affine
model $A_2$ for $C_2$, stable actual extended automorphisms
for $J$ and $\Theta_p$, all the required torus stability,
and marks of the form $\mu u^{e_0}b^e$ with $\mu$ a
$C_2$-monomial.  We supply these data in the successor
argument, together with the predicates just constructed.

\subsection{The corank induction with marks and radii}
\label{app:e3-successor}

The radius predicate is
$\mathsf S_{81}(\mathsf S_{69},\mathcal D)$.
In particular its divisor premise is supplied explicitly.
Together with $\mathsf S_{76},\mathsf S_{96},
\mathsf S_{109},\mathsf S_{104},\mathsf S_{113}$ and
$\mathsf S_{28}$ it supplies all seven inputs of the
zero-corank declaration $\mathsf S_{70}$.
The zero-corank construction first marks the finitely many
tight/unit-coefficient witnesses, the old radius variables,
the input marks and all clearing denominators for the affine
models.  E2 handles this entire finite set.  Zero corank
means that the ordinary-coordinate list is empty;
$\mathsf S_{109}$ stabilizes all families, and the toric
refinement and stability declarations preserve the marks.
The coefficient and unit-witness declarations give the
axis conclusions.  The new tuple may be empty.

Suppose now that the original corank is $c+1$ and the
conclusion is known for all coranks at most $c$.
Section~\ref{app:e3-start} supplies a starting family by a
corank-preserving Gauss adjunction.  The tower construction
gives $C_1,\rho_A$ before the later marks are selected.
Set
\[
 g_1=\min(g,\rho_A),\qquad\gamma=\sqrt{g_1}>1.
\]
For each tight axis choose its finite equality witness.
For an axis whose radius is strictly below its cap but is
not tight, choose a finite coefficient inequality witnessing
failure at some radius less than $\gamma r_l$.
Let $W_l$ denote these finite sets.  Use as the second
mark set in the tower
\[
 E=\left(\Psi\cup\{T_{\operatorname{var}(l)}\}_l
 \cup\{\text{all group-law coefficients}\}
 \cup\bigcup_lW_l\right)\setminus\{0\}.
\]
Thus all these nonzero elements are adapted monomials on
$C_2$.  The bounded law coefficients belong to $C_2$;
zero coefficients are handled separately as zero.

The image torus coordinates are
$\mathsf S_{33}(\mathsf S_{113})$.
The flow transport predicate is
\[
 \mathsf S_{36}(\mathsf S_{78},\mathsf S_{80},\mathsf S_{81}).
\]
Together with $\mathsf S_{45},\mathsf S_{48}$,
$\mathsf S_{78}$, the radius predicate and
$\mathcal D$, they give the pushed induction datum via
$\mathsf S_{32}$.  The latter's divisor premise is again
explicit.  Later torus stability is
$\mathsf S_{44}(\mathsf S_{114},\mathsf S_{104},
\mathsf S_{48})$, so $\mathsf S_{40}$ supplies the actual
smaller-corank input $M_1,A_1,\Psi_1$ and its return map.
The pushed image has strictly smaller corank by
$\mathsf S_{85}$.

Before applying induction, adjoin one more Gauss variable
$b_*$ over this input and prescribe
\[
 |b_*|=r_u.
\]
Choose it Gauss over $M_1$, which contains the original
input and its parameters. Include it among the protected
variables, take affine input $A_1[V[b_*]]$, and use the marks
$\Psi_1\cup\{b_*\}$. Declarations $\mathsf S_{48}$ and
$\mathsf S_{78}$ extend every family and flow fixing $b_*$;
append the $b_*$-torus. The same flow-extension predicate
retains the old radii. Its Gauss adjunction preserves corank
and, by Section~\ref{app:e3-gauss-fullness}, fullness, so
induction applies to this augmented configuration with allowance
$\gamma$. Flatten the tuple consisting of $b_*$ and the
induction's later variables; joint Gauss independence and
$\mathsf S_{114}$ combine the torus actions. This flattened
tuple is a Gauss output for the original input of
$\mathsf S_{40}$, so its return map applies. In particular the
later tuple $b$ contains $b_*$ as a specified entry.  Its corresponding
index $j$ therefore satisfies the exact identity
$Z.r_j=Y.r_u$ needed by $\mathsf S_{111}$.

The later ball property holds at every centred point,
with its given valuation. The determinant $J$
from $\mathsf S_{93}$ is an $R_1$-monomial; hence a centred
point $\pi$ satisfies $|\pi(J)|=|J|\geq e(C_1)$. The tower
bound $\theta<e(C_1)^4\leq|\pi(J)|^2$ allows
$\mathsf S_{65}$ to lift the prescribed near point while
fixing $u,b$. Extend the resulting point to the product
chart $R_1[a]$ by fixing the values $\pi(a)$. Its polynomial
values differ from those of $\pi$ by less than one; every
old localization denominator has value of norm one and retains
that norm, so this extension localizes. The definition of
$X.\texttt{Close}$ already fixes $a$. We have thus obtained
the required product-chart point in the same unit ball and
all the equalities in the later ball property.
Take $A_2$ from the actual affine model in $C_2$ and let
$J$ be all the old families.  The induction output and the
return map of $\mathsf S_{40}$ supply actual stable
extensions of each family and of $\Theta_p$, fixing the
later variables, and the stability of every required torus
action.  Every $\psi\in E$ satisfies the mark-shape premise
of descent with $\mu=\psi,e_0=0,e=0$.
Section~\ref{app:e3-tower} now gives all remaining
arguments of $\mathsf S_{111}$, whose conclusion applies
to all the relevant ball points.

The pullback declaration
$\mathsf S_{39}(\mathsf S_{48},\mathsf S_{104})$
returns a chart in $K(u,b)$ with monomial denominators over
$A[V[u,b]]$ and every $B_l[V[u,b]]$, the original marks
and all new variables adapted, all old families extended
and stable while fixing the new variables, and all the
new torus actions stable.

For each non-tight axis the permitted-variable statement
in the induction datum and output gives an allowed selected
variable $z_l$.  The two radius estimates are
\[
 |z_l|<\gamma r'_l,\qquad r'_l<\gamma r_l,
 \qquad |z_l|<\gamma^2r_l\leq g r_l,
 \qquad\gamma^2\leq\rho_A.
\]
The cap inequality is retained separately by the transport
and induction predicates.  Declarations $\mathsf S_{35}$
and $\mathsf S_{34}$ supply both letter/series directions;
$\mathsf S_{38}$ supplies the ball forms, including the
finite exceptional-parameter condition when the cap is
not reached.  Use
$\mathsf S_{42}(\mathsf S_{79},\mathsf S_{107},\mathsf S_{112})$
to obtain
all-order integrality and the unit-coefficient condition.
Perform the finitely many necessary toric refinements one
axis at a time;
$\mathsf S_{43}(\mathsf S_{104},\mathsf S_{107})$ preserves all previously
obtained axis, stability and marking properties.

For a tight axis retain its original radius variable.
Its equality witnesses were included in $E$.
Declaration $\mathsf S_{41}$, with
$\mathsf S_{78},\mathsf S_{81},\mathsf S_{76},
\mathsf S_{96}$, gives the complete coefficient conclusion
after the refinements.  A marked tight axis is in this
branch and is never replaced.  A norm-one element of the
valuation-center local chart is a unit, so the indicated
positive-degree coefficient has the required unit meaning.
Coefficients on the purely transcendental extension are
uniquely determined by their values on $K$ and by fixing
the new variables; the conclusion therefore has the stated
quantifier over all allowed extended flows.

This constructs the successor from the hypotheses for all
smaller coranks.  Ordinary strong induction on the finite
natural number corank gives
\nolinkurl{StabilizingGaussExtensionExistsAtCorank} at $(C,\Omega,c)$
for every $c$, and evaluating at each input's actual corank
gives \nolinkurl{StabilizingGaussExtensionExists} at $(C,\Omega)$.
Its fields are exactly the marked, family, torus, radius
and all-order coefficient conclusions of
Proposition~\ref{val:marked-gauss}.

All local-uniformization calls in this construction use E2
on the same finite-type function field supplied to that
call, with the displayed finite marks selected in advance.
The henselizations are auxiliary ambient constructions;
the final function field is $K(u,b)$. The valued premises
in this appendix follow from E2 and the fixed E3 components.
This gives their pointwise mathematical instantiation at
the actual pair $(C,\Omega)$.

\end{document}